\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox,afterpage}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage{refcount}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=3,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Parameter arrangements and Kazhdan-Lusztig bases with unequal parameters},pdfauthor={Yifeng Zhang}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}

\newcommand{\ba}{\mathbf a}

\newcommand{\spc}{\operatorname{sp}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Frac}{\operatorname{Frac}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title{Parameter arrangements and Kazhdan--Lusztig bases with unequal parameters}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\begin{document}
\begin{abstract}
The Kazhdan--Lusztig basis of a Hecke algebra depends on the order of its parameters.
Even when all cells stay fixed, the support of a simple multiplication can change.
We establish a common finiteness criterion for basis arrangements, labelled multiplication graph arrangements and Geck's equivalence classes.
For irreducible affine systems, we determine the least complete cell arrangement and give finite tests for preorders and chamber generation.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
For the basis of Kazhdan and Lusztig \cite{KL}, the
coefficients below a leading term are selected by their
exponents. With unequal parameters, changing the order
of the exponents can change the basis \cite[\S\S5--6]{LusztigBook}.
Geck \cite[\S2]{Gcompute} used simultaneous specialization
of these coefficients and of the simple multiplication
formulas to compare weight functions. At the end of that section Geck suggests studying these
equivalence classes for affine Weyl groups. We ask when
their number is finite. Bonnaf\'e's
semicontinuity conjectures \cite{BonSemi,BonBook} concern
the resulting cells and their modules. A single comparison
of parameters can affect these questions differently.
In the free product of three groups of order two, for
example, infinitely many distinct changes of simple
multiplication occur on a cone with constant cells
(Example~\ref{ex:freechanges}).

In finite type the asymptotic range of type $B$
\cite{BI,BonnafeAsym} and the domino description
\cite{BGIL,TangDomino} give precise information about
the partitions. The wall filtrations in
\cite{ZS,ZFinite} concern the corresponding integral
modules. For positive integral weights in type $B$ the
two adjacent intervals determine the recursive order
at each positive integral ratio \cite[Theorem~1.1(2)]{ZOrder}. The
individual coefficients of simple multiplication
require a separate comparison, even on a single
open interval. Parabolic induction
\cite{GeckInd,GeckRelative} and Guilhot's sufficient
bound for a parabolic to retain its cells
\cite{GuilInd} provide a way to study both questions.

In affine type, Du's polyhedral description
\cite{DuSign}, Guilhot's translation results
\cite{GuilTrans} and the affine hyperplane regions
of Gunnells \cite{Gun} relate cells to the geometry
of alcoves. Explicit partitions and leading products
are available in low rank
\cite{Guilhot,GPC,GPG}. The affine filtrations and
necessary walls in \cite{ZAffine} concern particular
families. For general affine rank we use Tang's
preprint \cite{TangAff} and the results on degree
detection, specialization and integral modules
in \cite{SeriesII,SeriesIII,SeriesIV}. The distinction
between a fixed partition and generation by nearby
partitions is essential in view of \cite{SeriesIX,SeriesXI}.

Fix a Coxeter system $(W,S)$ of finite rank. A weight
assigns an element of a totally ordered abelian group
to each simple conjugacy class. An arrangement compares
finitely many integral linear forms in these weights.
It is complete if it contains all coordinate hyperplanes.
A facet prescribes the signs of its defining forms, including
possible zeros. A chamber has no zero signs.
A common canonical column on a facet is one Laurent
combination of standard basis elements giving a
specified canonical basis element $C_w$ at every
weight on the facet. The labelled graph records
$y\xrightarrow{s}z$ when the coefficient of $C_z$ in
$C_s C_y$ is nonzero. The left preorder has $z\le_L y$
when $z$ is reachable from $y$. Inversion gives the right
preorder and the transitive closure of their union gives
the two-sided preorder. Cells are the corresponding classes
of mutual reachability. Geck's equivalence is generated
by simultaneous specializations satisfying the strict
sign tests of Section~\ref{sub:weight}.

\begin{theorem}\label{xii:overview}
\begin{enumerate}
\item A finite arrangement giving common canonical columns
on the full space of ordered weights exists if and only if
every irreducible component is finite, has rank two or
has just one simple conjugacy class. The same criterion
characterizes the existence of a finite arrangement fixing
the labelled graph on the full space and the finiteness of
the number of Geck equivalence classes of positive integral
weights.
\item In type $F_4$ let $a,b$ be the positive weights along
the chain, two generators of each weight. The least sets
of walls fixing the one-sided and two-sided preorders
on facets are respectively $b/a\in\{1/3,1/2,1,2,3\}$ and
$b/a\in\{1/2,1,2\}$, with ratios read by cross multiplication.
For each preorder five fixed comparisons of elements of
$W$ determine the relation for all nonnegative weights.
Four do not suffice even for positive weights.
\item For an irreducible affine system one can compute a
finite arrangement controlling all three cell preorders
and the smallest complete arrangement fixing the three
cell partitions on its facets. At every ordered weight
each two-sided cell meets a finite standard parabolic.
Generation by incident chambers and zero-weight
translations admits a finite test on a ball in $W$.
\item For $K\subseteq S$ and a nonnegative weight $L$,
the three conditions that $W_K=\langle K\rangle$ be a
union of left cells, a union of right cells and a union
of two-sided cells are equivalent.
If $W_K$ is finite, the common criterion is
\[
 L(t)>L(w_K)-L(w_{J_t})\quad(t\in S\setminus K),\qquad
 J_t=\{s\in K:st=ts\},
\]
where $w_P$ denotes the longest element of $W_P$.
\end{enumerate}
\end{theorem}

Section~\ref{sec:pre} gives the preliminary results.
Section~\ref{sec:limits} studies the number and variation
of the values of Lusztig's $\ba$-function.
Section~\ref{sec:edges} proves the classification in
Theorem~\ref{th:allgraphs} and compares the preorders in
type $F_4$ in Theorems~\ref{th:Fjump} and~\ref{th:Fpreorders}
and Corollary~\ref{cor:Ffive}.
Section~\ref{sec:aff} gives
short representatives and the affine tests of
Theorems~\ref{th:test}, \ref{th:affine} and~\ref{th:affpre}.
Section~\ref{sec:parthreshold} proves the parabolic
criterion in Theorem~\ref{th:parbound}, including the
infinite case, and identifies the quotient below a
simple weight. Sections~\ref{sec:heavy} and~\ref{sec:delete}
describe cells after adjoining generators of large
weight and reduce generation at a given weight by
removing generators of maximal weight. The proofs of Theorems~\ref{th:Fjump} and~\ref{th:width}
include the finite column calculation in type $F_4$ and the
prefix comparisons for the sharp strip widths.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:pre}

\subsection{Weights, cells and their modules}\label{sub:weight}
Let $(W,S)$ be a Coxeter system, with $S$ finite unless a
reflection subgroup is under discussion. Write $m_{st}$ for
the order of $st$, $\ell$ for length, $\le$ for Bruhat order
and $W_K$ for the parabolic subgroup generated by $K\subset S$.
We call $K$ spherical if $W_K$ is finite and then
write $w_K$ for its longest element. The spherical rank
is the largest cardinality of a spherical subset of $S$. A dot
between factors indicates addition of lengths. A prefix, suffix
or factor is understood in a reduced expression, so $u$ is a
factor of $w$ if $w=x\cdot u\cdot y$ for some $x,y$. Write
$\mathcal L(w),\mathcal R(w)$ for its left and right descent
sets, given by the simple reflections decreasing length on the
respective sides. Every finite subgroup is contained in a
conjugate of a finite standard parabolic
\cite[Proposition~29]{Cass}. We use the exchange condition, the word property, parabolic
factorization and the following facts
\cite[Chs.~1--2]{BjBr}, \cite[\S1]{BonDyer}. A descent set
generates a finite parabolic, and the longest word of any
subset of the left descents is a prefix. The element $u$ is
shortest in $W_Ku$ precisely if it has no left descent in
$K$. If $u$ has none but $uq$ does for $q\in S$, then
$uq=pu$ for some $p\in K$ and $\ell(uq)=\ell(u)+1$.
Ordering by prefixes gives the right weak order.
Each pair $x,y$ has a greatest common prefix, denoted
$x\wedge y$, by \cite[Theorem~3.2.1]{BjBr}. We will
use one more descent observation of Xi
\cite[Lemma~2.2]{XiComplete}. If the three exponents
among distinct $r,s,t$ are at least three, an element
with reduced prefix $rs$ cannot have $t$ as a left
descent. One may take its parabolic prefix on the three
letters before applying the result.

For two further prefix tests use the geometric representation
\cite[\S\S5.3--5.6]{Humphreys}, \cite[\S2.1 and
Proposition~2.1]{HL}. Write $\alpha_s$ for its simple roots
of norm one, with $(\alpha_s,\alpha_t)=-c_{st}$ for $s\ne t$,
where $c_{st}=\cos(\pi/m_{st})$ and $c_{st}=1$ for infinite
exponent. The action is $s(\beta)=\beta-2(\beta,\alpha_s)\alpha_s$.
For any reduced expression $s_1\cdots s_k$ of $x$ the roots
$s_1\cdots s_{j-1}(\alpha_{s_j})$ form its inversion set $\operatorname{Inv}(x)$,
the positive roots taken to negative roots by $x^{-1}$.
For a positive root $\beta$ with reflection $s_\beta$,
$\ell(s_\beta x)>\ell(x)$ exactly when $x^{-1}\beta$
is positive, by the inversion criterion
\cite[\S5.7]{Humphreys}. We also use the finiteness
criterion in \cite[\S6.4]{Humphreys}. The standard
form is positive definite exactly in finite type.
In a triangle with one exponent two and the others
$m,k$ this means $1/m+1/k>1/2$, by the determinant.
Two roots in one inversion set have inner product greater than $-1$.
Indeed if their inner product is at most $-1$, their
nonnegative span contains infinitely many positive roots of
their dihedral subsystem \cite[\S1.3 and Example~2.1]{HLR}.
All would be inversions. In particular a prefix $rs$
excludes descent $t$ if $c_{st}+2c_{rs}c_{rt}\ge1$, by
pairing $r(\alpha_s)$ with $\alpha_t$. This includes Xi's
observation.

In the geometric representation each reflection
determines a pair of opposite roots, and the roots
in the span of the simple roots for $K$ are precisely
the roots of the subsystem on $K$
\cite[\S5]{Humphreys}. We recall the double coset
factorization \cite[Proposition~2.7 and
Corollary~2.8]{BKPST}. If $d$ has no left or right
descent in $K$, it is shortest in $W_K d W_K$. Put
$P'=K\cap d K d^{-1}$ and $R'=d^{-1}P'd$.
Then
\[
 W_K\cap d W_Kd^{-1}=W_{P'},\qquad
 W_K\cap d^{-1} W_Kd=W_{R'}.
\]
Each element of the double coset is uniquely
$u\cdot d\cdot v$ with $u,v\in W_K$ and $v$ shortest
in $W_{R'}v$. In particular $dv$ is shortest on
the left for $K$. We use also the inverse form of
this rule.

In Section~\ref{sub:mixedpaths} we also use the
geometric representation with $c_{st}\ge1$ at
an infinite exponent. Faithfulness and the root
sign criterion still apply \cite[\S2.1 and
Proposition~2.1]{HL}.

We also use Speyer's theorem \cite{Speyer}. In an infinite
irreducible system of finite rank, repeating any fixed
ordering of the simple reflections gives a word all of
whose finite prefixes are reduced.

Let $\bar S$ be the set of $W$-conjugacy classes in $S$.
They are the components obtained by joining pairs with finite
odd exponent. Put $\Lambda=\Z[\bar S]$ as a free abelian
group, with basis elements $\bar s$. A weight $L$ is a
homomorphism from $\Lambda$ into a totally ordered abelian
group. Write $L(s)=L(\bar s)$ and extend to $W$ by adding
along a reduced word. Replace the target by the image
$\Gamma_L$ without changing the cells
\cite[Proposition~2.2]{BonSemi}. An integral weight takes
values in $\Z$. Positive and nonnegative refer to the values
on $S$, and the zero set is $\{s:L(s)=0\}$.

Put $A_L=\Z[\Gamma_L]$, now the group ring with monomials
$v^g$. The Hecke algebra $\HH_L$ has standard basis $T_w$,
length-additive products $T_xT_y=T_{xy}$, and
$T_s^2=1+(v^{L(s)}-v^{-L(s)})T_s$. The bar involution sends
$v^g$ to $v^{-g}$ and $T_w$ to $T_{w^{-1}}^{-1}$.
Use the bar-fixed basis
\[
       C_w=T_w+\sum_{y<w}p_{y,w}T_y,\qquad
       p_{y,w}\in\bigoplus_{g<0}\Z v^g,\qquad
       C_x C_y=\sum_z h_{x,y,z} C_z .
\]
This is the negative-power convention of
\cite[\S\S3--6]{LusztigBook}, \cite[\S1]{BonSemi}.
The $A_L$-linear anti-involution $*$ inverts indices of
either basis. The standard trace $\tau(T_w)=\delta_{w,1}$
satisfies $\tau(T_xT_y)=\delta_{x,y^{-1}}$.
Superscripts or subscripts specify the weight when necessary.
For $U\subseteq W$ let $\HH_L[U]$ be the $A_L$-span
of $\{C_w^L:w\in U\}$.

Write $m_i(w)$ for the number of occurrences of
the simple class $i$ in a reduced word. At an order
injective on $\Lambda$ an exponent $\gamma$ of
$p_{z,w}$ satisfies
\begin{equation}\label{eq:geckbox}
             |\gamma_i|\le m_i(w)-m_i(z)
                              \qquad(i\in\bar S).
\end{equation}
For positive orders use Geck's polynomiality for the
coefficient and its bar conjugate
\cite[Lemma~3.2]{Gcompute}, with one independent
variable per simple class. See also
\cite[Proposition~5.4]{LusztigBook}. For $z=w$ the
claim is immediate. The sign changes recalled below
give the assertion for arbitrary injective orders.
Triangular inversion preserves the estimate by
addition along chains.
In particular at positive equal weights $a$, the
lowest term of $p_{z,w}$ is $(v^a)^{\ell(z)-\ell(w)}$
with coefficient one, by the constant term assertion
of the same lemma. For the bar coefficients
$[T_z]\overline{T_w}$ we use the standard triangular
recursion of \cite[\S\S4--5]{LusztigBook}. The equation
for $p_{z,w}$ uses only bar coefficients with both
indices in $[z,w]$ and coefficients $p_{u,w}$ with
$z<u\le w$.

The left preorder $\leq_L$ is generated by $z\leq_L y$
if $h_{x,y,z}\ne0$ for some $x$. The subscript here denotes
the side. Use $\leq_R$ for right multiplication and
$\leq_{LR}$ for the preorder generated by both. One may
use simple generators, since they generate the algebra.
Mutual reachability defines the left, right and two-sided
cells. Write $\sim_\bullet^X$ for the equivalence at weight
$X$, with $\bullet=L,R,LR$. A lower set contains all
predecessors of its members. Its span is an ideal on the
chosen side. For a cell $E$ the module $V_E^X$ is the
quotient of its weak lower span by its strict lower span.
It has basis indexed by $E$. A two-sided section carries
two actions and an internal multiplication. Augmentation
$v^g\mapsto1$ gives the group ring $\Z W$ and the integral
module $\widehat V_E^X$. See \cite[\S8]{LusztigBook} and
\cite[\S2]{BonSemi}.

At any weight $x\cdot y\leq_R x$ and
$x\cdot y\leq_L y$, by the leading word in a product.
At positive weights suppose $ys<y<w<ws$ and
$\ell(w)=\ell(y)+1$. Let $c=L(w)-L(y)$. Then
\begin{equation}\label{eq:covercoef}
 [C_y](C_w C_s)=
 \begin{cases}
  0& L(s)<c,\\
  1& L(s)=c,\\
  v^{L(s)-c}+v^{c-L(s)}& L(s)>c .
 \end{cases}
\end{equation}
Indeed $p_{y,w}=v^{-c}$ by bar triangularity, since the
single deletion in $\overline{T_w}$ giving $T_y$ has
coefficient $v^{-c}-v^c$. The coefficient in question
is bar invariant with nonnegative part that of
$v^{L(s)}p_{y,w}$ by \cite[\S6.3 and Corollary~6.7]{LusztigBook}.
Use inversion for the left formula. More generally, when
$sy>y$ and all weights are positive, the top term
in $C_sC_y$ is $C_{sy}$. The only other terms have
indices $z<y$ with $sz<z$. In descending Bruhat order
the coefficient $M^s_{z,y}$ is the unique bar-fixed
polynomial with the same nonnegative part as
\begin{equation}\label{eq:Msimple}
       v^{L(s)}p_{z,y}-
       \sum_{\substack{z<t<y\\st<t}} M^s_{t,y}p_{z,t}
\end{equation}
by the same result of Lusztig. Each constant term
is used once in completing the polynomial by bar.
The exponents of $M^s_{z,y}$ are strictly between
$-L(s)$ and $L(s)$, by this rule and descending
induction, as in \cite[Proposition~6.4]{LusztigBook}.
We use Geck's equivalence for positive integral
weights \cite[Proposition~2.10 and Definition~2.13]{Gcompute}.
Call two such weights directly equivalent if both
are specializations of one positive ordered weight,
with the following two strict signs preserved
under both maps. Every lower monomial in a canonical
column stays negative in degree. In each nonzero
$M^s_{z,y}$ the exponents of its distinct monomials
retain their strict order. The maps are homomorphisms
on the parameter groups, with no other order
condition. Geck's equivalence is the transitive
closure. Each direct comparison gives the specialized
canonical columns and preserves the number of
monomials in each $M^s_{z,y}$. Thus the labelled
simple products have the same support throughout
each equivalence class.

At positive weights the right descent set is constant on a left cell
\cite[\S8.6]{LusztigBook}. Changing signs on any set of
weight classes gives an isomorphism $T'_s\mapsto\epsilon_s T_s$,
where $\epsilon_s=-1$ on the changed classes and $1$ elsewhere.
It takes $C'_w$ to $\epsilon_w C_w$ for the resulting sign
character and commutes with $*$. Thus the preorders are
unchanged, and one twists each external action accordingly
\cite[Proposition~2.4 and Corollary~2.5]{BonSemi}.

\subsection{Arrangements and specialization}\label{sub:arr}
A finite rational arrangement is given by nonzero forms
$\lambda\in\Lambda$, up to proportionality, and is
\emph{complete} if it includes the coordinate forms.
A facet prescribes all their signs. A chamber has no zero
signs. A facet $F$ is incident to a facet $F'$ on its
boundary side, written $F\subseteq\overline{F'}$, if the
signs on $F$ are obtained from those on $F'$ by allowing
some signs to become zero. For a complete arrangement the set
$I_F=\{s\in S:X(s)=0\}$ is independent of $X\in F$.
Put $W_F=\langle I_F\rangle$. Write $\operatorname{tr}^{F}_\bullet$
for the translation equivalence of $W_F$ on the left, right
or both sides. The join $\vee$ of equivalences is the
equivalence generated by their union.

We use the ordered-weight form of Bonnaf\'e's conjectures
\cite[\S\S3.B--3.E, 4]{BonSemi}. Conjecture~A asks for a
finite complete arrangement satisfying the following for
each side.
\begin{enumerate}
\item[(a)] The partition is fixed on every facet $F$, defining
$\sim_\bullet^F$.
\item[(b)] With $C$ ranging over the incident chambers one has
\begin{equation}\label{eq:join}
          {\sim_\bullet^F}
          =\operatorname{tr}^{F}_\bullet\ \vee\
                 \bigvee_{F\subseteq\overline C}{\sim_\bullet^C}.
\end{equation}
\end{enumerate}
The inclusion from right to left in~\eqref{eq:join} is
called refinement here. The converse is generation.
When A holds, the smallest such arrangement is the essential
arrangement \cite[Proposition~3.11]{BonSemi}. Conjecture~B
uses this arrangement. Fix a cell $E$ on $F$ and a weight
in one incident chamber. The chamber cells in $E$ are to be
grouped in finitely many blocks with smaller cells placed in
the same or earlier blocks. The integral module of $E$ should
have a filtration whose sections are the direct sums of the
chamber modules in these blocks. A positive-domain statement
uses only strictly positive weights, so the translations in
\eqref{eq:join} are trivial.

\begin{lemma}[Finite sign tests {\cite[Lemma~2.1]{SeriesII}}]\label{lem:sign}
The signs of finitely many lattice elements at an ordered
weight are realized by an integral weight. At bounded
input lengths the canonical columns, the inverses of the
transition matrices, the products and all comparisons
between their exponents are determined by a finite list
of such tests.
\end{lemma}

The sign realization is also \cite[Lemma~2.2]{ZS}.
The extension to products follows by triangularity as
in \cite[Lemma~2.2]{ZFinite}.

A weak specialization $Y\to X$ is a homomorphism
$\psi:\Gamma_Y\to\Gamma_X$ preserving nonnegativity with
$\psi Y=X$. Extension along $v^g\mapsto v^{\psi g}$,
denoted by $\spc$, identifies the standard bases. One has
\begin{equation}\label{eq:trans}
       \spc(C_w^Y)=C_w^X+\sum_{z<w}n_{zw}C_z^X,\qquad
                              n_{zw}\in\Z .
\end{equation}
Indeed both triangular changes have nonpositive exponents,
and bar invariance of the resulting entries forces exponent
zero. See \cite[Lemma~5.1]{ZS}, \cite[Lemma~2.1]{ZFinite}
and \cite[(2.1)]{ZAffine} for this comparison, also in the
dagger convention. The lexicographic lift $(X,Y)$ has
$X$ as first coordinate and specializes weakly to $X$.
For $X\ge0$ let $\mathscr Y_X$ consist of the positive
weights injective on $\Lambda$ which admit a weak
specialization to $X$. Following \cite[\S4,
Proposition~4.6]{SeriesVI}, set
\[
 {\equiv_\bullet^X}=\operatorname{tr}^X_\bullet\ \vee\
       \bigvee_{Y\in\mathscr Y_X}{\sim_\bullet^Y},
\]
where the translations use the zero subgroup of $X$.
Pointwise generation is the inclusion
$\sim_\bullet^X\,\subseteq\,\equiv_\bullet^X$.
The reverse inclusion is pointwise refinement.
Neither definition requires an arrangement.
If (a) holds, it gives the right side of~\eqref{eq:join}.
Indeed subdivision preserves the join, so one may add
sign images and use positive incident chambers by
changing signs at zero coordinates. Each such chamber
is represented by following $X$ with an injective chamber
weight in lexicographic order. Conversely every element
of $\mathscr Y_X$ is in such a chamber.

We will also use the description of orders in
\cite[Appendix~A, Proposition~A.6]{BonSemi}. On a
finite-rank lattice any weight is equivalent, after
identifying the image as an ordered group, to a finite
lexicographic list of real linear forms. Each successive
form is needed only on the common kernel of the preceding
ones and may be extended to the whole space. The length
of the list is at most the rank of the lattice.

We will also use real weight space and its dual lattice
$\Lambda$. A polyhedral fan is a finite collection of
closed polyhedral cones, closed under faces, with the
intersection of two cones a face of each. A complete
fan covers the space. One fan refines another if each
of its cones lies in a cone of the other. For a polytope
$K$ in the dual space, its support function sends $L$
to $\max_{x\in K}L(x)$. The normal cone of a nonempty face,
including $K$ itself, consists of weights at which that face attains
the maximum. The normal fan has the maximal linearity
domains of the support function as maximal cones
\cite[arXiv~v1, Lemma~1.5 and the following paragraph]{FIPoly}.
The relative interior of a normal cone specifies the
exact maximizing face. A rational polytope has rational
vertices.

\subsection{The leading ring and the integral hypothesis}\label{sub:properties}
For $p\in A_L$ let $\deg p$ be its largest exponent, with
$\deg0=-\infty$. Write $[v^g]p$ for its coefficient at $g$.
Chen and Hu \cite[Theorems~1.3--1.5, (1.2)--(1.3)]{CHbound}
give a uniform bound, depending only on $(W,S)$, for the
number of times a descent can be retained in the standard
basis expansion along a reduced word. In particular integral
weights have a finite degree bound, also at zero coordinates
where a retention gives zero. In
\cite[Theorem~B.1 and (B.2)]{CHbound} the proof assigns
to a path of the standard product $T_xT_y$ ending at
$z$ a set of positive roots made negative by both $y$
and $z$. In our convention this set is contained in
$\operatorname{Inv}(y^{-1})\cap\operatorname{Inv}(z^{-1})$.
Distinct roots in it have pairings of absolute value
less than one.
The negative triangular
changes of basis preserve a global upper bound. For integral
weights put
\[
 \ba_L(z)=\max_{x,y}\deg h_{x,y,z},\qquad
 \Delta_L(z)=-\deg\tau(C_z),\qquad
 \gamma_{x,y,z^{-1}}=[v^{\ba_L(z)}]h_{x,y,z}.
\]
Thus $\Delta$ may be infinite, and $\ba\ge0$ by $h_{1,z,z}=1$.
At ordered weights we use the same definition of $\ba$
when the maximum exists. An index $d$ is distinguished if
$\ba(d)=\Delta(d)$, and then
$n_d=[v^{-\ba(d)}]\tau(C_d)$.

By the \emph{integral hypothesis} on a zero set we mean that
every nonnegative integral weight with that zero set has the
following properties. We list the exact inputs so that the
statements for general systems are conditional only where
indicated.
\begin{enumerate}
\item[(H1)] One has $\ba\le\Delta$. The value weakly increases
on moving down the two-sided preorder. A comparison at equal
value on any side implies equivalence on that side.
\item[(H2)] The leading product
$t_xt_y=\sum_z\gamma_{x,y,z^{-1}}t_z$ on
$J=\bigoplus_w\Z t_w$ is associative, with $t_w^*=t_{w^{-1}}$.
A nonzero summand requires $x,y,z$ in one two-sided cell,
$z\sim_L y$, $z\sim_R x$ and $x\sim_L y^{-1}$.
\item[(H3)] Each left cell $D$ contains a unique distinguished
element $d$, with $d=d^{-1}$ and $n_d=\pm1$. The idempotent
$f_D=n_dt_d$ selects $D$ by right multiplication and $D^{-1}$
by left multiplication. The trace $\tau_J$ given by $n_d$ on
$t_d$ for distinguished $d$ and zero on other basis elements
satisfies $\tau_J(t_x^*t_y)=\delta_{xy}$.
\item[(H4)] On a level of $\ba$, every coefficient operator
of the left action commutes with every coefficient operator
of the right action. Here the actions are on the quotient
of the span of indices of value at least that level by the
span of those of strictly larger value.
\end{enumerate}
These are the usual consequences of Lusztig's P1--P15
\cite[\S\S14,18]{LusztigBook}. In particular (H3) uses
P2, P3, P5--P7 and P13, with no global unit required.
Under P4, (H4) is equivalent to P15 with independent
parameters \cite[\S14.2]{LusztigBook}, as in
\cite[\S2.3]{SeriesII}. Indeed, if the endpoints have
equal value, P4 forces each contributing intermediate index
to have that value. Taking coefficients in the two parameters
separately gives (H4), and summing gives P15. The
reformulation in \cite[\S14.15]{LusztigBook} assumes
P9 and P10 as well. Compare \cite[\S2]{Giso},
\cite[Proposition~2.3]{ZFinite} and \cite[\S2]{ZAffine}.
For the weaker hypotheses used below, P1 and P4 refer
just to the first two statements of (H1), and P7 to
cyclic symmetry of $\gamma$. Property P2 says that
$\gamma_{x,y,d}\ne0$ for distinguished $d$ requires
$x=y^{-1}$. We use these labels also at
zero or signed weights with the same formulas.
In the numbering of \cite[\S14.2]{LusztigBook}, P9
and P11 require that a comparison at equal value
give equivalence on the left and on both sides,
respectively. P13 requires a unique distinguished
$d$ in each left cell and $\gamma_{x^{-1},x,d}\ne0$
for every $x$ of that cell.
Property P3 requires for every $x$ exactly one
distinguished $d$ with $\gamma_{x^{-1},x,d}\ne0$.
P5 identifies this coefficient with $n_d=\pm1$ and
P6 gives $d^2=1$. The three left cell
relations of P8 follow by cycling $x\sim_L y^{-1}$ for a
nonzero $\gamma_{x,y,z}$. P10 is the right version of P9.
P12 identifies the value on a standard parabolic with the
intrinsic value, and P14 gives $x\sim_{LR}x^{-1}$.

Write $J[e]$ for the span of the indices of value $e$.
Throughout, (T) means that the maxima exist, P1 and P4
hold and the leading coefficients have cyclic symmetry.
Under (T) the leading product is associative, with the
support in (H2) and the trace
$\tau_J(t_z)=[v^{-\ba(z)}]\tau(C_z)$ satisfying
\begin{equation}\label{eq:weakorth}
            \tau_J(t_x^*t_y)=\delta_{xy}.
\end{equation}
See \cite[\S4.1]{SeriesII}, following the quotient argument
of \cite[Lemmas~3.6--3.7]{XieComplete}. Under (T) and P15,
the connected components of the graphs of nonzero left
and right leading multiplication are the respective cells.
Equal-value comparisons give equivalences on each side.
Adding P2 gives (H1)--(H4)
\cite[Proposition~4.9 and Corollary~4.10]{SeriesII}.
At integral weights P1 and P4 imply {\rm(T)}
\cite[Lemma~4.1]{SeriesII}. Under {\rm(T)} and P2 alone
the leading ring has local units. More precisely the
proof of \cite[Corollary~4.10]{SeriesII} gives diagonal
selectors $n_d t_d$ for the components of leading
multiplication. Each finite list of vectors admits a finite
sum of these selectors acting as an identity on both sides.
The components lie in the corresponding one-sided cells.

Write $M_b(h)$ for the matrix of left multiplication by
$h$ on the canonical section of value $b$. Under {\rm(T)},
\[
 \deg M_b(C_z)\le b,\qquad
 [v^b]M_b(C_z)=
 \begin{cases}
  \text{left multiplication by }t_z\text{ on }J[b]&\ba(z)=b,\\
  0&\ba(z)\ne b
 \end{cases}
\]
by \cite[(4.16)]{SeriesII}. Here matrix degree is the
supremum of the degrees of the entries. The entire action
is zero for $\ba(z)>b$ by P4.

At a common positive weight in finite rank,
boundedness \cite{CHbound} and positivity
\cite{EW} give {\rm(H1)--(H4)} by the argument
of \cite[\S15]{LusztigBook}, first for weight one
and then by rescaling. For a possibly infinite-rank
reflection subgroup at a common positive weight use
\cite[Proposition~3.4]{SeriesII} on the directed union
of its finite-rank standard parabolics. That proposition
also gives restriction of {\rm(H1)--(H4)} to a standard
parabolic at a fixed nonnegative ordered weight.

For type $A$ at positive weight we use the description in
\cite[Corollary~5.6 and Theorem~5.10]{GeckMurphy}.
Row insertion of a permutation in one-line notation
gives its insertion and recording tableaux. In each
row replace the first entry larger than the incoming
letter, inserting the displaced entry into the next
row. Append at the end if there is no larger entry,
and record the step in the new box. A two-sided
cell is specified by the shape, a left cell by the
recording tableau and a right cell by the insertion
tableau. For shape $\lambda$ at common weight $b>0$
the value is $b\sum_i(i-1)\lambda_i$. Indeed Geck uses
the conjugate shape, and the longest element of the
Young subgroup with block sizes $\lambda'_j$ has length
$\sum_j\binom{\lambda'_j}{2}=\sum_i(i-1)\lambda_i$.
The distinguished elements are the involutions.
Within a shape the leading basis multiplies as matrix
units with these row and column indices, up to the
sign of the intermediate distinguished element.
For permutations the lengths of the first row and
first column are the maximum lengths of increasing
and decreasing subsequences, respectively
\cite{Schensted}.

A ring, possibly without identity, is right
$s$-unital if $x\in xR$ for every element $x$ of the
ring $R$. Equivalently every finite list admits a
common $u\in R$ such that $xu=x$ on the list
\cite[Proposition~2.11]{Nystedt}. The involution will
give the left version as well. Higman's lemma
\cite{Higman} says that words in a finite alphabet
ordered by subword inclusion have no infinite
antichain, that is, no infinite set of pairwise
incomparable words. By taking reduced words and
using the subword criterion \cite[Theorem~2.2.2]{BjBr},
every Bruhat antichain in $W$ is finite.

\subsection{Zero weights}\label{sub:zero}
Suppose $L$ vanishes exactly on $I$ and is positive elsewhere.
Let $G=W_I$,
$\widetilde S=\{gsg^{-1}:g\in G,\ s\in S\setminus I\}$ and
$\widetilde W=\langle\widetilde S\rangle$. By
\cite[Theorems~1.1, 1.8 and Corollaries~1.3--1.4]{BonDyer},
$(\widetilde W,\widetilde S)$ is a Coxeter system and
$W=\widetilde W\rtimes G$. Its weight at $gsg^{-1}$ is
$L(s)$. In this Coxeter system we can use the
positive roots of the original representation whose
reflections belong to $\widetilde W$. The simple
roots are $g\alpha_s$ for $g\in G$, $s\notin I$.
In particular positivity and inversions for these
roots can be read in the original representation
\cite[Theorems~1.1, 3.6 and Lemma~3.5]{BonDyer}.
In $w=xg$ with $x\in\widetilde W$ and $g\in G$,
$\widetilde\ell(x)$ counts the letters outside $I$ in any
reduced expression of $w$. Write $\pi_I^+(w)=x$ for
this component in the positive system. For spherical
$P$ put
\[
 J_P=\{gsg^{-1}:g\in W_{P\cap I},\ s\in P\setminus I\}.
\]
Then $\pi_I^+(w_P)=\pi_I^+(w_P w_{P\cap I})=w_{J_P}$.
Indeed this projection has maximal positive length
in the finite positive subgroup for $P$
\cite[\S5.6, proof of Theorem~5.14]{SeriesII}.
We recall the matrix rule. For
$gsg^{-1},hth^{-1}$ use a shortest representative $v$ of
\[
  W_{I\cap s^\perp}g^{-1}h W_{I\cap t^\perp},\qquad
    s^\perp=\{q\in S:m_{qs}=2\}.
\]
For $s\ne t$ the exponent is $m_{st}$ if $v=1$ and $\infty$
otherwise. For $s=t$ the generators agree if $v=1$.
Otherwise the exponent is $m_{su}/2$ if $v=u\in I$ and
$\infty$ if $\ell(v)>1$, with $\infty/2=\infty$.

Bonnaf\'e \cite[Proposition~2.10 and Corollary~2.13]{BonSemi}
identifies the Hecke algebra with the corresponding crossed
product. For $x,y\in\widetilde W$ and $g,h\in G$ one has
\begin{equation}\label{eq:zero}
 C_{xg}=\widetilde C_x T_g,\qquad
 C_{xg} C_{yh}=\sum_z\widetilde h_{x,gyg^{-1},z} C_{zgh}.
\end{equation}
The left, right and two-sided cells are respectively
$G\widetilde D$, $\widetilde D G$ and $G\widetilde D G$,
taking a cell $\widetilde D$ on the corresponding side.

Here is the resulting transfer of the integral hypothesis,
as in \cite[\S2]{ZFinite}. If the positive system satisfies
(H1)--(H4), then $\ba(xg)=\widetilde{\ba}(x)$ by
\eqref{eq:zero}, and the trace vanishes off the identity
group component. Comparisons are comparisons in the positive
system up to the action of $G$. Thus (H1) follows. The leading
ring is $\widetilde J\rtimes G$, with trace supported on
$\widetilde J[1_G]$, where $[1_G]$ denotes the identity
component of this crossed product. The idempotent of
$G\widetilde D$ is the original idempotent of $\widetilde D$
in that component. This proves (H2)--(H3). In a triple product
with inputs $xg,yh,uk$, both orders in (H4) give the positive
comparison with inputs $x,gyg^{-1},(gh)u(gh)^{-1}$ and group
component $ghk$. Thus (H4) holds as well.

\subsection{Induction from a standard parabolic}\label{sub:parind}

Let $K\subseteq S$. Write $W^K$ for the shortest
representatives of the cosets $wW_K$, and $\HH_K$ for the
Hecke algebra of $W_K$ over the ambient coefficient ring.
The canonical basis restricts to $\HH_K$. We use Geck's parabolic
induction theorem \cite{GeckInd},
\cite[Proposition~3.2, Corollary~3.5 and
Theorem~3.6]{GeckRelative}. For a left cell $D$ in $W_K$
the induced module $\HH_L\otimes_{\HH_K}V_D^L$ is a
subquotient of the regular module with canonical basis
indexed by $xb$, $x\in W^K$, $b\in D$. In this quotient,
for $\bar C_b$ the class of $C_b$ in $V_D^L$, one has
\begin{equation}\label{eq:induce}
 T_x\otimes\bar C_b
 =\bar C_{xb}+\sum_{\substack{y\in W^K,\ \ell(y)<\ell(x)\\c\in D}}
            a_{yc}\bar C_{yc},\qquad \deg a_{yc}<0 .
\end{equation}

For the zero-weight extension see
\cite[\S2.7, (2.8)]{SeriesII}. Right equivalence in $W_K$
lifts to right equivalence after prefixing any $x\in W^K$.
This follows from the filtration of the right $\HH_K$-module
by representative length. The map to the parabolic prefix
$\pi_K(w)$, for which $\pi_K(w)^{-1}w$ is shortest modulo
$W_K$ on the left, preserves the right preorder. Thus
intersecting a right cell with $W_K$ gives a right cell
of $W_K$ if the intersection is nonempty. Inversion gives
the suffix map $\rho_K$ and the left versions. We use
these assertions for the one-sided partitions.
For spherical $K$ with positive weights on $K$,
\[
 C_{w_K}=\sum_{y\in W_K}v^{L(y)-L(w_K)}T_y .
\]
The right ideal $C_{w_K}\HH_L$ has canonical basis
indexed by words starting with $w_K$
\cite[\S\S8,12]{LusztigBook}. This holds even at
zero weights outside $K$. Indeed, in the standard
basis the joint equations $T_s h=v^{L(s)}h$ for
$s\in K$ determine the coefficients in each coset
$W_Kd$ from that at $w_Kd$, for $d$ shortest.
Their solution module has basis $C_{w_K}T_d$.
The $C_{w_Kd}$ satisfy the equations by the descent
formula, using~\eqref{eq:zero} when needed. They
are unitriangular in this basis with strictly negative
corrections by examining the entries at the longest
coset representatives. This also identifies the ideal
as the induced right module from the character
$T_s\mapsto v^{L(s)}$ of $\HH_K$.
For an even length element $w$ of an infinite dihedral
standard parabolic at positive weights the corresponding
formula is
\begin{equation}\label{eq:evenD}
           C_w=\sum_{y\le w}v^{L(y)-L(w)}T_y ,
\end{equation}
by \cite[\S7.1, Proposition~7.3, \S7.4 and
Proposition~7.6]{LusztigBook}. The interval contains
both alternating words of each strictly smaller
positive length, together with $1,w$. At equal weights
the formula holds at every length. For arbitrary
positive dihedral weights the formulas in
\cite[\S\S7.2--7.6]{LusztigBook} give fixed Laurent
expressions on each side of equality. Besides the top
term, the simple ascent products in infinite dihedral
type have nonzero coefficients drawn from $1$ and
$v^{a-b}+v^{b-a}$, where $a,b$ are the two weights,
with the support fixed in each range.
For $L(t)=b>L(r)=a>0$ and $2n+1<m_{rt}$, including
infinite $m_{rt}$, the odd length formula gives
\begin{equation}\label{eq:oddD}
 p_{t,t(rt)^n}=v^{-n(a+b)}\sum_{j=0}^n(-1)^j v^{2ja}
\end{equation}
by \cite[\S7.4 and Proposition~7.6]{LusztigBook}.

Guilhot \cite[Theorem~1.1 and Remark~4.2]{GuilInd} proves
that at positive integral parameters the complement of
$W_K$ spans a two-sided ideal in the canonical basis if
every weight outside $K$ exceeds a common degree bound
for products of standard basis elements of $\HH_K$.
In particular the cells of $W_K$ then remain cells in $W$.
See also \cite[Remark~7.9]{BGasym} for the finite case.

\subsection{Finite parabolics and affine Weyl groups}\label{sub:affinput}

In finite type we use
\cite[\S15]{LusztigBook}, \cite{EW},
\cite[Propositions~5.1--5.2]{Giso} and
\cite[Theorem~4.1]{TangP} for the positive integral hypothesis.
For rank at most three one can instead use
\cite[Theorem~9.1]{GaoXie}, including the finite
case $B_3$ discussed in \cite[\S25.1.A]{BonBook}.

For an irreducible finite factor with two weight classes
write $a,b$ for the simple values. The positive essential
walls in $B_n$ are $b=ja$ for $1\le j<n$, with $b$ the
end parameter \cite[Theorem~4.9]{ZS}. In $F_4$ they are
$b=a$, $b=2a$ and $a=2b$ \cite[Theorem~5.4]{BonSemi}.
In $I_2(2k)$ only $b=a$ occurs
\cite[Proposition~5.1]{BonSemi}, in agreement with $B_2$.
A one-class factor has no positive wall. The full
arrangements include the coordinates and all sign images.

The finite partition and integral conclusions A and B are
assembled in \cite[Table~1 and Corollary~4.4]{ZFinite}.
Left cells restrict to left cells by nonempty intersection
with a standard parabolic
\cite{GeckInd,GeckRelative}, \cite[Remark~3.13]{BonSemi}.

We also recall the finite character formula. For a positive
integral weight write $s_\chi$ for the Schur element of a
generic simple character $\chi$, normalized by
$\tau=\sum_\chi s_\chi^{-1}\chi$ over a splitting field.
Identify characters by deformation at $v=1$. For any constituent
of a left cell module in our $C$ convention the cell value is
$\tfrac12\deg_v s_\chi$. In the convention obtained by
$T_s\mapsto-T_s^{-1}$ one uses the sign twist, or equivalently
minus half the least exponent. See
\cite[\S\S20.6, 20.10--20.11]{LusztigBook},
\cite[\S4]{TangP} and \cite[\S4.1]{TangAff}.
For $F_4$ these latter values are linear on the chambers
defined by the three walls above, by \cite[Table~1]{Giso}.
For $B_n$ use the product of Chlouveraki and Jacon
\cite[Theorem~3.2]{CJ} with $q=v^{2a}$ and parameters
$v^{2b},-1$. In a label consisting of two partitions of
total size $n$, the only mixed factors have degrees determined
by $ah\pm b$, where
\[
 h=\lambda_i-i+\mu'_j-j+1,\qquad (i,j)\in\lambda .
\]
Here $\lambda,\mu$ are the two partitions in either order
and $\mu'_j$ is the height of column $j$. In particular
$1-n\le h\le n-1$, by $i,j\ge1$, $j\le\lambda_i$ and
$\lambda_i+\mu'_j\le n$. Thus both extreme degrees are
linear on those same chambers.

For an irreducible affine Weyl group we take the Coxeter
group itself. Write
\[
           W=\mathcal T\rtimes W_0,\qquad m=|W_0|,
\]
where $\mathcal T$ is the translation lattice and $W_0$
the finite Weyl group. In the Euclidean realization a word
traces a gallery of alcoves, the components cut out by the
reflecting hyperplanes. Starting at the fundamental alcove,
successive prefixes give the successive alcoves. A gallery
is reduced precisely when it crosses no hyperplane twice.
Use a reduced crystallographic root system $\Phi$ such that
$\mathcal T=Q^\vee$ is its coroot lattice. Write $\Phi^+$
for the positive roots, $\alpha_i$ for the simple roots and
$\varpi_i^\vee$ for the dual basis of fundamental coweights.
The hyperplanes are $H_{\alpha,j}=\{x:\alpha(x)=j\}$,
$\alpha\in\Phi^+$, $j\in\Z$. We use the left action on alcoves,
writing $\mathfrak a$ for the fundamental one, on which every
positive root lies between zero and one. Length counts the
hyperplanes separating $\mathfrak a$ and $w\mathfrak a$.
In particular, for translation $t_\lambda$ by $\lambda$
one has $\ell(t_\lambda)=\sum_{\alpha\in\Phi^+}|\alpha(\lambda)|$.
This length is invariant under conjugation. See
\cite[\S\S1.11--1.16]{LusztigBook},
\cite[Ch.~4]{Humphreys} and \cite[(1.17)]{Sol}.

For an equal-parameter calculation in
Section~\ref{sub:infproducts} put $R=\Phi^\vee$.
Thus the root lattice $\Z R$ of $R$ is precisely
the translation lattice $\mathcal T$ above. In particular the roots used in the partition
function below are the coroots of $\Phi$.
Let $R^+$ be its positive roots, $\rho$ their half-sum
and $\vartheta$ the dominant root of maximal norm
for a $W_0$-invariant Euclidean norm. Dominant means
lying in the closed positive chamber. For dominant
$\nu\in\mathcal T$ let $d_\nu$ be the longest element
of $W_0 t_\nu W_0$. These double cosets partition
$W$, since translation vectors are taken up to $W_0$.
One has $\ell(d_\nu)=\ell(w_0)+\ell(t_\nu)$, with
$w_0$ the longest element in $W_0$.

Write $F(\eta;z)$ for the polynomial whose coefficient
of $z^j$ counts multisets of $j$ positive roots of $R$
summing to $\eta$. For dominant $\lambda,\mu\in\mathcal T$
with $\lambda-\mu$ a sum of positive roots put
\[
 K_{\lambda\mu}(z)=\sum_{g\in W_0}(-1)^{\ell(g)}
            F\big(g(\lambda+\rho)-(\mu+\rho);z\big).
\]
For common weight $a>0$ the Lusztig--Kato formula gives
\begin{equation}\label{eq:weightmult}
 p_{u,d_\lambda}=
   v^{a(\ell(u)-\ell(d_\mu))}K_{\lambda\mu}(v^{-2a})
                \qquad(u\in W_0 t_\mu W_0).
\end{equation}
See \cite[(9.4) and the note following it]{LusztigMult},
\cite[Theorem~1.8]{KatoSF} and \cite[Theorem~3.17(c),(d)
and its proof]{NelsenRam}. In the latter notation
$q=v^a$, so (1.27)--(1.29) multiply the ordinary
Kazhdan--Lusztig polynomial at $q^2$ by
$q^{\ell(u)-\ell(d_\lambda)}$. The spherical
coefficient at $d_\mu$ is $K_{\lambda\mu}(q^{-2})$.
Equivalently use \cite[\S\S2.1--2.3, (2.3) and
(2.7)]{LPP} with their parameter equal to $v^{-a}$
and their root system equal to $R$. Conjugation by
the finite longest element takes the positive
fundamental alcove to their negative one and preserves
each $W_0$-double coset.

For nonnegative integral $L$ the Bernstein presentation
makes the Hecke algebra over $\C[v,v^{-1}]$ free of
rank $m$ on the right and on the left over the commutative
algebra $\C[v,v^{-1}][\mathcal T]$.
Use \cite[\S\S3.1--3.3 and Proposition~3.7(a),(b)]{LusztigGraded}
with translation lattice $\mathcal T$ and unnormalized
basis $v^{L(w)}T_w$. For nonzero numerical parameters
see \cite[Definition~1.6, Theorem~1.8 and (1.19)]{Sol}.
The quadratic parameters are $v^{2L(s)}$, including
the value $1$ at a zero weight. In our
normalization the monomial $\theta_\lambda$ in the Bernstein
subalgebra is $T_{t_\lambda}$ when $\lambda$ is dominant,
meaning that $\alpha_i(\lambda)\ge0$ for all $i$.
For $\lambda=\mu-\nu$ with $\mu,\nu$ dominant it is
$T_{t_\mu}T_{t_\nu}^{-1}$. The $W_0$-invariants in this
subalgebra form the centre
\cite[Proposition~3.11]{LusztigGraded}.

We will use one elementary consequence of the module
Gr\"obner basis algorithm \cite[\S\S2.4--2.5]{KR}.
Over an effective field, membership and intersection
of finitely generated submodules of a finite free
Laurent polynomial module can be computed. For clarity,
replace each variable $x_i^{-1}$ by a variable $y_i$
and add the vectors $(x_i y_i-1)e_j$ to the generators
in all components. This takes full inverse images in
a polynomial module. Division by a module Gr\"obner
basis tests membership. For submodules $F,G$ of a free
module $M$ compute in $M\oplus M$ with the second block
larger than every term of the first. Use generators
$(f,f)$ and $(0,g)$ from the two given lists.
The Gr\"obner basis vectors with second component zero
generate $(F\cap G)\oplus0$, by division on vectors
of the form $(u,0)$. Project back to the Laurent ring.
These operations use only arithmetic and zero tests in
the field, besides the operations on polynomial monomials.

In the right action convention of \cite{Gun},
the alcove of $w$ is $w^{-1}\mathfrak a$ in our notation.
In particular a statement about regions for left cells there
amounts to one for right cells under $w\mapsto w\mathfrak a$.

At positive integral weights we use Tang's preprint
\cite[Theorem~1.1]{TangAff} for P1--P15, including P12
for standard parabolics. In the notation of that
theorem take $R_0=\Phi^\vee$ and
$X=\Z R_0=Q^\vee=\mathcal T$. Thus the length-zero
group of this root datum is trivial, and its invariance
condition imposes no further identifications among
the parameters of the Coxeter system.
For a positive integral weight we need the following further
fact. Every two-sided cell meets a finite standard parabolic.
We give the sources by type, since the hypotheses used to
deduce this fact differ.

In affine types $\widetilde A_n$ $(n\ge2)$,
$\widetilde D_n$ and $\widetilde E_6,\widetilde E_7,
\widetilde E_8$, the odd bonds connect the diagram.
Rescale the common positive weight to one. Take the
adjoint group of the corresponding finite type in
\cite[\S\S1.2, 1.6 and Theorem~4.8(d), p.~312]{LusCellsIV}.
Its character lattice is the root lattice, which is
the coroot lattice under the simply laced identification.
Thus $W=W'$ in Lusztig's notation. The finite subgroup
$W'{}^I$ meeting the cell is generated by a subset $I$
of the affine simple reflections. For the comparison
with the extended group see \cite[\S4.10]{LusCellsIV}
and \cite[Remark~1.7]{Dawydiak}.

For $\widetilde G_2$ and the infinite dihedral group use
\cite[Theorem~8.30(1)]{SeriesVII}. In types $\widetilde B$,
$\widetilde C$ and $\widetilde F_4$ use finite parabolic
attainment for tempered representations, proved in
\cite[Theorems~6.1 and 7.1]{TangAff}. This is the hypothesis
of \cite[Proposition~4.3]{TangAff}. On a level $b$ it implies
that the complex leading algebra is generated as a two-sided
ideal by the units of its degree-$b$ finite parabolic cell
rings. Indeed, \cite[Lemmas~3.5, 4.2 and the proof of
Proposition~4.5, (4.7)]{TangAff} identify the Fourier algebra
and the generating idempotents with this product and these
units. Projection to any two-sided summand of $J[b]$ cannot
kill all of them. As each unit is supported on its finite
standard parabolic, the assertion follows.

For a direct product, the canonical basis is the tensor product
basis. Each simple multiplication acts in a single factor,
so two-sided cells are products, and the product of the
parabolic witnesses is a witness in the product group.
The same argument allows finite factors.

In affine root rank two one can use
\cite{GPG,GPC} in the unequal cases for the properties and
\cite[Theorems~5.2 and 5.4]{Guilhot} for the partitions.
The ordered and integral incidence statements in these two
cases are given in \cite[\S6]{ZAffine}.

We spell out the connected-component formulation of
\cite[Conjecture~3.3 and Remark~5.6]{Guilhot}, including
its proposed extension to infinite Coxeter groups. At positive
integral weights let
\begin{equation}\label{eq:Gmax}
 m_L(w)=\max\{\ba_{L|_K}(d):d\in W_K,\ W_K\text{ finite},
                             \ d\text{ a factor of }w\}.
\end{equation}
The two-sided cells should be the connected components
of its fibres under left and right simple steps, and the
left cells the components under left steps alone. For
$\widetilde C_2$ and $\widetilde G_2$ this is
\cite[Theorems~5.1 and 5.3]{Guilhot}. With P12 and (H1)
it gives $\ba_L=m_L$. Indeed, an attaining factor $d$
has $m_L(d)=m_L(w)$ by inclusion of factors, and deleting
the parts around it stays in this fibre. Thus $w$ and $d$
are in one two-sided cell and P12 computes its value.
In particular the formula~\cite[(2.7)]{SeriesII} applies
to these two affine groups, by the dihedral calculation
\cite[Table~1]{Guilhot}. The value formula extends to
positive ordered weights by the finite tests of
\cite[Theorem~3.1 and the argument following Example~3.3]{SeriesII},
applied to the given word and its finite parabolic factors.

The integral hypothesis holds on every zero set in finite
and affine type. Apply the reduction in Section~\ref{sub:zero}
separately to each irreducible affine component. In such
a component a proper $I$ has $W_I$ finite, so
$\widetilde S$ is finite. Here is one way to see that
the new factors are finite or affine. In the geometric
representation with unit simple roots $\alpha_s$ and
pairings $-\cos(\pi/m_{st})$, with $\pi/\infty=0$,
take the roots $g\alpha_s$ of the new generators.
For two of them the pairing is $(\alpha_s,v\alpha_t)$
in the double coset notation of Section~\ref{sub:zero}.
When $v=1$ or $s=t,\ v\in I$ the matrix rule follows
directly from the reflection formula. For an infinite
exponent the images of the roots in the Euclidean quotient
are parallel. Indeed a rotation in the finite linear group
coming from two nonparallel reflecting hyperplanes would
have a fixed point and finite order. The pairing must be
$-1$. Indeed for $s\ne t$ it is nonpositive since
$v\alpha_t-\alpha_t$ is a nonnegative combination of roots
in $I$. For $s=t$ the same combination has a nonzero
coefficient at a node not commuting with $s$ when the
generators are distinct. To see this, apply the rightmost
letter of a shortest $v$ first. It does not commute with
$s$, and each subsequent step adds a nonnegative multiple
of the corresponding simple root by the root criterion for
length in $W_I$. Thus the pairing is strictly less than one.
The new Coxeter matrix of pairings is consequently positive
semidefinite, so the assertion follows from the classification
\cite[\S\S1.11--1.15]{LusztigBook}. For $I=S$ the positive
subgroup is trivial. For direct products the bases and
cell modules are tensor products, the functions $\ba$ add
and the preorders are componentwise, by multiplying structure
constants and using one factor at a time.

We recall the facts on polynomial identities needed below.
The Jacobson radical is the intersection of annihilators
of simple modules. In a complex algebra of at most countable
dimension each radical element is nilpotent, and a complex
division algebra of at most countable dimension is algebraic
over $\C$, by \cite[Corollaries~3 and~$2'$]{Amitsur},
respectively. A primitive algebra, one with a faithful
simple module, satisfying a polynomial identity is a
matrix algebra of finite order over a division algebra
\cite[Theorem~1 and the first paragraph of its proof]{Kaplansky}.
The standard polynomial of degree $2m$ is the alternating
sum of the products of $2m$ variables over all permutations.
It vanishes on $m$ by $m$ matrices over a commutative
complex algebra by \cite[Theorem~1]{AmLev} and multilinearity.
Every polynomial identity on $r$ by $r$ complex matrices
has degree at least $2r$
\cite[\S3, Consequences~(2), p.~338]{Levitzki}.

\subsection{Degree detection and specialization}\label{sub:prior}

Here are the results on degrees used below. A column
means a left cell, and a row a right cell. For a cell
or a level the coordinate projection in the canonical
basis is denoted by $p_E$. A weak or strict cut at $e$
means the indices with $\ba\ge e$ or $\ba>e$,
respectively. We use $M_X^{\ge e}$ and $M_X^{>e}$ for
their integral spans in canonical coordinates.

Under the integral hypothesis on the zero set of an
ordered weight $L$, (H1)--(H4) hold at $L$. There is
a unique $z=d_L(w)$ with
$[v^0](h^L_{w^{-1},w,z}\tau(C_z^L))\ne0$. The coefficient
is one, the value is $\deg h^L_{w^{-1},w,z}$ and the
fibres of $d_L$ are the left cells
\cite[Theorem~3.1]{SeriesII}. Use $d_L(w^{-1})$ for
right cells. We distinguish the hypothesis on an entire
zero set from a hypothesis at a single weight.

With only {\rm(T)} at $L$, the same detecting coefficients
sum to one over $z$, and every nonzero term satisfies
\[
   \ba_L(w)=\ba_L(z)=\deg h^L_{w^{-1},w,z}
                      =-\deg\tau(C_z^L).
\]
Thus $z$ is distinguished. See \cite[Lemma~4.2]{SeriesII}
and the support property of the leading product.

For a weak specialization $Y\to X$ with group map
$\psi$, reverse the order of $\ker\psi$ while keeping
the quotient order to obtain $Y'$. Write
$b_w=\spc(C_w^Y)$ in $X$-coordinates. If (T) holds at
$Y,Y'$, it holds at $X$ and
\begin{equation}\label{eq:height}
 \ba_X(w)=\psi(\ba_Y(w)),\qquad
 M_X^{\ge e}=\bigoplus_{\psi(\ba_Y(w))\ge e}\Z b_w
\end{equation}
by \cite[Theorem~4.5]{SeriesII}. The strict version holds
as well. If P1 and P4 hold on a dense set of positive
integral directions, these assertions apply to every
weak specialization and values restrict to every
standard parabolic \cite[Theorem~4.7]{SeriesII}.
At a single weight satisfying (T), a nonzero trace
summand for $w^{-1},w$ with $w\in W_K$ has index in $W_K$.
Cycling the leading coefficient realizes $\ba(w)$ inside
$W_K$, giving the same restriction as in the proof of that
theorem.

For finite rank, the integral hypothesis on the relevant
zero sets gives refinement under specialization
\cite[Theorem~4.3]{SeriesIII}. If {\rm(H1)--(H4)} hold at
\emph{every nonnegative integral weight}, parabolic Schur
element comparisons give an arrangement for A{\rm(a)}
\cite[Corollary~5.7]{SeriesIII}. On an arrangement with
the sign images and coordinates included, chamber
linearity of the values suffices for constancy on each
facet under the hypotheses of
\cite[Theorem~6.1 and Corollary~6.7]{SeriesIII}.
For any incidence with constant partitions on the
facets, under the corresponding integral hypotheses,
the integral filtrations are those of
\cite[Theorem~6.3]{SeriesIV}. In particular A implies B
in this setting \cite[Corollary~6.4]{SeriesIV}.

For a nonnegative ordered weight $X$ of finite rank and
zero set $I$, put
\[
 M(X)=\max_{P\ \mathrm{spherical}}X(w_P),\qquad
 \mathcal M(X)=\{P\ \mathrm{spherical}: X(w_P)=M(X)\},
 \qquad d_P=w_P w_{P\cap I}.
\]
The largest degree in the standard and canonical products
is $M(X)$, by \cite[Proposition~5.1]{SeriesII}. By
\cite[Theorems~5.14 and~5.16]{SeriesII}, the indices
attaining it form the lowest two-sided cell
\[
 V_X=\{p\cdot d_P\cdot q:P\in\mathcal M(X),\ p,q\in W\}.
\]
Write $\mathcal C(a)=\{b:\ell(ab)=\ell(a)+\ell(b)\}$
for the continuations of $a$. The right cells in $V_X$
consist of all reduced extensions of their unique
shortest prefixes. If such a prefix is $a=p\cdot d_P$
with $P\in\mathcal M(X)$, then $p\in W^P$, and $a q$ is
length-additive precisely when $d_P q$ is. These statements
do not assume the integral hypothesis. In an irreducible
infinite nonaffine system with $X\ne0$, finiteness of the
number of right cells in $V_X$ is equivalent to finiteness
of the parabolic obtained by deleting all letters of
weight $M(X)$, and also to finiteness of the whole right
partition \cite[Theorem~5.19]{SeriesII}. Inversion gives
the same statements on the left.

\subsection{The type \texorpdfstring{$B$}{B} inputs for a positive wall}
\label{sub:dom}

The type $B$ conventions in Section~\ref{sub:orderB}
agree with those of \cite[\S6]{SeriesXI}. The group $W(B_n)$ consists of
signed permutations. In one-line notation right multiplication
by $s_0$ changes the first sign and $s_i$ interchanges
positions $i,i+1$ for $1\le i<n$. The weights are
$b=L(s_0)$ and $a=L(s_i)$ for $i>0$.

At $ra<b<(r+1)a$ with $a>0$, the right cells are the fibres
of the insertion tableau of rank $r$ and the left cells
those of the recording tableau
\cite[Theorem~1.1]{TangDomino}, \cite[\S\S2.3--2.6]{ZS}.
In domino insertion the initial diagram is the staircase
$\delta_r=(r,r-1,\ldots,1)$. Each step adds a horizontal
or vertical pair of edge-adjacent boxes. A letter starts
with the row insertion of a horizontal domino if positive
and the column insertion of a vertical domino if negative,
with labels ordered by absolute value. The recording tableau
labels the two new boxes by the step. We use the following
special cases of the bumping rule
\cite{vanLeeuwen,Taskin}. A positive decreasing run from
the start adds a horizontal domino to each of the successive
rows. Transposition gives the column rule for an initial
negative run with decreasing absolute values. A new
largest positive letter appends to the first
row and a new largest absolute letter with negative sign
appends to the first column. Two successive new positive
letters larger than all the preceding ones and in decreasing
order add a horizontal domino to each of the first two rows.
Indeed in a full overlap the displaced horizontal domino
goes to the end of the next row.

For a shape $\lambda$ use $l\ge\ell(\lambda)$ rows padded
by zeros, $l\equiv r+1\bmod 2$. Separate the numbers
$\lambda_j+l-j$ according to parity and replace each by
its integer half rounded down. From each decreasing list
of length $d$ subtract $(d-1,d-2,\ldots,0)$. This is the
two-quotient $(\alpha,\beta)$, even runner first. The
character in the $C$ convention has label
$(\beta',\alpha')$, where prime means transpose
\cite[\S4.1]{TangP}, \cite[\S2.4]{ZS}. We will use
the following version of the Schur formula for that
character label $(\lambda,\mu)$. Write $n(\nu)=
\sum_j(j-1)\nu_j$ and sort the combined rows as $\nu$.
With $h_{ij}^{\lambda,\mu}=\lambda_i-i+\mu'_j-j+1$
and $x_+=\max(x,0)$, its value is
\begin{align}
 -a n(\nu)&+a\sum_{\rho=\lambda,\mu}
               \sum_{(i,j)\in\rho}(h_{ij}^{\rho,\rho}-1)
       +\sum_{(i,j)\in\lambda}(a h_{ij}^{\lambda,\mu}+b)_+
       \notag\\[-2pt]
      &\hspace{30mm}
       +\sum_{(i,j)\in\mu}(a h_{ij}^{\mu,\lambda}-b)_+ .
       \label{eq:schur}
\end{align}
The two diagonal sums count both components even if equal.
This is half the highest degree in \cite[Theorem~3.2]{CJ}
with the parameters of Section~\ref{sub:affinput}.

For the numerical comparisons in Section~\ref{sub:orderB}
put $t=b/a$ for positive real weights. Divide~\eqref{eq:schur}
by $a$ and denote the result by $F_{\lambda,\mu}(t)$.
Write $c_j=\binom j2$ and put
$g(\lambda)=2n(\lambda')-n(\lambda)$. In the asymptotic
range $t>n-1$ we have
\begin{equation}\label{eq:asymB}
       F_{\lambda,\mu}(t)=|\lambda|t+g(\lambda)+n(\mu'),
       \qquad n(\mu')=\sum_i c_{\mu_i}.
\end{equation}
This is the formula of Geck and Iancu
\cite[Example~3.6]{GIa} after the change of label
to $(\mu',\lambda')$. It follows also from~\eqref{eq:schur}.
Indeed $n(\nu)-n(\lambda)-n(\mu)$ counts
$\sum_j\lambda'_j\mu'_j$. This cancels the mixed term
in the sum of the $\lambda$-hooks. The expression
in~\eqref{eq:asymB} therefore holds whenever all the
$\lambda$-terms and none of the $\mu$-terms in the two
positive-part sums are active.

For the count of rays use Euler's totient $\varphi(q)$,
the number of integers from $1$ to $q$ coprime to $q$.
We use the classical estimate
\begin{equation}\label{eq:totient}
 \sum_{q\le x}\varphi(q)=\frac{3x^2}{\pi^2}+O(x\log(2x)),
 \qquad
 \sum_{q\le x}\frac{\varphi(q)}q
           =\frac{6x}{\pi^2}+O(\log(2x)) .
\end{equation}
See \cite[Chs.~2--3, in particular Theorem~3.7]{Apostol}.
For the second formula count the coprime integers by
inclusion and exclusion. With $\mu_{\rm M}(d)$ the
M\"obius function, zero on nonsquarefree numbers and
$(-1)^r$ on products of $r$ distinct primes, the sum is
$\sum_{d\le x}\mu_{\rm M}(d)\lfloor x/d\rfloor/d$.
Replace the floor by $x/d$ and use
$\sum_{d\ge1}\mu_{\rm M}(d)/d^2=6/\pi^2$.

At $b=(r+1)a$ the right cell is a union of insertion
fibres of rank $r$, related by moving through noncore open
cycles \cite[Proposition~3.1]{TangDomino},
\cite[\S\S2.5--2.6]{ZS}. We need only the following
criterion. A variable square has row plus column congruent
to $r$ modulo two. A noncore open cycle changes the shape
by removing a variable corner outside $\delta_{r+1}$ and
adding another variable square. In particular if there
is no removable variable corner, the fibre alone is the
wall cell. For the variable squares and the
two ends of an open cycle see \cite[\S2]{PietrahoConstruct}
and \cite[\S2.5]{ZS}. The wall partition is also the
join of the two adjacent partitions by the combinatorial
equivalence of \cite[Theorem~3.6]{PietrahoEquiv} together
with \cite[Proposition~3.1]{TangDomino}. The augmented
one-sided cell character on this positive wall is
multiplicity-free, meaning that each irreducible occurs
at most once \cite[(4.3)]{ZS}. The sign twist between
the two conventions does not affect multiplicities.
Both the finite
properties and the domino results used here rely on the
preprints \cite{TangP,TangDomino}.

\subsection{Finite cell characters on a wall}\label{sub:syminput}

We recall how the character labels enter comparisons of values
on chambers and at their boundaries. For their application to
free products see \cite[\S\S6--7]{SeriesXI}.
In this subsection use the dagger labels
of Section~\ref{sub:affinput}, twisting both the cell modules
and their constituents by sign. This has no effect on the
partitions or on any value assigned to an index.
For a finite wall cell the character is the sum of the
characters of the cells it contains from one incident chamber,
by the finite filtration already cited. Thus the set of
chamber values occurring on this wall cell is the set of
chamber values of its constituents. Each constituent occurs
in a unique two-sided cell. One can recover that partition
by chains of one-sided cells sharing constituents
\cite[\S\S20--21,23]{LusztigBook},
\cite[Corollary~2]{Gerr}. For ordered weights, including zeros,
two left cells $D,E$ share a constituent precisely when
$D\cap E^{-1}\ne\varnothing$ by
\cite[Proposition~6.1]{ZOrder}. Thus the right cell $E^{-1}$
connects the left cells it meets through $E$. Indeed,
by {\rm(H1)} a path within a two-sided cell has constant
value, so each step is a one-sided equivalence. Thus the
join of the two one-sided relations gives the two-sided
partition. In particular a two-sided cell
need not give pairwise intersections of all constituent lists.

In type $B_n$ the character of a bipartition $(\lambda,\mu)$
has dimension $\binom{n}{|\lambda|}f^\lambda f^\mu$,
where $f^\lambda$ counts standard Young tableaux of shape
$\lambda$ \cite[Ch.~5]{GP}, \cite[\S2.4]{ZS}. Take
$b=ka$, $a>0$, with $k$ a nonnegative
integer. For a dagger label $(\alpha,\beta)$ and $N$ large,
put
\begin{equation}\label{eq:rows}
  P=\{\alpha_j+N+k-j:1\le j\le N+k\},\qquad
  Q=\{\beta_j+N-j:1\le j\le N\}.
\end{equation}
A single is an entry occurring in exactly one row, a
double one in both. There are $k+2d$ singles, where
$d=N-|P\cap Q|$. Use the following two facts.
\begin{enumerate}
\item In the two rows of numbers $aP+\epsilon$ and $aQ$
take the sum of the minima over all unordered pairs of
positions. Subtract the same expression for the empty
bipartition. This gives the value for $b=ka+\epsilon$
when $0\le\epsilon<a$
\cite[\S22.10 and Proposition~22.14]{LusztigBook}.
For $-a<\epsilon<0$ and $k>0$ the same formula works.
Indeed use $k-1,N+1$ and remainder $a+\epsilon$.
Both rows are then shifted by $a$ and the second has
one extra zero, so the changes cancel in the difference.
At $k=0$ the limiting formula at zero follows also by
specialization from $\epsilon>0$ for the incident labels.
\item For $k>0$ an ordinary one-sided wall cell character
in the dagger convention has the following set of labels.
Keep the multiset of the two rows. Pair the singles by
successive removal of adjacent pairs in the remaining
ordered set, leaving $k$ unpaired. Put the unpaired
singles in $P$ and one member of each pair in each row,
with all $2^d$ choices. All the indicated pairings occur.
This is the constructible-character description of
\cite[\S\S22.19--22.24]{LusztigBook},
\cite[Proposition~6.3]{Gconstruct}, \cite{Gerr}, using
\cite[Theorem~4.1]{TangP}.
\end{enumerate}
The same list rule for $k=0$ follows from the description
for the even signed permutation subgroup $W(D_n)$
\cite[\S22.26]{LusztigBook},
\cite[Proposition~6.7]{Gconstruct}. In fact this is
the positive subgroup at $b=0$. By~\eqref{eq:zero}
a one-sided cell character is induced from that subgroup
\cite[\S4]{ZS}. If there are singles, the two row exchanges
of a label restrict to the same irreducible and induction
includes both. With no singles, either of the two split
constituents induces to the single equal-row label.
At $a=0<b$ the wall right cells are indexed by the set of
absolute values of the negative letters, and the two-sided
cells by its size. In each such right cell the asymptotic
chamber contains all the shape labels with those component
sizes, by the ordinary bitableau correspondence on the
positive and negative subwords
\cite{BI}, \cite[\S4.3]{ZS}.

In type $F_4$ we number the simple reflections along
the chain with exponents $3,4,3$, giving weights $a$
to $1,2$ and $b$ to $3,4$. Here $a,b>0$.
Geck's reduction \cite[Proposition~2.10 and \S4]{Gcompute}
fixes the supports of simple products throughout each of
the open intervals used in Theorem~\ref{th:Fpreorders} below
for positive integral weights. We use his numbering of
characters. For $b>2a>0$ all three partitions are
constant \cite[Corollary~4.8]{Gcompute},
\cite[Theorem~5.4]{BonSemi}. By \cite[Proposition~5.2
and Tables~1--2]{Giso}, the two-sided cells with value
forms $3b-3a$ and $3b$ have the single labels $2_1$
and $8_1$, respectively. Each form occurs just once
as a linear form in the table. The former cell covers
the latter in the two-sided order. Their left cells
have sizes two and eight, respectively, since the
leading Schur coefficients are one and the multiplicity
identity below applies. We use these labels for the
value table, independently of the convention for
twisting the cell character by sign. The one-sided characters
are the constructible characters of
\cite[\S22.27]{LusztigBook},
\cite[\S7.4 and Table~1]{Gconstruct}, \cite{Gerr}.
For $b=2a$ the two families of four characters have
dimensions $1,2,8,9$. The cell characters in each are
the pairs of dimensions $(1,8),(2,9),(8,9)$.
In the five-character family all degrees are $3b+a$
on both sides near $b=2a$. At equal parameters the family of
value $4a$ has five distinct column supports. All contain
$12_1$ and $16_1$. \cite[\S2.9]{SeriesXI} records the
supports used to take extrema.
The two other nonsingleton families have labels
$\{2_1,2_3,4_2\}$ and $\{2_2,2_4,4_5\}$.
In each use the two columns pairing the four-dimensional
label with either two-dimensional label. Equivalently, the
trace identity $\sum_\chi m_\chi/f_\chi=1$ for the cell
multiplicities and the leading Schur coefficients
\cite[Lemma~4.6]{Gconstruct} and the two-column lists
give the same degree extrema.

\subsection{Two sign calculations and the affine support filtration}
\label{sub:supportinput}

For Sections~\ref{sub:simpleB} and~\ref{sub:Fjump}
we fix several conventions.
Number the generators of type $B_m$ by $0,\ldots,m-1$,
starting with the sign change. Let $b$ be its weight
and let $a$ be the common weight of the adjacent
transpositions. Set
\[
  g_0=1,\qquad
  g_j=g_{j-1}(s_{j-1}\cdots s_1s_0).
\]
Thus $g_j$ reverses the first $j$ coordinates and
changes their signs. Put $\sigma_{[j,m]}$ equal to the
longest permutation on positions $j,\ldots,m$.
We use two results of Bonnaf\'e for positive weights,
with numbering in the cited arXiv versions.
\begin{enumerate}
\item For $b>(j-1)a$ one has
\begin{equation}\label{eq:BonPi}
 C_{g_j}=T_{\sigma_{[1,j]}}^{-1}
             \prod_{i=1}^j (T_{\tau_i}+v^{-b}),
\end{equation}
where $\tau_i$ changes the sign in position $i$.
Apply \cite[Propositions~2.5 and 5.1]{BonnafeAsym}
in rank $j$. For $b>(m-1)a$ the number of negative
entries is constant on each two-sided cell
\cite[Corollary~5.2]{BonnafeAsym}, \cite{BI}.
Also in this range the $C_{g_m\sigma}$ for permutations
$\sigma$ span a two-sided ideal. Indeed these are
exactly the indices with $m$ negative entries, and
\cite[Propositions~2.1(c) and 5.1]{BonnafeAsym}
give the ideal first for the lexicographic order with
$b$ dominant and then by specialization.
\item If $b\le(m-1)a$, then for every $1\le j\le m$,
\begin{equation}\label{eq:Bonedge}
   v_j=\sigma_{[j,m]}g_j\ \sim_R\ v_j s_0 .
\end{equation}
This is \cite[Proposition~6.1 and Remark~6.2]{BonnafeCells}
after inversion, using the reduced expression for
$u_{j,m}$ in that proof. It is one of the elementary
relations, independent of the assertion on generation
by such relations corrected in \cite{BonnafeErratum}.
The two elements have $j$ and $j-1$ negative entries.
\end{enumerate}
For finite signed permutations use the length and
sign-change formulas of \cite[\S8.1]{BjBr}.

Still assuming $a,b>0$, put $t=s_0$. Write $m_t(w)$ for
the number of negative entries, equivalently the number
of occurrences of $t$. In the lexicographic order with
$b$ dominant, \cite[Theorems~6.3 and 6.6]{BI} give
$M^s_{z,y}=0$ whenever $m_t(z)\ne m_t(y)$, for
every simple $s$. For $b>(m-1)a$ the lexicographic
canonical basis specializes to the canonical basis,
and the specialized preorders are contained in the
lexicographic preorders, by
\cite[Proposition~5.1 and Corollary~5.2]{BonnafeAsym}.
For positive $b\le(m-1)a$ the whole basis fails
to specialize \cite[Proposition~5.5 and
Lemma~5.6]{BonnafeAsym}. In the open asymptotic
range the restriction of the left preorder to a
fixed number of negative entries is independent
of the parameters by Geck's description in terms
of the relative preorder for a Young subgroup of
the symmetric group \cite[Theorem~5.11]{GeckRelative}.
For $m_t(z)=m_t(y)$ the light-parameter formula for
$p_{z,y}$ is \cite[Corollary~2.6]{BonnafeCells}.
For $tz<z<y<ty$ with these equal counts, the polynomial
$\mu_{z,y}$ of \cite[(2.7) and Corollary~2.8]{BonnafeCells}
uses the normalized coefficients
$U^{\ell(y)-\ell(z)}p_{z,y}$, with $U=v^a$. It is
obtained from that triangular matrix by eliminating
the intermediate rows with left descent $t$. We use
the arXiv numbering in these references.

In type $\widetilde C_n$, $n\ge2$, use parameters
$(b,a,c)$ in the order $s_0$, $s_1,\ldots,s_{n-1}$,
$s_n$. Thus our $b,c$ are interchanged relative to
\cite{ZAffine}. The fundamental alcove is
$1/2>x_1>\cdots>x_n>0$. The generators act by
$x_1\mapsto1-x_1$, the adjacent transpositions,
and $x_n\mapsto-x_n$, respectively.
Write $w=t_\eta \sigma$ with $\eta\in\Z^n$ and
$\sigma$ a signed permutation. Put
\[
 r(w)=|\{i:\eta_i\ne0\}|,\qquad
 \epsilon(w)=(\operatorname{sgn}\eta_i)_{i=1}^n.
\]
We call $r(w)$ the support size. If $r(w)=r$,
the remaining signed permutation $y(w)$ has rank
$n-r$. Retain the rows of $\sigma$ where $\eta_i=0$
and their nonzero columns, in their original orders.
This gives the finite entry in \cite[(5.4)]{ZAffine}
by the shortest representatives there.
We use the following results in the undaggered
convention. The automorphism $T_s\mapsto-T_s^{-1}$
applied to the canonical basis leaves the structure
constants unchanged.
\begin{enumerate}
\item Put $j_r=2n-\max(1,r)-1$ for $0\le r\le n$.
If $a,b,c\ge0$ and $b>c+j_r a$, the indices of
support size at least $r$ are two-sided lower.
Every cell through size $r$ has that size throughout.
For a right cell both $\epsilon(w)$ and the finite
right cell of $y(w)$ are constant. For a left cell
invert the elements. For a two-sided cell the finite
two-sided cell of $y(w)$ is constant
\cite[Lemma~5.6, Theorem~5.7 and Corollary~5.8]{ZAffine}.
The rank-zero finite group is trivial.
\item At a weight $X=(B,0,C)$ with $B>C\ge0$,
these data classify the cells on each side, using
the residual finite weight with end $C$ and middle
zero \cite[Theorems~7.2 and 7.4]{ZAffine}. More
generally at middle zero the two end reflections
and their conjugates under the permutation subgroup
give $n$ commuting infinite dihedral factors, one
per coordinate. The group is their semidirect product
by the symmetric group. Use \cite[Corollary~2.13
and Proposition~5.2]{BonSemi} for the cell rule.
At $B=C>0$ each coordinate has three right labels,
the identity and the two possible initial letters
of a nonempty dihedral word. These correspond to the
three regions $0<x_i<1/2$, $x_i>1/2$, $x_i<0$
of the image alcove. Indeed the two possible initial
reflections send the alternating intervals to the
two sides of the fundamental interval. The two-sided
label is the number of nonidentity coordinates,
and the left labels use $w^{-1}$.
\item For $B>C\ge0$ and positive integral $(b,a,c)$,
if $b>c+j_r a$ and also $c>(n-r-1)a$ when $C>0$,
the integral modules of the size-$r$ cells at $X$
admit filtrations by the corresponding modules at
$(b,a,c)$ after augmentation
\cite[Theorem~7.7]{ZAffine}.
\end{enumerate}

\subsection{Finite parabolic character matrices}\label{sub:spchar}

Let $\mathcal F$ be the set of maximal spherical subsets
of $S$, including $\varnothing$ if $S$ is empty. Fix
a positive integer $m$ divisible by every finite $m_{sr}$
and take $k=\Q(\zeta_m)$, with $\zeta_m$ a primitive
$m$th root of unity. This field contains all
$\cos(2\pi/m_{sr})$ for finite $m_{sr}$, so splits every
finite standard parabolic by \cite[Theorem~6.3.8]{GP}.
Use the Laurent ring $R=k[\Lambda]$, writing its
monomials as $z^\lambda$. In $W_J$ use the parameters
$z^{[s]}$ for the ambient conjugacy classes $[s]\in\bar S$.

For each $J\in\mathcal F$ there is an algebra map from the
Hecke algebra over $R$ to $R[W_J]$, equal to the identity
at $z=1$ and an isomorphism over $\Frac R$. This is
\cite[Theorem~2.12 and Corollary~5.5]{Giso}, which allows
any weight function with group ring a domain. Composing
with the ordinary irreducible matrix representations over
$k$ gives matrices with entries in $R$. Denote their
characters by $\chi$ and their dimensions by $d_\chi$.
The determinant of the algebra map evaluates to one at
$z=1$. Thus after imposing any relations
$z^\lambda=v^{L(\lambda)}$ for integral $L$, the matrices
still give a split system over $k(v)$, including when some
weights vanish or some parameters become equal.

For each such character use the Schur element
\begin{equation}\label{eq:spcharacter}
 s_{J,\chi}=\frac1{d_\chi}\sum_{u\in W_J}
    \chi(T_u)\chi(T_{u^{-1}}),\qquad
 \tau_J^{\rm std}=\sum_\chi s_{J,\chi}^{-1}\chi .
\end{equation}
Here $\tau_J^{\rm std}$ is the coefficient of $T_1$ in
the finite Hecke algebra. These are the orthogonality
relations in \cite[\S3]{Giso} for the dual bases
$T_u,T_{u^{-1}}$. In particular $s_{J,\chi}\in R$ and
$s_{J,\chi}(1)=|W_J|/d_\chi$.
All matrices and Laurent polynomials in this construction
are defined over the ring of integers of $k$ with finitely
many rational primes inverted.

Use the numerator space of \cite[\S3.3]{SeriesIII}.
Choose a common multiple $D$ of the Schur elements in $R$
with $D(1)\ne0$ and put $Q_{J,\chi}=D/s_{J,\chi}$.
A subscript $L$ denotes the substitution $z^\lambda\mapsto
v^{L(\lambda)}$. For an integral weight set
\[
 \mathscr V_L=\operatorname{span}_k\{Q_{J,\chi,L}:J\in\mathcal F,\ \chi\}
           \subset k[v,v^{-1}],\qquad
 Q_{J,\chi,L}=(Q_{J,\chi})_L .
\]
We write $\mathscr V_L$ for the space denoted $V_L$ in
\cite[\S3.3]{SeriesIII}. A pivot degree of
a subspace is the degree of any of its nonzero elements,
or equivalently one of the pivot columns with exponents
in decreasing order. One may choose the common denominator
after specialization, translating the pivot degrees by
the change of degree of the denominator.

Let $c_{\rm tor}(W)$ be the number of conjugacy classes of
finite-order elements. It is finite by the finite subgroup
theorem in Section~\ref{sub:weight}. The cocenter of an
algebra is the quotient by the linear span of its
commutators. We recall \cite[\S7 and Theorem~7.5]{SeriesI}.
At a nonnegative integral weight put $t=v^{-1}$ and use
the completion in coefficient series of bounded below
$t$-order, with finite support in $W$ at each exponent.
Write $\widehat{\HH}$ and $\widehat{\HH}_k$ for this algebra
with coefficients in $\Z$ and $k$, respectively. For
$A=\Z$ or $k$ the completed cocenter is the quotient
by the closure of the $A((t))$-linear span of the
commutators \cite[\S7.1]{SeriesI}. For a matrix $P$
denote by $[P]$ the image of its matrix trace
in the completed cocenter. The reduction to the minimal
representatives of conjugacy classes extends continuously
by \cite[Lemma~7.3]{SeriesI}. Every continuous trace factors
through this reduction, by applying the ordinary cocenter
identity to finite truncations and using the continuous
section given by fixed minimal representatives.

Let $E_{J,\chi}$ denote a diagonal matrix unit in the
$\chi$-block of a finite parabolic algebra over $k(v)$,
zero on the other blocks. The classes of all matrix
idempotents over $\widehat{\HH}_k$ span a rational space
of dimension $c_{\rm tor}(W)$, with a basis chosen from
the $[E_{J,\chi}]$ \cite[Theorem~7.5]{SeriesI}.
For matrix idempotents over $\widehat{\HH}$ an integral
combination of the full list of these classes suffices
\cite[Corollary~7.6]{SeriesI}.

\section{Specialization and finitely many levels}\label{sec:limits}
\subsection{Integral idempotents at infinity}\label{sub:hensp}

Fix a nonnegative integral weight. Use the completion of
Section~\ref{sub:spchar}. For a free abelian group $V$ write
$V((t))$ for Laurent series bounded below, every coefficient
being an element of $V$. In particular when $V$ is free on
an infinite set, each coefficient has finite support.
Complete the Hecke algebra in this sense in its canonical
basis and write $\widehat{\HH}$ for the resulting algebra.
Indeed a uniform upper degree bound $B$ on the structure
coefficients gives
\[
 \operatorname{ord}_t(xy)\ge
 \operatorname{ord}_t x+\operatorname{ord}_t y-B .
\]
The trace $\tau$ and the involution $C_x^*=C_{x^{-1}}$,
$t^*=t$, extend continuously. The same construction in standard
coordinates gives the same algebra by unitriangularity
with strictly negative $v$-degrees below the diagonal.

The integral correction in \cite[Theorem~4.11]{SeriesII}
bounds the multiplication operator of a lift. The power
argument in \cite[Corollary~4.13]{SeriesII} and
\cite[Lemma~3.3]{SeriesIII} uses such corrections to
control traces. Here we require an exact idempotent with
a specified leading vector. We give the details at each
level, including the correction of its degree-zero action.

For the next proposition assume {\rm(T)} and P2.
Let $\widehat{\HH}_{\le N}$
denote the quotient by the closed span of the indices of
value greater than $N$. The closed span is a two-sided ideal by P4.

\begin{proposition}\leavevmode\label{prop:hensp}
For each value $e$ of $\ba$ and distinguished element $d$
of that value, $\widehat{\HH}$ contains a self-adjoint
idempotent $P$ with all coefficients of order at least $e$,
supported on values at least $e$, and with
\[
 t^{-e}P\equiv n_d C_d\pmod t
 \quad\text{on the indices of value }e,\qquad
 \tau(P)=t^{2e}+O(t^{2e+1}).
\]
\end{proposition}

\begin{proof}
For a value $N$ consider the ideal on the indices of value
$N$ in $\widehat{\HH}_{\le N}$. In this ideal let $U_N$
be the power series lattice on the vectors $t^N C_y$.
It is closed under multiplication and reduces modulo $t$
to the level $J[N]$ of the leading ring. By
\cite[Corollary~4.10]{SeriesII} this ring has local units
which are finite sums of signed distinguished basis
elements. Their left actions are diagonal projections.
In particular left multiplication $\lambda$ on $J[N]$ is
faithful. It follows that an element of $U_N[t^{-1}]$
and its left multiplication on $U_N$ have the same
$t$-order. Indeed after division by the leading power
their reductions are a nonzero element and its nonzero
left multiplication.

The lattice has a symmetric form with matrix the identity
modulo $t$. For $u,v\in U_N$ set
\[
 (u,v)_N=t^{-N}\sum_{\substack{d'\ {\rm distinguished}\\
         \ba(d')=N}}
    n_{d'}[C_{d'}](u^*v).
\]
This sum is finite at each power of $t$.
Reduction gives~\eqref{eq:weakorth}. Symmetry follows
from $d'=(d')^{-1}$, and associativity gives
$(hu,v)_N=(u,h^*v)_N$ in Laurent series for every
$h\in\widehat{\HH}_{\le N}$.

First work in $\widehat{\HH}_{\le e}$. The element
$n_dt^e C_d$ of $U_e$ is idempotent modulo $tU_e$.
Whenever $h^2-h\in t^jU_N$ with $j\ge1$ and $h$
preserves $U_N$ by multiplication on both sides, set
\[
    h'=3h^2-2h^3 .
\]
Then $h'-h=(1-2h)(h^2-h)\in t^jU_N$ and
$(h')^2-h'=(h^2-h)^2(4h^2-4h-3)\in t^{2j}U_N$.
Iteration at $e$ gives a self-adjoint idempotent with
the prescribed reduction.

Now lift through one further value $N>e$. Take the
self-adjoint lift $h$ with zero coefficients on the new
level. Then $h^2-h\in U_N[t^{-1}]$. Let $B$ be the
operator of left multiplication by $h$ on that level.
Its order is at least $e-N$ by the degree bound for
an output of value $N$. If its leading term is $t^{-r}A$
with $r>0$, the form above shows that $A$ is symmetric
in the orthonormal basis of $J[N]$. It commutes with
right multiplication on $J[N]$ by associativity, taking
the leading term against the right action of $U_N$.
The same argument applies to the reduction $A$ of $B$
whenever $B$ has order at least zero.

For $r>0$, $A^2$ is left multiplication by a finite
element $c$ of $J[N]$. Indeed $B^2-B$ has order at
least $-2r$, hence so does $h^2-h$ in the normalized
lattice by faithfulness. Take its coefficient at $-2r$.
Choose a signed local unit $f$ with $cf=c$. Then
$A^2(1-\lambda(f))=0$, so $A(1-\lambda(f))=0$
by symmetry and positivity of the ordinary integral
dot product. Consequently
\[
     A=A\lambda(f)=\lambda(Af).
\]
Indeed $A$ commutes with the right action, so that
$A(fz)=(Af)z$ for every $z\in J[N]$. The vector $Af$
has finite support since $f$ does and $A$ is column
finite. It is self-adjoint by faithfulness and the
adjoint identity on the leading ring.
Subtract from $h$ its lift in the normalized basis
multiplied by $t^{-r}$. This leaves an operator of
strictly higher order, and the correction in canonical
coordinates has order $N-r\ge e$. After finitely many
such steps $B$ preserves $U_N$.

Now $A=B\bmod t$ is a symmetric integral matrix and
$A^2-A=\lambda(c)$ for some $c\in J[N]$. Choose $f$
as above. For any basis vector $t_y$ killed by
$\lambda(f)$ we have
\[
   \sum_x A_{xy}^2=A_{yy}.
\]
Thus $A_{yy}=0$ or $1$ and every other entry in its
column vanishes. It follows that $A(1-\lambda(f))$
is a diagonal projection. Subtract from $h$ the
normalized lift of $Af$, which is self-adjoint since
$\lambda(Af)=A\lambda(f)$ is symmetric. For the
resulting $h$ we have $h^2-h\in tU_N$ by faithfulness.
Left and right multiplication preserve $U_N$, the
right assertion following by $*$. The iteration above
therefore lifts the idempotent exactly.

There are only finitely many values at this weight.
On a higher level $N$ all added canonical coefficients
have order at least $e$, hence their trace has order
at least $e+N$ by P1. On level $e$ the leading term
of the trace is $n_d^2t^{2e}$. This proves the claim.
\end{proof}

For arbitrary idempotents the trace assertion below
follows directly from \cite[Theorem~7.5 and
Corollary~7.6]{SeriesI}. For different completions
compare the right-angled trace calculations
of \cite[Corollary~4.5 and Proposition~4.6]{RaumSkalski}
and the infinite dihedral dimension formulas in
\cite[Theorem~5.5]{OkunScott}. Here the topology is
given by the formal parameter $t$.

\begin{corollary}[Rationality of traces]\label{cor:sprational}
For any nonnegative integral $L$ and every idempotent
$P\in\Mat_r(\widehat{\HH})$ one has
\begin{equation}\label{eq:sprational}
 D_L\,(\tau\circ\operatorname{Tr})(P)\in \mathscr V_L.
\end{equation}
In particular the trace belongs to $\Q(v)$.
The $k$-linear span of traces, allowing scalar extension
of the completed algebra to $k((t))$ in the sense of
coefficient series, is exactly the span of the specialized
inverse Schur elements. Under {\rm(T)} and P2 there is
an integral self-adjoint idempotent with trace of order
$2e$ at $t=0$ for every level $e$.
\end{corollary}

\begin{proof}
For $P$ over the integral completion use
\cite[Corollary~7.6]{SeriesI} and~\eqref{eq:spcharacter}.
For suitable integers $m_{J,\chi}$ this gives
\[
 D_L\,(\tau\circ\operatorname{Tr})(P)=
    \sum_{J,\chi} m_{J,\chi} Q_{J,\chi,L}.
\]
The trace is a rational function in $k(v)$ with rational
Laurent coefficients at $t=0$. It therefore belongs to
$\Q(v)$ by Galois invariance. For a matrix idempotent
over $\widehat{\HH}_k$ the same calculation with
\cite[Theorem~7.5]{SeriesI} uses rational multipliers.
Conversely each $E_{J,\chi}$ has trace
$1/(s_{J,\chi})_L$. The prescribed order at each occupied
level follows from Proposition~\ref{prop:hensp}, since
the local selectors supply a distinguished element there.
\end{proof}

\subsection{Testing the Schur candidates by bounded representations}
\label{sub:cocrows}

We adapt the fixed-basis degree bound of
\cite[\S2.1]{GPG} and \cite[arXiv~v1, \S1, pp.~2--3]{GLP}
to nonnegative integral weights and the field $k(v)$.
Consider a representation $\rho$ over $k(v)$ on a nonzero
finite-dimensional space with a specified basis.
Call it bounded if
\[
              b_\rho=\sup_{w\in W}\deg\rho(T_w)<\infty ,
\]
using the maximum degree of the entries. Replacing $T_w$
by $C_w$ gives the same bound since both triangular
changes of basis have entries of nonpositive degree.
Fix the finite parabolic matrix units $E_i$ whose classes
give the basis of \cite[Theorem~7.5]{SeriesI}. Put
$r_{\rho i}=\rank\rho(E_i)$ and denote their
specialized numerators by $Q_{i,L}$.

\begin{proposition}\label{prop:cocrows}
For an idempotent $P$ of any matrix size over
$\widehat{\HH}_k$ write $[P]=\sum_i a_i[E_i]$.
For every bounded $\rho$ one has
\begin{equation}\label{eq:cocrows}
    \sum_i a_i r_{\rho i}=\rank\rho(P)\in\Z_{\ge0}.
\end{equation}
This integer vanishes if all coefficients of $P$
have order strictly greater than $b_\rho$.

Assume {\rm(T)} and P2. For a proposed level $e$
take any collection of bounded representations
and form the subspace
\[
   \mathscr V_L(e)=\left\{\sum_i a_i Q_{i,L}:
         (a_i)\in k^{c_{\rm tor}(W)},\quad
         \sum_i a_i r_{\rho i}=0
           \text{ for every chosen }\rho
              \text{ with }b_\rho<e\right\}.
\]
If $e\in\ba_L(W)$, the degree $\deg D_L-2e$ is a
pivot of $\mathscr V_L(e)$. More precisely, there is a rational
vector $(a_i)$ satisfying~\eqref{eq:cocrows} for
all bounded representations, giving a numerator of
that degree and with the same leading coefficient
as $D_L$.
\end{proposition}
\begin{proof}
Boundedness extends $\rho$ continuously to the
completed algebra, with values in matrices over
$k((t))$. Its ordinary matrix trace therefore factors
through the completed cocenter. On idempotents this
is rank, proving~\eqref{eq:cocrows}. A matrix
idempotent with entries of positive order vanishes,
by taking powers. This gives the vanishing assertion,
also in canonical coordinates by negative triangularity.
Apply these statements to the idempotent of
Proposition~\ref{prop:hensp} and use its standard trace.
\end{proof}

\begin{example}\label{ex:cocrows}
Take $W=I_2(4)*W(A_1)$ at weight one, with $s,r$
the dihedral generators and $u$ the remaining one.
The hypotheses of Proposition~\ref{prop:cocrows} hold by
\cite[Theorem~4.1]{SeriesV} applied to the free product
of the two finite parabolics. Set $X=v^2$ and
$D_L=(1+X)^2(1+X^2)$. In \cite[Example~3.7]{SeriesIII}
the dihedral numerator space contains $1$, $X(1+X^2)$,
$X^2$ and $X^4$, of distinct degrees.
The extra generator adds no dimension to the scalar
numerator span, since
\[
       D_L/(1+X)=(1+X)(1+X^2)
          =1+X(1+X^2)+X^2.
\]
The second numerator is $D_L-D_L/(1+X)$, also in that
span. The scalar pivot test still allows $e=2$.
In the cocenter take the five dihedral matrix units,
one per character, together with the positive
character idempotent of the $u$-algebra. They span
by \cite[Theorem~7.5]{SeriesI}, since the two $u$-idempotents
sum to $1$. The retraction killing $u$ keeps the five dihedral
classes distinct in $W$, and abelianization separates
$u$ from them. Hence $c_{\rm tor}(W)\ge6$, and the
six spanning classes are independent by that theorem.

Extend the two mixed dihedral characters, the
all-negative dihedral character and the degree-two
representation by $T_u=-v^{-1}$. In the last case take
\[
       T_s=\begin{pmatrix}v&2\\0&-v^{-1}\end{pmatrix},
       \qquad
       T_r=\begin{pmatrix}-v^{-1}&0\\1&v\end{pmatrix}.
\]
Both products in opposite orders square to $-1$,
so the braid holds and the alternating triples are
negative inverses of simple generators. This is the
irreducible degree-two representation, since the
two matrices have no common eigenline. All four
representations have bound at most one on the
dihedral factor, and each separating $u$ lowers
the degree by one. The character negative on $s,r$
and positive on $u$ also has bound one, since two
consecutive occurrences of $u$ require an intervening
nonempty dihedral word. For $e>1$ the first four rows
force the corresponding dihedral coordinates to be
zero. The last row then kills the extra coordinate.
Only the all-positive dihedral numerator $1$ remains,
so the sole candidate above one is four. The three
values $0,1,4$ are attained at $1,s,w_{\{s,r\}}$
by the values in the finite factor and P12.
\end{example}

\subsection{Separating two-sided cells}\label{sub:coctwosided}

For a fixed weight write $\mathcal A$ for the set of
two-sided cells containing only finitely many left cells.
A cell in $\mathcal A$ may itself be infinite. Write
$\mathcal E$ for the set of values on the remaining
two-sided cells. The bound for the number of distinct values
in \cite[Corollary~4.13]{SeriesII} can be sharpened by
separating the cells in $\mathcal A$.

\begin{theorem}\label{th:coctwo}
At a nonnegative integral weight satisfying
P1, P2, P4 and {\rm(H4)}, one has
\begin{equation}\label{eq:coctwo}
                  |\mathcal A|+|\mathcal E|
                       \le c_{\rm tor}(W).
\end{equation}
Without {\rm(H4)} the total number of two-sided
cells is still at most $c_{\rm tor}(W)$ provided each
contains only finitely many distinguished indices.
\end{theorem}
\begin{proof}
P1 and P4 give {\rm(T)} by \cite[Lemma~4.1]{SeriesII}.
For each two-sided cell $D\in\mathcal A$ and each
$e\in\mathcal E$ choose a distinguished $d$, in the
first case in $D$ and in the second case in a cell
outside $\mathcal A$ of value $e$. Use the idempotent
$P_d$ of Proposition~\ref{prop:hensp}. We prove
independence of their cocenter classes over $\Q$.

First assume {\rm(H4)}. For $D\in\mathcal A$ of value
$b$ the leading ideal $J_D$ on $D$ has identity
\[
            f=\sum_{d'\in D\ {\rm distinguished}}n_{d'}t_{d'}.
\]
Indeed this is the finite sum of the selectors of its
left cells. On the section of value $b$ the action
$M_b(h)$ of Section~\ref{sub:properties} commutes with
all leading right multiplications by {\rm(H4)}.
It therefore preserves $J_D$ after scalar extension
and acts there by left multiplication by $M_b(h)f$.
The map
\[
                   h\longmapsto\tau_J(M_b(h)f)
\]
is a trace. It extends continuously to the completed
algebra by~\cite[(4.16)]{SeriesII}, since $f$ is finite.
On $P_d$ of value greater than $b$ this trace is zero
by P4. For value $b$ its constant coefficient is one
if $d\in D$ and zero otherwise, by~\cite[(4.16)]{SeriesII}
and the prescribed reduction of $P_d$.

In any finite rational dependence take the least
value occurring. Applying these traces at that value
removes every term there except possibly the one
chosen for $\mathcal E$. Its coefficient vanishes
by the standard trace at order twice that value,
by Proposition~\ref{prop:hensp}. This proves
independence, hence~\eqref{eq:coctwo} by
\cite[Theorem~7.5]{SeriesI}.

Now assume that every two-sided cell has finitely many
distinguished indices, with no {\rm(H4)}. At a fixed
value $b$ each two-sided cell still gives a summand
of $J[b]$, by cyclic symmetry and P4. Its identity
is the finite sum of its signed selectors, since the
left multiplication components are contained in left
cells by \cite[Corollary~4.10]{SeriesII} and its proof.
In the power series algebra $U_b$ of
Proposition~\ref{prop:hensp} lift the identity of
one such summand to an idempotent $p$ by the same
iteration. This idempotent is central. In the
unitization, $pU_b(1-p)$ is zero modulo $t$, hence
contained in $tpU_b(1-p)$ by applying the two
projections again. Iteration gives zero, and the
other off-diagonal space vanishes as well. Thus
$p$ is central after inverting $t$, and also in
$\widehat{\HH}_{\le b}$ since $U_b[t^{-1}]$ is
an ideal there. Indeed for arbitrary $h$ in the
quotient both $hp$ and $ph$ are in the ideal, giving
$hp=php=ph$.

Starting at the highest value, these central
idempotents separate the two-sided summands by
$h\mapsto\tau(ph)$. Indeed the iteration preserves
self-adjointness. For any nonzero self-adjoint
idempotent $p$ in the full completion over $\Q$,
\[
              \tau(p)=\tau(p^*p)=\sum_{w\in W}
                      \big([T_w]p\big)^2
\]
has positive leading coefficient, since only finitely
many terms enter at the highest degree. Two different such idempotents
are orthogonal, since their product is an idempotent
in $tU_b$. Thus \cite[Theorem~7.5]{SeriesI} gives only
finitely many of them. Their sum is the identity of
the ideal, by reduction and successive division by
$t$. Splitting off this central summand identifies
the next quotient with the complementary summand
of the full completed algebra. This identification
preserves $*$ since the summand just removed was
self-adjoint. We can therefore iterate with the same
nonvanishing test for the full trace at every value. The resulting central idempotents
are pairwise orthogonal and have nonzero standard
trace. Their classes are independent by the traces
$h\mapsto\tau(ph)$ and the desired bound follows.
\end{proof}

\begin{corollary}\label{cor:coctop}
At every ordered weight at which the lowest two-sided
cell contains finitely many left cells, the total
number of two-sided cells is at most $c_{\rm tor}(W)$.
\end{corollary}
\begin{proof}
Change signs and take irreducible factors. The
hypothesis passes to each factor and both counts
multiply. In finite and affine type use
\cite[Theorem~5.19]{SeriesII} and Theorem~\ref{th:coctwo}, with
the inputs of Section~\ref{sub:affinput}, first
at integral weights.
At an ordered weight of the same finite or affine
system take an integral weight in the same facet
of the finite arrangement for the partitions,
using \cite[Corollary~6.4]{SeriesIV} and Lemma~\ref{lem:sign}.

The zero weight gives one cell. In an infinite
nonaffine irreducible factor of nonzero weight,
\cite[Theorem~5.19]{SeriesII} gives a finite $W_K$ and
every element outside it belongs to the lowest
two-sided cell. Each two-sided cell of $W_K$
lies in a single two-sided cell of $W$, since
parabolic products are unchanged. There is a retraction to $W_K$
sending the letters of $H$ in \cite[Theorem~5.19]{SeriesII}
to $1$, since they have only commutations or
infinite exponents with other letters. Thus
distinct classes of $W_K$ remain distinct, and
the letters in $H$ give $|H|$ further classes by
abelianization. In particular the count in this
case is at most
\[
               1+c_{\rm tor}(W_K)\le c_{\rm tor}(W).
\]
\end{proof}

\subsection{How many comparisons are needed in type \texorpdfstring{$B$}{B}?}
\label{sub:orderB}

Call the rays of the fan of \cite[Theorem~6.8]{SeriesIII}
in the open positive quadrant of type $B_n$ the
\emph{order walls}. Identify each ray with $t=b/a$.
The partition walls are $t=1,\ldots,n-1$ by
Section~\ref{sub:affinput}. We determine how far the
order walls extend beyond these rays and count them
asymptotically.

\begin{lemma}\label{lem:Bslope}
The order walls are the partition walls and the proper
crossings of the affine functions $F_{\lambda,\mu}$
inside the complementary intervals. A proper crossing
means equality of two values with different slopes.
If $1\le K<n$ and $K-1<t<K$, the slopes lie in
$[K-n,n]$. The minimum is attained only at
$(\varnothing,(n))$. The maximum is attained exactly
at $(\lambda,\varnothing)$ with $\ell(\lambda)\le K$.
\end{lemma}
\begin{proof}
A partition wall has to be retained by
\cite[Theorem~6.8]{SeriesIII} and Section~\ref{sub:affinput}.
On a complementary interval the cell characters are
fixed by the type $B$ description of Section~\ref{sub:dom}
and the asymptotic correspondence. Every label occurs,
since the cell characters sum to the regular character.
Thus the list of functions to be compared on such an
interval is precisely the list in~\eqref{eq:schur} with
$a=1$, ignoring repetitions. It suffices to identify
these functions on rational weights by the character
formula, since the values are continuous. This argument
does not require an element to retain a character label
when it crosses a partition wall.

By~\eqref{eq:schur} the slope is the number $A$ of
$\lambda$-boxes with $h^{\lambda,\mu}\ge1-K$ minus
the number of $\mu$-boxes with $h^{\mu,\lambda}\ge K$.
Write $B$ for the number of $\mu$-boxes missed by
the latter test. Adding $n$ to the slope gives
$|\lambda|+A+B$. If $j=\ell(\lambda)\ge K$, all boxes
in the first $K$ rows of $\lambda$ contribute to $A$.
Otherwise $A=|\lambda|$ and at least
$\min(\mu_i,K-j)$ boxes in each row of $\mu$ contribute
to $B$. In fact $h_{il}^{\mu,\lambda}\le\mu_i-l+j$.
In both cases $A+B\ge K$, and equality in the lower
slope bound requires $\lambda=\varnothing$. Two or more
nonempty rows of $\mu$ then give
$\sum_i\min(\mu_i,K)>K$. A single row gives equality.
The upper bound requires all $n$ boxes to belong to
$\lambda$ and to pass the first test. With $\mu$ empty
the last box in row $i$ has mixed hook $1-i$.
\end{proof}

\begin{example}\label{ex:Bcompare}
In $B_3$ the ten functions $F_{\lambda,\mu}$ are affine
on each interval cut out by $t=1,2$. \cite[\S2.11, (2.12)]{SeriesVII}
gives the forms obtained from~\eqref{eq:schur}.
The proper crossings occur at $1/2$, $3$ and $5$.
For instance the last one compares $2+2t$ with $3t-3$.
Together with $1$ and $2$ this gives five order walls.
\end{example}

\begin{theorem}\label{th:Brange}
Let $n\ge3$. The first and last order walls strictly
above $n-1$ are
\[
          n-1+\frac1{n-2},\qquad
          P_n=\frac{(n-1)(3n-4)}2 .
\]
In that interval $t>n-1$ the largest crossing for
slope difference $d$ is
\begin{equation}\label{eq:envelope}
              R_{n,d}=n-1+\frac{3c_{n-d}}d
                  \qquad(1\le d\le n-2).
\end{equation}
There are no larger slope differences at such crossings.
Over the whole positive quadrant, write the order walls
as $p/q$ in lowest terms. The largest numerator is $P_n$.
For $n\ge4$ the largest denominator is
\[
      Q_n=\begin{cases}
       2n-3 & n\equiv1\pmod 3,\\
       2n-2 & \text{otherwise}.
      \end{cases}
\]
For $n=3$ the largest denominator is two. For $n=2$
there is just the wall $1$.
\end{theorem}
\begin{proof}
For $t>n-1$,~\eqref{eq:asymB} gives at slope $i$
the smallest and largest intercepts
\[
                         -c_i,\qquad 2c_i+c_{n-i}.
\]
Columns in both components give the minimum and rows
in both the maximum. For slopes $i,i+d$ this bounds
the crossing from above by
\[
                 (2c_i+c_{n-i}+c_{i+d})/d .
\]
As a function of $0\le i\le n-d$ the numerator is convex.
Its larger endpoint value is at $i=n-d$. This gives
\eqref{eq:envelope}, attained by
$((n-d),(d))$ and $((1^n),\varnothing)$ when $d\le n-2$.
For $d\ge n-1$ the bound is at most $n-1$. The upper
envelope decreases with $d$, so the last wall is
$R_{n,1}=P_n$. Every denominator here divides a slope
difference. The least possible excess over $n-1$ is
therefore $1/(n-2)$, attained by $(\varnothing,(n))$
and $((1^{n-2}),(1^2))$. The numerator is at most
$d(n-1)+3c_{n-d}$. Convexity in $d$ and comparison
at $1,n-2$ bound this by $P_n$.

For $n=2$ use \cite[Example~6.9]{SeriesIII}, and for $n=3$
use Example~\ref{ex:Bcompare}. Suppose $n\ge4$.
At a proper crossing in $(K-1,K)$ let $d$ again denote
the positive difference of the slopes. We have
$q\le d\le 2n-K$ by Lemma~\ref{lem:Bslope}.
For $K\le n-2$ this yields
\[
                p<K(2n-K)\le n^2-4\le P_n .
\]
For $K=n-1$ we need only consider $d=n+1$, since
$n(n-1)\le P_n$. The lower slope then comes from the
single row in the second component. Its intercept is
$2c_n-c_{n-1}$, by~\eqref{eq:schur}. The other label
has just the first component, with at most $n-1$ rows.
Its intercept is $g(\lambda)\ge-c_{n-1}$ because
$\sum_i c_{\lambda'_i}\le c_{n-1}$ for a partition of
$n$ other than a column. Hence $p\le2c_n$.

To get $q\ge2n-2$ one must take $K=1$ or $2$. For
$K=1$ the only slope $n$ comes from $((n),\varnothing)$.
Its value $2c_n+nt$ is largest throughout. In fact all
slopes are at most $n$, and at $t=0$ the mixed terms of
\eqref{eq:schur} are bounded by
$n(\lambda')+n(\mu')+2\sum_j\lambda'_j\mu'_j$.
Thus the initial value is at most
$2c_{|\lambda|}+2c_{|\mu|}+|\lambda||\mu|\le2c_n$.
The largest form cannot meet another affine form properly
inside an interval.
Thus for both $K$ the only way to reach slope difference
at least $2n-2$ is to pair $(\varnothing,(n))$ with
$((n-r,r),\varnothing)$, $1\le r\le n/2$. Indeed for
$K=2$ this follows from the equality cases of the lemma.
For $K=1$ slope $n-1$ requires exactly one missed
$\lambda$-box with $\mu$ empty, hence two rows.
If $\mu=(1)$ its box would be counted with negative
sign, excluding that slope.

The two-row function is
$nt+2c_n-2r(n-r)-r+(1-t)_+$ in these intervals.
The second-component row has value
$2c_n-c_K-(n-K)t$. Either crossing requires
\begin{equation}\label{eq:largeq}
                    t=\frac{2r(n-r)+r-1}{2n-2}.
\end{equation}
For $r=1$ this gives $1$ and for $r\ge3$ the numerator
is at least $6n-16\ge4n-4$. For $r=2$ it gives
$2-3/(2n-2)$, with reduced denominator $2n-2$ unless
$n\equiv1\bmod 3$. Finally, $((n-2,2),\varnothing)$
and $(\varnothing,(n-1,1))$ meet inside $(0,1)$ at
$(2n-5)/(2n-3)$. Their intercepts there are
$2c_{n-2}+1$ and $2c_{n-1}$, and their slopes are
$n-1$ and $2-n$. This fraction is reduced.
\end{proof}

\begin{theorem}\label{th:Bcount}
In type $B_n$ the numbers of order walls in $(0,n-1)$
and in $(n-1,\infty)$ are respectively
\[
       \frac{7}{\pi^2}n^3+O(n^{5/2}),\qquad
       \frac{3}{\pi^2}n^3+O(n^{5/2}).
\]
In particular the total in the positive quadrant is
$10n^3/\pi^2+O(n^{5/2})$.
\end{theorem}

\begin{proof}
Write $t=p/q$ in lowest terms. The key point is to
realize all but $O(n^{5/2})$ of the candidate fractions
by actual character comparisons. Put
$R=\lceil20\sqrt n\rceil$ and take $n$ sufficiently large.

First observe that every integer in $[0,4n]$ is a sum
of numbers $c_j$ with the sum of their indices at most
$R$. For a positive integer in this range take the largest
$c_m$ below or equal to it. The remainder is less than
$m$, so that copies of $c_2$ suffice and the cost in
indices is at most $3m\le R$. Consequently, for
$R\le l\le n$, the values $n(\tau')$ for partitions of $l$
include every integer from $0$ to $c_{l-R}$. Take the
largest admissible triangular number again, pay for
the remainder as above, and fill unused places with ones.

We will also use paths of partitions of $s\le n$ with
at most $k$ rows, for $k\ge1$. Start at the row of
length $s$ and finish with columns packed to height $k$,
with a possibly shorter last column. Move one box at
a time from row one to a lower row, filling rows in
order up to their required lengths. The first row always
has at least its required length, so all intermediate
shapes are partitions. Each move decreases $g$ by at
most $3n$, since the change of $n(\lambda')$ costs at
most $n$ and that of $n(\lambda)$ at most $n$.

\smallskip
\noindent\emph{Above the last partition wall.}
By~\eqref{eq:envelope}, since $d\ge q$ and $R_{n,d}$
decreases with $d$, the possible fractions satisfy
\begin{equation}\label{eq:upperstrip}
  1\le q\le n-2,\qquad
           1\le p-(n-1)q\le 3c_{n-q}.
\end{equation}
For $q\ge2R$ compare the column
$((1^n),\varnothing)$ with $(\lambda,\mu)$ where
$|\lambda|=n-q$ and $|\mu|=q$. We need
\[
                  p=c_n+g(\lambda)+n(\mu').
\]
Along the path with no height restriction $g$ goes
from $2c_{n-q}$ to $-c_{n-q}$. Each value can be
increased by every integer up to $c_{q-R}\ge3n$.
The resulting intervals overlap. The lower endpoint
$c_n-c_{n-q}=(n-1)q-c_q$ lies below the required
range. At the upper end we lose at most
$c_q-c_{q-R}\le nR$ integers for each $q$. Discarding
$q<2R$ as well costs $O(n^2R)$ fractions in all.

\smallskip
\noindent\emph{Below the last partition wall.}
In the interval $K-1<t<K$ we have $q\le2n-K$.
It suffices to realize every reduced fraction satisfying
\begin{equation}\label{eq:innerstrip}
 R+1\le K\le n-2R,\qquad
                 2\le q\le2n-K-4R .
\end{equation}
The discarded intervals and the discarded denominators
cost $O(n^2R)$ fractions, since one interval has at most
$2n$ denominators and at most $2n$ numerators per denominator.

Put $k=K-1$. For $q<K$ compare
$((1^q),(1^{n-q}))$ with $(\varnothing,\mu)$,
using $\mu$ of width at most $K$. The values are
$qt-c_q$ and $n(\mu')$, by~\eqref{eq:schur}
and~\eqref{eq:asymB}. Indeed a first component of
height at most $k$ paired with a column makes all first
mixed terms active and no second mixed terms active.
The required integer $p-c_q$ is nonnegative and at
most $c_{K+1}$. Take the largest triangular number at
most $p-c_q$ with index at most $K$. The remainder
is at most $K$ and can be supplied by rows of total
length at most $R$. They fit both the width and the
size restrictions.

For $q\ge K$ use the two labels
\[
          (\lambda,(1^{n-s})),\qquad
          (\varnothing,(h,\tau)),\qquad
          s=q+K-h,\quad |\lambda|=s,\quad |\tau|=n-h,
\]
with $\ell(\lambda)\le k$ and $\tau_1\le K\le h$.
Their values in this interval are
\[
        st+g(\lambda),\qquad
        2c_h-c_K-(h-K)t+n(\tau').
\]
Thus the slopes differ by $q$. The desired equality is
\begin{equation}\label{eq:targetB}
              n(\tau')=g(\lambda)-2c_h+c_K+p .
\end{equation}
It suffices to bring the right side into $[0,4n]$
while keeping $h\le n-R$. The initial observation
then supplies $\tau$.

Start with $\lambda=(s)$, interpreted as empty if $s=0$,
and run $h$ through the consecutive integers
\[
        \max(K,q+K-n)\ \le h\le\
                      h_1=\min(n-R,q+K).
\]
This interval is nonempty by~\eqref{eq:innerstrip}.
The right side of~\eqref{eq:targetB} starts positive,
since initially $h=K$ with $s=q$ or $s=n$ with $h\le n$.
It decreases by at most $4n$ at each step. If $h_1=q+K$
it ends negative by $p<qK$. Otherwise take $h=h_1=n-R$
and continue down the partition path of height at most $k$.

To check the final sign, if $s\le k$ the last shape is
a column and
\[
  2c_h-c_K-p+c_s>
      h(h-K)+\tfrac12(q-h)^2-\tfrac12(h+q)>0
\]
since $h-K\ge R$. If $s>k$ the first column has height
$k$ and the width is $\lceil s/k\rceil$. Hence
$g(\lambda)\le -c_k+2n^2/k$, by summing $2(j-1)$
over boxes in column $j$ and retaining only the first
column in $-n(\lambda)$. Now $qK\le(n-2R)^2$ by
\eqref{eq:innerstrip}, so
\[
   2c_h-c_K-p+c_k
       > (n-R)^2-(n-2R)^2-2n>2n^2/k .
\]
This proves the final sign in both cases. Just before
the right side of~\eqref{eq:targetB} becomes negative
it is in the required range. Both constructions
therefore give proper crossings.

\smallskip
\noindent\emph{Counting the reduced fractions.}
For the lower intervals the count, including an error
of $O(n^2R)$ for the discarded fractions and integer
walls, is
\[
   \sum_{K=1}^{n-1}\ \sum_{2\le q\le 2n-K}\varphi(q)
      +O(n^2R)=\frac{7n^3}{\pi^2}+O(n^{5/2})
\]
by~\eqref{eq:totient}. For the upper interval count
the integers in~\eqref{eq:upperstrip} by complete
residue blocks modulo $q$, with error at most $q$.
The result is
\[
       \sum_{q=1}^{n-2}3c_{n-q}\frac{\varphi(q)}q
            +O(n^2R)=\frac{3n^3}{\pi^2}+O(n^{5/2}).
\]
The last equality follows by partial summation in
\eqref{eq:totient} and $\sum_{q=1}^{n-2}c_{n-q}=\binom n3$.
\end{proof}

\begin{example}\label{ex:orderdiagram}
For $n=4$ the lower open intervals give respectively
\[
   \{1/4,1/3,1/2,3/5,3/4\},\qquad
   \{3/2,5/3\},\qquad \{7/3\}
\]
by~\eqref{eq:schur}. Above $3$ the crossings are
$7/2,4,9/2,5,6,7,12$. Adding the three partition
walls gives $18$ rays, with largest denominator five.

For general $n$ use coordinates $u=q/n$, $v=p/n^2$.
The two regions below show the limiting bounds for
the reduced fractions. The lower region ends at
$v=\min(u,u(2-u))$. The upper region lies between
$v=u$ and $v=u+\tfrac32(1-u)^2$ for $0\le u\le1$.
Their areas are $7/6$ and $1/2$. The constructions
in the proof realize every coprime pair in a fixed
compact subset of either interior for all sufficiently
large $n$.
\begin{center}
\begin{tikzpicture}[x=4cm,y=2.45cm,every node/.style={font=\small}]
 \fill[blue!9] (0,0)--plot[domain=1:2,samples=61] (\x,{\x*(2-\x)}) --cycle;
 \fill[orange!15] (0,0)--plot[domain=1:0,samples=61] (\x,{\x+1.5*(1-\x)^2}) --cycle;
 \draw[gray,densely dashed] (0,1)--(1,1)--(1,0);
 \draw[semithick] (0,0)--(1,1) plot[domain=1:2,samples=61] (\x,{\x*(2-\x)});
 \draw[semithick] (0,1.5) plot[domain=0:1,samples=61] (\x,{\x+1.5*(1-\x)^2});
 \draw[-{Latex}] (-.03,0)--(2.22,0) node[right] {$u$};
 \draw[-{Latex}] (0,-.04)--(0,1.74) node[above] {$v$};
 \foreach \i in {0,1,2} \draw (\i,.025)--(\i,-.025) node[below] {$\i$};
 \draw (.015,1)--(-.015,1) node[left] {$1$};
 \draw (.015,1.5)--(-.015,1.5) node[left] {$3/2$};
 \node at (.244,.731) {$t>n-1$};
 \node at (1.29,.416) {$0<t<n-1$};
\end{tikzpicture}
\end{center}
\end{example}

\subsection{A real perturbation valid on the entire group}\label{sub:real}

For Theorem~\ref{th:near} and the two lemmas
\ref{lem:primaryunit} and~\ref{lem:primarybound}
assume the integral hypothesis on all zero sets.
For Lemma~\ref{lem:bottom} we only need P1 and P4
on a dense set of positive integral directions. For each fixed word the
weight $(X,L)$, with $X,L$ real, describes what happens
on a sufficiently short segment from $X$ towards $L$.
The length of that segment could depend on the word.
We will obtain a single neighbourhood valid for every
word, without assuming A{\rm(a)}. The local cone in
\cite[Theorem~7.7]{SeriesIII} is taken in a rational
subspace on whose exponent lattice $X$ is injective.
Here the neighbourhood is in the full parameter space,
even at intersections of rational hyperplanes.

\begin{theorem}\label{th:near}
Suppose there are finitely many left cells at the real
weight $X$. There is a real neighbourhood of $X$ such
that for every real $L$ in it, putting $Y=(X,L)$, one has
\begin{equation}\label{eq:nearequality}
             \ba_Y(w)=(\ba_X(w),\ba_L(w))
                                  \qquad(w\in W).
\end{equation}
The map from the values at $Y$ to their second coordinates
preserves strict order. The leading products, leading
traces and the three partitions at $Y$ and $L$ agree.
In particular the partitions are constant along each
open radial segment from $X$ in a sufficiently small
ball, and each value function is affine along that
segment, with its prescribed value at $X$.
\end{theorem}

We first give two facts about one primary level. Let
$K=\ker X\subset\Lambda$, $B=\Z[K]$. For the moment
allow infinitely many left cells. At a given value $e$
write $V_e=\{w:\ba_X(w)=e\}$ and choose $\xi_e\in\Lambda$
with $X(\xi_e)=e$. Let $P_b$ retain precisely the
monomials $v^\lambda$ with $X(\lambda)=b$. As in
\cite[\S7.6]{SeriesIII}, $\mathcal A(X,e)$ denotes
the rational algebra generated on $\Q^{(V_e)}$ by the
coefficient operators of both Hecke actions at $X$
on the section of value $e$. Use any order $P$ on
$\Lambda$ refining $X$. Recall the common $B$-lattice
with basis $C_w^P$ in \cite[Theorem~4.4]{SeriesII}.
In the full lattice
take $o_w$ to be the unique lift of $T_w$ under extraction
of primary degree zero in standard coordinates. This map
is unitriangular. By~\cite[(4.10)]{SeriesII} every primary
cut has the basis of its $o$-vectors. Their images in
the section at $e$ give exactly the orthonormal basis
of \cite[Lemma~6.2]{SeriesIII}, since they have the two
strict triangular bounds in opposite orders.

\begin{lemma}\leavevmode\label{lem:bottom}
Suppose the rational coordinate space on $V_e$
is finitely generated as a module over the algebra
$\mathcal A(X,e)$.
It suffices that $\Q\otimes J_X[e]$ be finitely
generated as a two-sided ideal of itself. There is a finite
subset $F_e\subset V_e$ such that for every weak
specialization $Y\to X$
\begin{equation}\label{eq:least}
                   \min_{w\in V_e}\ba_Y(w)
                       =\min_{z\in F_e}\ba_Y(z).
\end{equation}
The set of exponents occurring in
$\sigma_e(o_w)=v^{\xi_e}P_{-e}\tau(o_w)$, for all
$w\in V_e$ together, is finite. Under the integral
hypothesis, if $X$ has finitely
many left cells in $V_e$, one can take $F_e$ to be
the union, in this level, of the lower Bruhat intervals
of their distinguished elements.
\end{lemma}
\begin{proof}
The actions include the regular multiplications
in the leading ring by extraction at degree $e$.
Take the supports of a finite family of generators and
close downwards for Bruhat order inside $V_e$. Call
the resulting finite set $F_e$. At a given refinement
take the cut at the smallest refined value on $F_e$.
Its image on the primary level after specialization is
stable under $\mathcal A(X,e)$ after tensoring
with $\Q$. Indeed the cut specializes to a constant
ideal and \cite[Theorem~4.5]{SeriesII} identifies the
primary section.
Its triangular basis contains a basis of the coordinate
span of $F_e$, since all lower indices in this level
were included. It is therefore the full level, and
triangularity shows that every index belongs to the cut.
This proves~\eqref{eq:least}. In the last case the sum
of the finitely many selectors is the identity.

In the $P$-basis the corrections in each $o_w$ have
strictly negative kernel degrees. The trace bound in
\cite[(6.3)]{SeriesIII} and~\eqref{eq:least} give
\[
        \deg_P\sigma_e(o_w)
                \le \xi_e-\min_{z\in F_e}\ba_P(z).
\]
Choose a basis of the dual of $K$. For each coordinate
and its negative, take an order $P$ using that coordinate
first in the kernel, then breaking ties injectively.
The inequalities bound every coordinate of every exponent
above and below. The same $o_w$ and $\sigma_e$ work for
all these choices.
\end{proof}

\begin{lemma}\label{lem:primaryunit}
Assume there are finitely many values at $X$. In the
full $o$-basis, for each $e$ take the coefficient of
primary degree $e$ on outputs in $V_e$ and divide by
$v^{\xi_e}$. Denote the resulting table by $m_e$.
It vanishes if either input is outside $V_e$.
On $V_e$ it is the product~\cite[(6.2)]{SeriesIII}.
If $X$ has finitely many left cells in $V_e$, this
product over $B$ has identity
\begin{equation}\label{eq:unitvector}
                   b_e=\sum_{w\in V_e}\sigma_e(o_w^*)o_w ,
\end{equation}
where only finitely many terms are nonzero.
\end{lemma}
\begin{proof}
Go down the finite list of primary levels. Modulo
the higher cut the degrees of products are at most
$e$, so $m_e$ is associative there. An input of
higher value already gives zero by the cut property.
The trace pairing in the full $o$-basis has primary
degree zero part $\delta_{xy}$ on $o_x^*o_y$ by the
standard coordinates. When $y\in V_e$, only outputs
of primary value at least $e$ occur. At higher values
the contributions to this degree are zero by induction,
since $y$ is outside those levels. Thus
\[
             \sigma_e(m_e(o_x^*,o_y))=\delta_{xy}
                                     \qquad (y\in V_e).
\]
This proves the vanishing for an input of lower value.
Indeed pair $m_e(o_x,o_z)$ with an arbitrary vector of
$V_e$, using the trace of its product with that vector.
Reassociate to put $o_x$ against a product in $V_e$.
If $x$ is outside $V_e$ the pairing vanishes. It is
nondegenerate on $V_e$, and inversion gives the same
conclusion on the right.

Write $b$ for the family in~\eqref{eq:unitvector},
initially allowing infinite support. The pairing and
associativity on $V_e$ give cyclic symmetry. Thus
$m_e(o_x,b)=o_x$ coordinate by coordinate for $x\in V_e$.
In detail, the coefficient at $o_y$ is
\[
 \sum_w \sigma_e(o_w^*)[o_y]m_e(o_x,o_w)
       =\sigma_e(m_e(o_y^*,o_x))=\delta_{yx}.
\]
The sum is finite at every $x,y$, by the finite support
of $m_e(o_y^*,o_x)$.

By Lemma~\ref{lem:bottom} the possible exponents in
$b$ form a finite set. Send the kernel variables to
integer powers of $t$ separating this set. Expand at
$t=1$ in powers of $t-1$. The constant term of $b$
is the identity $f$ at $X$, of finite support by
hypothesis. In the equation $m_e(f,b)=f$, take the
coefficient of order $l>0$. The term involving the
$l$-th coefficient of $b$ is that coefficient itself,
since multiplication by $f$ in the constant table is
the identity, also coordinatewise. All other terms
have finite support by induction, as they use only
finitely supported inputs. Thus every Taylor coefficient
of $b$ is finitely supported. Finitely many such
coefficients detect every Laurent polynomial in the
fixed finite set of powers, by clearing negative powers
and bounding the degree. Therefore $b$ itself has
finite support. It is fixed by $*$ since the trace
is invariant under $*$. This proves the identity
on both sides over $B$.
\end{proof}

\begin{example}\label{ex:primaryid}
In $I_2(4)$ take $X(s)=1$, $X(t)=0$ and keep the
monomial $y$ of the $t$-coordinate. In the primary
level two write $p=o_{sts}$, $q=o_{stst}$ and divide
the product by the monomial of twice the $s$-coordinate.
With $D=y-y^{-1}$ the multiplication and identity are
\[
       p^2=q,\qquad pq=qp=p+Dq,\qquad
       q^2=Dp+(1+D^2)q,\qquad b_2=q-Dp.
\]
Indeed in $T_{sts}T_{sts}$ one must fold at both
occurrences of $s$ on the right to reach degree two.
The intervening $t$ increases length, giving $q$.
Now $T_t$ commutes with $T_{sts}$ and
$T_t^2=1+DT_t$, giving the other products.
At $y=1$ the identity is $q$. The two further
monomials of $b_2$ are needed before specialization.
\end{example}

\subsection{Bounds for the primary quotients}\label{sub:nearquotient}

Return to the hypothesis of Theorem~\ref{th:near}. Write
$e_1>\cdots>e_r$ for the primary values, $D_j=V_{e_j}$
and $\xi_j=\xi_{e_j}$. In the algebra over $\Z[\Lambda]$
let $Q_j$ be the quotient by the first $j-1$ primary
levels in the $P$-basis. These cuts and quotients
are independent of $P$ by \cite[Theorem~4.4]{SeriesII}.
Use the surviving standard images as basis. In this
subsection fix a Euclidean norm on the real exponent
space and the dual norm on weights.

\begin{lemma}\label{lem:primarybound}
In $Q_j$ every exponent $\gamma$ occurring in any standard
product $T_xT_y$ satisfies
\begin{equation}\label{eq:controlled}
  X(\gamma)\le e_j,\qquad
  \|\gamma\|\le A_j(1+e_j-X(\gamma))
\end{equation}
for a constant $A_j$ independent of $x,y$.
Every correction in the projection $Q_j\to Q_{j+1}$
of a standard basis vector on $D_j$ has exponent $\beta$
satisfying
\begin{equation}\label{eq:controllednegative}
                 X(\beta)<0,\qquad
                 \|\beta\|\le B_j(-X(\beta))
\end{equation}
for a constant $B_j$ independent of the vector.
\end{lemma}
\begin{proof}
The primary degree bound holds by triangularity and
the product bounds in the $P$-basis. The table in
degree $e_j$ in the surviving standard basis is
$v^{\xi_j}m_{e_j}$ extended by zero, by
Lemma~\ref{lem:primaryunit}. Indeed every $o_w$ has
primary standard part $T_w$, and the two changes are
strictly negative in primary degree off the diagonal.
This works also for removed inputs by using the full
$o$-basis first. Similarly the images of removed
standard vectors have strictly negative primary degrees.

For $j=1$ the norm bound follows from the finite
support supplied by the fold bound, retaining even
the formal variables with zero primary weight.
Suppose~\eqref{eq:controlled} holds for $Q_j$.
Among its product exponents there is a uniform
positive gap below $e_j$ after omitting equality.
Indeed the lattice points in~\eqref{eq:controlled}
within one unit of the upper bound are in a bounded
set. Consequently every normalized exponent
$\beta=\gamma-\xi_j$ strictly below primary degree
zero satisfies~\eqref{eq:controllednegative} for
some common constant. This remains true after adding
any one of the finitely many kernel exponents in the
identity $b_{e_j}$ of Lemma~\ref{lem:primaryunit}.

Now use the argument of \cite[Lemma~7.8]{SeriesIII}. In $Q_j$
let $b_w$ be the standard basis vector and put
\[
       u=v^{-\xi_j}\sum_{w\in D_j}
                        \sigma_{e_j}(o_w^*)b_w .
\]
For $z\in D_j$ write $b_z u=b_z+c_z$.
The top table identifies the degree-zero part with $b_z$,
so every exponent in the standard expansion of $c_z$
has strictly negative primary degree. Choose
$\epsilon>0$ and $B>0$, independent of all standard
indices, such that each normalized product exponent
$\delta$ of strictly negative primary degree, with
or without an additional kernel exponent from the
finite support of the coefficients of $b_{e_j}$,
satisfies
\[
        -X(\delta)\ge\epsilon,\qquad
        \|\delta\|\le B(-X(\delta)).
\]
Such constants exist by the uniform gap and the norm
bound established above. The kernel shifts preserve the
gap and their bounded norms are absorbed into $B$.

Let $\pi:Q_j\to Q_{j+1}$ and write $r_w=\pi(b_w)$
in the surviving standard basis. For a surviving index
$r_w$ is itself a basis vector and its only coefficient
exponent is zero. Every coefficient exponent for
$w\in D_j$ has strictly negative primary degree, as noted
above. Each $r_w$ is a finite expansion by triangularity.
The identity used in \cite[(7.7)]{SeriesIII} here takes the form
\[
                       r_z=r_z\,\pi(u)-\pi(c_z).
\]
In the first term expand the projected inputs in the
surviving basis, multiply those basis vectors first in
$Q_j$, and project the resulting output. By
Lemma~\ref{lem:primaryunit} each such product has zero
table in degree $e_j$, since both surviving indices lie
outside $D_j$. Taking account of the factor $v^{-\xi_j}$
and the kernel coefficients in $u$, every monomial so
obtained, before collecting coefficients, has exponent
\[
                    \delta+\beta_1+\cdots+\beta_m,
\]
where $\delta$ satisfies the preceding two bounds and
each $\beta_i$ is an exponent of some $r_w$ (possibly
zero). The same assertion holds for $\pi(c_z)$, using
an exponent of $c_z$ for $\delta$. Collecting
coefficients can delete monomials but cannot introduce
a different exponent.

We prove the required bound simultaneously for all
$r_w$ by induction on the strips
$n\epsilon\le -X(\beta)<(n+1)\epsilon$,
$n=0,1,2,\ldots$. A surviving index contributes only
$\beta=0$, for which the norm bound holds. For any
other exponent $\beta$ of a projected vector, a
contributing monomial on the right of the displayed
identity supplies a decomposition as above. If
$h=-X(\beta)$, then
\[
      h=-X(\delta)+\sum_i(-X(\beta_i)),
      \qquad
      0\le -X(\beta_i)\le h-\epsilon .
\]
Thus there are no such exponents in the first strip,
and for each subsequent strip all the $\beta_i$ belong
to earlier strips. Applying the inductive bound with
the same $B$ gives
\[
       \|\beta\|\le\|\delta\|+\sum_i\|\beta_i\|
                       \le Bh .
\]
This induction neither assumes a finite number of
indices nor changes the constant with the strip.
It proves~\eqref{eq:controllednegative} with $B_j=B$.

Projecting a standard product now gives the same type
of bound~\eqref{eq:controlled} with $e_j$ still on
the right and a possibly larger constant. Since
$X(\gamma)\le e_{j+1}$ for the surviving terms, the
fixed difference $e_j-e_{j+1}$ can be absorbed in the
constant. This completes the induction.
\end{proof}

\subsection{Separated sets of levels}\label{sub:separatedlevels}

We now give an exact criterion for the neighbourhood in
Theorem~\ref{th:near}. The proof also separates out the
hypotheses used just for the values. Assume P1 and P4
on a dense set of positive integral directions, so that
{\rm(T)} holds everywhere and both comparisons in
\cite[Theorems~4.4 and~4.5]{SeriesII} apply.
We allow signed weights.

Say that $U\subseteq W$ is separated at $X$ if
\begin{equation}\label{eq:sepU}
       \ba_X(u)>\ba_X(v)\qquad (u\in U,\ v\notin U).
\end{equation}
For $U$ separated at $X$, take an injective refinement
of $X$ on $\Lambda$. The canonical ideal of $U$ at that
refinement has unique representatives
\[
 r_w=T_w+\sum_{\substack{y<w\\ y\notin U}}q_{yw}T_y
             \quad(w\in U),\qquad q_{yw}\in\Z[\Lambda].
\]
One eliminates the lower indices of $U$ as in
\cite[(5.1)]{SeriesIII}, retaining the full exponent
lattice even when $X$ has a kernel.

\begin{lemma}\label{lem:sepcut}
These representatives are independent of the chosen
injective refinement. Every correction exponent $\beta$
satisfies $X(\beta)<0$. If $U$ is separated throughout
a convex set of real weights, the same representatives
work at all its points. When this set is a relatively open
rational polyhedral cone the assertion extends to every
ordered point of the cone at which separation holds.
\end{lemma}
\begin{proof}
At $X$ the set $U$ is a union of cuts of the form
$\ba_X\ge\ba_X(u)$, $u\in U$. Apply
\cite[Theorems~4.4 and~4.5]{SeriesII} to
these nested cuts. This gives a common ideal for all
injective refinements and hence the same $r_w$ by
uniqueness. Its corrections are strictly negative in
each of the refining orders. Reversing the kernel
order shows that they are already strictly negative
at $X$.

Fix a refinement direction injective on $\Lambda$ and
place it last at all points of a segment in the set.
For one $r_w$ only finitely many signs are needed,
by Lemma~\ref{lem:sign}. At a change, use the weight
at the change first, either endpoint second and the
fixed direction last. These two orders give the
one-sided tests and both refine the weight at the
change. Thus the full expressions agree, including
at the change itself. The same argument at either
endpoint uses just the inward direction. This proves
constancy on the segment. For an ordered point of a
rational cone realize the finitely many tests in the
first coordinate by a real point of the cone and
append the same last direction.
\end{proof}

The following observation will allow us to compare
successive maxima without a spanning assumption on
the leading products. Give $\Lambda_\mathbb R$ a
Euclidean norm, with the dual norm on real weights.
For a real weight $X$ let
\[
    V=\{P:\ker X\subseteq\ker P\text{ on }\Lambda\}.
\]
This is the smallest rational real subspace containing
$X$. In particular the restrictions of lattice forms
to $V$ constitute a lattice in $V^*$.

\begin{lemma}[Translation of strict inequalities]\label{lem:tubeshift}
Let $X\ne0$ and $\rho>0$. For a fixed real weight
$\eta$ and $q\ge0$ write
\[
 \mathcal T(q)=
 \{qX+\eta+t(X+u):t>0,\ u\in V,\ \|u\|<\rho\}.
\]
There is a constant $d>0$ depending only on $X,\rho$
and the lattice with the following property.
Let $\delta\in\Lambda$ satisfy $X(\delta)>0$ and
$L(\delta)\ge b$ on $\mathcal T(q)$. Then
\[
 L(\delta)> b+h d\qquad
                (L\in\mathcal T(q+h),\ h\ge0).
\]
\end{lemma}
\begin{proof}
By letting $t$ tend to infinity we find
$(X+u)(\delta)\ge0$ for every indicated $u$.
Consequently $X(\delta)\ge\rho\|\delta|_V\|$.
We can take $d$ to be $\rho$ times the length of
a shortest nonzero vector of the restriction lattice.
The proof works also for any rational subspace $V$
containing $X$, using its own restriction lattice.
The inequality is strict at every interior point of
$\mathcal T(q)$, since this is open in the affine
space $\eta+V$ and $\delta|_V\ne0$. Now translate
by $hX$. Notice that $\mathcal T(q+h)$ is a subset
of $\mathcal T(q)$ by convexity of the ball in $V$.
\end{proof}

\subsection{Replacing a lexicographic weight by a real weight}
\label{sub:radial}

Continue to assume P1 and P4 on a dense set of positive
integral directions. Let $X\ne0$ and $\eta$ be real
weights and put $Y=(X,\eta)$. Consider any initial
list of $r\ge1$ levels at $X$, with sets $D_j$ in
decreasing order, values $e_j$ and forms $\xi_j\in\Lambda$
such that $X(\xi_j)=e_j$. We allow further levels.
By \cite[Theorem~5.1]{SeriesIII} there is a $\rho>0$ such that
for $P=X+u$, $u\in V$, $\|u\|<\rho$, these first
$r$ levels are still $D_j$, of values $P(\xi_j)$.
Indeed $X$ is generic on $V$, so every equality in
the finite tests persists there. More generally we
may use any rational subspace $V$ containing $X$
and any $\rho>0$ on which this relative assertion
about the ordered levels and forms holds. Take $d$
as in Lemma~\ref{lem:tubeshift}. For a primitive integral
$X$ we may take $d=1$, since every positive
$X(\delta)$ is then at least one.

Suppose for each $j$ that the values at $Y$ on $D_j$
have finitely many distinct second coordinates
\[
                      k_{j,1}>\cdots>k_{j,m_j}=b_j.
\]
Set $q_0=0$ and take $B_1=N\max_{s\in S}|\eta(s)|$
for a bound $N$ on the number of folds in
Section~\ref{sub:properties}. Define successively
\begin{equation}\label{eq:shiftcost}
  q_j=q_{j-1}+\frac{B_j-b_j}{d},\qquad
  B_{j+1}=b_j+q_j(e_j-e_{j+1})\quad(j<r)
\end{equation}
with the first formula also used for $j=r$.

\begin{theorem}[A bound for real perturbations]\label{th:shiftcost}
One has $B_j\ge k_{j,1}$ for all $j$. For every
$L\in\mathcal T(q_r)$ the first $\sum_j m_j$ levels
are exactly the indicated levels of $Y$ with their
index sets unchanged. The value on the part of $D_j$
with second coordinate $k_{j,i}$ is
\[
                         (L-\eta)(\xi_j)+k_{j,i}.
\]
The leading tables and traces agree there with
those at $Y$. In particular this holds at $L=qX+\eta$
for every $q>q_r$. A sufficient strict lower bound
for $q$ is
\begin{equation}\label{eq:explicitradius}
 \frac{B_1-\min_j b_j}{d}
       \prod_{j<r}\left(1+\frac{e_j-e_{j+1}}d\right).
\end{equation}
It uses no count of the refined levels. Within the
last $D_r$ one may stop after any finite initial list
of refined levels, taking its last second coordinate
as $b_r$, even when further refined levels exist.
\end{theorem}
\begin{proof}
We identify successive maxima in standard quotients.
The group where exponents will be collected is
$\Lambda/H$, where
$H=\{\gamma\in\Lambda:\gamma|_V=0,\ \eta(\gamma)=0\}$.
It maps to the
parameter group of every point of the sets
$\mathcal T(q)$. Points with kernel exactly $H$ are
dense there. Indeed a lattice form vanishes on all
of $\eta+V$ exactly when it belongs to $H$, and
one can avoid the remaining countably many proper
affine hyperplanes.

Suppose we have already identified some initial levels
on $\mathcal T(a)$, with the claimed index sets and
values. Let $U$ be their union, allowing the empty
set. They are separated from the rest, so by
Lemma~\ref{lem:sepcut} the quotient by $U$ has
common standard products before evaluation. They
are also the products obtained using the cut at
$Y$. Indeed for any one representative compare
$(qX+\eta,Z)$ with $(X,\eta,Z)$, where $Z$ is
injective on $\Lambda$. Its finitely many tests
agree for sufficiently large $q$. Use the standard
quotient of this common ideal and collect all
coefficients modulo $H$.

At a given point the largest standard degree in the
quotient equals the highest remaining value, and
the table there gives precisely that level by its
nonzero outputs. This is the argument of
\cite[Theorem~5.1]{SeriesIII}. The triangular basis changes
preserve the top table and each remaining index
occurs at its own value in a product with both
inputs of that value by \cite[Lemma~4.2]{SeriesII}
and cyclic symmetry. Thus an upper bound given by
an affine function of $L$ on the remaining values
bounds $L(\gamma)$ for each collected exponent
$\gamma$. Apply it first at points with kernel
exactly $H$, and then use continuity. We will
also use such bounds at the point $aX+\eta$ of
the closure.

\smallskip
\noindent\emph{Entering $D_j$.}
Take $a=q_{j-1}$ and $U=D_1\cup\cdots\cup D_{j-1}$.
We claim that every collected exponent of the
remaining products satisfies
\begin{equation}\label{eq:shiftband}
       L(\gamma)\le (L-\eta)(\xi_j)+B_j
                         \qquad(L\in\mathcal T(a)).
\end{equation}
For all $P=X+u$ in the chosen relative ball,
\[
                         P(\gamma)\le P(\xi_j).
\]
In fact the set $U$ is separated there, and the
full lattice representatives are the same as at
$X$, by Lemma~\ref{lem:sepcut}. These are also the
representatives used at $Y$, since $Y$ refines $X$.
Use an injective refinement of $P$ to bound every
exponent before collection, by projection of the
highest remaining value in \cite[Theorem~4.5]{SeriesII}.
For $j=1$,~\eqref{eq:shiftband} now follows from
the fold bound on $\eta(\gamma)$. For $j>1$ the
previous level bounds the remaining exponents at
the point $aX+\eta$ by $a e_{j-1}+b_{j-1}=a e_j+B_j$.
Adding $tP$ proves~\eqref{eq:shiftband}. Since the
largest remaining value at $Y$ is $(e_j,k_{j,1})$,
an exponent at that value occurs. Inserting it in
\eqref{eq:shiftband} gives $k_{j,1}\le B_j$.

\smallskip
\noindent\emph{Within $D_j$.}
Write $k_{j,0}=B_j$. At step $i$ suppose the
remaining exponents have bound
$(L-\eta)(\xi_j)+k_{j,i-1}$ on $\mathcal T(a)$.
For $i=1$ this was just proved. For $i>1$ use
the value of the preceding level on the smaller
set obtained at the last step, passing to the new
quotient as above. Set
\[
                      h=(k_{j,i-1}-k_{j,i})/d .
\]
For every remaining exponent let $L$ tend to infinity
in each direction $X+u$ in the stipulated ball in $V$.
The bound gives $(X+u)(\gamma)\le (X+u)(\xi_j)$.
In particular $X(\gamma)\le e_j$, with equality
only if $\gamma|_V=\xi_j|_V$. This observation
also handles any extra relations at $X$ when $V$
is larger than its smallest rational subspace.
If $X(\gamma)<e_j$, apply
Lemma~\ref{lem:tubeshift} to $\xi_j-\gamma$
with lower bound $\eta(\xi_j)-k_{j,i-1}$. This gives
\[
            L(\gamma)<(L-\eta)(\xi_j)+k_{j,i}
                            \qquad(L\in\mathcal T(a+h)).
\]
If $X(\gamma)=e_j$, we have
$L(\gamma)=(L-\eta)(\xi_j)+\eta(\gamma)$.
The largest possible second coordinate is $k_{j,i}$,
attained by a unique exponent modulo $H$. Indeed
on these exponents equality of the second coordinates
is equality modulo $H$, so collection at $Y$ loses
none of them. Thus
the same top table occurs throughout $\mathcal T(a+h)$
without cancellation. Its outputs give exactly the
next set of indices. Replace $a$ by $a+h$ and
continue. The increments within this primary level
sum to $(B_j-b_j)/d$, giving~\eqref{eq:shiftcost}.

For the leading trace use the representatives of
the weak cut through the new level. The coefficient
at the negative of the level value is unchanged
by strictly negative triangular corrections within
that cut, by P1. After collection modulo $H$ each
trace exponent is bounded above by that negative
value throughout the new set, by density as before.
Equality at one point forces equality on $\eta+V$,
since the bound is affine and the set is relatively
open. Conversely a contributing exponent at $Y$ has
the required value at $X$ and at $\eta$. Its
bound on all the directions $X+u$ forces equality
of the restrictions to $V$ as above. Hence exactly
the same coefficient contributes at either weight.

Finally the recursion gives
\[
       d q_j=B_1-b_j+
               \sum_{\ell<j}(e_\ell-e_{\ell+1})q_\ell .
\]
Replace $b_j$ by the common minimum and induct
to obtain~\eqref{eq:explicitradius} as an upper
bound for $q_r$. The proof required no information
below the last level under consideration.
\end{proof}

\begin{example}\label{ex:shiftdih}
In the infinite dihedral group take $X(s)=X(t)=1$,
$\eta(s)=0,\eta(t)=1$. At $X$ the two levels have
values $1,0$. The secondary values are $1,0$ on
the first, and $0$ on the second. There is at most
one fold, by the alternating reduced words. Thus
$d=B_1=1$, $q_1=1$ and $q_2=2$. For example the
integer weights $(3,4)$ realize the entire refined
order. Here every $q>0$ gives the order, by the
dihedral formula. The purpose of the bound is to
work without computing any intermediate wall.

For a primitive integral $X$ with $e_1=M$ the
product in~\eqref{eq:explicitradius} is at most
$2^M$ when $d=1$, since $1+n\le2^n$ for nonnegative
integers. This also bounds the cost of passing
through several primary levels in higher rank.
\end{example}

\subsection{A neighbourhood for all directions}\label{sub:allnormal}

\begin{proposition}[A uniform neighbourhood]\label{prop:ball}
Assume P1 and P4 on a dense set of positive integral
directions. Suppose the real weight $X$ has finitely
many levels $D_1,\ldots,D_r$ in decreasing order of
their values $e_j$. Put $U_j=D_1\cup\cdots\cup D_j$.
Use the full lattice representatives $r_{j,w}$ of
Lemma~\ref{lem:sepcut} for $w\in U_j$. The following
conditions are equivalent.
\begin{enumerate}
\item In some neighbourhood of $X$, every strict comparison
between values at $X$ remains strict in the same direction,
with one neighbourhood for all comparisons.
\item In the representatives $r_{j,w}$ every correction
exponent satisfies $\|\beta\|\le B(-X(\beta))$ with a
common $B$.
\item In some neighbourhood of $X$, the equality
\eqref{eq:nearequality} and its strict order assertion
hold simultaneously for all indices.
\item The union of the following sets over all $j$ is
finite.
\[
   E_j=\{\beta\in\Lambda:X(\beta)=-e_j,\
       [v^\beta]\tau(r_{j,w})\ne0\text{ for some }w\in U_j\}.
\]
\end{enumerate}
When these conditions hold, on a sufficiently small
neighbourhood the leading tables and traces at $L$
and $(X,L)$ agree. With {\rm(H4)} at all nonnegative
integral weights we also have the conclusions about
cells in Theorem~\ref{th:near}.
\end{proposition}
\begin{proof}
The third assertion implies the first by projection
to $X$. To deduce (2) from (1), take an open ball
on which the comparisons persist. By
Lemma~\ref{lem:sepcut} the corrections are fixed
and strictly negative throughout it. The reciprocal
of the radius gives $B$. Since the trace reads the
standard identity coefficient, (2) gives (4) by
discreteness of the lattice. For $X=0$ the four
conditions are immediate. Suppose $X\ne0$ and (4)
holds. Take $C$ bounding the norms of all members
of the $E_j$.

Let $\|\eta\|\le1$, with $\eta(\ker X)$ discrete.
At $Y=(X,\eta)$ write $\ba_Y(w)=(e_j,k_w)$ for
$w\in D_j$. We claim $k_w\ge-C$. Indeed take a
distinguished $z$ with the same $Y$-value by
\cite[Lemma~4.2]{SeriesII}. Expand $C_z^Y$ in
the evaluated representatives of $U_j$, which
give the same cut by \cite[Theorem~4.5]{SeriesII}.
Its coefficients are the standard coordinates
on the cut, of nonpositive degree. The trace of
each representative has primary degree at most
$-e_j$, by P1 at an injective refinement and
elimination within the cut. Thus only coefficients
of primary degree zero can contribute at this
degree, and these have nonpositive secondary degree.
Since the trace at $z$ attains $(-e_j,-k_w)$,
we obtain $-k_w\le\max_{\beta\in E_j}\eta(\beta)\le C$.

Consequently there are finitely many refined values.
Otherwise the successive maxima of \cite[Theorem~5.1]{SeriesIII}
give an infinite strictly decreasing sequence.
Eventually the first coordinate is constant, and
the second coordinates are in one translate of the
discrete group $\eta(\ker X)$ and bounded below.

Choose $\rho,d$ from Theorem~\ref{th:shiftcost}
at $X$ for its whole list. Choose $q>0$ strictly
above the bound~\eqref{eq:explicitradius} with
$B_1$ replaced by $N\max_{\|\eta\|\le1,s\in S}|\eta(s)|$
and $\min b_j$ by $-C$. For every rational $L$ with
$\|L-X\|<1/q$ take $\eta=q(L-X)$. Its restriction
to $\ker X$ has discrete image. The theorem compares
$qL=qX+\eta$ with $(X,\eta)$, whose order is that
of $(X,L)$. The second coordinate changes from
$k_w$ to $e_j+k_w/q$ in the latter order, giving
\eqref{eq:nearequality} with strict order preserved.

All the numerical and table assertions pass to
arbitrary $L$ in the ball. For each fixed test
the signs still to be realized are signs of rational
forms in $L$, including equalities, since $X$ is
held fixed in $(X,L)$. For the numerical identity
retain also the comparison of the two linear forms
giving its last coordinate. Rational points with
these signs exist in the ball. Use
Lemma~\ref{lem:sign} and \cite[Lemma~4.2]{SeriesII}.
If {\rm(H4)} holds at nonnegative integral weights,
it holds at both weights by finite tests and sign
changes. \cite[Proposition~4.9]{SeriesII} gives
the cell assertions. Along $L=X+t\eta$ for $t>0$
the order of $(X,L)$ is that of $(X,\eta)$,
giving radial constancy and linearity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:near}]
Finitely many left cells give finitely many values.
The projection of a removed standard vector to a
surviving basis is a composite of the projections in
Lemma~\ref{lem:primarybound}. Its nonzero exponents are
sums of the corrections there. The triangle inequality
gives Proposition~\ref{prop:ball}(2) with the largest of
the constants $B_j$, so the proposition applies.
\end{proof}

\begin{example}\label{ex:nearB}
In type $B_3$ take $X=(a,b)=(1,1)$. All real weights
in the open sector $a>0$, $a/2<b<2a$ satisfy the
conclusions of Theorem~\ref{th:near} at this $X$.
Indeed the two open parts separated by $b=a$ have
fixed ordered levels and tables by
Example~\ref{ex:Bcompare} and \cite[Theorem~6.8]{SeriesIII}.
The boundary $b=a/2$ cannot be included. Two
different values there coalesce, although the cell
partitions are unchanged from its side towards $X$.
\end{example}

\subsection{Perturbing one simple class}\label{sub:singleclass}

Even when the primary levels are known, the
exponent estimates of Proposition~\ref{prop:ball}
can involve infinitely many different words. We
replace these estimates by finiteness at a few
specified refinements of the given weight. The
resulting global test will use integral primary
weights and one simple class at a time. For $i\in\bar S$
write $\epsilon_i$ for the weight one on $i$ and zero
on the other simple classes. Consider the condition
\begin{equation}\label{eq:coordtest}
 \left|\ba_{(I,\epsilon_i)}(W)\right|<\infty
 \qquad
 (0\ne I\in\Z_{\ge0}^{\bar S},\quad i\in\bar S).
\end{equation}
One can restrict $I$ to primitive weights. The test
requires no common upper bound. The two entries
are ordered lexicographically.

We first work just under the density assumption for
P1 and P4. Suppose $P$ is any ordered weight with a
finite list of levels $D_j$. By \cite[Theorem~5.1]{SeriesIII},
there is a relatively open rational polyhedral cone
$\mathcal C$ containing $P$ as an ordered point, where
the levels are precisely these $D_j$, in the same
order, with values given by fixed forms $\lambda_j$.
Take the signs of the simple coordinates fixed as well.
For $U_j=D_1\cup\cdots\cup D_j$ write $r_{j,w}$ for the
representatives of Lemma~\ref{lem:sepcut}, $w\in U_j$.

\begin{lemma}\label{lem:secondarymin}
Let $\eta$ be any integral weight. For $X\in\mathcal C$
including ordered points, set
\[
    k_X(w)=\operatorname{pr}_2\ba_{(X,\eta)}(w).
\]
The infimum of $k_X$ on each $D_j$, allowing $-\infty$,
is independent of $X$. In particular the following
conditions are equivalent.
\begin{enumerate}
\item At some $X$ in the cone, the values at $(X,\eta)$
are finite in number.
\item On each $D_j$ the second coordinates are bounded
below at some $X$ in the cone.
\item At every $X$ in the cone, the values at $(X,\eta)$
are finite in number.
\end{enumerate}
\end{lemma}
\begin{proof}
For $w\in U_j$ take the part of $\tau(r_{j,w})$ with
$X$-degree $-X(\lambda_j)$, and evaluate its exponents
by $\eta$. Denote the result by $p_{j,w}\in\Z[t^{\pm1}]$.
The part selected before evaluation is independent of
$X$. Indeed the full trace has degree at most
$-X(\lambda_j)$ everywhere in the cone, even before
collecting monomials at $X$. This follows by using
an injective refinement to form $r_{j,w}$ and applying
P1 to the whole cut. For each exponent equality at a
relative interior point is therefore equality identically
on the cone. For ordered points use finite sign tests.
Lemma~\ref{lem:sepcut} gives the same trace throughout.
Cancellation in evaluation by $\eta$ is allowed.

We claim that
\begin{equation}\label{eq:secondarymin}
        \inf_{w\in D_j} k_X(w)
           =-\sup_{w\in U_j}\deg_t p_{j,w}.
\end{equation}
At $Y=(X,\eta)$ the evaluated representatives form
a basis of the canonical cut of $U_j$ by
\cite[Theorem~4.5]{SeriesII} and triangularity. Their change
of basis with the canonical vectors in either direction
has nonpositive degrees and is unitriangular.
In $X$-degree $-X(\lambda_j)$ of the trace only changes
of primary degree zero can contribute. They have
nonpositive secondary degrees. The supremum of the
secondary degrees of these traces is thus the same in
both bases. In the canonical basis only indices in
$D_j$ contribute, with degrees at most $-k_X(w)$ by P1.
For every $w\in D_j$, \cite[Lemma~4.2]{SeriesII} supplies
a distinguished element with the same $Y$-value.
This proves the formula, without assuming a minimum.

It remains to justify that a lower bound suffices.
If there were infinitely many distinct values, the
construction of the next largest value in
\cite[Theorem~5.1]{SeriesIII} would give an infinite strictly
decreasing sequence. Its first coordinate is eventually
constant, and its second would then be a strictly
decreasing sequence of integers bounded below on that
primary level. This is impossible.
\end{proof}

\begin{example}\label{ex:coordB}
In $B_3$ take $I=(1,1)$ in $(a,b)$-coordinates.
For a form $pa+qb$ of Example~\ref{ex:Bcompare} the
tests in~\eqref{eq:coordtest} give $(p+q,p)$ when
increasing $a$ from the wall and $(p+q,q)$ when
increasing $b$, using the respective sides $b<a$ and $b>a$.
Evaluating the forms in \cite[\S2.11, (2.12)]{SeriesVII} gives these sets.
For instance the form $5a-b$ at the second test gives
$(4,-1)$. The supremum on the right in
\eqref{eq:secondarymin} before the minus sign is one
for this level.
\end{example}

\begin{proposition}[A local test by single classes]\label{prop:coordnear}
Assume P1 and P4 on a dense set of positive integral
directions. Let $X$ be a nonnegative real weight with
finitely many levels. The conditions of
Proposition~\ref{prop:ball} are equivalent to each
of the following.
\begin{enumerate}
\item At $(X,\epsilon_i)$ there are finitely many
values for each $i\in\bar S$.
\item At $(X,\eta)$ there are finitely many values
for each real $\eta$ with $\eta(\ker X)$ discrete.
\end{enumerate}
It also suffices to use in {\rm(2)} any finite list
of such $\eta$ whose restrictions to $\ker X$ span
the real dual of that lattice by nonnegative linear
combinations. If the kernel has rank $p>0$ one may
use $p+1$ integral directions. If it is zero no
extra test is needed.

In particular~\eqref{eq:coordtest} implies the
conclusions of Proposition~\ref{prop:ball} at every
real weight with finitely many levels.
\end{proposition}
\begin{proof}
Under the neighbourhood conditions the proof of
Proposition~\ref{prop:ball} gives finiteness at each
such $(X,\eta)$, rescaling $\eta$ by a positive
factor if necessary. At zero this holds by the
fold bound. This proves (2). Clearly (2)
gives (1).

Conversely, for any tested $\eta$ let $Y=(X,\eta)$.
Apply \cite[Theorem~5.1]{SeriesIII} for its full number of levels,
changing signs as needed. The real points $X+t\eta$
for all sufficiently small $t>0$ have exactly the
same ordered level sets as $Y$, since only finitely
many signs are required. Thus every original $U_j$
is separated on the whole segment including $X$,
by \cite[Theorem~4.5]{SeriesII}. Lemma~\ref{lem:sepcut}
now gives, for every correction exponent $\beta$
over the \emph{full} lattice,
\[
                       (X+t\eta)(\beta)<0 .
\]
This uses constancy on the segment before evaluation.
Testing only the evaluated expressions at its endpoints
might lose exponents by cancellation.

On $V$ from Lemma~\ref{lem:tubeshift} there is also
a relative neighbourhood of $X$ preserving the original
ordered levels. Indeed $X$ is generic on that subspace,
so the equalities in the finite tests there are
identities. Thus the same strict inequalities hold
throughout this relative neighbourhood. For a list
spanning by nonnegative combinations as in the statement,
the convex hull of the relative neighbourhood and
the finitely many $X+t\eta$ contains an open ball
about $X$. Otherwise a nonzero supporting linear
form there would vanish on $V$ and be weakly of
one sign on the directions, which is impossible
modulo $V$. The radius gives the required bound
on $\|\beta\|$ as in Proposition~\ref{prop:ball}.
For the count $p+1$ take a dual basis on $\ker X$
and the negative of its sum. The kernel is saturated,
so the forms extend integrally to $\Lambda$.

In (1) include $-\epsilon_i$ when $X(i)=0$, by
a sign change. These directions span in the required
sense. Indeed $X=\sum_i X(i)\epsilon_i$ restricts
to zero on $\ker X$, so every direction with
$X(i)>0$ has its negative there in the nonnegative
span of the others. This proves the implication
from (1) as well.

Finally for nonzero $X$ choose an integral weight
$I$ on the same facet for its finite ordered levels
and forms, by \cite[Theorem~5.1]{SeriesIII}. Condition
\eqref{eq:coordtest} transfers from $I$ to $X$ by
Lemma~\ref{lem:secondarymin} separately for each
$i$. At zero the integral secondary weights have
finite value sets by the fold bound. Apply sign
changes for other orthants.
\end{proof}

\begin{example}\label{ex:normaltests}
Suppose $X$ has coordinates $1,\sqrt2,1+\sqrt2,3$
on four simple classes. Its kernel has basis
$(-1,-1,1,0)$ and $(-3,0,0,1)$. The restrictions of
$\epsilon_3,\epsilon_4,-\epsilon_3-\epsilon_4$
are $(1,0),(0,1),(-1,-1)$. Thus three infinitesimal
tests at this one real point suffice for the
neighbourhood comparison once its values are
finite. For example, on the product of four groups
of type $A_1$ the possible values are the subset sums.
On the level $1+\sqrt2$ the two labels correspond to
$\{3\}$ and $\{1,2\}$. The three lists of secondary
values there are $\{0,1\}$, $\{0\}$ and $\{-1,0\}$.
\end{example}

\begin{example}\label{ex:cancelex}
Take $I_2(4)\times A_1$ with simple reflections
$s,t,z$, the last in the second factor, and
$I=(1,0,0)$. On the primary level two the words are
$sts,stst$ and their products with $z$. Increasing the weights of $s,t,z$ separately
gives second coordinates in $\{2\},\{-1,2\},\{0,1\}$,
respectively, with each indicated value attained.
This follows from the unequal dihedral values
$2L(s)-L(t)$ and $2L(s)+2L(t)$ when $L(s)>L(t)>0$,
and additivity in the two factors. One can also
read off the three minima from the traces.
In the unshifted traces on this cut the primary parts
at $sts,stst$ are
\[
        -x^{-2}(y-y^{-1}),\qquad x^{-2},
\]
where $x,y$ are the $s,t$ monomials, respectively.
On the top cut $r_w$ and $o_w$ have the same primary
standard part, so their difference in the canonical
basis of the cut has strictly negative primary degree.
Their traces thus agree at degree $-2$ by P1.
Now use the two coefficients of the identity in
Example~\ref{ex:primaryid} and the identity element
of the zero-weight factor. More explicitly, the primary
table of the second factor has basis $1,T_z$ with the
usual quadratic relation in the retained variable.
Its identity is $1$, so both other trace coefficients
are zero. For the lift by $\epsilon_z$ the two monomials
at $sts$ cancel, while the trace at $stst$ gives the
minimum zero.
\end{example}

\begin{corollary}[A radius from lengths at one integral weight]\label{cor:lenradius}
Let $I$ be nonzero nonnegative primitive integral,
$M=M(I)$ and $N$ a fold bound. Suppose the rational
coordinate space of each level at $I$ is generated
over $\mathcal A(I,e)$ by vectors supported in lengths
at most $R$. Then the numerical, leading table and
trace conclusions of Proposition~\ref{prop:ball} hold
for $X=I$ on the whole ball
\begin{equation}\label{eq:lenradius}
              \max_{s\in S}|L(s)-I(s)|
                    <\frac{1}{(N+R)2^M}.
\end{equation}
We take $N\ge1$.
The number of values at any $(I,\eta)$ with
$\eta$ integral and $\max_s|\eta(s)|\le1$ is at most
$(N+R)2^M+M+1$.
At the top level we can always use the largest
length of a finite standard parabolic longest element
for the required length bound.
\end{corollary}
\begin{proof}
For an injective order the class bound~\eqref{eq:geckbox}
gives
\[
  |\gamma_i|\le m_i(x)+m_i(y)-m_i(z)
     \quad\text{for every exponent of }h_{x,y,z}.
\]
Indeed the analogous standard product estimate
holds at each simple step, since a fold adds just
one signed simple class and a move changes the
corresponding count by one. The two basis changes
preserve the estimate. Applying it to the two
expressions of \cite[Lemma~4.2]{SeriesII} for the
same value at $w$ gives
\begin{equation}\label{eq:smallform}
  |\gamma_i|\le
  \min\{2m_i(w)-m_i(z),m_i(z)\}\le m_i(w)
       \qquad (i\in\bar S).
\end{equation}
Here $z$ is any index with nonzero detecting term,
and injectivity identifies the exponents from
the product and the trace up to sign. Hence for
any ordered $Y$ we can write $\ba_Y(w)=Y(\gamma)$
with $|\gamma_i|\le m_i(w)$. Use an injective lift
and \cite[Theorem~4.5]{SeriesII} to obtain this form,
including at zero coordinates.

For $Y=(I,\eta)$ with $\eta(\ker I)$ discrete
and $\max_s|\eta(s)|\le1$, Lemma~\ref{lem:bottom}
and~\eqref{eq:smallform} give $b_j\ge-R$.
The finite set there can be taken in lengths at
most $R$. As in Proposition~\ref{prop:ball} this
gives finitely many refined levels. Apply
Theorem~\ref{th:shiftcost} with $d=1$. For
rational $L$ in~\eqref{eq:lenradius} take a real
$q>(N+R)2^M$ with $\eta=q(L-I)$ in the indicated
unit ball. The comparison follows at $L$ and
passes to all real $L$ by finite signs. For integral
$\eta$ the number of distinct second coordinates
on $D_j$ is at most $1+B_j-b_j=1+q_j-q_{j-1}$.
Sum over $j$ and use $r\le M+1$. Finally use
\cite[Theorem~5.14]{SeriesII} for the top level.
\end{proof}

\begin{example}\label{ex:shortgenerators}
A useful sufficient condition for the generation
assumption at $e$ is that every word of value $e$
have a reduced factor of the same value and length
at most $R$. Indeed, if $w=x\cdot z\cdot y$ with
such a factor $z$, all partial extensions have
value $e$ by P4. The action of $T_x$ on the left
and $T_y$ on the right on $C_z$ gives $C_w$ plus
shorter terms. Take the constant coefficient on
the level and induct on length. This applies to
the positive factor formulas of
\cite[Proposition~2.2]{SeriesII}. It also illustrates
why a bound on the lengths of distinguished
elements is unnecessary.
\end{example}

\subsection{From pointwise finiteness to a uniform bound}\label{sub:realtest}

We can now replace a uniform bound over the integral
directions by separate finiteness assertions. The only
nonreal weights in the test have two integral coordinates,
with the second chosen from a fixed finite list.

\begin{theorem}\label{th:realtest}
Assume P1 and P4 on a dense set of positive integral
directions. The following are equivalent.
\begin{enumerate}
\item The number of distinct values of $\ba$ has a
uniform bound over the positive integral weights.
\item At each nonnegative real weight there are finitely
many values, and~\eqref{eq:coordtest} holds.
\end{enumerate}
In (2) the test at real weights can omit all rescalings
of integral weights. For the test~\eqref{eq:coordtest}
one may equivalently ask just that on each $I$-level
the second coordinates be bounded below, with the
bound allowed to depend on $I$, the level and $i$.

With {\rm(H4)} at nonnegative integral weights the
two conditions are also equivalent to A{\rm(a)}.
Under the full integral hypothesis they give refinement
and the finite integral filtrations, and every ordered
weight has the same ordered levels, leading tables and
partitions as some integral weight.
\end{theorem}
\begin{proof}
By \cite[Theorem~5.1]{SeriesIII} and \cite[Corollary~5.6]{SeriesIII},
(1) bounds the number of values at every ordered weight.
The omissions in the tests follow from boundedness at
integral weights and Lemma~\ref{lem:secondarymin}.

Conversely assume (2). By sign changes every real weight
has finitely many levels. We prove the same assertion for
every ordered weight. Use a lexicographic list of real
weights as in Section~\ref{sub:arr} and induct on its length.
A single coordinate is covered, as is the zero weight.
Omit any initial zero coordinates. Let the first two
coordinates be $X,Z$. By Proposition~\ref{prop:coordnear}
there is a neighbourhood of $X$ where
\eqref{eq:nearequality} holds with its strict order assertion.
Take $t>0$ so small that $L=X+tZ$ is in that neighbourhood.
Replace the first two coordinates by $L$, keeping the
remaining ones. If the value at a word in the old list
was $(e,k,k_3,\ldots,k_d)$, it is now
\begin{equation}\label{eq:shortenflag}
                 (e+tk,k_3,\ldots,k_d).
\end{equation}
For clarity, apply~\eqref{eq:nearequality} with second
weight
\[
        L'=L+\epsilon X_3+\cdots+\epsilon^{d-2}X_d
\]
for the remaining forms $X_3,\ldots,X_d$.
For a fixed word take $\epsilon>0$ sufficiently small
for its finite tests, both for $(X,L')$ and for $L'$.
The former order on those tests is that of the original
list, the latter that of the shortened list. Equating
the coefficients of the two polynomials in $\epsilon$
gives~\eqref{eq:shortenflag}. The case of two coordinates
uses~\eqref{eq:nearequality} directly. The neighbourhood,
and hence $t$, is independent of the word. The strict
order assertion for the first two coordinates shows
that the shortened list preserves every strict inequality
of values, using projection to those coordinates by
\cite[Theorem~4.5]{SeriesII}. By induction the shorter list
has only finitely many values. So does the original one.
\cite[Theorem~5.1]{SeriesIII} now gives (1).

For the equivalence with A{\rm(a)} use
\cite[Corollary~6.7]{SeriesIII}. Under the integral hypothesis
use \cite[Corollary~5.6]{SeriesIII} and \cite[Theorem~6.3]{SeriesIV}
for refinement and the filtrations. Every facet of the
finite arrangement for the levels and tables has an
integral realization by Lemma~\ref{lem:sign}.
\end{proof}

\begin{corollary}\label{cor:finideal}
Assume P1 and P4 on a dense set of positive
integral directions. Suppose that at every nonzero
nonnegative integral weight $I$, at every level
$e<M(I)$ the rational coordinate space of that level
is finitely generated over $\mathcal A(I,e)$.
Then the two conditions of Theorem~\ref{th:realtest}
are equivalent to finiteness of the number of values
at each nonnegative real weight. Moreover the
conclusions of Proposition~\ref{prop:ball} hold
at every real weight with finitely many values.
With {\rm(H4)} at nonnegative integral weights the
equivalence includes A{\rm(a)}.

Under the integral hypothesis it suffices, in
particular, to have finitely many left cells at
each nonnegative integral weight. In
this case the numbers of left, right and two-sided
cells are uniformly bounded over all ordered weights.
\end{corollary}
\begin{proof}
\cite[Theorem~5.14]{SeriesII} supplies the ideal generators at
the missing level. Lemma~\ref{lem:bottom} gives a lower bound for the
secondary integer in each test~\eqref{eq:coordtest}.
Use Proposition~\ref{prop:coordnear} and
Theorem~\ref{th:realtest}. For the last assertion the
arrangement is supplied by \cite[Corollary~5.7]{SeriesIII},
independently of the extra real-weight test.
Take the largest cell count over integral
representatives of the finitely many facets, using
inversion and the join for the other sides.
\end{proof}

\begin{corollary}\label{cor:twoparam}
Suppose there are two simple conjugacy classes,
P1 and P4 on a dense set of positive integral
directions and {\rm(H4)} at nonnegative integral
weights. The following statements hold.
\begin{enumerate}
\item If A{\rm(a)} fails, either some positive irrational
ratio gives infinitely many distinct values or at some
nonzero nonnegative integral weight $I$ a level
$e<M(I)$ fails finite generation over
$\mathcal A(I,e)$. In the latter case its rational
leading algebra also fails finite generation as a
two-sided ideal of itself.
\item On a fixed side of any rational ray where the
levels satisfy this finite generation condition,
there is an open angular interval next to the ray with
fixed ordered levels, linear values, leading tables
and partitions. This is a local assertion independent
of the finiteness assumption at irrational points.
\end{enumerate}
\end{corollary}
\begin{proof}
For (1) a noninjective nonzero real weight is a
rescaling of an integral one. Its value set is finite
by boundedness. Apply Corollary~\ref{cor:finideal}.
For (2) take a generic lexicographic refinement by
an integral direction on the chosen side. The lower bound
in Lemma~\ref{lem:bottom} and Lemma~\ref{lem:secondarymin}
give finitely many levels there.
A finite arrangement for that many levels in
\cite[Theorem~5.1]{SeriesIII} fixes all of them on its chamber.
The signs in the lexicographic order are precisely
those on an angular interval on the chosen side.
At a coordinate ray use sign changes.
\end{proof}

\begin{example}\label{ex:idealfinite}
Let $W=W(\widetilde A_2)*W(A_1)$, writing $z$ for the
rank-one generator. Give the three generators with
mutual exponents three weight $a$ and give $z$ weight
$b>3a>0$. There are two conjugacy classes. Every word
containing $z$ has value $b$, by
\cite[Proposition~2.2]{SeriesII}. There are infinitely many
left cells at that value, since the suffix following
the last $z$ can be an arbitrary element of
$W(\widetilde A_2)$. Yet the level algebra is generated
as a two-sided ideal by $t_z$. Indeed split at the
\emph{first} occurrence, $x=p\cdot z\cdot q$.
Folding the repeated $z$ gives
\[
            t_{pz}t_{zq}=t_x,\qquad t_{pz}t_z=t_{pz}.
\]
The term without this fold uses $T_pT_q$ and has
degree at most $3a$ by taking the parabolic prefix
of $q$ in the first factor. Thus these are the whole
top products by \cite[Proposition~5.1]{SeriesII}.
The lower levels lie in the first factor. The left cells
there are unchanged, by parabolic multiplication and the
fact that every path leaving the factor reaches the top
level and cannot return. They are finite in number by
\cite[Theorem~5.19]{SeriesII}. Hence every level meets
the hypothesis in Corollary~\ref{cor:twoparam}(2),
including at rational ratios $b/a>3$.
\end{example}

\subsection{Changing one positive integer by one}\label{sub:drops}

There is also a criterion involving only pairs of
ordinary positive integral weights. It tests the
\emph{decrease} of a value when a simple class gets
heavier. No upper bound on increases has to be
included. All results of this subsection assume P1
and P4 on a dense set of positive integral directions.

Let $p=|\bar S|>0$ and identify the weights with
their $p$ coordinates. For $w\in W$ put $f_w(L)=\ba_L(w)$
at real weights. This function is continuous and
positively homogeneous, given by finitely many
integral linear forms. Indeed the finite tests for
$w$ follow from \cite[Lemma~4.2]{SeriesII}. Each
formula extends to the closure of its chamber by
\cite[Theorem~4.5]{SeriesII}. Call a lattice form
$\gamma$ a slope of $f_w$ if the function is
$L(\gamma)$ on a nonempty open subset of the strictly
positive orthant.

\begin{theorem}[A bound on decreases]\label{th:drops}
The following conditions are equivalent.
\begin{enumerate}
\item The number of distinct values is uniformly
bounded at positive integral weights.
\item There is an integer $D\ge0$ such that
\begin{equation}\label{eq:drop}
     \ba_{I+\epsilon_i}(w)\ \ge\ \ba_I(w)-D
     \quad(I\in\Z_{>0}^p,\ i\in\bar S,\ w\in W).
\end{equation}
\item The functions $f_w$ have a common Lipschitz
constant on the nonnegative orthant.
\end{enumerate}
For a specified $D$ the second condition is equivalent
to requiring that every coordinate of every slope be
at least $-D$. Equivalently all the functions
$f_w(L)+D\sum_i L(i)$ are nondecreasing in each
coordinate on the nonnegative orthant.
\end{theorem}
\begin{proof}
To test a given slope take an integral $I$ inside a
cone where the formula holds. For all sufficiently
large integers $n$ both $nI$ and $nI+\epsilon_i$ are
in the cone. Thus~\eqref{eq:drop} gives the stated
coordinate bound. Conversely the coordinate bound
gives the monotonicity by restricting to segments
and using continuity, hence gives~\eqref{eq:drop}.

The first assertion gives a finite list of slopes
by \cite[Theorem~5.1]{SeriesIII}, hence (3). This gives (2).
Assume (2) and let $N$ be a fold bound. Every
nonnegative $X$ has for each $w$ a slope $\gamma$
with $f_w(X)=X(\gamma)$, by closure. Thus
\begin{equation}\label{eq:slopelocal}
       0\le X(i)(\gamma_i+D)
            \le (N+pD)\|X\|_\infty .
\end{equation}
The upper bound uses the maximum standard degree.
At fixed $X$ the coordinates on its positive support
therefore have finitely many possibilities, and no
others affect the value. So $X$ has finitely many
values. At any nonnegative integral $I$, the second
coordinate of $\ba_{(I,\epsilon_i)}(w)$ is the
directional derivative of $f_w$ by the same finite
tests. Monotonicity bounds this coordinate below
by $-D$, also when $I$ has zero coordinates.
Theorem~\ref{th:realtest} proves (1).
\end{proof}

\begin{proposition}[Sharp changes in one coordinate]\label{prop:sharpdrops}
On the positive domain put
$h_i=\max_{W_K\ {\rm finite}}m_i(w_K)$ for a simple class $i$.
In a right-angled system, a complete graph or a hyperbolic
triangle, the greatest one-step increase in class $i$ is $h_i$.
The least decrease bound in~\eqref{eq:drop} is the maximum
of zero and the numbers $k-1$ for finite $m_{st}=2k\ge4$
with $t$ in class $i$ and $s$ outside it.
For $B_n$, $n\ge2$, the sharp decrease bounds and greatest
increases in coordinates $(a,b)$ are respectively
\[
      \left(\binom n2,n-1\right),\qquad \big(n(n-1),n\big).
\]
\end{proposition}
\begin{proof}
By the scaling argument of Theorem~\ref{th:drops}
the extremes of the slopes are attained by actual
unit changes. Conversely a unit segment gives an
average of slopes by piecewise linearity and continuity.
For the systems in \cite[Proposition~2.2]{SeriesII}, a
spherical longest element attains $h_i$. The positive
slope $k$ of an active alternating word in the heavier
class is also attained by the corresponding longest
element, so it cannot exceed the bound for that class.
In the lighter class $i$ each relevant alternating word
$tw_{\{s,t\}}$ attains the slope $-(k-1)$
when $L(s)>L(t)$. The only proper nontrivial active
factors which can compete in this word are single
letters. In the right-angled case the clique formula
gives decrease bound zero and greatest increase one.

For type $B$ use Lemma~\ref{lem:Bslope}
and~\eqref{eq:asymB} for the end weight $b$.
The attainable slope in $a$ is an intercept of
$F_{\lambda,\mu}(t)$. For each fixed label this
function is convex by~\eqref{eq:schur}. At positive
break points its slopes in $t$ increase and the
intercepts decrease. Hence the least intercept
over all labels is attained in the last interval.
By~\eqref{eq:asymB} it is $-c_n$, attained at
$((1^n),\varnothing)$. The largest intercept is
at most $2c_n$ by the maximum value at $b=0$
and continuity. The longest element attains it.
\end{proof}

\begin{example}\label{ex:drop}
Use the forms in \cite[\S2.11, (2.12)]{SeriesVII} for
Example~\ref{ex:Bcompare}. The label $((1^3),\varnothing)$
gives $3b-3a$ for $b>2a$. With $b=5$ increasing
$a$ from one to two lowers the value from twelve
to nine. The label $(\varnothing,(3))$ in the first interval
gives $6a-2b$. With $a=3$ increasing $b$ from
one to two lowers this value from sixteen to
fourteen. In each case one can use the same group
element at the two ends of the segment by the
constant cell characters on the interval.
\end{example}

We give a uniform form of the implication from
decreases to increases. The number of simple
reflections in a conjugacy class is unrestricted.

\begin{theorem}[A common finite arrangement]\label{th:commondrop}
Given positive integers $p,N$ and a nonnegative
integer $D$, there is a computable integer
$H=H(p,N,D)$ with the following property. For
\emph{every} finite-rank system with $p$ simple
classes, fold bound $N$, the stated density
assumption and~\eqref{eq:drop}, all coordinates
of all slopes lie in $[-D,H]$. In particular
\[
        |\ba_L(W)|\le (H+D+1)^p
\]
for all ordered weights. The comparisons of the
integer vectors in this box, completed by coordinates
and sign changes, work simultaneously for all
these systems in \cite[Theorem~5.1]{SeriesIII}{\rm(4)}.
With {\rm(H4)} at every nonnegative integral weight they also
work in A{\rm(a)}.
\end{theorem}

Here is an explicit recursion for $H$. Its size is
irrelevant for the proof. We give a smaller bound for
two parameters below. Start with $\mu_1=1$. For
$k=1,\ldots,p-1$, set $\mu=\mu_k$ and put
\[
 A=\lceil 8(N+pD)/\mu\rceil+D,\quad
 C=A+D,\quad U=pC,\quad R=p!\,C^p,\quad r_1=\mu/R .
\]
For $1\le j\le k$ use
\begin{equation}\label{eq:uniformQ}
\begin{split}
 \rho_j&=r_j/(4U),\qquad d_j=\rho_j/R,\\
 Q_j&=1+\frac{2N+2p A}{d_j}
                (1+2N/d_j)^{(C+1)^k},\\
 s_j&=1/(2Q_j),\qquad r_{j+1}=s_j/(2R).
\end{split}
\end{equation}
Take $\mu_{k+1}=r_{k+1}/2$. Then one may use
\[
                  H=\lceil(N+pD)/\mu_p\rceil .
\]
There are $p(p-1)/2$ steps in~\eqref{eq:uniformQ}.

\begin{proof}
Fix a slope $\gamma$ of some $f_w$. We show by
induction on $k$ that it occurs locally at a positive
rational point of maximum norm one with at least $k$
coordinates at least $\mu_k$. This is immediate for
$k=1$. For $k=p$ apply~\eqref{eq:slopelocal}. In
what follows all norms on the parameter space are
maximum norms.

Fix $k<p$, a point $L$ for that $k$ and a set $K$
of $k$ such coordinates. Call the integral rows
supported on $K$ with entries in $[-C,C]$ the test
rows. A row has norm at most $U$ as a linear
functional. For any invertible square submatrix
of order at most $p$ with integral entries bounded
by $C$ in absolute value its inverse has row sums
of absolute values at most $R$, by cofactors.
In particular, for every $k$ independent test rows,
some row has absolute value at least $r_1$ at $L$.

\smallskip
\noindent\emph{One step.}
At step $j$ suppose that for every $k-j+1$
independent test rows, some row has absolute value
at least $r_j$ at the current $L$. We will either
find another large coordinate or obtain this
assertion for $j+1$. All changes to $L$ keep
$\gamma$ as a local slope and have size at most
$s_j<\rho_j/4$ at step $j$. In particular the
total change is less than $\mu/4$ since
$\rho_j\le\mu/(4p)$. We keep the original scale
until the end of the $k$ steps.

If any coordinate off $K$ is at least $r_{j+1}$,
we are done with this $k$. If no $k-j$ independent
test rows have absolute values less than $r_{j+1}$,
the assertion for $j+1$ already holds. Otherwise
choose such $k-j$ rows, using the empty list
for $j=k$. Adjoin the coordinate rows off $K$,
obtaining a matrix $M$ of rank $p-j$. Let $V=\ker M$
on the real parameter space. Choose $p-j$ pivot
columns giving an invertible minor. Solve $Mv=ML$
with $v$ supported on the pivot columns and write
\[
       X=L-v,\qquad t=\|v\|,\qquad \eta=v/t.
\]
Then $0<t<Rr_{j+1}=s_j/2$, since $L$ is positive
off $K$. The vector $X$ vanishes off $K$ and $\eta$
is strictly positive there. All these data are rational.

\smallskip
\noindent\emph{Keeping the slope.}
Every test row outside the span of the chosen
$k-j$ rows has absolute value at least $r_j$ at
$L$ by the induction hypothesis. It has constant
strict sign on the ball in $V$ of centre $X$ and
radius $\rho_j$, since $U(t+\rho_j)<r_j$.
On this ball the norm is less than two and the
coordinates on $K$ are greater than $\mu/4$.
By~\eqref{eq:slopelocal} the slopes used by closure
on the ball have entries in $[-D,A]$ on $K$.
Differences of these restrictions are test rows.
Consequently the restrictions have fixed comparisons
on the ball. By continuity each value has a single
linear formula there, with fixed ordered levels.
There are at most $(C+1)^k$ levels.

We can take $d=d_j$ in Lemma~\ref{lem:tubeshift},
whose proof uses only norm duality and hence applies
to the maximum norm used here. In fact, let $B$ be
the invertible minor of $M$ on the pivot columns.
For each free column take the corresponding free
coordinate equal to $\det B$, the other free
coordinates zero, and solve the homogeneous system for
the pivot coordinates.
The resulting vectors form a basis of $V$ over $\mathbb R$.
They are integral, and their nonzero coordinates are,
up to sign, determinants of square matrices of order at most $p$ with entries
bounded by $C$. Their maximum norms are at most $R$.
If $\delta\in\Lambda$ has nonzero restriction to $V$, it
takes a nonzero integral value on at least one of
these vectors. Therefore the dual norm satisfies
\[
          \|\delta|_V\|_*
            =\sup_{\substack{P\in V\\ \|P\|_\infty\le1}}
                       |P(\delta)|
            \ge 1/R .
\]
The estimate in the proof of Lemma~\ref{lem:tubeshift}
now gives $X(\delta)\ge \rho_j/R$ whenever its
hypotheses hold. This justifies $d_j=\rho_j/R$ without
requiring $V$ to be the smallest rational subspace
containing $X$.

Take any rational direction $\eta'$ with
$\|\eta'\|_\infty\le2$ and $\eta'_i\ge0$ for $i\notin K$.
The latter inequalities ensure that the ray
$X+u\eta'$ stays in the nonnegative orthant for
small $u>0$. For each fixed $w$, use the finite
linear formulas of $f_w$ and continuity on chamber
closures to choose a slope $\alpha$ from the
positive orthant whose formula holds on the initial
part of that ray, including $X$. The finite tests
for this individual element identify its one-sided
directional derivative with the second coordinate
at $(X,\eta')$. Thus that coordinate is
$k_w(\eta')=\sum_i\eta'_i\alpha_i$.
On $K$ we have $-D\le\alpha_i\le A$ by
\eqref{eq:slopelocal}. Off $K$ we have
$\alpha_i\ge-D$ by~\eqref{eq:drop}. As $A\ge D$,
\[
 k_w(\eta')\ge -2|K|A-2(p-|K|)D\ge-2pA.
\]
Here the nonnegativity of $\eta'_i$ off $K$ is
essential: there is no assumed upper bound on the
corresponding slope coordinates. Since $\eta'$ is
rational, its values on $\Lambda$ form a discrete
subgroup of $\mathbb R$. The successive maxima of
\cite[Theorem~5.1]{SeriesIII}, together with the finite
primary list and this uniform lower bound, imply that
the refined levels are finite in number, as in
Proposition~\ref{prop:ball}. The largest primary value
is at most $2N$, and $B_1\le2N$ in
Theorem~\ref{th:shiftcost}. Hence the bound in
\eqref{eq:explicitradius} is at most
\[
       \frac{2N+2pA}{d_j}
                     (1+2N/d_j)^{(C+1)^k}=Q_j-1.
\]
For $0<u\le s_j$ we have $1/u\ge2Q_j>Q_j-1$.
Apply Theorem~\ref{th:shiftcost} to $(1/u)X+\eta'$
and rescale by $u$. This gives
\begin{equation}\label{eq:expand}
 f_w(X+u\eta')=f_w(X)+u\,k_w(\eta')
           \qquad (0<u\le s_j),
\end{equation}
where $k_w(\eta')$ is this second coordinate for $w$.

Replace $L$ by $L'=X+s_j\eta$. For rational $\eta'$
near $\eta$, the slope at $X+t\eta'$ is $\gamma$.
Eliminating $k_w(\eta')$ gives
\[
 f_w(X+s_j\eta')=
 f_w(X)+\frac{s_j}{t}\big((X+t\eta')(\gamma)-f_w(X)\big).
\]
Continuity extends this identity to an open
neighbourhood. Its linear part as a function of
$X+s_j\eta'$ is $\gamma$. Positive homogeneity
forces the constant term to vanish, so $L'$ has
the required local slope.

\smallskip
\noindent\emph{Reducing the number of small rows.}
If no coordinate off $K$ has reached $r_{j+1}$ at
$L'$, there cannot be $k-j$ independent test rows
of absolute value less than $r_{j+1}$ there.
Indeed, any such rows must be in the span of the
chosen rows, since $Us_j<r_j-r_{j+1}$. They would
give another basis of that span. Adjoin again the
coordinates off $K$ to obtain $M'$ with the same
row space as $M$. The same pivot columns work.
Since $M'X=0$ and $L'-X$ is supported on these
columns, we obtain
\[
                 s_j=\|L'-X\|<Rr_{j+1}=s_j/2,
\]
a contradiction. This proves the induction assertion
for $j+1$. For $j=k$ the empty list is always
independent, so a coordinate off $K$ must have
reached the required size by then.

Dividing the final point by its norm, which is
less than two, gives the assertion for $k+1$.
This proves the recursion. There are at most
$(H+D+1)^p$ possible forms. They suffice at
every nonnegative real weight by closure and
at ordered weights by finite tests. Change signs
for the other orthants. Apply \cite[Theorem~5.1]{SeriesIII}
and \cite[Corollary~5.6]{SeriesIII}.
\end{proof}

\begin{corollary}[Two parameters and integral samples]\label{cor:intsamples}
When $p=2$, one may take
\[
             H=(D+1)(N+D)2^N-D .
\]
More precisely, with respective decrease bounds
$D_1,D_2$ one may bound the second coordinate of
every slope by
\[
          (D_1+1)(N+D_2)2^{M_1}-D_2,\qquad
                 M_1=\max_w f_w(1,0),
\]
and similarly with the indices exchanged.

For arbitrary $p$, given bounds $[-D,H]$ as in
Theorem~\ref{th:commondrop}, put $C=H+D\ge1$ and
$B=p!\,C^{p-1}$. Every nonnegative facet of the
comparisons and coordinate signs has an integral
representative of norm at most $B$. Every slope of
each $f_w$ occurs as a vector of simultaneous differences
\[
       \big(f_w(I+\epsilon_i)-f_w(I)\big)_{i\in\bar S},
        \qquad I>0,\quad \|I\|_\infty\le (C+1)B,
\]
with $I$ and all the $I+\epsilon_i$ in one chamber.
\end{corollary}
\begin{proof}
For the first bound use $X=(1,0)$, $\eta=(0,1)$
in Theorem~\ref{th:shiftcost}. The primary and
secondary lists are finite by Theorem~\ref{th:drops}.
Here $d=1$ and $b_j\ge-D_2$. Define
$U_j=(N+D_2)2^{M_1-e_j}$. The recursion gives
\[
             B_j+D_2\le q_j+b_j+D_2\le U_j .
\]
Indeed $q_j+b_j=N+\sum_{\ell<j}
(e_\ell-e_{\ell+1})q_\ell$ and $1+m\le2^m$ for
nonnegative integers $m$. In particular $q_j\le U_j$.

Take a point $(q,1)$ of an open region of the
slope $(a,b)$ in question, avoiding the $q_j$.
Let $j$ be the first index with $q<q_j$, if any.
On any already identified level $\ell$ we have
$b\le B_\ell$. This covers all levels if $j$ does
not exist. Otherwise~\eqref{eq:shiftband} bounds
every remaining value by $q e_j+B_j$ since
$q>q_{j-1}$. Thus
\[
 b\le q(e_j+D_1)+B_j
    \le(e_j+D_1+1)U_j-D_2
    \le(D_1+1)(N+D_2)2^{M_1}-D_2 .
\]
Use $M_1\le N$ and interchange the axes.

In any dimension the comparing rows in the
nonnegative orthant have entries bounded by $C$.
Use the coordinate signs and the comparisons of
the original box there. If the reflected comparisons
are included too, their rows have the same bound,
since one reflects a difference as a whole. Each
nonzero closed face is pointed and is generated by
its extreme rays. A ray has a primitive integral
generator with coordinates at most $(p-1)!\,C^{p-1}$
by the maximal minors of $p-1$ independent defining
rows. Add linearly independent such generators
spanning the face. The sum $J$ is relatively
interior and has norm at most $B$. Use zero for
the origin. For a slope take a chamber where it occurs,
using continuity and fixed comparisons of the forms.
Each strict inequality at $J$ has integral margin
at least one. Thus $I=(C+1)J$ and all the indicated
neighbours remain in that chamber.
\end{proof}

\begin{example}\label{ex:intsamples}
For $B_3$ Proposition~\ref{prop:sharpdrops} gives
$D=3$, $H=6$. The sampling assertion gives a bound
of $180$ for the starting coordinates. The two
points $(1,5)$ and $(3,1)$ in Example~\ref{ex:drop}
already witness both maximal decreases. The general
sampling assertion bounds the weights only. It
places no bound on the lengths of elements needed
in an infinite group.
\end{example}

\section{Simple products and changes of basis}\label{sec:edges}
\subsection{Simple products at fixed multiplicity}
\label{sub:fixedcount}

We next compare individual edges, before taking paths.
No conjectural hypothesis is used in this subsection
or in the calculations through
Corollary~\ref{cor:graphintegers}. For nonnegative weights the
\emph{left multiplication graph} has an edge
$y\xrightarrow{s}z$ if $[C_z]C_sC_y\ne0$. The right
graph is defined by inversion. Constancy of either
labelled graph implies constancy of all three preorders.

Partition $S$ into two unions of simple conjugacy
classes $J,H$. In the following calculation take all
weights positive. Fix the ordered weights on $J$ and
vary those on $H$, keeping the order on the subgroup
of parameters on $J$. Call coefficients in the group
ring of this subgroup fixed when given
by one expression valid in every parameter ring.
Write $m_H(w)$ for the number of letters of $H$ in
a reduced word for $w$. We consider
\begin{equation}\label{eq:fixedcount}
             sz<z<y<sy,\qquad m_H(z)=m_H(y).
\end{equation}
Use $p_{x,x}=1$ and a zero coefficient for incomparable
pairs. On the finite set $I=\{x:z\le x<y,\ sx<x\}$ put
\[
 P=(p_{x,u})_{x,u\in I},\qquad
 (q^s_{x,y})_{x\in I}=P^{-1}(p_{x,y})_{x\in I}.
\]
The entry at $z$ does not depend on which larger
interval is used for the triangular elimination.

\begin{theorem}[Truncating a fixed polynomial]\label{th:truncate}
Under~\eqref{eq:fixedcount}, $P$ and the column $q^s$
are fixed. Write $q^s_{z,y}=\sum_{h>0}c_h v^{-h}$
in the parameters on $J$. Then
\begin{equation}\label{eq:truncate}
 M^s_{z,y}=\sum_{0<h<L(s)} c_h
        \big(v^{L(s)-h}+v^{h-L(s)}\big)+c_{L(s)} ,
\end{equation}
where a missing coefficient is zero. In particular,
if $s\in H$, the edge occurs precisely when some
$h\le L(s)$ has $c_h\ne0$. The set of these edges
increases with $L(s)$, independently of all other
weights on $H$. If $s\in J$, the coefficient is fixed.

When the parameters on $J$ are all $a$, the possible
indices are $h=ja$ with
\[
        1\le j\le\ell(y)-\ell(z),\qquad
        j\equiv\ell(y)-\ell(z)\pmod 2 .
\]
\end{theorem}

\begin{proof}
Every pair of comparable elements of $[z,y]$ has equal
counts in each class of $H$, by the subword criterion.
The bar coefficients on this interval use only the
parameters on $J$. Indeed expand a reduced expression
in the inverses $T_i^{-1}$ letter by letter. To attain
the full count in $H$ every such letter must give an
increasing move. Its coefficient is one, and neither
a scalar term nor a decreasing move can contribute.
Triangular bar recursion on the interval now proves
that all its canonical coefficients are fixed. The
inverse of $P$ is unitriangular with strictly negative
lower corrections in degree. It follows that $q^s_{z,y}$
has only negative exponents.

By~\eqref{eq:Msimple} the difference between
$P(M^s_{x,y})_{x\in I}$ and $v^{L(s)}(p_{x,y})_{x\in I}$
has only strictly negative exponents. Multiplying
by $P^{-1}$ preserves that condition. Hence $M^s_{z,y}$
is the bar completion of the nonnegative part of
$v^{L(s)}q^s_{z,y}$, which proves~\eqref{eq:truncate}.
Distinct positive exponents in this expression cannot
coalesce. The final bounds follow by the word and
parity bounds of \cite[\S~5.8]{SeriesIV} and
addition along the elimination chains.
\end{proof}

\begin{example}\label{ex:increasingedge}
Let $s\in H$, $i\in J$ with $m_{si}>2$. For $z=s$,
$y=is$ we get $q^s_{z,y}=v^{-L(i)}$, recovering the
three cases of~\eqref{eq:covercoef}. More generally,
if $s$ commutes with none of the letters in a nonempty
finite parabolic $K\subseteq J$, take
$y=w_Ks$, $z=s$. No intermediate index in the interval
has left descent $s$, since a single final $s$ cannot
move past any letter of $K$. Here
$q^s_{s,y}=v^{-L(w_K)}$, so the whole parabolic weight
occurs as an edge threshold.
\end{example}

\subsection{The exact simple multiplication range in type
\texorpdfstring{$B$}{B}}\label{sub:simpleB}

For $B_n$ take $n\ge2$, $H=\{t\}$, $t=s_0$ of weight
$b>0$, the other letters of weight $a>0$, and put $U=v^a$,
$V=v^b$. In the equal-count situation of
\eqref{eq:fixedcount} for $s=t$ we have
\[
 q^t_{z,y}=U^{\ell(z)-\ell(y)}\mu_{z,y}
\]
in the notation recalled in Section~\ref{sub:supportinput}.
This follows by cancelling the normalizing powers along
the chains of the triangular inverse. For
$b\ge(\ell(y)-\ell(z))a$, formula~\eqref{eq:truncate}
is precisely \cite[Corollary~2.8]{BonnafeCells}.
The following bound is independent of the interval length.

\begin{theorem}\label{th:simpleB}
For $tz<z<y<ty$ in $B_n$ with $m_t(z)=m_t(y)$ one has
\begin{equation}\label{eq:sharpM}
        q^t_{z,y}=\sum_{j=1}^{n-1}c_j U^{-j}.
\end{equation}
The bound $n-1$ is sharp. Throughout $b>(n-1)a>0$
the labelled multiplication graphs coincide with those
of the lexicographic order with $b$ dominant. In particular
all three preorders coincide, giving the reverse inclusion
in \cite[Corollary~5.2(b)]{BonnafeAsym}. At $b=(n-1)a>0$
both graphs still contain all their asymptotic edges,
so each asymptotic preorder is contained in the wall
preorder.
\end{theorem}

\begin{proof}
Work first in the lexicographic order over the ring on
$U,V$. For any $x\le w$ the coefficient $[V^{-1}]p_{x,w}$
has $U$-degree at most $n-1$. Indeed at any generic real
ratio $b/a>n-1$ this column is canonical by Bonnaf\'e's
specialization theorem. A term $V^{-1}U^j$ with $j>n-1$
would have positive degree for a generic ratio between
$n-1$ and $j$. No two distinct monomials become equal
there.

Take the $T_z$-coefficient of $C_t C_y$. This gives
\begin{equation}\label{eq:Vminus}
 p_{tz,y}+Vp_{z,y}=
 p_{z,ty}+M^t_{z,y}
       +\sum_{\substack{z<u<y\\tu<u}}p_{z,u} M^t_{u,y}.
\end{equation}
All coefficients $p_{z,u}$ in the sum use only strictly
negative powers of $U$, and $p_{z,y}$ is independent
of $V$. At the lexicographic order \eqref{eq:truncate}
gives $M^t_{z,y}=Vq^t_{z,y}+V^{-1}\overline{q^t_{z,y}}$.
Take $[V^{-1}]$ in~\eqref{eq:Vminus}. Descending
induction on $z$ bounds the $U$-degree of
$\overline{q^t_{z,y}}$ by $n-1$, proving~\eqref{eq:sharpM}.

By Bonnaf\'e--Iancu's vanishing theorem in
Section~\ref{sub:supportinput}, all lower edges in
the lexicographic graph have equal counts. For $s\ne t$
they persist at every positive weight by
Theorem~\ref{th:truncate}. For $t$, every nonzero
coefficient in~\eqref{eq:sharpM} contributes to the
product at $b\ge(n-1)a$. Its exponent $b-ja$ is
nonnegative, and different $j$ give distinct exponents.
Thus all the edges persist. For the strict inequality
no other edge can appear, by specialization of the
canonical basis and hence of the structure constants.
Inversion proves the statement for the other side.

To attain the bound, use the longest permutations
$w_A,w_K$ on $A=\{s_1,\ldots,s_{n-1}\}$ and
$K=A\setminus\{s_1\}$. Take $y=w_A t$, $z=w_K t$.
An index below $y$ with left descent $t$ must be
$u t$ with $u\in W_K$. Indeed the only $t$ in the
subword is final, and only letters commuting with it can
precede it if $t$ is also to be a left descent. Thus $z$
is maximal among these indices. Since $C_y=C_{w_A}C_t$,
we have $q^t_{z,y}=p_{z,y}=U^{-(n-1)}$.
\end{proof}

The equality of preorders in the open range alone
also follows from Geck's theorem recalled in
Section~\ref{sub:supportinput}. Indeed all comparisons
at equal count agree by that theorem. In the
lexicographic graph the only steps changing the count
are increasing simple steps by Bonnaf\'e--Iancu
\cite[Theorems~6.3 and 6.6]{BI}. These steps always
persist. Use Bonnaf\'e's containment in the other
direction and inversion. Theorem~\ref{th:simpleB}
controls individual coefficients and also retains
all edges at the boundary.

\begin{example}\label{ex:allcuts}
Write $t=0$ and abbreviate the other generators by
their indices. By taking the same pair in each
standard $B_{j+1}$, all thresholds $b=ja$,
$1\le j<n$, occur in a single $B_n$. By~\eqref{eq:truncate}
the coefficient of $C_z$ in $C_tC_y$ is zero below
$b=ja$, one on the wall and $VU^{-j}+V^{-1}U^j$ above it.
For instance $j=3$ in $B_4$ gives $z=0232$ and $y=1213210$.
On the final wall $b=(n-1)a$, \eqref{eq:Bonedge} with $j=n$
exhibits equivalent elements of different counts.
The asymptotic preorders are therefore strictly
contained in the respective wall preorders, on all
three sides, using inversion on the left.
\end{example}

\subsection{A generator with exponents two and infinity}\label{sub:light}

The two bounds in type $B$ just considered coincide,
by Theorem~\ref{th:simpleB} and
\cite[Propositions~5.1 and 5.5]{BonnafeAsym}.
We now compute the threshold for fixed-count edges and the
threshold for evaluating the whole basis in a setting where
they can be different. Throughout Sections~\ref{sub:light}--\ref{sub:Geckrange}
let
\begin{equation}\label{eq:tlightsystem}
 S=J\sqcup\{t\},\qquad
 K=\{s\in J:m_{st}=2\},\qquad
 m_{st}=\infty\quad(s\in J\setminus K).
\end{equation}
Except where indicated, $W_J$ is finite. Omit any
components of $J$ contained in $K$. They are direct
factors, so the comparison of bases and products below
is unchanged. If nothing remains in $J$ the comparison
is immediate. Fix nonnegative ordered parameters $L$
on $J$, with group $\Gamma$ generated by their values.
We vary $b=L(t)>0$ allowing ordered extensions of
$\Gamma$. The dominant order has group
$\Z\times\Gamma$ in lexicographic order, with $t$ of
weight $(1,0)$ and $s\in J$ of weight $(0,L(s))$.
Write
\[
 R=\Z[\Gamma],\qquad V=v^{(1,0)},\qquad q=V^{-1}.
\]
Evaluation sends $V$ to $v^b$ and uses the given
inclusion on $R$. In this subsection and the next
ones, degrees of elements of $R$ are taken in $\Gamma$.
For a vector or matrix a degree bound applies to all
its entries in the indicated bases. The degree of
zero is $-\infty$.

Here is the finite calculation in $\HH_J$ over $R$.
Let $E$ be the standard basis projection to $\HH_K$,
and put $\widehat E(h)=\overline{E(\bar h)}$.
Both maps are $\HH_K$-bimodule maps, since the
standard span outside $W_K$ is stable on both sides
under $\HH_K$. Write
\[
      X=(W_J\cap W^K)\setminus\{1\},\quad
      D=L(w_J)-L(w_K),\quad M=L(w_K).
\]
Thus $\max_{x\in X}L(x)=D$. Define
\begin{equation}\label{eq:lightbound}
 \begin{aligned}
 H&=\max_{x,y\in X}
       \deg (1-E)\big(T_y(T_x-\widehat E(T_x))\big),\\
 B_*&=\max\{D,M+H\}.
 \end{aligned}
\end{equation}
An empty maximum or a maximum of zero vectors gives
$H=-\infty$. We use $B_*=0$ for the empty $J$.

\begin{theorem}[The exact range for a dominant parameter]\label{th:light}
In~\eqref{eq:tlightsystem} with $W_J$ finite we have
$D\le B_*\le L(w_J)$. The following conditions on $b$
are equivalent.
\begin{enumerate}
\item The entire canonical basis in the dominant order
evaluates to the canonical basis at $b$.
\item $b>B_*$.
\end{enumerate}
Throughout this open range the labelled simple
multiplication graphs and the three preorders agree
with those in the dominant order. At positive weights
on $J$, every exponent $h$ of
Theorem~\ref{th:truncate} for the letter $t$, with
$m_t(z)=m_t(y)$, satisfies
\begin{equation}\label{eq:lightfixed}
                         h\le D.
\end{equation}
For $D>0$ the latter bound is attained with one $t$
in each index. No conjectural hypotheses on cells
or degrees are needed.
\end{theorem}

In particular if $K$ is empty the exact threshold is
$L(w_J)$. Compare the cell results in \cite{ShiYangMixed}
and the parabolic preservation theorem in \cite{GuilInd}. More generally the threshold is given by
finitely many integral linear forms and sign tests on
$J$, by~\eqref{eq:lightbound}. This calculation of the
range uses only standard products and bar, even when the
basis to be compared has infinitely many columns. We
first isolate the part of the comparison involving
only the variable $V$.

\subsection{Lifting the constant coefficient}\label{sub:constantlift}

Let $\mathscr M$ be the free $R$-module with basis $T_w$.
In the dominant order take the lattice
$\mathscr N=R[q]\otimes_R\mathscr M$. Its intersection
with its bar image has two useful descriptions.
The recovery of a basis from reduction on such an
intersection is related to the balanced triples in
\cite[\S2.1]{KashGB}. Here the coefficient ring $R$
itself carries a nontrivial bar in general.
\begin{lemma}\label{lem:constantlift}
The intersection $\mathscr N\cap\overline{\mathscr N}$
is the $R$-span of the dominant canonical basis.
Taking $[q^0]$ in standard coordinates identifies it
with $\mathscr M$. Write
\[
    F:\mathscr M\longrightarrow\mathscr N\cap\overline{\mathscr N},
       \qquad F=\sum_{j\ge0} q^j F_j,\qquad F_0=1
\]
for the inverse map. It is an $\HH_J$-bimodule map,
Bruhat unitriangular, and satisfies $F(T_a)=T_a$
and $F(T_{ta})=C_tT_a$ for $a\in W_J$.

Let $\mathscr D$ be the standard span of $T_u$
with $tu<u$, let $P$ be projection onto this span,
and set $U T_y=T_{ty}$, a permutation of the basis.
On $\mathscr D$ we have
\begin{equation}\label{eq:FandG}
             F|_{\mathscr D}=(1+qU)G,\qquad
             G=PF|_{\mathscr D}=\sum_{j\ge0} q^j G_j .
\end{equation}
Here $G_0=1$. The maps $P,U$ and $G$ on their
respective domains commute with the left $\HH_K$-action.
\end{lemma}
\begin{proof}
Both the dominant canonical transition and its
inverse have entries in $R[q]$. Using the bar-fixed
basis in the two lattices therefore gives the
intersection assertion. The constant coefficient
matrix of these columns, denoted $Z$, is unitriangular
with all corrections of strictly negative degree in
$\Gamma$. The same holds for $Z^{-1}$. This proves
the isomorphism and triangularity. The actions of
$\HH_J$ in standard coordinates use no $V$, proving
the bimodule assertion. The displayed lifts of $T_a$
and $T_{ta}$ belong to the intersection and have the
required constant terms.

The dominant columns with $tu<u$ satisfy
$T_t C_u=V C_u$. This holds also with zero weights
on $J$. In~\eqref{eq:zero} the letter $t$ is a
positive simple generator of the reflection subgroup,
and deleting the initial $t$ decreases its length
in that system by one. Thus the positive-parameter
descent formula applies. Pairing $T_z,T_{tz}$ with $tz>z$
shows that their $T_z$-coordinate is $q$ times the
$T_{tz}$-coordinate. Their constant terms consequently
form a basis of $\mathscr D$. This proves~\eqref{eq:FandG}.
The left $\HH_K$-action preserves both halves and is
the same on corresponding pairs, since $K$ commutes
with $t$ and $t$ has no other braid moves.
\end{proof}

We give details on the words used below. Each element
has a unique reduced product
\begin{equation}\label{eq:tseq}
        x_0\, t\, x_1\, t\cdots x_{n-1}\, t\, a,
       \qquad x_0\in X\cup\{1\},\quad
       x_i\in X\ (1\le i<n),\qquad a\in W_J ,
\end{equation}
or belongs to $W_J$. Indeed factor each block before
a $t$ on the right by $W_K$ and pass its $W_K$ part
through the $t$. A trivial internal block would give a
cancellation. The word property gives uniqueness since
the only moves involving $t$ pass a letter of $K$
across it. Conversely these products are reduced.
In any sequence of braid moves each internal block
stays in its original $W_K$-double coset, so no $t$'s
can cancel. The successive right coset factorizations
give the least possible total length of the blocks.
More explicitly, passing the parabolic factor through
and reducing the next block never increases length,
and gives the same normalized list even if cancellations
are allowed inside blocks. A first shortening would
therefore contradict the length of that list.
We also use the reversed description, with left
coset representatives. A word in~\eqref{eq:tseq}
has left descent $t$ precisely for $x_0=1$.

In formulas for operators on standard coordinates
we let an element of $\HH_J$ denote its left action.
For $h$ in the standard span outside $W_K$ put,
on $\mathscr D$,
\begin{equation}\label{eq:candana}
 \mathsf c_h=U h,\qquad
 \mathsf a_h=P h U,\qquad
 N_h=U(1-P)hU-\widehat E(h).
\end{equation}
All three maps are $\HH_K$-bilinear in the subscript,
meaning for example $\mathsf c_{b h d}=b\mathsf c_h d$
for $b,d\in\HH_K$. We write just $x$ in a subscript
for $h=T_x$. Since $P h P=0$, the first map does
take values in $\mathscr D$. For $x\in X$ it
prepends $tx$ without any coefficient. For general
$h$ as above, the first operator increases the number
of $t$'s by one, the second decreases it by one,
and $N_h$ preserves it. For two such elements $h,h'$
we have
\begin{equation}\label{eq:paircontract}
                \mathsf a_h\mathsf c_{h'}=E(hh')
                           \quad\text{on }\mathscr D .
\end{equation}
Indeed $P h h' P=E(hh')P$ by the normal form.
These identities also follow from the two summands
of the standard basis specified by $P$.

\begin{lemma}\label{lem:liftoperator}
On $\mathscr M$ let $\beta$ be the semilinear
involution induced by bar via $F$ and $[q^0]$.
The matrix of left multiplication by $C_t$ in the
basis given by $F$ has the form
\begin{equation}\label{eq:tmat}
          F^{-1}C_t F = q^{-1}P+A+q\,\beta P\beta ,
\end{equation}
where the notation uses scalar extension of $F$.
For $h$ as in~\eqref{eq:candana} and $z\in\mathscr D$,
\[
   A(hz)=(\mathsf c_h+\mathsf a_h)z,\qquad
   (\beta P\beta)(hz)=\widehat E(h)z .
\]
Furthermore
\begin{equation}\label{eq:commuteN}
      G\mathsf c_h=(\mathsf c_h+\mathsf a_h)G
                         -G\mathsf a_h+q N_h G .
\end{equation}
\end{lemma}
\begin{proof}
In the standard basis multiplication by $C_t$ is
$q^{-1}P+U+q(1-P)$. Since $F$ and its inverse
have constant coefficient one and no negative
$q$-powers, the first possible power in the new
matrix is $q^{-1}$ with coefficient $P$. Bar in
these coordinates is $\beta$ together with inversion
of $q$, by the defining intersection in
Lemma~\ref{lem:constantlift}. As $C_t$ is bar fixed
this proves~\eqref{eq:tmat}. The involution $\beta$
preserves $\mathscr D$ by the basis of constant
terms in the preceding proof, and
$\beta(hz)=\bar h\beta(z)$. Thus the formula for
$\beta P\beta$ follows by applying $P$ to the
parabolic part of $\bar h$.

As $P h z=0$, the constant term in~\eqref{eq:tmat}
at $hz$ is $U h z+P F_1(hz)$. But
$F(hz)=h(1+qU)Gz$ and $P h P=0$, giving
$P F_1(hz)=P h U z$. Finally apply $P$ to
$C_t F(hz)=F(A(hz)+q\widehat E(h)z)$ in standard
coordinates. The left side gives
$(\mathsf c_h+\mathsf a_h)Gz+qU(1-P)hU Gz$.
Use commutation of $G$ with $\HH_K$ on the right
side to obtain~\eqref{eq:commuteN}.
\end{proof}

\begin{corollary}\label{cor:tdegree}
All coefficients of the dominant $C_t$ action
in canonical coordinates are of the form
\[
                         V c+d+V^{-1}\bar c,\qquad c,d\in R.
\]
All exponents of $c$ are in $[-D,0]$. In each
coefficient at most one of $c,d$ is nonzero.
At positive weights on $J$ this gives
\eqref{eq:lightfixed}.
\end{corollary}
\begin{proof}
For $x\in W_J$, the coefficient of $T_k$ in
$\bar T_x$ has exponents of absolute value at most
$L(x)-L(k)$. Indeed in multiplying the inverses
along a reduced word, a letter contributing to the
exponent contributes no increase to the weight of
the output. Both $T_k$ and $\bar T_k$ act with
degree at most $L(k)$. Therefore
$\widehat E(T_x)$ acts with degree at most $L(x)$.
By~\eqref{eq:tseq} and Lemma~\ref{lem:liftoperator}
the matrix $\beta P\beta$ has degree at most $D$.
Here it is the identity on $\mathscr D$, and zero
on the standard span of $W_J$.

Conjugate~\eqref{eq:tmat} by $Z$. Both $Z$ and
$Z^{-1}$ have degree at most zero, so the coefficient
of $V$ has degree at most zero and that of $V^{-1}$
degree at most $D$. Bar fixes each entry in the
canonical basis. For the parity assertion give
$T_t$ and $V$ odd degree modulo two and $\HH_J$
even degree. Bar preserves this grading, so $C_w$
is homogeneous of degree $m_t(w)$ by triangular
uniqueness. This separates the two possible parities
in one entry. For the last assertion use
Theorem~\ref{th:truncate} at the dominant order.
To attain $D>0$ take $y=w_J t$, $z=w_K t$ as in
Theorem~\ref{th:simpleB}. Then $z$ is maximal
below $y$ with left descent $t$ and
$q^t_{z,y}=v^{-D}$.
\end{proof}

\subsection{The cost of decreasing the number of occurrences}\label{sub:lightcost}

For a finite list $x_1,\ldots,x_m$ in $X$ define
\[
  P(x_1,\ldots,x_m)=
       \sum_{a=0}^m
         \mathsf c_{x_1}\cdots\mathsf c_{x_a}
         \mathsf a_{x_{a+1}}\cdots\mathsf a_{x_m},
              \qquad P(\varnothing)=1.
\]
The argument list distinguishes this notation from
the coordinate projection $P$. For $a\in W_J$ put
$e_a=T_{ta}$. For $j\ge1$,
\begin{equation}\label{eq:lightDuh}
\begin{split}
 G_j(\mathsf c_{x_1}\cdots\mathsf c_{x_n}e_a)
  =\sum_{i=1}^{n} &P(x_1,\ldots,x_{i-1}) N_{x_i}\\
         &{}\cdot G_{j-1}(\mathsf c_{x_{i+1}}\cdots
                                      \mathsf c_{x_n}e_a).
\end{split}
\end{equation}
Indeed $G_j e_a=0$ and $\mathsf a_h e_a=0$.
For $n\ge2$ use~\eqref{eq:commuteN} at the first
occurrence. The second term on the right there
contracts the first two operators to $E(T_{x_1}T_{x_2})$
by~\eqref{eq:paircontract}. It may be taken outside
$G_j$. In the induction on $n$ this cancels exactly
the terms starting with $\mathsf a_{x_1}\mathsf c_{x_2}$
in $(\mathsf c_{x_1}+\mathsf a_{x_1})P(x_2,\ldots,x_{i-1})$
for $i\ge3$. The remaining terms are the displayed
ones, with the $i=1$ term supplied by $qN_{x_1}G$.
The same calculation without a contraction gives $n=1$.

The operators $\mathsf c_x$ for $x\in X$ just insert
letters. It remains to bound
\begin{equation}\label{eq:Achain}
              \mathsf a_{x_1}\cdots\mathsf a_{x_m}N_x
               \quad (x,x_1,\ldots,x_m\in X).
\end{equation}
With no $\mathsf a$ the bound $D$ follows directly
from~\eqref{eq:candana} and the proof of
Corollary~\ref{cor:tdegree}. The following result
explains why longer sequences can give a larger
degree, but still require only the finite calculation
in~\eqref{eq:lightbound}.

\begin{lemma}\label{lem:achain}
With $m\ge1$ the largest degree in~\eqref{eq:Achain},
over all $m$ and inputs, is $M+H$.
Whenever a degree occurs in a matrix of this form
it occurs with the output in the span of $T_{tk}$
for $k\in W_K$, in the sense that one of those
rows has an entry of that degree. In particular
the largest degree, if finite, can be attained
with $m+1$ letters $t$ at the input and one at
the output, for some $m\le |K|+1$.
\end{lemma}
\begin{proof}
We compute the transposed matrix in the orthonormal
standard basis, with no inversion of coefficients.
The transpose of a left action is given by $*$.
On $\mathscr D$ the transpose is therefore
\[
             N_{x^{-1}}\mathsf c_{x_m^{-1}}\cdots
                           \mathsf c_{x_1^{-1}} .
\]
Here the subscripts $x_i^{-1}$ are shortest on
the left, and the operators may have coefficients.
Set
\[
     h=(T_{x^{-1}}-\widehat E(T_{x^{-1}}))T_{x_m^{-1}},
     \qquad
     \gamma=x_{m-1}^{-1}t\cdots x_1^{-1}t ,
\]
with $\gamma=1$ for $m=1$. Since the two parabolic
projections commute with $*$,
$\deg (1-E)h\le H$. At $T_{tk}$, $k\in W_K$, the
transpose gives
\begin{equation}\label{eq:ttranspose}
             U(1-P)\big(h T_t T_\gamma T_k\big).
\end{equation}
In fact the new initial $t$ in each $\mathsf c$
acts by standard length-additive multiplication,
as the argument after the other multiplication
has no $t$-descent. In $N_{x^{-1}}$ use
$U(1-P)\widehat E(T_{x^{-1}})U=\widehat E(T_{x^{-1}})$
on $\mathscr D$. This proves the formula.

Use the parabolic expansion on the left
\begin{equation}\label{eq:parblocks}
        T_\gamma T_k=\sum_{\rho} B_\rho T_\rho,\qquad
          B_\rho=\sum_{l\in W_K} b_{\rho,l}T_l,
                \qquad \mathcal L(\rho)\cap K=\varnothing .
\end{equation}
When $\gamma\ne1$, each $\rho$ occurring is again
a product of nontrivial shortest left representatives
in $W_J$ each followed by $t$, by the reversed
normal form. Indeed right multiplication by $K$
passes through the last $t$ and never makes a
nontrivial internal double coset trivial. Also
\begin{equation}\label{eq:parcost}
                   \deg b_{\rho,l}\le L(k)-L(l).
\end{equation}
The left parabolic prefix of $\gamma$ in $W_K$ is
trivial. Under right multiplication by one letter
a moving term can increase the weight of this prefix
by at most the weight of the letter, by the parabolic
coset lemma. A term staying at its index increases
only the possible exponent, by at most that same
weight. Summing proves~\eqref{eq:parcost}.

In~\eqref{eq:ttranspose} move $B_\rho$ through
$T_t$. The terms surviving $1-P$ are precisely
\begin{equation}\label{eq:nonKhead}
             \big((1-E)h\big) B_\rho\, T_t T_\rho
                        \qquad\text{before applying }U .
\end{equation}
Indeed in $u t\rho$, $u\in W_J$, lengths add and
a left descent $t$ means $u\in W_K$. The products
for distinct pairs $(u,\rho)$ are distinct by
parabolic factorization. Thus~\eqref{eq:parcost}
and the bound $L(l)$ for multiplying by $T_l$
give the bound $H+M$.

A general input to the transpose is $T_{tk}T_v$
where $v$ has no left descent in $K\cup\{t\}$.
The entire calculation just made can be followed
by $T_v$, without further coefficients. In fact
each surviving word before $U$ ends in $t$ and
begins with a $J$-block outside $W_K$. The first
nonempty $J$-block of $v$, if present, is outside
$W_K$ and is shortest on the left for $K$. Thus
the suffix adds length, also after prefixing $t$
by $U$, and does not change the test by $1-P$.
For the terms discarded by $1-P$ the same suffix
preserves their left descent. This proves the row
assertion and the upper bound.

We prove attainment. If $H=-\infty$ there is nothing
to prove. Choose $x,x_m$ realizing $H$ in $(1-E)h$.
We need a word $\gamma$ of the form above such that
\begin{equation}\label{eq:farword}
       K\subseteq\mathcal R(\gamma),\qquad
       \mathcal L(\gamma u)\cap K=\varnothing
                                  \quad(u\in W_K).
\end{equation}
We can take $\gamma=1$ for $K=\varnothing$. We give
a construction using at most $|K|$ occurrences of $t$
in general. Start with the empty word and append
blocks $a t$ with $a\in W_J\setminus W_K$. Say
that a reflection $r$ of $W_K$ survives a product
$f$ of such blocks if $f^{-1}r f\in W_K$. Once lost
it cannot survive a longer product. At the first
loss the conjugate has the form $t u t$ with
$u\in W_J\setminus W_K$. All later conjugations
preserve these two occurrences of $t$ by the
normal form~\eqref{eq:tseq}.

If any reflection survives, choose its current
root $\beta$ in the subsystem on $K$. For some
$a\in W_J$, $a^{-1}\beta$ is outside the span of
the simple roots for $K$. Indeed the span of the
$W_J$-orbit contains the simple roots in the component
of $\beta$. It contains the root of at least one
simple reflection moving $\beta$, by subtraction,
and then those of adjacent vertices successively.
Each remaining component meets $J\setminus K$.
In particular $a\notin W_K$. Append $a t$. The
span of the roots of the surviving reflections,
measured before conjugation by $f$, strictly decreases
in dimension. All the new survivors map under
$a^{-1}f^{-1}$ into the span for $K$, whereas
the original root $f\beta$ does not. Hence after at most
$|K|$ blocks no reflection survives.

For nonempty $K$ take $d$ shortest in $W_K f W_K$
at this stage. It has the same number of $t$'s as
$f$, can end with $t$, and has no left descent $t$.
Indeed multiplication on either side by $W_K$ keeps
the outside $J$-blocks outside $W_K$ and commutes
with the final $t$. Since no reflection survives,
the intersection in the double coset rule of
Section~\ref{sub:weight} is trivial. Thus every
$d l$, $l\in W_K$, is shortest on the left for
$K$. Taking
\[
                          \gamma=d w_K
\]
gives~\eqref{eq:farword}. Its reversed normal form
has the required shape. In particular it is a
product of $m-1\le |K|$ blocks.

Use $k=w_K$ in~\eqref{eq:parblocks}. At strictly
positive weights the only way to reach degree $M$
is to stay at $\gamma$ at every step. With zero
weights let $g$ be the product of the zero letters
in the chosen word for $w_K$. At each positive
letter stay at the index and at each zero letter
move. This is possible throughout. The current
index has the form $d w_K g'$ with $g'$ in the
zero parabolic of $K$, and every positive letter
in $K$ is still a right descent. This follows
from $\ell(w_K u)=\ell(w_K)-\ell(u)$ in $W_K$.
This unique path gives top term $v^M T_{\gamma g}$.
By~\eqref{eq:farword} it gives $v^M T_1$ in
$B_{\gamma g}$.

For the product in~\eqref{eq:nonKhead} we need
to exclude contributions at that degree from other
terms of this same $B_{\gamma g}$. In fact all
the indices of $T_\gamma T_k$ lie in $\gamma W_K$,
and all its elements are already shortest on the
left for $K$, again by~\eqref{eq:farword}. So
every $B_\rho$ here is scalar. We have obtained
degree $M+H$ as required. The transpose increases
the count by $m$, proving the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:light}]
The estimate for $\widehat E(T_x)$ in the proof of
Corollary~\ref{cor:tdegree} gives $H\le D$. Indeed
$T_yT_k$ has no corrections for $y\in X$, $k\in W_K$,
and the cost of $T_x$ on the right is at most $L(x)$.
Thus $B_*\le M+D=L(w_J)$. We claim
\begin{equation}\label{eq:pjbound}
                \deg G_j\le j B_*,
                      \qquad \deg F_j\le j B_* .
\end{equation}
In~\eqref{eq:lightDuh} the product before $G_{j-1}$
has degree at most $B_*$ by Lemma~\ref{lem:achain}
and the estimate for $N_x$ alone. Prepending the
remaining letters by $\mathsf c_{x_i}$ costs nothing.
All basis elements of $\mathscr D$ occur on the left
by~\eqref{eq:tseq}. This proves the first assertion
by induction. For the second use~\eqref{eq:FandG}
and the left $\HH_J$-action. On an input $T_x T_u$
with $x\in X$, $tu<u$, the two contributions to
$F_j$ for $j\ge1$ are
\[
               T_x G_j(T_u),\qquad T_x U G_{j-1}(T_u).
\]
In the first the lengths add, and in the second
the cost of $T_x$ is bounded by $D$. On $W_J$ itself
the lift is the identity. This proves~\eqref{eq:pjbound}.

The canonical transition is $F Z$. If $b>B_*$,
every positive power $q^j$ in this matrix gives
strictly negative degree on evaluation, and the
constant term $Z$ is already unitriangular with
strictly negative corrections. Since bar is
preserved this proves sufficiency.

Conversely if the canonical columns evaluate
correctly then $F$ also evaluates to a unitriangular
matrix with strictly negative corrections, by
multiplication by $Z^{-1}$. This requires $b>D$.
Adapt the one-occurrence construction from type $B$
\cite[Proposition~5.5 and Lemma~5.6]{BonnafeAsym}
by taking $x=w_Jw_K$.
For $D>0$ we have
\[
             F(T_{x t w_J})=T_{x t w_J}+q T_x T_{w_J},
                     \qquad \deg T_x T_{w_J}=D .
\]
The degree follows by taking the stationary term
at every positive letter and moving at the zero
letters, as in the preceding proof.

Suppose now $D<b\le B_*$. Choose the least $m\ge1$
for which some operator~\eqref{eq:Achain} has
degree at least $b$, using Lemma~\ref{lem:achain}.
By the row assertion we can choose a standard input
$z\in\mathscr D$ with $m+1$ letters $t$ and an output
with one $t$ at which the entry has degree at least
$b$. Apply~\eqref{eq:lightDuh} with $j=1$ to
\[
        \mathsf c_{x_1}\cdots\mathsf c_{x_m}
                              \mathsf c_x z .
\]
There are $2m+2$ letters $t$ in this input. Only
the summand using $N_x$ and all the indicated
$\mathsf a$'s can contribute to this output. Indeed
each summand leaving a $\mathsf c$ on the left
produces at least two $t$'s, and a term with $l$
operators $\mathsf a$ decreases the total count
by $2l+1$. Hence the entry in $G_1$ has the stated
degree.

No higher power of $q$ can cancel its nonnegative
part after evaluation. In the repeated expansion
of $G_j$, $j\ge2$, each of the $j$ steps decreases
the count by $2l+1$ with its own $l\ge0$. To leave
one $t$ no step can have $l\ge m$. Thus every step
costs strictly less than $b$ by minimality, and
every term after evaluation is strictly negative
in degree. This contradicts the necessary property
of $F$, since we are on its $\mathscr D$-block.
It proves necessity, including the endpoint $b=B_*$.

For simple products by a letter in $J$ the matrix
in the lifted basis is the usual standard-coordinate
matrix for the same action, independent of $V$.
Conjugation by $Z$ preserves this independence.
For $C_t$ use Corollary~\ref{cor:tdegree}. With
$b>D$ every nonzero $Vc$ has strictly positive
exponents and its bar has strictly negative ones.
Thus no nonzero edge disappears, and no new edge
appears where the canonical columns evaluate.
Use inversion and the definition of the preorders
for the remaining assertions.
\end{proof}

\begin{corollary}\label{cor:shortcount}
Let $S=J\sqcup\{t\}$, with $W_J$ finite and all
mixed exponents even or infinite. At positive weights
put $K=\{s\in J:m_{st}=2\}$. For $tz<z<y<ty$
assume
\[
 m_t(z)=m_t(y)<m_{st}/2
       \qquad(s\in J,\ 2<m_{st}<\infty).
\]
Here equality of the two counts is required also
when there are no indicated $s$. Then in
Theorem~\ref{th:truncate} every $h$ satisfies
$h\le L(w_J)-L(w_K)$. In particular the bound
holds with one $t$ in each index.
\end{corollary}
\begin{proof}
Replace each of the indicated exponents by infinity.
No word on at most the stated number of $t$'s can
use a removed braid. During braid moves and deletions
this number never increases. Hence the expressions,
order intervals and left descent tests in the
fixed-count calculation agree in the two systems.
The bar calculation agrees too, since every index
encountered has at most this count. Apply
Corollary~\ref{cor:tdegree}.
\end{proof}

\subsection{How many occurrences suffice?}\label{sub:shortlight}

For $m\ge1$ write $A_m$ for the largest degree in
\eqref{eq:Achain} with exactly $m$ factors $\mathsf a$.
It is $-\infty$ if all those operators vanish. By
Lemma~\ref{lem:achain} one can compute it from the
finite set of rows $T_{tk}$, $k\in W_K$. For $p\ge1$
put
\begin{equation}\label{eq:lightcount}
   B(p)=\max\big(\{D\}\cup\{A_m:m\ge1,\ 2m+2\le p\}\big).
\end{equation}

\begin{theorem}[A finite test for all columns]\label{th:lightcount}
Under the assumptions of Theorem~\ref{th:light}, the
dominant columns with at most $p$ occurrences of $t$
all specialize correctly if and only if $b>B(p)$.
One has
\[
                    B(2|K|+4)=B_*.
\]
Consequently the specialization of the whole basis
can be tested on elements of length at most
\begin{equation}\label{eq:lightlength}
 (2|K|+4)\big(1+\ell(w_J)-\ell(w_K)\big)+\ell(w_J).
\end{equation}
This test is independent of the ordered groups and
the weights.
\end{theorem}
\begin{proof}
The span indexed by words with at most $p$ occurrences
is a Bruhat lower set in the sense that it contains
all the indices below any of its indices, by the
subword property. Thus $F$, $Z$ and their inverses
restrict to it. In a nonzero summand
of~\eqref{eq:lightDuh}, a step with $m$ factors
$\mathsf a$ decreases the count by $2m+1$ and must
leave at least one occurrence. The proof of
\eqref{eq:pjbound} therefore applies with $B(p)$.
Conversely, failure at $b\le D$ already occurs with
one $t$. For $D<b\le B(p)$ the least $m$ in the
necessity argument of Theorem~\ref{th:light} satisfies
$2m+2\le p$, so the same argument gives failure on
the restricted span.

Lemma~\ref{lem:achain} gives $B(2|K|+4)=B_*$.
By~\eqref{eq:tseq} each block preceding a $t$ has
length at most $\ell(w_J)-\ell(w_K)$ and the final
block has length at most $\ell(w_J)$. This proves
the length assertion.
\end{proof}

When direct factors were omitted one uses the length
bound in the remaining system. It suffices to take
the identity on all omitted factors.

Here is a useful estimate for $A_m$. For $Q\subseteq K$
put
\[
 H(Q)=\max_{x,y\in X,\ l\in W_Q}
    \deg T_l(1-E)\big(T_y(T_x-\widehat E(T_x))\big).
\]
Thus $H(\varnothing)=H$. For a word $\gamma$ as
in~\eqref{eq:ttranspose}, let
$P_\gamma=K\cap d K d^{-1}$ where $d$ is shortest
in $W_K\gamma W_K$. Since $\gamma$ is shortest on
the left for $K$, we have
\begin{equation}\label{eq:survive}
       W_{P_\gamma}=W_K\cap \gamma W_K\gamma^{-1}.
\end{equation}

\begin{lemma}[The remaining parabolic subgroup]\label{lem:lightrem}
Suppose $Q\subseteq P_\gamma$ for every $\gamma$
with $m-1$ blocks in~\eqref{eq:ttranspose}. Then
\begin{equation}\label{eq:remcost}
                     A_m\le M-L(w_Q)+H(Q).
\end{equation}
At strictly positive weights equality holds if some
such $\gamma$ has $P_\gamma=Q$ and $H(Q)$ is
attained with $l=w_Q$.
\end{lemma}
\begin{proof}
Put $P'=P_\gamma$ and $R'=d^{-1}P'd$. Write
$\gamma=d u$ with $u\in W_K$ shortest on the left
for $R'$, by the double coset rule. Then
$L(u)\le M-L(w_{R'})=M-L(w_{P'})$. In expanding
$T_\gamma T_k=T_d(T_u T_k)$, first use this degree
bound for $T_u T_k$. Each resulting index in $W_K$
has a reduced factorization $l v$ with $l\in W_{R'}$
and $v$ shortest on the left for $R'$. Thus
\[
                   T_d T_l T_v=T_{d l d^{-1}}T_{d v},
\]
with $d v$ shortest on the left for $K$. These are
exactly the terms to use in~\eqref{eq:parblocks}.
The cost in~\eqref{eq:nonKhead} of multiplication
by $T_{d l d^{-1}}$ together with $(1-E)h$ is at
most $H(P')$, by transposition. Factoring $W_{P'}$
on the right by $W_Q$ gives
\[
             H(P')\le L(w_{P'})-L(w_Q)+H(Q).
\]
This proves~\eqref{eq:remcost}.

For the equality assertion take the specified double
coset. Replace $u$ by $w_{R'}w_K$ and take $k=w_K$.
This gives another allowable $\gamma$. In fact when
$m>1$ the number of blocks, the initial block outside
$W_K$ and the final $t$ are preserved by the two
$W_K$-actions, and the new word is shortest on the
left. For $m=1$ this gives $\gamma=1$. The unique
term of degree $L(u)$ in $T_u T_{w_K}$ has index
$w_K=w_{R'}u$. Hence it uses exactly $T_{w_Q}$
on passing through $T_d$. Choose the two other
indices realizing $H(Q)$ with this factor. All
terms of lower degree have the same upper bound
$H(Q)$ for their further cost, so they cannot cancel
the top degree.
\end{proof}

\subsection{A quadratic parameter bound for a chain}\label{sub:lightA}

\begin{example}\label{ex:lightA}
Let $W_J$ have type $A_n$, with generators numbered
$0,\ldots,n-1$ along the chain, of common weight $a>0$.
Let $t$ commute with all but $0$, with $m_{t0}=\infty$.
Although the only bond to $t$ is at the end of the
chain, the two thresholds in Theorem~\ref{th:light}
are
\begin{equation}\label{eq:lightA}
                  D=na,\qquad
              B_*=\left(\binom n2+1\right)a .
\end{equation}
For $n=1$ use the infinite dihedral case. For $n\ge2$
the set $X$ consists of the $x_i=i\cdots 1\,0$,
$0\le i<n$. Put $\nu=v^a-v^{-a}$.
Standard projection after bar gives
\[
       T_{x_j}-\widehat E(T_{x_j})
                              = T_j\cdots T_1 T_0^{-1}.
\]
In fact the prefix before $0$ is in $W_K$, and
$\widehat E(T_0)=\nu$.

For $l\ge0$ put
$R_l=(T_{l-1}T_l)(T_{l-2}T_{l-1})\cdots(T_0T_1)$,
with $R_0=1$. The braid relations give
\[
 T_{x_i}(T_{x_j}-\widehat E(T_{x_j}))=
 \begin{cases}
    (T_i\cdots T_{j+1})R_j,&i\ge j,\\
    (T_j\cdots T_{i+2})T_{i+1}^{-1}R_{i+1},&i<j.
 \end{cases}
\]
Empty strings denote one. To see the formula,
at stage $l$ commute $T_l$ through the factors of
indices at least $l+2$ and use
$T_l T_{l+1} T_l^{-1}=T_{l+1}^{-1}T_l T_{l+1}$.
This continues until one of the two initial strings
is exhausted.

The positive word in $R_l$ is reduced and for $l>0$
has only the left descent $l-1$. Indeed in the
symmetric group on $0,\ldots,n$ it puts $l,l+1$
at the front, followed by $0,\ldots,l-1$ and the
untouched letters. Thus on expanding
$T_{i+1}^{-1}=T_{i+1}-\nu$ all the resulting positive
products are length-additive. This gives $H\le a$,
with equality at $i=0,j=1$ because the term
$-\nu T_0T_1$ survives $1-E$. Now
$M=\binom n2 a$, proving~\eqref{eq:lightA}.
For $n\ge3$ the range where every fixed-count
threshold has been passed can therefore contain
parameters where the dominant basis still fails
to specialize. In contrast the finite chain with
$m_{t0}=4$ has the common bound $na$ by
Section~\ref{sub:simpleB}.
\end{example}

\begin{theorem}[The first failing count for an end of $A_n$]\label{th:lightAn}
Under the assumptions of Example~\ref{ex:lightA}, take
$n\ge3$. For $1\le p\le3$ one has $B(p)=na$. For
$p\ge4$ put
\[
  d=\min\{\lfloor(p-4)/2\rfloor,n-2\},\qquad r=n-d .
\]
Then
\begin{equation}\label{eq:Ancounts}
  B(p)/a=\binom n2-\binom r2+\max\{r,2r-4\}.
\end{equation}
In particular $2n$ is the least $p$ for which
$B(p)=B_*$. For $n=1,2$ one occurrence suffices.
\end{theorem}
\begin{proof}
Work in units of $a$. First fix $m=d+1$ with
$0\le d\le n-2$, and put $Q=\{d+1,\ldots,n-1\}$.
Identify $W_Q$ with the symmetric group on the last
$r=n-d$ values $d+1,\ldots,n$. We check that
$Q\subseteq P_\gamma$ in~\eqref{eq:survive}.
In conjugation by the inverse of one block
$x_i^{-1}t$, the permutation $x_i$ sends the values
$1,\ldots,n$ increasingly to a list in which each
has decreased by at most one. As long as both
values of a transposition remain positive, the
transposition lies in $W_K$ and passes through
$t$. Starting in the last $r$ values one can
therefore pass through $d$ blocks. For
$\gamma=(x_{n-1}^{-1}t)^d$ the surviving subgroup
is exactly $W_Q$. Each of the first $d$ adjacent
transpositions in $K$ meets $0$ at some step, and
once lost it cannot return by the argument in
Lemma~\ref{lem:achain}.

We now bound $H(Q)$. Write $[e,f]$ for the
permutation with $e,f$ first and all remaining
values in increasing order. By the braid calculation
in Example~\ref{ex:lightA}, before applying $1-E$
the two possibilities are
\[
 T_{x_i}(T_{x_j}-\widehat E(T_{x_j}))=
 \begin{cases}
  T_{[j,i+1]}, & i\ge j,\\
  T_{[i+1,j+1]}T_0^{-1},&i<j .
 \end{cases}
\]
Indeed in the second case the positive term has
the two initial values interchanged and the other
one has coefficient $-\nu$. For $e<f$ the length
of the left parabolic factor of $[e,f]$ in $W_Q$
is the number of inversions among the last $r$
values. If at most one of $e,f$ belongs to these
values, this length is at most $r-1$. Multiplication
on the left by any $T_l$ with $l\in W_Q$ then costs
at most $r-1$, and the possible $T_0^{-1}$ at most
one more.

If both belong, the length is at most $2r-4$, with
equality only at $[n-1,n]$. This suffices for $r=2$.
For $r\ge3$ the parabolic factor at equality uses
every simple generator of $Q$. To reach degree
$2r-4$ in multiplying by $T_l$ one must stay at
$l$ throughout that factor, so $l=w_Q$. The
remaining shortest representative begins with the
two least values of the last $r$ in increasing
order. Applying $w_Q$ reverses them. Hence the
resulting index has right descent $0$, and right
multiplication by $T_0^{-1}$ there costs zero.
Every term of smaller degree can gain at most one.
This proves $H(Q)\le\max\{r,2r-4\}$.

For $r\ge4$ take $i=j=n-1$ and $l=w_Q$.
The stationary term just exhibited gives degree
$2r-4$ and survives $1-E$ since the first value
is nonzero. For $r=2,3$ and $d\ge1$ take
$i=0,j=n-1$ and $l=w_Q$. The term
$-\nu T_{[1,n]}$ gives degree $r$ after multiplication
on the left. Its first value is still $1$ and the
term from $T_{[n,1]}$ has degree at most $r-1$.
Thus Lemma~\ref{lem:lightrem} gives equality in
the claimed bound for $A_m$, with the possible
exception $d=0,r=3$ where $D=3$ already gives the
required value for $B(p)$.

The right hand side of~\eqref{eq:Ancounts} increases
strictly as $r$ decreases from $n$ to $2$. It starts
at a value at least $n$ and reaches $\binom n2+1$
at $r=2$. Now use~\eqref{eq:lightcount} and
Theorem~\ref{th:light}. The two smallest ranks
follow directly from~\eqref{eq:lightA}.
\end{proof}

\begin{example}\label{ex:Anpanel}
Theorem~\ref{th:lightAn} gives $B(2j)=B(2j+1)$
for $j\ge1$. For $n=5$ it gives $B(9)=10a$ and
$B(10)=11a$. Hence at $b=11a$ all columns
through nine occurrences specialize correctly, and
some column with exactly ten fails. The endpoint is
included in the failure by the strict inequality in
Theorem~\ref{th:lightcount}.
\end{example}

\subsection{Sharpness for a signed permutation group}\label{sub:lightBn}

At the other end of a chain of type $B$ the general
bound on the count is attained. Here $b$ continues
to denote the parameter at the added vertex $t$.

\begin{theorem}\leavevmode\label{th:lightBn}
Let $W_J=W(B_n)$, $n\ge2$, with the sign change
$s_0$ of weight $c$ and adjacent transpositions
$s_1,\ldots,s_{n-1}$ of weight $a$. Let $t$ have
exponent infinity with $s_{n-1}$ and commute with
all of $K=\{s_0,\ldots,s_{n-2}\}$. If
$c>2(n-1)a\ge0$, then
\begin{align*}
    D&=c+2(n-1)a,\qquad M=(n-1)c+(n-1)(n-2)a,\\
    B_*&=M+c,\qquad
    B(2n+1)\le M+2(n-1)a<B(2n+2)=B_* .
\end{align*}
In particular at $b=B_*$ the first failure requires
exactly $2n+2$ occurrences of $t$.
\end{theorem}
\begin{proof}
Use signed permutations as in
Section~\ref{sub:supportinput}. The longest element
negates every position, giving $M$ and $D$. Each
$x\in X$ has its first $n-1$ entries positive and
in increasing order. The final entry can be any
signed value except $n$, the choice for the identity.
The only representative with last entry $-n$ is
$\tau_n$, the sign change in position $n$.
Every other $x\in X$ is $u s_{n-1}$ with
$u\in W_K$ and lengths adding. Indeed, deleting
the final transposition in this expression places
$n$ last.

Write $\nu_e=v^e-v^{-e}$ for a weight $e$.
For $x=u s_{n-1}$ as above we have
$\widehat E(T_x)=\nu_a T_u$. For $\tau_n$,
\begin{equation}\label{eq:hatTau}
        \widehat E(T_{\tau_n})=
                 \nu_c+\nu_a^2\sum_{i=1}^{n-1}T_{\tau_i}.
\end{equation}
To see this let $s=s_{n-1}$ and use
$\tau_n=s\cdot\tau_{n-1}\cdot s$.
In $E((T_s-\nu_a)\bar T_{\tau_{n-1}}(T_s-\nu_a))$
the mixed terms vanish. For $l\in W_K$ the projection
of $T_s T_l T_s$ is $T_l$ if $l$ fixes position
$n-1$ with positive sign, and zero otherwise. In
the first case $s$ commutes with $l$. In the second,
$s l s$ is reduced as a product and does not belong
to $W_K$, by the parabolic coset lemma. Thus the
term with two $T_s$'s gives the same projection
one rank lower. Applying bar and starting at
$\widehat E(T_{\tau_1})=\nu_c$ for the trivial
subgroup in rank one proves~\eqref{eq:hatTau}.

For $x,y\in X$ consider
\[
                (1-E)T_y(T_x-\widehat E(T_x)).
\]
We claim it is a vector of degree at most $2(n-1)a$
with one possible additional term given by
\begin{equation}\label{eq:tauonly}
              -\nu_c T_y
           \quad\text{if $x=\tau_n$ and $y$ is unsigned.}
\end{equation}
For $x=u s_{n-1}$ the product $T_y T_u$ has no
corrections. Only the last transposition can contribute
degree. For $x=\tau_n$, the terms with $T_{\tau_i}$
in~\eqref{eq:hatTau} also multiply without corrections.
In the word
\[
              s_{n-1}\cdots s_1 s_0 s_1\cdots s_{n-1}
\]
the only way to use a scalar at $s_0$ is for $y$
to have a negative last entry and for this entry
to move to the first position at every preceding
step. After staying at $s_0$ the entry moves back
by forced ascents. This gives precisely $\nu_c T_y$,
which cancels the projected contribution. For
unsigned $y$ there is no such term. All remaining
terms use at most $2(n-1)$ scalar factors of weight
$a$. This proves the claim.

Hence $H=c$. Moreover multiplication on the left by
$T_{s_0}$ costs nothing on~\eqref{eq:tauonly}, so
\[
                  H(\{s_0\})\le c+2(n-1)a .
\]
For any $\gamma$ with $d=m-1\le n-2$ blocks as
in~\eqref{eq:ttranspose}, $s_0\in P_\gamma$. Indeed
each inverse block acts on the sign changes by
moving position $i<n$ up by at most one, followed
by conjugation by $t$ which fixes the resulting
sign change as long as its position is less than
$n$. Starting at $1$ there are at least $n-1$
steps before position $n$ can be reached. Apply
Lemma~\ref{lem:lightrem} with $Q=\{s_0\}$. This
bounds $A_m$ by $M+2(n-1)a$ for $m\le n-1$.
Since $M\ge c$, the bound covers $D$ as well.
The assertion now follows from~\eqref{eq:lightbound}
and Theorem~\ref{th:lightcount}, using the count
bound already proved there.
\end{proof} 

This proves sharpness of the bound in Theorem~\ref{th:lightcount} for every $|K|\ge1$. Indeed, in Theorem~\ref{th:lightBn} take $n=|K|+1$, choose positive integers $a,c$ with $c>2(n-1)a$, and take $b=B_*$. No word with fewer than $2n+2=2|K|+4$ occurrences detects the change, whereas a word with exactly that many does.

\begin{example}\label{ex:lightBn}
Let $n=2$. Then $W_J$ is dihedral of order eight.
For $c=4$ and $a=1$ the bounds in the theorem give
$B(p)=6$ for $1\le p\le5$ and $B(p)=8$ for $p\ge6$.
For $c=1$, $a=0$ the same calculation gives $1$
and $2$. Thus the count bound can also be attained
on a coordinate hyperplane.
\end{example}

\subsection{The first change of the basis}\label{sub:firstwall}

In~\eqref{eq:tlightsystem} assume again that
$W_J$ is finite, with positive weights, and
$B_*>D$. Write $C_w^\infty$ for the dominant column,
$\operatorname{ev}_b$ for its evaluation, and put
\[
           \Omega_t=\{w:t w_K\text{ is a factor of }w\}.
\]

\begin{proposition}\label{prop:lightwall}
At $b=B_*$ one has
\begin{equation}\label{eq:lightwall}
 \operatorname{ev}_b C_w^\infty-C_w\in
      \bigoplus_{\substack{u<w\\u\in\Omega_t}}\Z C_u .
\end{equation}
The labelled simple graphs on the complement of
$\Omega_t$ and the full two-sided preorder agree
with those for the dominant order.

Let $p$ be the least count with $B(p)=B_*$.
For a word with $p$ occurrences of $t$ beginning
and ending with $t$, the right side
of~\eqref{eq:lightwall} can be replaced by
$\Z C_{t w_K}$. At least one such word has nonzero
difference.
\end{proposition}
\begin{proof}
Every evaluated column has degree at most zero
by~\eqref{eq:pjbound}. In the canonical basis
its coefficients are then integers by bar invariance.
Off the diagonal their constant terms are exactly
those of the evaluated $F$, since all off-diagonal
terms of $Z$ have strictly negative degree.

To reach degree zero from $q^j F_j$, $j\ge1$, the
term with $U G_{j-1}$ cannot contribute since
$D<B_*$. In the outermost step of~\eqref{eq:lightDuh}
there must be an operator~\eqref{eq:Achain} of
degree $B_*=M+H$ with $m\ge1$. For an output row
$T_{tk}T_v$ as in the proof of Lemma~\ref{lem:achain}
the actual bound there is $L(k)+H$ by
\eqref{eq:parcost}. Positivity forces $k=w_K$.
The remaining prefix operators add lengths and
keep the indicated factor. This proves~\eqref{eq:lightwall}.

Since $b+M>L(w_J)$, the only maximizing spherical
subset is $\{t\}\cup K$. By \cite[Theorem~5.7]{SeriesII}
its lowest two-sided cell is $\Omega_t$ for both
weights. Quotient by its ideal. Now all remaining
columns specialize correctly, and all remaining
edges persist by Corollary~\ref{cor:tdegree} and
the argument at the end of the proof of
Theorem~\ref{th:light}. A path leaving the complement
cannot return. The lowest cell lies below every other
cell in the two-sided preorder. Indeed, extend any
element on the left by completing its parabolic prefix
on $\{t\}\cup K$ to the longest element there.
The extension is reduced and belongs to $\Omega_t$.

For the last assertion write $p=2m+2$ by
\eqref{eq:lightcount}. Every step contributing at
degree zero must decrease the count by at least
$2m+1$. Thus only $G_1$ can contribute and its
output has just one $t$. Since the input has
$t$ on both ends, its canonical column also has
right $T_t$-eigenvalue $V$. After evaluation each
standard entry at an index without right descent
$t$ is $v^{-b}$ times the entry at its mate,
hence strictly negative in degree. The one remaining
$t$ is initial, so this leaves only $T_{t w_K}$.
In the necessity argument of Theorem~\ref{th:light}
an attaining input to the chain is obtained by
transposing from $T_{t w_K}$. By~\eqref{eq:nonKhead}
it ends with $t$ and the added prefix starts with
$t$. Thus the nonzero difference can be attained.
\end{proof}

\begin{example}\label{ex:lightwords}
Use the digit conventions of
Example~\ref{ex:lightA} and Theorem~\ref{th:lightBn}.
Take $A_3$ with weights $(1,1,1)$ and $B_2$ with
weights $(4,1)$ in digit order. In both cases the first
change occurs at six letters $t$. We exhibit a word $w$
with $\operatorname{ev}_{B_*} C_w^\infty=C_w-C_{t w_K}$.
Here $(B_*,w_K)$ is $(4,121)$ or $(8,0)$, respectively.

Set $m=2$ in~\eqref{eq:Achain} and write $w=t x_1 t x_2 t x\,y$.
For $A_3$ and $B_2$ take $(x_1,x_2,x,y)$ to be, respectively,
\[
  (210,0,210,t\,102\,t\,012\,t)
       \qquad\text{and}\qquad (01,1,101,t\,1\,t\,10\,t).
\]
For $A_3$ the part of degree two in $T_{012t}T_{121}$ is
$v^2 T_2 T_{012t}$, by the stationary choices in
$T_{12}T_{121}$ and $0\cdot121=2\cdot012$.
In $T_2 T_0(T_{210}-\widehat E(T_{210}))$ the part
of degree two is $-v^2 T_{201}$ by the increasing
pair calculation. Transposing as in~\eqref{eq:nonKhead}
therefore gives coefficient $-1$ at degree four
at $T_{t\,102\,t\,012\,t}$. For $B_2$ the part of
degree four in $T_{10t}T_0$ is $v^4 T_{10t}$ and
\eqref{eq:tauonly} gives $-v^4 T_1$ after projection
at the other end. This gives $-1$ at degree eight
at $T_{t\,1\,t\,10\,t}$. Prepending $t x_1 t x_2 t x$
in each case proves the assertions by~\eqref{eq:lightDuh}
and Proposition~\ref{prop:lightwall}.
\end{example}

\subsection{The asymptotic class of integral weights}\label{sub:Geckrange}

\begin{corollary}\label{cor:Geckrange}
In type $B_n$ with $n\ge2$, the positive integral weights
$b>(n-1)a$ form exactly one class for Geck's
equivalence of Section~\ref{sub:weight}. This is
the class $\mathcal L_{\rm asymp}$ of
\cite[Example~2.16 and Conjecture~2.17]{Gcompute}.
In~\eqref{eq:tlightsystem} suppose $W_J$ is finite,
$J$ is nonempty and all its members are conjugate
with weight $a$.
Then the positive integral weights $b>B_*$ also
form exactly one such class.
\end{corollary}
\begin{proof}
The discussion before \cite[Conjecture~2.17]{Gcompute}
attributes the asymptotic comparison to Bonnaf\'e and
Iancu. We verify the two strict sign conditions of
\cite[Proposition~2.10]{Gcompute} and show that no chain
can leave the stated range. Use the dominant order.
In type $B_n$ every lower monomial of a dominant
column stays strictly negative
throughout the open range. Indeed a monomial having
nonnegative degree at an interior ratio would have
positive degree at some generic interior ratio, which
contradicts specialization there. For the simple
coefficients use~\eqref{eq:sharpM} and the vanishing
for unequal counts. Those for $s\ne t$ are fixed,
and for $s=t$ each nonzero lower coefficient is
a sum of distinct terms of weights $\pm(b-ja)$ with
$j\le n-1$, whose order is preserved.

For~\eqref{eq:tlightsystem} use~\eqref{eq:pjbound}
for strict negativity and Corollary~\ref{cor:tdegree}
for the simple coefficients. In an entry with a
nonzero coefficient of $V$ its terms after multiplication
by $V$ all have strictly positive weights, with
unchanged order. Their bar images give the negative
terms, and there is no constant part in $V$ in that
entry. This proves direct equivalence in both cases.

Suppose a chain of direct equivalences leaves one
of the ranges. At the first crossing, the two integral
weights are nonproportional. The subgroup generated
by the common two parameters is thus free of rank
two. On this subgroup the two specializations are
linear maps. Strict negativity for every lower
monomial holds also on the line segment between
them, so the common columns specialize correctly on
that segment. Take an interior point in the open
range with irrational ratio. The specialization is
injective there. The common columns must therefore
be the dominant columns. Their evaluation at the
other end would contradict \cite[Proposition~5.5]{BonnafeAsym}
or Theorem~\ref{th:light}, respectively.
\end{proof}

\subsection{Infinitely many changes of simple products}
\label{sub:infproducts}

We say that an arrangement gives \emph{common canonical
columns} if on every facet each $C_w$ is obtained from
one Laurent combination of standard basis vectors over
the lattice of that facet by evaluation. This is the
basis property in \cite[Proposition~2.10]{Gcompute}
without the extra conditions on the simple coefficients.
The definition allows the expression to depend on $w$.
The next result only uses positive weights.

\begin{theorem}\label{th:infproducts}
Let $H$ be a union of simple classes, $J=S\setminus H$,
and $t\in H$. Suppose that some infinite irreducible
component of $W_J$ has a generator not commuting with
$t$. Give $J$ weight $a$ and $H$ weight $b$, both
positive. For every integer $h\ge1$ there is a simple
coefficient, with one letter from $H$ in each of the
two indices, whose Laurent expression changes at $b=ha$.
No finite arrangement gives common canonical columns.

If the component has just two generators, for every $h$
one can choose the coefficient to be
\begin{equation}\label{eq:everycut}
    0\quad(b<ha),\qquad
    1\quad(b=ha),\qquad
    v^{b-ha}+v^{ha-b}\quad(b>ha).
\end{equation}
In this case no finite arrangement fixes even the
labelled multiplication graphs.
\end{theorem}

\begin{proof}
Put $K=\{i\in J:m_{it}=2\}$. For $v_0\in W_J$
choose $u$ of greatest length in $W_K\cap[1,v_0]$.
If $u\ne v_0$, set $y=v_0t$, $z=ut$. As in the
proof of Theorem~\ref{th:simpleB}, a subword with
left descent $t$ must end in $t$ with all preceding
letters in $K$. To see this directly, fix an expression
ending in its only $t$. Before a first braid of length
at least three involving $t$, only letters commuting
with it can have moved past it. Hence there can be no
such braid. In particular $ty>y$, and there is no
intermediate $x$ with $tx<x$. Since $C_y=C_{v_0}C_t$,
\begin{equation}\label{eq:parpol}
 q^t_{z,y}=p_{z,y}=p_{u,v_0},\qquad
                   h=\ell(v_0)-\ell(u)>0 .
\end{equation}
The coefficient of $v^{-ha}$ on the right is one by
Section~\ref{sub:weight}. Thus at $b=ha$ the change
in~\eqref{eq:truncate} includes the new pair of terms
$v^{b-ha}+v^{ha-b}$ above the cut, with a single
constant on it.

For the possible $h$, take $v_0$ successively along
the prefixes of the repeated Coxeter word of the given
component. These prefixes are reduced by Speyer's
theorem. The greatest length of $u$ can only stay
unchanged or increase by one at a step, by the subword
criterion applied to this expression. Hence $h$ starts
at zero and increases in steps of at most one. It is
unbounded, since a reduced subword for $u$ must omit
every occurrence of the chosen noncommuting generator.
This proves the first assertion.

A common expression for every canonical column gives
one for each simple product by triangular inversion.
The restriction of a finite arrangement to this plane
has only finitely many positive cuts. A cone meeting
both sides of any omitted cut would give the same
Laurent expression on both sides, by injectivity at
generic ratios in the plane. This contradicts the
coefficient just obtained. For an infinite dihedral
component $p_{u,v_0}=v^{-ha}$ by the equal-parameter
formula of Section~\ref{sub:parind}. This gives
\eqref{eq:everycut} and the last claim.
\end{proof}

\begin{corollary}\label{cor:RAgraph}
In a finite rank right-angled system the following are
equivalent on the positive weight space.
\begin{enumerate}
\item A finite arrangement gives common canonical columns.
\item A finite arrangement fixes the labelled multiplication
graphs.
\item Each irreducible component has rank at most two.
\end{enumerate}
\end{corollary}
\begin{proof}
If a component has rank at least three, choose distinct
$t,r,s$ with $m_{tr}=m_{rs}=\infty$. All simple classes
are singletons. Apply Theorem~\ref{th:infproducts} to
$J=\{r,s\}$, which rules out both (1) and (2).
Otherwise the factors are of rank one or infinite
dihedral. Section~\ref{sub:parind} gives both properties
by comparing the weights in each pair. In a direct
product the canonical basis is the tensor basis by
bar invariance and triangularity, and a simple generator
acts only in its own factor.
\end{proof}

\begin{example}\label{ex:freechanges}
Let $r,s,t$ generate a free product of three groups
of order two, with $L(r)=L(s)=a<b=L(t)$. The cells
for universal Coxeter systems are described in
\cite{ShiYang}. Write $v_h$
for the alternating word of length $h$ starting with
$r$ on $\{r,s\}$. The edge $v_h t\xrightarrow{t} t$
has coefficient~\eqref{eq:everycut}. Yet $v_ht$ and
$t$ belong to the same left cell throughout this cone.
Every successive suffix ending in $t$ has value $b$
and these suffixes give reversible steps by
\cite[Theorem~3.8]{SeriesXI} and inversion. Indeed in this example the maximum in
\cite[(3.14)]{SeriesXI} is $b$ for words containing $t$,
$a$ for the other nonempty words and zero for the
identity. Thus the constant-value step graphs, and
so all three partitions, are fixed on the whole cone.
\end{example}

\begin{proposition}[Edges from an affine parabolic]\label{prop:affcuts}
With $J,H,t,a,b$ as in Theorem~\ref{th:infproducts},
suppose that $I\subseteq J$ generates an irreducible
affine Weyl group and that $t$ fails to commute with
some member of $I$. Put
\[
 K=\{i\in I:m_{it}=2\},\qquad u=w_K.
\]
In the notation of Section~\ref{sub:affinput} for $W_I$
take $u\in W_0t_\mu W_0$ with $\mu$ dominant. For each
$n\ge1$ set
\[
 y_n=d_{\mu+n\vartheta}t,\qquad z=ut,\qquad
 h_n=2n+\ell(d_\mu)-\ell(u).
\]
The edge $y_n\xrightarrow{t}z$ occurs exactly when
$b\ge h_n a$, with coefficient one at equality.
In particular no finite arrangement fixes the labelled
multiplication graphs.
\end{proposition}

\begin{proof}
Every proper standard parabolic of $W_I$ is finite,
so $u$ exists. Set $\lambda=\mu+n\vartheta$.
We claim that the lowest term of $K_{\lambda\mu}(z')$
is $(z')^n$ with coefficient one. The identity
summand counts partitions of $n\vartheta$. No sum
of fewer than $n$ roots has this norm, and equality
in the triangle inequality for $n$ roots forces
every root to be $\vartheta$. For $g\ne1$ we have
\[
 \begin{aligned}
 &\|g(\lambda+\rho)-(\mu+\rho)\|^2-\|n\vartheta\|^2\\
 &\qquad=2\big(\lambda+\rho,(\mu+\rho)-g^{-1}(\mu+\rho)\big)>0 .
 \end{aligned}
\]
Indeed the difference in the second slot is a nonzero
nonnegative combination of simple roots, by expanding
along a reduced expression, and $\lambda+\rho$ is
strictly dominant. Thus every partition in this
summand uses more than $n$ roots.

By~\eqref{eq:weightmult} the highest term of
$p_{u,d_\lambda}$ is $v^{-h_n a}$. In particular
$u<d_\lambda$. It is the longest commuting subword
in the sense of~\eqref{eq:parpol}, since it is
already longest in $W_K$. Applying that calculation
inside $W_{I\cup\{t\}}$ gives
$q^t_{z,y_n}=p_{u,d_\lambda}$. The conclusion
now follows from~\eqref{eq:truncate} and parabolic
restriction.
\end{proof}

\begin{example}\label{ex:affcuts}
Take $I$ of type $\widetilde A_2$ with finite
simple generators $1,2$. Let $t$ commute with
$1,2$ and have infinite exponent with $0$.
Here $u=w_0$, $\mu=0$ and $\vartheta=\rho$.
The only contributing Weyl group element is the
identity, since every other image of $\vartheta$
omits at least one simple root or is negative.
A partition of $n\vartheta$ is determined by the
number of copies of $\vartheta$, giving
\[
         q^t_{z,y_n}=\sum_{j=0}^n v^{-2(n+j)a}.
\]
The first edge threshold for this pair is $2na$.
The other terms enter the simple coefficient at
the successive even multiples through $4na$.

For type $\widetilde C_2$ let $t$ commute with
$0,2$ and have infinite exponent with $1$.
Take $\Phi=C_2$ in the standard coordinates,
with $0$ reflecting in $x_1=1/2$, $1$ interchanging
the coordinates and $2$ changing the second sign.
Now $u=s_0s_2=t_{e_1}(-1)$, with $-1$ the central
inversion. Thus $\mu=e_1$, $R=B_2$ and
$\vartheta=e_1+e_2$. Since $\ell(t_{e_1})=4$ and
$\ell(w_0)=4$, the thresholds are $(2n+6)a$.
\end{example}

\subsection{An interval calculation for simple edges}
\label{sub:deletions}

Even when deletion of \emph{any} node leaves a finite
group, there can be infinitely many thresholds in
Theorem~\ref{th:truncate}. We give exact coefficients.
The calculation will use two kinds of marked words. In
the first every choice of optional letters gives a
different element. In the second some choices agree
and some expressions shorten.

Mark positions of a reduced expression of $y$ as
mandatory or optional. Write $z$ for the word on the
mandatory positions. In the following lemma $U$ is an
auxiliary Coxeter group with the positive weights indicated
by the optional letters. Its letters are labels of positions.
Different positions carrying the same original letter
may have different labels.

\begin{lemma}[Retaining the mandatory letters]\label{lem:marked}
Assume that the mandatory positions are the unique reduced
subword for $z$. Read the optional labels in order to
obtain a reduced word $f$ in $U$. For every subset $B$ of
the optional positions let $g_B$ be the product of its
labels and $y_B$ the product in $W$ retaining the mandatory
positions and $B$. Suppose
\begin{equation}\label{eq:marklength}
 y_B=y_{B'}\ \Longleftrightarrow\ g_B=g_{B'},
 \qquad \ell(y_B)=\ell(z)+\ell_U(g_B).
\end{equation}
Then $g_B\mapsto y_B$ identifies $[1,f]$ with $[z,y]$,
including all the standard bar coefficients and canonical
coefficients between their indices.

Suppose further that $U=\langle d\rangle\times U_0$,
where $d$ is a simple reflection and $f=d f_0$, with
$\ell_{U_0}(f_0)=n>0$. Let $t$ be a simple reflection
of $W$ whose count is fixed on $[z,y]$. Suppose the elements
in this interval with left descent $t$ correspond to
\begin{equation}\label{eq:markdes}
                    \{(1,g):g<f_0\}.
\end{equation}
Then
\begin{equation}\label{eq:markq}
          q^t_{z,y}=(-1)^{n-1}v^{-L(f)} .
\end{equation}
\end{lemma}

\begin{proof}
Take a reduced subword for any element of $[z,y]$ in
the given word. By the subword property it must contain
the mandatory positions. The length formula gives the
bijection, and the same argument inside any such subword
gives both directions of the order comparison.

Read one of these reduced subwords from the left. At
any prefix the length and equality rules still hold with
the number of mandatory letters already read. Indeed append
the remaining mandatory letters. Equality for the same
auxiliary element follows by cancelling that fixed suffix.
Its length gives the lower bound for the prefix length.
For the upper bound reduce the selected auxiliary word to
a reduced subword and use the equality just proved.

Now multiply the inverses $T_i^{-1}$ in sequence to
compute the bar. A mandatory letter must be taken,
since omission precludes any subsequent output above
$z$ by the subword property and deletion. It increases
length by the prefix rule. At an optional letter the same
rule gives exactly the descent or ascent in $U$, with
the same weight. The bar expansion on the interval is
therefore the auxiliary one. Bar triangularity gives
the assertion about the canonical coefficients.

Write $P_0$ for the canonical coefficient matrix on
$[1,f_0]$. On the proper lower interval the column to
be eliminated in~\eqref{eq:markdes} is $v^{-L(d)}$
times the last column of $P_0$ with its last entry
omitted. Hence
\[
             q^t_{z,y}=-v^{-L(d)}(P_0^{-1})_{1,f_0}.
\]
The row at $1$ of the inverse is the sign character on
the standard basis. Indeed $T_i\mapsto-v^{-L(i)}$
respects the relations and the bar, and takes every
nonidentity $C_u$ to zero by bar invariance and strictly
negative degree. This proves~\eqref{eq:markq}.
\end{proof}

\subsection{Triangles with two even bonds at one node}
\label{sub:twoeven}

Let $r,s,t$ be distinct, with
\[
        m_{st}=2p,\qquad m_{rt}=2q,\qquad 2\le p,q<\infty .
\]
Allow any $m_{rs}$, including $2$ and $\infty$. All
calculations in the three generators hold in the ambient
system by parabolic restriction. Use $t$-counts within the
three-generator group. Put $a_i=s$ for odd $i$ and $a_i=r$
for even $i$, and set $h_i=m_{t a_i}/2-1$.
For $n\ge1$ define
\begin{align}
 z_n&=t\prod_{i=1}^{n-1}(a_i t)^{h_i},\label{eq:twoevenz}\\
 y_n&=r s t\prod_{i=1}^{n-1}
                 (a_i t)^{h_i-1}a_i a_{i+1}t ,\label{eq:twoeveny}\\
 H_n&=L(r)+\sum_{i=1}^{n}L(a_i).\label{eq:twoevenh}
\end{align}
Products are read in increasing order of $i$.

\begin{theorem}[Two incident even bonds]\label{th:twoeven}
The displayed words are reduced and $tz_n<z_n<y_n<ty_n$.
At all positive weights, with $b=L(t)$, one has
\begin{equation}\label{eq:triangleedge}
 M^t_{z_n,y_n}=(-1)^{n-1}
 \begin{cases}
    0 & b<H_n,\\
    1 & b=H_n,\\
    v^{b-H_n}+v^{H_n-b} & b>H_n .
 \end{cases}
\end{equation}
\end{theorem}

\begin{proof}
Mark the initial $r$, the following $s$ and the last
$a_{i+1}$ before the final $t$ of each block in
\eqref{eq:twoeveny} as optional. Call the first of
these choices $\epsilon$ and the others $e_0,\ldots,e_{n-1}$,
where $1$ means retained. The word for $z_n$ has no
available braid, so it is reduced and unique. Any
subword giving this reduced expression has to take all
the $t$'s and then exactly the mandatory letters in
the gaps. We check \eqref{eq:marklength} and
\eqref{eq:markdes}.

\smallskip
\noindent\emph{Noncommuting ends.}
Suppose $m_{rs}\ge3$. Take $U_0$ to be the free
product of $n$ groups of order two with distinct
generators for the $e_i$. The label $d$ has weight
$L(r)$. For $1\le i<n$ let $A_i$ be the selected word
starting at block $i$, put $A_n=1$ and $B_i=t A_{i+1}$
for $0\le i<n$. We have
\[
 A_i=(a_i t)^{h_i-1}a_i a_{i+1}^{e_i}B_i.
\]
We claim all these expressions are reduced,
$\mathcal L(B_i)=\{t\}$, and $\mathcal L(A_i)=\{a_i\}$
for $i<n$.

For descending induction put $a=a_i$, $c=a_{i+1}$.
Given the assertion at $B_i$, first find the
$\{t,a\}$-prefix of $c^{e_i} B_i$. If $e_i=0$ this last
prefix is $t$, since $A_{i+1}$ has no descent $a$.
For $e_i=1$ it is either empty or $t$. Indeed $cB_i$
starts in $ct$ and excludes $a$ by Xi's observation in
Section~\ref{sub:weight}. If it also starts in $t$,
it starts in the full $\{t,c\}$ braid, and after
deleting the initial $t$ the prefix $ct$ again excludes
$a$. Consequently the $\{t,a\}$-prefix of $A_i$
has length $2h_i-1$ or $2h_i$, beginning in $a$,
and that of $t A_i$ is one letter longer, beginning
in $t$. All concatenations add lengths. The prefix
$ta$ excludes $c$ from $\mathcal L(t A_i)$.
The same exclusion for $A_i$ follows from $at$
when $h_i>1$ or $e_i=0$. In the remaining case the
$\{a,c\}$-prefix of $A_i$ is exactly $ac$, since
$B_i$ has only descent $t$. This proves the claim.

We can recover $e_i$ by stripping the fixed beginning
of its block and testing for descent $a_{i+1}$ on
$a_{i+1}^{e_i}B_i$. The initial $\{r,s\}$-prefix is
exactly $r^\epsilon s^{e_0}$. This proves
\eqref{eq:marklength}. For $\epsilon=1$ the initial
$r$ excludes descent $t$ by the prefix $rs$ or by
the full $\{r,t\}$-prefix test on $rB_0$. In the
latter case $A_1$ has no descent $r$.
For $\epsilon=0$ the descent $t$ is present if $e_0=0$.
If $e_0=1$ it is present just when $B_0$ starts with
the alternating $\{t,s\}$-word of length $2p-1$.
At block $i$ the analogous test succeeds exactly when
$e_i=0$ or $t$ is a descent of $a_{i+1}B_i$, by the
prefix lengths just proved. The test at $a_n t$
fails. Thus $t$ is a descent exactly for
$\epsilon=0$ with at least one omitted $e_i$.

\smallskip
\noindent\emph{Commuting ends.}
Suppose now $m_{rs}=2$. We give the details of the
identifications among the $e_i$ in this case. A gap
is a position between successive $t$'s, or before the
first or after the last $t$. In each internal gap there
is a mandatory letter. In block $i$ the $h_i$ successive
mandatory letters are all $a_i$. An extra letter there
can only be $a_{i+1}$. Allow it in the first or last
gap of that block, denoted $F_i,E_i$, respectively,
identifying these positions when $h_i=1$. Use $E_0$
for the initial gap of the optional $s$, and $F_n$
for the final gap. Initially only the $E_i$ can be
occupied. The initial $r^\epsilon$ is recorded separately.

Besides interchanges within a gap the possible braids
move one extra letter between the following positions,
provided block $i$ contains no extra letter:
\begin{equation}\label{eq:transfers}
         E_{i-1}\ \longleftrightarrow\ F_{i+1}
               \qquad (1\le i<n).
\end{equation}
In fact a braid on $t,a_i$ needs $h_i$ consecutive
internal gaps with just $a_i$, and one more $a_i$
at an end. These gaps must form a whole block, since
consecutive blocks have different mandatory letters.
The braid moves the extra letter across that block.
If the destination already has the extra letter, the
two cancel. No such move can use the initial $r^\epsilon$.
These rules also apply after moves and cancellations.
No pair $tt$ can arise, since internal gaps keep their
mandatory letters.

Take one involutory label for each component of the
positions linked by~\eqref{eq:transfers}, using only
components meeting some $E_i$. Each component carries
one letter weight. Let $U_0$ be the free product on
these labels. The ordered list of extra letters gives
a word in them. Successive $E_i$ have different
labels by parity. Each component is a chain in gap
order, and a move in~\eqref{eq:transfers} is possible
precisely when no occupied position lies strictly
between its ends. Thus adjacent equal labels can be
brought together and cancelled. If the list is
reduced, the word property and the preceding description
of the braids show that the original expression is
reduced. Moreover, two placements with the same reduced
list give the same element. Move the entries successively
to the leftmost position in their component strictly
after the preceding entry, beginning at the left.
This gives the same placement in both cases. Conversely
the list of labels of a reduced expression and
$\epsilon$ survive every braid. This proves
\eqref{eq:marklength}.

For the descent test use a reduced subword of the
selected labels, retaining its positions among the $E_i$.
The cancellations above preserve the element. The
initial gap can be emptied only if $\epsilon=0$.
When all the $E_i$ are occupied,
every block is blocked and the initial $s$ cannot move.
If $E_j$ is unoccupied in the selected subword, take
the least such $j$. Move successively the letters at
$E_{j-1},E_{j-2},\ldots,E_0$ across the following block.
These moves are possible because the next block has
just been emptied or was empty to begin with. A
collision would contradict reducedness. Thus
\eqref{eq:markdes} holds also for commuting ends.

In both cases the first optional letter has label
$d$ and the others spell $f_0$ of length $n$.
The result now follows from Lemma~\ref{lem:marked}
and Theorem~\ref{th:truncate}.
\end{proof}

\begin{example}\leavevmode\label{ex:twobonds}
In type $\widetilde C_2$ take the two end weights
$\alpha=L(r)$ and $\gamma=L(s)$, and the middle
weight $b=L(t)$. Since $h_i=1$ and $rs=sr$, we have
\[
  y_n=(rst)^n,\qquad z_n=t\prod_{i=1}^{n-1}(a_i t),\qquad
  H_n=(1+\lfloor n/2\rfloor)\alpha+\lceil n/2\rceil\gamma .
\]
The coefficient on $b=H_n$ is $(-1)^{n-1}$.
Here all the $F_i,E_i$ in a given block coincide.
The group $U_0$ uses the two alternating labels if
$n\ge2$. For instance with $n=3$ keeping the first
and third of the three labels and omitting the middle
one gives a cancellation. The interval has twelve
elements, compared with sixteen when $m_{rs}\ge3$.
\end{example}

\subsection{An even bond at an end}\label{sub:endeven}

Consider the other three-node diagrams needed when
every pair generates a finite group. Assume
\begin{equation}\label{eq:endrels}
 m_{rt}=2,\qquad m_{rs}=m\ge3,\qquad m_{st}=2p\ge4,
 \qquad \frac1m+\frac1{2p}\le\frac12 ,
\end{equation}
with $p$ finite and $1/m=0$ allowed for $m=\infty$.
Write $D=(ts)^{p-2}t$, and now put
\begin{equation}\label{eq:endwords}
    z_n=rD(srD)^{n-1},\qquad y_n=(srsD)^n,
    \qquad H_n=(n+1)L(s)\qquad(n\ge1).
\end{equation}

\begin{theorem}[An even end bond]\label{th:endeven}
The words in~\eqref{eq:endwords} are reduced,
$tz_n<z_n<y_n<ty_n$ and~\eqref{eq:triangleedge}
holds with these words and threshold. In particular
the thresholds are independent of the weight of $r$
when this weight is free.
\end{theorem}

\begin{proof}
Write
\[
   z_n=(rt)\big((st)^{p-2}s(rt)\big)^{n-1}(st)^{p-2}.
\]
Interchange the letters only within the indicated
$rt$ pairs. No adjacent equal letters occur, and
an alternating segment on $s,t$ has length at most
$2p-1$. There is no $srs$, since each $r$ stays
next to its paired $t$. For $p\ge3$ there is a $t$
between successive $r$'s. For $p=2$ one may obtain
$rsr$, but $m\ge4$ and there is still no $srs$.
Thus no other braid or cancellation is available.
The expression is reduced and every
reduced subword for it in $y_n$ has to take all $r,t$
and exactly the indicated $s$'s, by their order
relative to $r,t$. The optional positions are the
first $s$ and the $s$ immediately following each
$r$. Write a selection as
\begin{equation}\label{eq:endselect}
            s^\epsilon r s^{e_1} D
                   \prod_{i=2}^n s r s^{e_i}D
           \qquad(\epsilon,e_i\in\{0,1\}).
\end{equation}
We verify Lemma~\ref{lem:marked} with a separate
label $d$ for $\epsilon$, all labels of weight $L(s)$.

\smallskip
\noindent\emph{Strict inequality in~\eqref{eq:endrels}.}
Use a different free involutory generator for each $e_i$.
Put $A_{n+1}=1$ and, in descending order, set
\[
 V_i=D A_{i+1},\qquad B_i=r s^{e_i} V_i,\qquad A_i=s B_i .
\]
Put $\delta_i=1-\prod_{j=i}^n e_j$. We prove length
additivity and the following prefix identities for
$\epsilon\in\{0,1\}$.
\[
 \begin{aligned}
 \pi_{\{r,s\}}(V_i)&=1,&
 \pi_{\{r,s\}}(s^\epsilon B_i)&=s^\epsilon r s^{e_i},\\
 \pi_{\{s,t\}}(V_i)&=D\,\pi_{\{s,t\}}(A_{i+1}),&
 \pi_{\{s,t\}}(s^\epsilon B_i)&=s^\epsilon t^{\delta_i}.
 \end{aligned}
\]

Here are the exclusions needed for the induction.
If $m\ge4$, the prefix $st$ excludes $r$ and $rsr$
excludes $t$, since $2c_{rs}c_{st}\ge1$ by
Section~\ref{sub:weight}. If $p\ge3$, the prefix
$sts$ excludes $r$ since $(4c_{st}^2-1)c_{rs}\ge1$.
The latter two tests use the third inversion root
of the indicated prefix.

Assuming the identities at $i+1$, the $\{s,t\}$-prefix of
$V_i$ is as stated, of length at most $2p-1$, so
$V_i$ has no descent $s$. It has no descent $r$
either. Indeed $r$ commutes with the first $t$, and
after that $t$ we have $A_{i+1}$ for $p=2$, when
$m\ge5$, or a prefix $st$ for $p\ge3$. In the last
case use $sts$ if $m=3$, since then $p\ge4$.
This gives both $\{r,s\}$-prefixes by
parabolic factorization. In particular $B_i$ has
no descent $s$. Since $r$ commutes with $t$, $B_i$
has descent $t$ for $e_i=0$, and for $e_i=1$ precisely
when $V_i$ has $\{s,t\}$-prefix of length $2p-1$.
This gives the stated condition.

It remains to rule out prefix $ts$ in $B_i$ when
$t$ is a descent. Otherwise $t s^{e_i} V_i$ would
start with the alternating word on $s,r$ of length
$m-1$ beginning in $s$, since $t B_i=r(t s^{e_i}V_i)$
has both descents $r,s$. This already excludes
$m=\infty$ by finiteness of the descent parabolic.
For finite $m$ and $e_i=0$ this is impossible
as follows.
\begin{itemize}
\item For $p=2$ the word is $A_{i+1}$, whose
$\{r,s\}$-prefix has length at most three, and $m\ge5$.
\item For $p=3$ we have $st A_{i+1}$, and $t A_{i+1}$
cannot start in $r$, since $m\ge4$ and $A_{i+1}$ has
no descent $r$.
\item For $p\ge4$ we have $(st)^{p-2} A_{i+1}$.
After the first $s$, a descent $r$ would persist
after the next $t$, where the prefix $st$ excludes
it for $m\ge4$. For $m=3$ use $sts$ there, or the
absence of $r$ if $A_{i+1}=1$.
\end{itemize}
For $e_i=1$ the word $t s V_i$ starts in the alternating
word of length $2p-1$ on $s,t$ beginning in $s$.
For $p=2$, stripping $s$ would leave both a prefix
$rsr$ and a descent $t$, which is excluded. For
$p\ge3$ a descent $r$ after stripping $s$ would
persist after the next $t$, contradicting $st$ for
$m\ge4$ or $sts$ for $m=3$. Thus $B_i$ has
$\{s,t\}$-prefix $t^{\delta_i}$, which gives the
remaining identity by prepending $s$.

The $\{r,s\}$-prefix determines $\epsilon,e_1$,
and stripping the prescribed blocks recovers each
successive $e_i$. Thus \eqref{eq:marklength} holds.
The $\{s,t\}$-prefix gives exactly~\eqref{eq:markdes}.

\smallskip
\noindent\emph{Equality in~\eqref{eq:endrels}.}
Here $(m,2p)=(4,4)$ or $(3,6)$. Equalities among
the selections must now be taken into account.
Take $U_0$ infinite dihedral with successive labels
alternating from its first generator. We give the
root calculation verifying the length rule and
both descent tests.

Use the scaled roots
\[
 R=2c_{rs}\alpha_r,\qquad S'= \alpha_s,\qquad
 T=2c_{st}\alpha_t,\qquad k=4c_{st}^2\in\{2,3\}.
\]
In these coordinates on a vector $(a,b,c)$ the
reflections change only the indicated entry:
\[
     r:\ a\mapsto b-a,\quad
     s:\ b\mapsto(4-k)a+kc-b,\quad
     t:\ c\mapsto b-c .
\]
Put $P=R+S'$, $Q=S'+T$. Their inner product is
$-1$, and their reflections are $rsr,tst$.
They generate an infinite dihedral group. In fact
each reflection negates its own root and adds twice
that root to the other, and the product acts as a
nontrivial unipotent operator on their span.
Conjugating each optional $s$ after an $r$ by the
preceding mandatory prefix gives alternately these
two reflections. For the first this uses $r S'=P$.
For the others $z_i s r S'$ alternates from $Q$ at
$i=1$, by the displayed coordinate rules or by
applying $rD s$ successively to $P$. Thus
\eqref{eq:endselect} is $s^\epsilon u z_n$, where
$u$ is the indicated subword product in the dihedral
group.

For the signs use the positive linear functional
$F(a,b,c)=(2k-3)a+b+c$. Put $F_n=F\circ z_n^{-1}$.
Direct substitution gives
\[
        F_n(P)=F_n(Q)=k,\qquad
        F_n(S')=k^2 n-1,\qquad F_n(T)=k+1-k^2 n .
\]
Indeed these formulas hold for $rD$ at $n=1$ and
$F_{n+1}=F_n\circ (rD s)^{-1}$, since
$z_{n+1}=rD s z_n$. In particular $z_n^{-1}$
takes every positive dihedral root to a positive
root. To see the length of $u z_n$, prepend the
letters in a reduced subword for $u$, starting at
its right end. Each step increases length by the
reflection criterion, since the corresponding
dihedral root is positive. On the other hand the
subword in~\eqref{eq:endselect} uses just one extra
letter per step. Thus the increase is exactly
$\ell_{U_0}(u)$.

Let $j=\ell_{U_0}(u)$ and let $\eta$ be $1$ for
a word starting in $rsr$, $-1$ for one starting in
$tst$, and $1$ at the identity. The same calculation
gives
\begin{align*}
 F_n(u^{-1}S')&=k^2 n-1-\eta(k-2)kj,\\
 F_n(u^{-1}T)&=k+1-k^2 n+\eta k^2 j,\\
 F_n(u^{-1}s T)&=1+(k-1)k^2 n+\eta(3-k)k^2 j .
\end{align*}
For example, the successive pairings of $T$ with
the inversion roots of the alternating word are
all $-\eta k/2$, since $P+Q$ is radical. Those
of $S'$ are $\eta(k-2)/2$. Each reflection
changes the value under $F_n$ by the corresponding
multiple of $k$. This gives the first two lines and
$s T=T+k S'$ gives the third.

The first and third lines are positive for $j\le n$.
Hence prepending $s$ adds one letter, the two choices
of $\epsilon$ are distinguished by left descent $s$,
and the choice $\epsilon=1$ excludes descent $t$.
At $\epsilon=0$ the second line is negative precisely
for $j<n$, since a subword of length $n$ must start
in $rsr$. This proves~\eqref{eq:marklength} and
\eqref{eq:markdes} also in the affine cases.
Apply Lemma~\ref{lem:marked} and Theorem~\ref{th:truncate}.
\end{proof}

\begin{example}\label{ex:endG}
In $\widetilde G_2$ let $m_{rs}=3$, $m_{st}=6$
and $L(s)=L(r)=a$. For $n=2$ the words are
$z_2=rtst\,srtst$, $y_2=(srstst)^2$.
The coefficient at $b=3a$ is $-1$. For $n=3$
the coefficient at $b=4a$ is $1$. In general the
edge first occurs at $b=(n+1)a$, although $r$ and
$t$ commute and the other two generators span
a parabolic of order six.
\end{example}

\subsection{Edges with thresholds tending to equality}\label{sub:ratiocuts}

Assume $L(r)=L(s)=a>0$ and $L(t)=b>0$. The
next two formulas detect infinitely many changes
even in a bounded interval of ratios. Write
\[
 \Phi(c)=
 \begin{cases}
  0&c<0,\\
  1&c=0,\\
  v^c+v^{-c}&c>0 .
 \end{cases}
\]
We work in the indicated standard parabolic. All
calculations extend to the ambient group when the
weights extend.

\begin{proposition}\label{prop:ratioabove}
Suppose $m_{st}=2$, $m_{rs}>2$ and $2n+1<m_{rt}$
for some $n\ge1$, allowing infinite exponents.
For $b>a$ and $d=t(rt)^n$ we have
\[
                [C_{st}]C_{sd}C_s
                    =(-1)^n\Phi\big((n+1)a-nb\big).
\]
\end{proposition}
\begin{proof}
Since $d$ lies in the parabolic on $r,t$,
$C_{sd}=C_s C_d$ by triangularity. Every subword
of $sd$ with right descent $s$ gives either $s$
or $st$. Indeed a reduced subword containing $s$
has the form $su$ with $u$ on $r,t$. The only
possible move of $s$ is across an initial $t$.
A first longer braid involving $s$ would require
two $s$'s or an $r$ before $s$. Thus no intermediate
index for the coefficient in question occurs in the
right version of~\eqref{eq:Msimple}. By~\eqref{eq:oddD},
\[
              p_{st,sd}=p_{t,d}
              =v^{-n(a+b)}\sum_{j=0}^n(-1)^j v^{2ja}.
\]
After multiplication by $v^a$ all terms except possibly
the last have strictly negative degree.
\end{proof}

For the next result take
\begin{equation}\label{eq:belowdiagram}
     2\le m_{rs}=m<\infty,\qquad
     m_{rt},m_{st}\in\{4,6,8,\ldots\}\cup\{\infty\}.
\end{equation}
Write $z=w_{\{r,s\}}$. Let $F$ be the alternating word
of length $m-1$ on $r,s$ ending in $s$, so $Fr=z$.
Set $x_j=r$ for odd $j$, $x_j=s$ for even $j$ and
\[
      W_0=F,\qquad Y_j=W_{j-1}t,\qquad W_j=Y_j x_j
                      \qquad(j\ge1).
\]
The words $W_0,Y_j,W_j$ admit no braid moves, so
they are reduced and their last letters are their
only right descents.

\begin{theorem}\label{th:ratiobelow}
Under~\eqref{eq:belowdiagram} let $n\ge2$ and
$0<(n-1)(a-b)<a$. Then
\begin{equation}\label{eq:ratiobelow}
          [C_z]C_{Y_n} C_{x_n}=\Phi\big((n-1)a-nb\big).
\end{equation}
\end{theorem}
\begin{proof}
Put $\delta=a-b$. Write $H(u),T(u)$ for the counts of
letters in $\{r,s\}$ and of $t$, respectively. We first
give the two descent estimates needed in the proof.
Use $M_{u,y}(q)$ for the right simple coefficient of
$C_u$ in $C_y C_q$ when $uq<u<y<yq$.

If $y$ ends in $t$, $q\in\{r,s\}$ and $ut>u$, then
\begin{equation}\label{eq:ratioM}
             \deg M_{u,y}(q)\le\delta
               \quad\text{with strict inequality if }ut\ne y.
\end{equation}
Indeed $p_{u,y}=v^{-b}p_{ut,y}$ by $T_t$ acting on
the right of $C_y$ by $v^b$. In the right version
of~\eqref{eq:Msimple}, an intermediate $w$ ending
in $t$ similarly gives $\deg p_{u,w}\le-b$, while
$\deg M_{w,y}(q)<a$. For $wt>w$ use descending
induction and $\deg p_{u,w}<0$. This proves the
estimate. Interchanging the roles of the two letters
shows also that, if $y$ ends in $q$ and $uq>u$,
then $M_{u,y}(t)=0$ since $b<a$.

For $u\in W_{\{r,s\}}$ and $w$ with both $q,t$
as right descents, put $I=\{q,t\}$. Then $m_{qt}=2p$
is finite with $p\ge2$. Factor $u=u' c$ with $c$
its longest suffix in $W_I$, necessarily $1$ or $q$.
The same descent identity gives
\begin{equation}\label{eq:ratiosuffix}
      p_{u,w}=v^{L(c)-L(w_I)}p_{u'w_I,w},
                       \qquad \deg p_{u,w}<-a.
\end{equation}
In particular this coefficient cannot attain the
maximum possible exponent $H(w)-H(u)$ of $v^a$
when $a,b$ are independent. Indeed the prefactor
decreases that exponent by at least one, and the
upper bound for the last coefficient decreases by
the same amount.

\smallskip
\noindent\emph{An extreme coefficient.}
Temporarily take independent weights $a,b$ with
$0<n\delta<a$. For $u\le w$ let $e(u,w)$ be the
coefficient in $p_{u,w}$ of the monomial
\[
          v^{(H(w)-H(u))a-(T(w)-T(u))b}.
\]
Put $e(u,w)=0$ for incomparable indices or $u>w$.
The bounds of \cite[\S~5.8]{SeriesIV} show
that both exponents here are extreme. In a product
along a Bruhat chain each factor must therefore
attain its own corresponding exponents. This applies
also to $M_{u,y}(q)$ with the bounds for $(u,yq)$,
by~\eqref{eq:Msimple} and bar completion.

First, for every $u\in W_{\{r,s\}}$ and $1\le j\le n$,
\begin{equation}\label{eq:ratioextt}
                 e(u,Y_j)=e(u,W_{j-1}).
\end{equation}
In $C_{W_{j-1}}C_t$ the standard coefficient at $u$
is $v^{-b}p_{u,W_{j-1}}+p_{ut,W_{j-1}}$, and the
second term misses the required exponent of $v^b$
by at least two. Every simple correction with nonzero
coefficient has both $t$ and the last letter of $W_{j-1}$
as right descents, by the vanishing after~\eqref{eq:ratioM}.
Thus~\eqref{eq:ratiosuffix} excludes every correction
from this extreme coefficient.

Next, for $1\le j<n$,
\begin{equation}\label{eq:ratioextq}
                 e(z,W_j)=e(z,Y_j)+e(zx_j,Y_j).
\end{equation}
Indeed the standard coefficient at $z$ in $C_{Y_j}C_{x_j}$
is $v^a p_{z,Y_j}+p_{zx_j,Y_j}$ since $zx_j<z$.
In a correction at $w$ with $z\le w<Y_j$ and
$wx_j<w$, we can again exclude $wt<w$ by
\eqref{eq:ratiosuffix}. Otherwise $w\le W_{j-1}$
by the subword property, and $w\ne W_{j-1}$ by the
last letters. Hence $\deg M_{w,Y_j}(x_j)<\delta$
by~\eqref{eq:ratioM}. If $w=z$, the required exponent
is $-a+j\delta<-\delta$, impossible by bar symmetry.
If $w>z$ and $e(z,w)\ne0$, strict negativity gives
$H(w)-m<T(w)$. Consequently
\[
 H(W_j)-H(w)\ge j-T(w)\ge1 .
\]
The required exponent in $M_{w,Y_j}(x_j)$ is then at
least $(j-T(w))\delta\ge\delta$, again impossible.
This proves~\eqref{eq:ratioextq}.

By~\eqref{eq:ratioextt}, $e(zx_j,Y_j)=e(zx_j,W_{j-1})$.
This is one at $j=1$, and zero for $j>1$ as the required
exponent is $(j-1)\delta>0$. Since $z\not\le W_0$,
the two recursions give
\begin{equation}\label{eq:ratioext}
                 e(z,Y_n)=1 .
\end{equation}

\smallskip
\noindent\emph{Specialization and the simple coefficient.}
Throughout $0<(n-1)\delta<a$, all canonical coefficients
on $[z,Y_n]$ are obtained by evaluation of the preceding
generic expressions. Indeed the exponent bounds there
are $|i|\le n-2$, $|j|\le n$ for $ia+jb$. The sign
of $(i+j)a-j\delta$ is that of $i+j$ when this sum
is nonzero. For $|i+j|=1$ we have $|j|\le n-1$, and
for larger absolute values use $n\delta<2a$. For
$i+j=0$ the sign is fixed too. Thus bar triangularity
on the interval is preserved.

To compute $M_{z,Y_n}(x_n)$, every intermediate $w$
ending in $t$ contributes only negative degrees by
\eqref{eq:ratiosuffix}. Otherwise $w<W_{n-1}$ as
before, so $\deg M_{w,Y_n}(x_n)<\delta$.
Here $\deg p_{z,w}\le-\delta$. Indeed write any
exponent as $(i+j)a-j\delta$ with $|i|\le n-2$,
$|j|\le n-1$. If $i+j=0$ use strict negativity.
For $i+j\le-2$ the degree is less than $-a$.
For $i+j=-1$ the only possible exception is
$(i,j)=(n-2,1-n)$, which would require all the
letters of $W_{n-1}$ in $w$, a contradiction.

It remains to take the nonnegative part of
$v^a p_{z,Y_n}=v^\delta p_{zt,Y_n}$. In the same
bounds for $p_{zt,Y_n}$ the sum $i+j$ is odd by
the parity rule in \cite[\S~5.8]{SeriesIV},
since $\ell(Y_n)-\ell(zt)=2n-3$.
Only the exceptional pair just found can contribute.
Its coefficient is one by~\eqref{eq:ratioext}.
After the shift by $\delta$ the resulting exponent
is $-a+n\delta$, as required.
\end{proof}

\begin{example}\label{ex:ratiocuts}
For $m_{rs}=3$, $m_{st}=4$ and $m_{rt}=\infty$
the cuts in~\eqref{eq:ratiobelow} have $b/a=1-1/n$,
$n\ge2$. For instance $[C_{rsr}]C_{rstrtst}C_r$ is
one at $b/a=2/3$. Each edge occurs at equality and
disappears on the side closer to $b=a$.
The same sequence of ratios occurs when both
exponents at $t$ are infinite. Related numerical
ratios occur as critical values for cells when the
diagram varies in \cite[\S9.3]{GaoXie}. Here the
diagram is fixed and the assertions concern individual
edges. For $m_{rs}=2$,
$m_{rt}=m_{st}=4$ it adds the cuts $1-1/n$ in
type $\widetilde C_2$ to the unbounded sequence
of Theorem~\ref{th:twoeven}.
\end{example}

\begin{corollary}[Three generators]\label{cor:trigraph}
Suppose $|S|=3$. The following are equivalent on
the positive parameter space.
\begin{enumerate}
\item Some finite arrangement gives common canonical columns.
\item Some finite arrangement fixes the labelled simple
multiplication graphs.
\item The system is reducible, the group is finite,
or all simple reflections are conjugate.
\item There are only finitely many classes of positive
integral weights under Geck's equivalence.
\end{enumerate}
If {\rm(3)} fails there is a plane of parameters $a,b>0$
on which infinitely many cuts are necessary even for
the graphs. If every pair generates a finite subgroup,
every $b=ja$, $j\ge1$, is necessary on such a plane.
These obstructions persist in any overgroup containing
the triple as a standard parabolic if the two indicated
weight values can be assigned independently.
\end{corollary}
\begin{proof}
In finite type use Lemma~\ref{lem:sign} for all columns
and products. In the one-class case the order on the
parameter lattice is fixed. Reducible systems are
products of systems of rank at most two, so use the
dihedral formulas and tensor products as in the proof
of Corollary~\ref{cor:RAgraph}.

Otherwise choose a singleton class $\{t\}$ and give
$t$ weight $b$ and the other letters $r,s$ weight $a$.
If $m_{rs}=\infty$, use Theorem~\ref{th:infproducts}
since $t$ cannot commute with both letters.
If $m_{rt}=\infty$ and $m_{rs}<\infty$, apply
Proposition~\ref{prop:ratioabove} for $m_{st}=2$
and Theorem~\ref{th:ratiobelow} otherwise. The same
argument applies with $r,s$ interchanged.

Finally suppose every pair generates a finite subgroup.
Both exponents at $t$ are even. If both exceed two use
Theorem~\ref{th:twoeven}. If one is two, the triangle
inequality for an infinite Coxeter group gives
\eqref{eq:endrels} after relabelling, and we use
Theorem~\ref{th:endeven}. The two formulas account for
$j\ge2$, and Example~\ref{ex:increasingedge} gives $j=1$.
In each case a cone meeting both open sides near an
omitted cut has neither constant edges nor common
Laurent columns, by the argument of
Theorem~\ref{th:infproducts}. Restriction proves the
last assertion.

For {\rm(4)} in finite type apply
\cite[Proposition~2.14 and Corollary~3.6]{Gcompute}.
For an infinite dihedral factor apply the argument
of \cite[Example~2.12]{Gcompute} to the formulas
in Section~\ref{sub:parind}. Indeed every column and
simple coefficient through a fixed length agrees with
that in an even finite dihedral group whose braid is
longer than the lengths in question. The same
lexicographic order works on one whole side of equality,
the opposite order on the other, and scaling on the ray.
In the one-class case use scaling. This gives
{\rm(4)} under {\rm(3)}. In the remaining cases
the indicated sequences give infinitely many distinct
graphs already at integral parameters. In the case
of~\eqref{eq:ratiobelow}, take $b/a=1-1/n$ and
distinguish it from every $1-1/k$ with $k>n$
by the edge for $n$. For Proposition~\ref{prop:ratioabove}
use $1+1/n$ and the edge for $k>n$. Since the
support of every simple product is preserved under
Geck's equivalence, {\rm(4)} fails.
\end{proof}

In particular these failures for $\widetilde C_2$
and $\widetilde G_2$ coexist with a finite arrangement
for all three preorders, as will follow from
Section~\ref{sec:aff}. Taking transitive closure can
therefore lose infinitely many of the comparisons
required to describe single edges.

\subsection{Unbounded thresholds in affine types B and C}\label{sub:affBCcuts}

The interval for $(m,2p)=(4,4)$ in
Theorem~\ref{th:endeven} extends to longer diagrams.
We will need a test for uniqueness of a reduced
subword. Scan an expression from the left, taking
a letter exactly when it is a left descent of the
remaining target, then removing it from that target
by left multiplication. There is also the reverse
scan using right descents. These are the two greedy
choices, as for the complements of greedy facets in
finite type \cite[\S4.2, Lemmas~4.10--4.11]{PilaudStump}.
The exchange argument below works in arbitrary type.

\begin{lemma}\label{lem:bothgreedy}
If a word contains a reduced subword for $w$, the
two scans produce reduced subwords for $w$. If the
positions agree, this subword is unique.
\end{lemma}
\begin{proof}
Take any reduced subword for $w$. To make it agree
with the left scan, consider the first difference.
The scan takes the current letter and the subword
skips it, since a letter taken by the subword is
necessarily a left descent of the remaining target.
By exchange we may take this letter and drop one
later letter of the subword, keeping a reduced word
for the same target. Repetition proves the first
assertion, also in reverse. The last exchange, if
there is one, gives a subword differing from the
left scan by replacing a single earlier position
by a later one. Such a subword is impossible when
the left scan is also the right scan, since the
reverse scan would have taken the later position.
\end{proof}

Let $N\ge2$. In $\widetilde C_N$ use the notation
of Section~\ref{sub:supportinput}. In
$\widetilde B_{N+1}$ write
$s_0,\ldots,s_{N-1}$ for the chain with a four
at $s_0,s_1$ and threes on all subsequent edges.
Its two final neighbors $u,u'$ are attached to
$s_{N-1}$ by threes and commute with each other.
In both types put $t=s_0$, $s=s_1$ and
\[
  R=s_2\cdots s_{N-1}\,D\,s_{N-1}\cdots s_2,\qquad
  D=\begin{cases}
      s_N&\text{in }\widetilde C_N,\\
      u u'&\text{in }\widetilde B_{N+1}.
     \end{cases}
\]
The two strings flanking $D$ are empty for $N=2$.

\begin{theorem}\label{th:affBCcuts}
At positive parameters $b=L(t)$, $a=L(s)$, set
\[
        Z_j=R t(sR t)^{j-1},\qquad
        Y_j=(sR s t)^j                    \qquad(j\ge1).
\]
In both types
\begin{equation}\label{eq:affBCcuts}
 [C_{Z_j}] C_t C_{Y_j}=(-1)^{j-1}
 \begin{cases}
  0& b<(j+1)a,\\
  1& b=(j+1)a,\\
  v^{b-(j+1)a}+v^{(j+1)a-b}& b>(j+1)a.
 \end{cases}
\end{equation}
In $\widetilde C_N$ the far end weight is arbitrary
and diagram reversal gives the same conclusion at
the other end.
\end{theorem}

\begin{proof}
Use the $\widetilde C_2$ generators $t,s,r$ with
$m_{ts}=m_{sr}=4$ and $m_{rt}=2$. We prove the
properties needed for substitution of $R$ for $r$.
In type C the fundamental alcove has
$1/2>x_1>\cdots>x_N>0$. In type B it has
$1/2>x_1>\cdots>x_N>|x_{N+1}|$.
This is the standard type B realization in the
coordinates $y_i=1/2-x_{N+2-i}$, where
$y_1>\cdots>y_{N+1}>0$ and $y_1+y_2<1$.
The two fork reflections interchange the last
two $x$-coordinates, one also changing both signs.
Thus $t,s,R$ act on $x_1,x_2$ by
$x_1\mapsto1-x_1$, interchange, and
$x_2\mapsto-x_2$. In type B, $R$ also negates
$x_{N+1}$. Everything else is fixed. This defines
an embedding $\iota$ of $\widetilde C_2$, since
the extra sign depends only on the parity of
the number of $r$'s.

A reduced word in this subgroup expands to a reduced
word in the ambient group. In fact, by the gallery
criterion of Section~\ref{sub:affinput}, the $r$-steps
of the original word cross distinct walls $x_i=k$
with $i=1,2$ and $k\in\Z$. Before applying the
preceding prefix, the expansion $R$ crosses the
walls $x_2\pm x_h=0$ for $3\le h\le N$, also
$x_2=0$ in type C or the two walls
$x_2\pm x_{N+1}=0$ in type B. This follows by
moving the second coordinate to the end of the
chain and back. Thus the expanded crossing at
$x_i=k$ uses both $x_i\pm x_h=k$ for every
additional coordinate, together with $x_i=k$ in
type C. All are distinct, and disjoint from the
other crossings, which involve a half-integral
coordinate wall or a wall $x_1\pm x_2=k$.
Consequently
\begin{equation}\label{eq:expansionlength}
 \ell(\iota w)=\ell(w)+\big(\ell(R)-1\big)m_r(w).
\end{equation}
In particular left and right descent tests at $s,t$
are unchanged.

When $r$ is a left descent of $w$, the full block
$R$ is a reduced prefix of $\iota w$. Otherwise
no letter of this block is a left descent of $\iota w$.
Indeed the second coordinate of the image alcove
is then positive, being an integer plus or minus
one of the first two coordinates in the fundamental
alcove. Thus it exceeds the remaining chain
coordinates, including $|x_{N+1}|$ in type B.
All the inequalities for the letters of $R$ hold.
The right-hand assertion follows by inversion.

It follows that both scans of Lemma~\ref{lem:bothgreedy}
take or skip a whole $R$ exactly as they would the
single letter $r$ before expansion. In
Theorem~\ref{th:endeven}, $z_j$ has a unique
reduced subword in $y_j$. Hence the expanded
mandatory positions are the unique reduced subword
for $Z_j$ in $Y_j$.

Keep the optional positions in~\eqref{eq:endselect}
and their auxiliary labels from the case $(4,4)$
of that proof. Each subword retaining the mandatory
positions has $r$-count $j$ as a group element.
Indeed one may reduce its auxiliary word to a
reduced subword. The corresponding selection gives
the same element by~\eqref{eq:marklength} and is
reduced with all $j$ occurrences of $r$. Thus
\eqref{eq:expansionlength} adds the same length to
every such element, including $z_j$. Injectivity
and the descent tests transfer both
\eqref{eq:marklength} and~\eqref{eq:markdes} to
the expanded expressions. Lemma~\ref{lem:marked}
and Theorem~\ref{th:truncate} now give
\eqref{eq:affBCcuts}.
\end{proof}

\begin{example}\label{ex:affBCcuts}
In type $\widetilde C_3$ use digits for the indices
of the simple reflections. For $j=2$ the edge has
\[
 Z_2=2320\,12320,\qquad Y_2=(123210)^2,\qquad
  [C_{Z_2}]C_0C_{Y_2}=-1\quad\text{when } b=3a .
\]
In type $\widetilde B_3$ the same coefficient occurs
for $Z_2=u u' t s u u' t$ and $Y_2=(s u u' s t)^2$.
\end{example}

\subsection{A marked interval in affine type F}\label{sub:affFcuts}

For $\widetilde F_4$ number the chain $0,1,2,3,4$,
with the four between $2$ and $3$. Use digits for
indices of simple reflections and put
\[
 L(0)=L(1)=L(2)=a>0,\qquad L(3)=L(4)=b>0.
\]
Define $Y',Y$ by
\[
   Y'=101\underline{2}324321,\qquad
   Y=Y'\,23\underline{2}432 .
\]
Deleting the underlined positions gives the mandatory
words $Z'=101324321$ and $Z=Z'\,23432$, respectively.
For $h=2j+\epsilon\ge1$, $\epsilon\in\{0,1\}$, set
$Y_h=Y^j(Y')^\epsilon$, $Z_h=Z^j(Z')^\epsilon$.

\begin{theorem}\label{th:affFcuts}
All these expressions are reduced. For each $h\ge1$
one has
\begin{equation}\label{eq:affFcuts}
 [C_{Z_h}]C_3 C_{Y_h}=(-1)^{h-1}
 \begin{cases}
  0& b<ha,\\
  1& b=ha,\\
  v^{b-ha}+v^{ha-b}& b>ha .
 \end{cases}
\end{equation}
\end{theorem}

\begin{proof}
We use the crystallographic realization of
Section~\ref{sub:affinput}. Its simple affine roots
are given, for $x\in\mathbb R^4$, by
\[
 \begin{aligned}
   \alpha_0&=1-x_1-x_2,& \alpha_1&=x_2-x_3,\\
   \alpha_2&=x_3-x_4,& \alpha_3&=x_4,\\
   \alpha_4&=\tfrac12(x_1-x_2-x_3-x_4).
 \end{aligned}
\]
The action on these functions is $w\alpha=\alpha\circ w^{-1}$.
The positive finite roots are $x_i\pm x_j$ with $i<j$,
the $x_i$ and all $(x_1\pm x_2\pm x_3\pm x_4)/2$.
Applying the simple reflections gives
\[
 Yx=(1+x_1,x_2,1+x_3,x_4),\qquad
 Zx=(1+x_3,x_2,1-x_4,-x_1).
\]
Thus $Y$ and $Z^3$ translate by $(1,0,1,0)$ and
$(2,0,2,-2)$. The three lists of finite roots
contribute $10+2+4=16$ and $24+6+12=42$
to their lengths. The same length formula applies
to all positive powers, so the indicated prefixes
$Y_h,Z_h$ are reduced.

The three long affine roots
\begin{align*}
 P&=\alpha_0+\alpha_1+\alpha_2=1-x_1-x_4,\\
 Q&=\alpha_1+\alpha_2+2\alpha_3+2\alpha_4=x_1-x_3,\\
 R&=\alpha_2+2\alpha_3=x_3+x_4
\end{align*}
are simple roots for a subgroup $U$ of type
$\widetilde A_2$, as seen in the three coordinates
$x_1,x_3,-x_4$. Write $s_P,s_Q,s_R$ for their
reflections. In the first copy of $Y$ the mandatory
prefixes before the optional positions take $\alpha_2$
to $P,Q$ respectively, since
\[
             (101)\alpha_2=P,\qquad
             (10132432123)\alpha_2=Q .
\]
Both $Z$ and $Z'$ take $(P,Q,R)$ to $(R,P,Q)$.
Hence the successive optional reflections conjugated
by the preceding mandatory prefixes follow the
periodic list
\[
                  s_P,\ s_Q,\ s_R,\ s_P,\ s_Q,\ s_R,\ldots .
\]
Write $f_h$ for the product of the first $h$ letters.
It is reduced by Speyer's theorem on Coxeter words.
Each selection is $u Z_h$ with $u$ the corresponding
subword product in this list.

Consider an optional position, with mandatory prefix
$A$ and mandatory suffix $B$, so $Z_h=AB$.
Both $A\alpha_2$ and $B^{-1}\alpha_2=Z_h^{-1}A\alpha_2$
belong to $\{P,Q,R\}$. Thus both scans of
Lemma~\ref{lem:bothgreedy} omit this position when
seeking $Z_h$ in $Y_h$. All mandatory positions
are taken because their word is reduced. This
gives uniqueness.

The map $Z_h^{-1}$ permutes $P,Q,R$, so carries
every positive root of $U$ to a positive root of
the ambient system. For a reduced selected subword
of $u$ prepend its reflections to $Z_h$, starting
at the right. Every step increases ambient length
by the reflection criterion in Section~\ref{sub:weight}.
The selected expression itself uses only
$\ell(Z_h)+\ell_U(u)$ letters. The increase is
therefore exactly $\ell_U(u)$. Any selection reduces
to a subword giving the same $u$, proving both rules
of~\eqref{eq:marklength}.

For the descent test let $E$ take the coefficient
of $\alpha_2$ in an affine root and put $E_h=E\circ Z_h^{-1}$.
All of $P,Q,R$ have $E_h$-value one. Directly
\[
 Z^{-1}\alpha_3=\alpha_3-Q-R,\qquad
 (Z')^{-1}\alpha_3=\alpha_4-Q,
           \qquad E_h(\alpha_3)=-h .
\]
Applying any one of $s_P,s_Q,s_R$ to a short
root changes its $E_h$-value by at most one.
Indeed the inner product of its linear part with
a long root is $0$ or $\pm1$, and long roots have
squared length two. Consequently for $u<f_h$,
\[
        E\big((uZ_h)^{-1}\alpha_3\big)
                    \le -h+\ell_U(u)<0.
\]
This makes $3$ a left descent. At $f_h$ it is not,
since $Y_h^{-1}\alpha_3$ is $\alpha_3$ for even
$h$ and $\alpha_4$ for odd $h$.

By the first part of Lemma~\ref{lem:marked} the
canonical coefficient matrix on this interval is
that on $[1,f_h]$ with equal weight $a$. The set
of rows with descent $3$ omits only the top.
Hence $q^3_{Z_h,Y_h}$ is the negative of the
$(1,f_h)$ entry of the inverse matrix. The sign
character as in the proof of Lemma~\ref{lem:marked}
gives $q^3_{Z_h,Y_h}=(-1)^{h-1}v^{-ha}$. The
count on $\{3,4\}$ is fixed, so
Theorem~\ref{th:truncate} proves~\eqref{eq:affFcuts}.
\end{proof}

\begin{example}\label{ex:affFcuts}
At $h=4$ the auxiliary word is $s_P s_Q s_R s_P$.
Selecting just the first and fourth optional letters
gives $Z_4$ itself. Its reduced subword in $Y_4$
still consists precisely of the mandatory letters.
The edge coefficient at $b=4a$ is $-1$.
\end{example}

\subsection{Paths and branches beyond finite type}\label{sub:mixedpaths}

We give two further applications of
Theorem~\ref{th:endeven}. In the diagrams below the
edge from $0=t$ to $1=s$ has label four. Continue
from $1$ by a path $1,2,\ldots,k$ with labels three.
For $k=1$ this is just the vertex $1$. Complete the
diagram in one of the following ways.
\begin{enumerate}
\item For $k\ge2$, attach a last vertex $v$ to $k$
by an edge with label $d\ge5$.
\item For $k\ge1$, attach two vertices $u,v$ to $k$
by edges with label three, and join $u,v$ by an edge
with label $d\ge3$.
\end{enumerate}
In each case $d=\infty$ is allowed and unmentioned
pairs commute. Set
\[
 P=2\cdots k,\qquad
 D=\begin{cases}
 v&\text{in (1)},\\
 u v u&\text{in (2)},
 \end{cases}
 \qquad R=P D P^{-1}.
\]
Here $P$ is empty for $k=1$ and $P^{-1}$ denotes
the reversed word.

\begin{theorem}\label{th:mixedpaths}
Let $a=L(s)$, $b=L(t)$ at any positive weights.
Then $Z_j=R t(sR t)^{j-1}$ and $Y_j=(sR s t)^j$
are reduced and satisfy
\[
           [C_{Z_j}]C_t C_{Y_j}
                      =(-1)^{j-1}\Phi\big(b-(j+1)a\big)
                            \qquad(j\ge1).
\]
\end{theorem}

\begin{proof}
Write $\kappa=2\cos(\pi/d)$, taking $\kappa=2$
for infinite $d$. In the geometric representation put
\[
 (\lambda,\gamma)=
 \begin{cases}
   (\kappa,\alpha_v)&\text{in (1)},\\
   (1+\kappa,\kappa\alpha_u+\alpha_v)&\text{in (2)}.
 \end{cases}
\]
Then $D$ is the reflection of $\gamma$, and $R$ that
of the unit root
\[
             \beta=P\gamma
                    =\lambda\sum_{i=2}^{k}\alpha_i+\gamma .
\]
This root is orthogonal to $\alpha_t$ and has inner
product $-\lambda/2$ with $\alpha_s$. Consequently
$t,s,R$ give an embedded rank-three Coxeter group,
with exponents $m_{tR}=2$, $m_{ts}=4$ and
$m_{sR}=d$ in (1) or $m_{sR}=\infty$ in (2).
Indeed the three roots are independent and satisfy
the geometric representation conditions, including
the allowed inner product at most $-1$ for an infinite
bond \cite[\S2.1 and Proposition~2.1]{HL}. The
reflections satisfy the finite relations in the ambient
space, and their action on the span of the three roots
is faithful for this Coxeter presentation. Signs of
roots on this span are preserved under inclusion,
so descent tests at the simple letters $s,t$ agree.

In Theorem~\ref{th:endeven} use $p=2$ and the strict
case of~\eqref{eq:endrels}. With $r$ replaced by $R$
the selections~\eqref{eq:endselect} have the form
\begin{equation}\label{eq:tailselection}
       s^\epsilon R s^{e_1}t\prod_{i=2}^j sR s^{e_i}t .
\end{equation}
All these words are reduced in the three-generator
system. For an infinite exponent between $s$ and $R$
the same argument applies, since the extra descent
that would require the full braid on this pair is
impossible. We prove that all words remain reduced
after expanding each $R$. Only roots crossed within
the copies of $R$ need checking, by the root criterion
and the agreement of signs on the three-dimensional
span.

Use the basis consisting of $\alpha_t/\sqrt2$,
$\alpha_s$ and the remaining simple roots. Write
a vector as $A\alpha_t/\sqrt2+B\alpha_s+\eta$,
where $\eta$ uses the remaining roots. Set
\[
        C=-2(\alpha_s,\eta),\qquad E=2(\beta,\eta).
\]
Thus $C$ is the coefficient at $2$ for $k\ge2$,
and the sum of the coefficients at $u,v$ for $k=1$.
When $\eta$ has nonnegative coordinates,
\begin{equation}\label{eq:taillinear}
                     E\le\lambda C .
\end{equation}
Indeed for $k\ge2$ the values of $2(\beta,\alpha_i)$
on $2,\ldots,k$ are $\lambda,0,\ldots,0$. On $v$
in (1) the value is $2-\kappa^2$. On $u,v$ in (2)
the values are $\kappa-\lambda,2-\kappa^2-\lambda$.
For $k=1$ they are $\kappa,2-\kappa^2$.
These give~\eqref{eq:taillinear} in each case.

Each inversion root in the displayed expansion of $R$
has $A=B=0$, nonnegative $\eta$ and $C>0$.
For the path $P$ the roots are
$\sigma_i=\alpha_2+\cdots+\alpha_i$, $2\le i\le k$.
For $D$ take the images under $P$ of its inversion
roots. In (1) this gives $\beta$. In (2) each positive
root crossed in $u v u$ has positive sum of its
$u,v$ coordinates. When $k\ge2$ this sum becomes
the coefficient at $2$ after applying $P$. For
$P^{-1}$ the roots are $-R\sigma_i=\lambda\beta-\sigma_i$
in reverse order, and $C=\lambda^2-1>0$.

We claim both $R s^e t s$, $e=0,1$, preserve the
conditions
\[
         A\ge B\ge0,\qquad \eta\ge0,\qquad
                       C\ge B,\quad C>0 ,
\]
where the inequality on $\eta$ is coordinatewise.
Indeed the new coordinates are
\[
 \begin{aligned}
 A'&=A+2(C-B),\\
 B'&=\begin{cases}
       A+C-B&e=0,\\
       2C-B&e=1,
     \end{cases}\\
 \eta'&=\eta+(\lambda B'-E)\beta .
 \end{aligned}
\]
Here $A'\ge B'\ge C$ and $\lambda B'-E\ge0$
by~\eqref{eq:taillinear}. Thus
$C'=C+\lambda(\lambda B'-E)\ge B'$ since
$\lambda^2\ge1$. The preceding prefix of any copy
of $R$ in~\eqref{eq:tailselection} consists of an
initial $s^\epsilon$ followed by a sequence of these
operators. The initial $s^\epsilon$ acts last on
roots and leaves $C$ unchanged. This proves positivity
of every root needed for reducedness.

Finally, both scans of Lemma~\ref{lem:bothgreedy}
omit the optional positions, since the tests there
are at $s$ and agree with those for the unique
mandatory subword in the rank-three system.
They take every mandatory position because $Z_j$
is reduced. The selections therefore satisfy the
hypotheses of Lemma~\ref{lem:marked}, using exactly
the labels from the strict case in
Theorem~\ref{th:endeven}. Indeed they are distinct
by the embedding, their lengths increase by the
same $j(\ell(R)-1)$ upon expansion, and descent
at $t$ is unchanged. Apply Theorem~\ref{th:truncate}.
\end{proof}

\begin{example}\label{ex:mixedpaths}
For the paths with successive edge labels $(4,3,5)$
and $(4,3,3,5)$ one uses $R=232$ and $R=23432$,
respectively. If instead the vertices $1,2,3$
form a triangle with exponents $3,3,d$ at
$12,13,23$, use $R=232$ for every $d\ge3$.
Here even the triangle on $1,2,3$ is infinite,
although its three generators are conjugate.
\end{example}

\subsection{The alternating four-cycle}\label{sub:cyclecuts}

Number the vertices cyclically $0,1,2,3$, with
\[
          m_{01}=m_{23}=3,\qquad
          m_{12}=m_{30}=4,\qquad m_{02}=m_{13}=2.
\]
Let $\tau$ be the diagram automorphism interchanging
$0,1$ and also $2,3$. Set $D=03103$. For $h\ge1$
and a binary sequence $e=(e_1,\ldots,e_h)$ define
\begin{equation}\label{eq:cycleword}
       W(e)=\left(\prod_{i=1}^{h-1}\tau^{i-1}(3^{e_i}D)\right)
                            \tau^{h-1}(3^{e_h}0).
\end{equation}
Here $3^0$ means omission and $3^1$ is the single
letter $3$. Write $Z_h,Y_h$ for the all-zero and
all-one choices.

\begin{theorem}\label{th:cyclecuts}
At $b=L(0)=L(1)>0$ and $a=L(2)=L(3)>0$ we have
\[
            [C_{Z_h}] C_0 C_{Y_h}
                           =(-1)^{h-1}\Phi(b-ha).
\]
\end{theorem}
\begin{proof}
Use coordinates $(A,B,C,D')$ in the basis
$\alpha_0/\sqrt2,\alpha_1/\sqrt2,\alpha_2,\alpha_3$.
For the maps $G_e=3^e D\tau$ the simple reflection
formulas give
\[
 G_e(A,B,C,D')
   =\big(A-2C+6D',\,B-2C+4D',\,D',\,F_e\big),
 \quad
 \begin{cases}
 F_0=A-C+2D',\\
 F_1=-C+5D'.
 \end{cases}
\]
Both maps preserve the cone $A,B\ge0$, $D'\ge C\ge0$.
The blocks $3^eD$ are reduced. Indeed from $03103$
and $303103$ one can only interchange the adjacent
$3,1$, obtaining $01303$ and $301303$ respectively.
There is no cancellation or further braid.
Their inversion roots have $C=0$, as do the roots
for the terminal blocks $3^e0$. Thus every root
crossed in~\eqref{eq:cycleword} is positive, since
it comes from such a block by applying a product of
the $G_e$. All selections are reduced.

One can recover $e_1$ by left descent at $3$, since
prepending $3$ in the case $e_1=0$ gives another
reduced selection. Stripping the first block and
applying $\tau$ recovers all subsequent choices in
the same way. Hence all selections are distinct.
In seeking $Z_h$ inside $Y_h$, the left scan omits
each optional position by the same test. The right
scan also omits it, since the preceding mandatory
prefix takes the simple root there to
$G_0^{i-1}\alpha_3$, which is positive by the cone
calculation. Both scans take the remaining letters.
Lemma~\ref{lem:bothgreedy} proves uniqueness.

For descent at $0$, the first block with $e_1=0$
starts in $0$. When $e_1=1$ and $h>1$, the identity
$G_1^{-1}\alpha_0=\alpha_0$ reduces the test to
the shorter sequence. In fact the word acts by
$G_1$ followed on the right by the untwisted suffix
and a final $\tau$, which preserves root signs.
The terminal word $30$ has no descent $0$.
Thus $0$ is a left descent precisely for the proper
selections. Give each optional position a different
generator in a free product of $h$ groups of order two.
The first part of Lemma~\ref{lem:marked} applies,
and the same inverse entry at the identity as in
Theorem~\ref{th:affFcuts} gives
$q^0_{Z_h,Y_h}=(-1)^{h-1}v^{-ha}$. Use
Theorem~\ref{th:truncate} with the count on $\{0,1\}$.
\end{proof}

\begin{example}\label{ex:cyclecuts}
For $h=3$ the words are $Z_3=03103\,12012\,0$
and $Y_3=303103\,212012\,30$. Exactly seven of
the eight selections have left descent $0$.
At $b=3a$ the coefficient in the theorem is one.
\end{example}

\subsection{Classification of the finite arrangements for simple products}
\label{sub:allgraphs}

\begin{theorem}\label{th:allgraphs}
For any Coxeter system of finite rank the following
conditions on positive parameters are equivalent.
\begin{enumerate}
\item A finite arrangement gives common canonical columns.
\item A finite arrangement fixes the labelled simple
multiplication graphs.
\item Every irreducible component is finite, has rank
two, or has just one class of simple reflections.
\item Geck's equivalence has only finitely many classes
of positive integral weights.
\end{enumerate}
The same equivalence holds if in either or both of
{\rm(1)} and {\rm(2)} the positive domain is replaced
by the full space of ordered weights.
\end{theorem}

\begin{proof}
This settles the finiteness question for affine Weyl
groups suggested by the closing observation in
\cite[\S2]{Gcompute}. Assume {\rm(3)}. For finite
components use Lemma~\ref{lem:sign} on all columns and
all simple products. On a one-class component the sign
of its sole parameter fixes the order on its image,
including the case of the zero image. On an infinite
dihedral component use the positive formulas of
Section~\ref{sub:parind} after sign changes whenever
both parameters are nonzero. If one vanishes, the
remaining sign again fixes the order on the image.
Thus coordinates and the comparisons of absolute
values suffice on each infinite dihedral component.
The sign isomorphism of Section~\ref{sub:weight} changes
each basis vector by a fixed sign on a given facet.
Taking tensor products of the columns and acting
by each simple generator in its own component gives
{\rm(1)} and {\rm(2)} for all ordered weights.
Restriction to positive weights gives the original
conditions.

For positive integral weights the same argument gives
{\rm(4)}. Indeed in a direct product the canonical
lower monomials multiply and each nontrivial lower
simple coefficient comes from just one factor.
For a finite factor take all comparisons in Geck's
definition, a finite list. For infinite dihedral factors
use the comparison in the proof of
Corollary~\ref{cor:trigraph}. On each resulting facet
the parameter lattice
modulo its equalities admits a generic real order
realizing all these strict signs. Every integral weight
on the facet is directly equivalent to every other
through that order.

Conversely suppose an infinite irreducible component
of rank at least three has more than one class.
We work inside this component. Call an edge mixed
if its two vertices are not conjugate in the ambient
system. Thus its label is even or infinite. In the
following argument each chosen subdiagram is induced.
Each obstruction gives infinitely many distinct cuts
for simple edges as the ratio of two positive
weights varies, and rules out (1) as well as (2) by
the argument of Theorem~\ref{th:infproducts}.
Weight assignments on the subdiagrams will be constant
on ambient classes, so they extend by assigning the
remaining classes either value. In particular we
apply the fixed-count calculation in the indicated
parabolic before restricting its parameters by any
further conjugacies in the ambient system. Infinitely
many distinct integral edge supports also rule out
{\rm(4)}, by the same reasoning as in
Corollary~\ref{cor:trigraph}.

Choose a mixed edge. Any connected triple containing
it gives the obstruction by Corollary~\ref{cor:trigraph}
if the triple is infinite. Indeed the triple meets at
least two ambient classes. If it meets exactly two,
one of them occurs only once and can serve as the
singleton class in that proof. Thus we may assume
every such triple is finite, for every mixed edge.
By the spherical triangle criterion in
Section~\ref{sub:weight}, every mixed edge now has
label four. Any further neighbor at either end joins
it by a three and commutes with the opposite end.

Suppose first that a mixed edge has a terminal
vertex. Follow this edge and continue along the
path of threes until a branch or an edge of another
label occurs. If neither occurs, the component has
finite type B, which is impossible. All earlier
vertices have exhausted their incident edges, so
the new neighbors have no extra edges back to
the earlier path. If a new edge has label $d\ge4$,
take just that edge and the path so far. For $d=4$
this is affine type C, covered by
Theorem~\ref{th:affBCcuts}. For $d\ge5$ use
case (1) of Theorem~\ref{th:mixedpaths}. If a branch has
two further neighbors both joined by threes, take
them with the path. If they commute, the result
is affine type B. Otherwise use
case (2) of Theorem~\ref{th:mixedpaths}. These formulas
require only different weights on the initial mixed
edge. In particular any ambient identification at
the far end of a path is harmless.

Finally let $t,s$ be the ends of a mixed edge
with neighbors on both sides. If either has two
further neighbors the preceding branch argument
applies to those four vertices. Thus $t,s$ have
degree two. Denote their further neighbors by
$u,v$ respectively. These are distinct and
belong to the classes of $t,s$ respectively.
If joined to each other, their edge is mixed,
hence has label four. This gives
Theorem~\ref{th:cyclecuts}. Otherwise the four
vertices form finite type $F_4$. There must be
an additional neighbor $q$ at one end of this
path, say at $u$. If $m_{qu}\ge4$, the path
$s,t,u,q$ has already been treated. If $m_{qu}=3$,
then $q$ is conjugate to $t$. An edge from $q$
to $v$ would be mixed and the path $t,s,v,q$
would have labels $4,3,4$, again giving the
obstruction. With no such edge the five vertices
are of type $\widetilde F_4$, covered by
Theorem~\ref{th:affFcuts}. This exhausts the
possibilities.
\end{proof}

\begin{corollary}[Accumulation at equal positive weights]\label{cor:localgraph}
Suppose an irreducible component of rank at least
three contains either of the following configurations.
\begin{enumerate}
\item An infinite edge between nonconjugate generators.
\item A generator joined by mixed edges to two neighbors
whose product has finite order.
\end{enumerate}
Here mixed refers to nonconjugacy in the ambient group.
In every real neighbourhood of the all-one weight, no
finite arrangement fixes the labelled multiplication
graphs or gives common canonical columns. In particular
this holds in every right-angled system having a
component of rank at least three.
\end{corollary}

\begin{proof}
In (2), give both neighbors the same weight and apply
Theorem~\ref{th:ratiobelow}. The cuts $b/a=1-1/n$
tend to equality. In (1), if either endpoint has a
conjugate among the other simple generators, let
$r$ be that endpoint, $t$ the other, and choose a
neighbor $s$ of $r$ on a finite odd edge. If $s,t$
do not commute use (2). Otherwise use
Proposition~\ref{prop:ratioabove}, with cuts
$b/a=1+1/n$.

It remains to consider two singleton classes $r,t$
with $m_{rt}=\infty$. Choose a third generator $s$
adjacent to at least one of them. If it commutes
with one endpoint, the same proposition applies
after relabelling. Otherwise we may assign
independent weights $a=L(s)$, $b=L(t)>c=L(r)>0$.
Take $d=t(rt)^n$. Since $s$ commutes with neither
letter, the only element below $sd$ with right descent
$s$ is $s$ itself. As in the proof of
Proposition~\ref{prop:ratioabove}, we have
\[
   p_{s,sd}=p_{1,d}
         =v^{-b-n(b+c)}\sum_{j=0}^n(-1)^j v^{2jc}.
\]
Consequently $[C_s]C_{sd}C_s$ is nonzero precisely
when $a\ge b+n(b-c)$. The distinct hyperplanes
of equality all meet every neighbourhood in the
region $b>c$. Indeed set $b=1$, $c=1-\epsilon$
and $a=1+n\epsilon$ for sufficiently small
$\epsilon>0$. Thus no finite arrangement suffices
in any of the cases, using the same generic
restriction argument as in Theorem~\ref{th:infproducts}.
\end{proof}

\begin{example}\leavevmode\label{ex:localgraph}
In the free product of three groups of order two
fix $a>b>0$. For $n>(a-b)/b$ the preceding edge
changes at
$c=b-(a-b)/n$. Thus the required hyperplanes
accumulate even at the point with $b=c<a$.
\end{example}

\begin{corollary}\label{cor:graphintegers}
Suppose an infinite irreducible component of rank
at least three has at least two simple classes.
If there is no infinite edge between different
classes in this component, then there is a plane
of two positive weights $a,b$ on which every
$b=ja$, $j\ge1$, is required for the simple graphs.
\end{corollary}
\begin{proof}
In the rank-three step of Theorem~\ref{th:allgraphs}
an infinite pair now consists of two conjugate
generators. Apply~\eqref{eq:everycut} in the triple,
giving that pair weight $a$ and the third generator
weight $b$. For triples with finite exponents use
Corollary~\ref{cor:trigraph}. In the remaining
diagrams apply Theorems~\ref{th:affBCcuts},
\ref{th:affFcuts}, \ref{th:mixedpaths}
and~\ref{th:cyclecuts} as appropriate, adjoining
the cut $a=b$ along the same mixed edge by
Example~\ref{ex:increasingedge} when necessary.
\end{proof}

\subsection{One-sided and two-sided preorders in type
\texorpdfstring{$F_4$}{F4}}\label{sub:Fjump}

The extra tests for the one-sided preorders in
\cite[Theorem~5.20]{SeriesIV} can be necessary even in
finite type. The parameter $b=3a$ already occurs among
the cuts in Geck's calculation
\cite[Lemmas~4.2--4.3]{Gcompute}. We exhibit the
comparison it separates and determine its value on
the cut itself.

\begin{theorem}\label{th:Fjump}
In type $F_4$ write words in the numbering of
Section~\ref{sec:pre}, and put
\[
 u=321323,\quad x=u4,\quad y=4u4,\quad d=343,\quad w=y3 .
\]
In the chamber $b>2a>0$ one has
\begin{equation}\label{eq:Fcompare}
        d\le_L x\quad\Longleftrightarrow\quad b\le 3a
          \quad\Longleftrightarrow\quad d\le_R x^{-1}.
\end{equation}
These equivalences persist in every Coxeter system
containing this standard parabolic with the indicated
weights. In $F_4$ the three partitions and the two-sided
preorder are constant on the entire chamber, and
$w\sim_L d$. Put $U=v^a$, $V=v^b$. Use superscripts
$-$ and $+$ for any two generic orders in the chamber
with $b<3a$ and $b>3a$, respectively. The transport
from $-$ to $+$ on the left cell of $d$ takes
\begin{equation}\label{eq:Ftransport}
 c_w^-\longmapsto c_w^+ +(U^3 V^{-1}+U^{-3}V)c_d^+,
             \qquad c_d^-\longmapsto c_d^+,
\end{equation}
where lower case denotes images in the cell module.
\end{theorem}

\begin{proof}
The partitions and two-sided order
are given by Geck's results recalled in Section~\ref{sec:pre}.
We first compute the simple products at $y$. Set
$D=U^{-1}-U$. In the parabolic on $1,2,3$ we have
$u=g_3$ with the indexing in Section~\ref{sub:supportinput}
reversed. Equation~\eqref{eq:BonPi} gives
\[
 C_u=T_{121}^{-1}(T_3+V^{-1})(T_{232}+V^{-1})
                                (T_{12321}+V^{-1}).
\]
Each of the three nonconstant terms contributes one
letter $3$ when selected. The three inverse light
generators on the left preserve that count. Thus only
the all-scalar choice can contribute to $\tau(C_u)$.
Expanding $T_{121}^{-1}$ by the quadratic relation gives
$\tau(C_u)=V^{-3}(D^3+D)$. The same light coefficient
occurs at $T_3$ with factor $V^{-2}$, since the other
single choices $232$ and $12321$ lie outside
$W_{\{1,2\}}3$. A computer calculation gives the following coefficient
distribution. For an index $v$ containing $m_b(v)$ letters $3$,
write $[T_v]C_u=V^{m_b(v)-3}Q_v$. The nonzero $Q_v$ are
$D^3+D,D^2,D,1$ with respective multiplicities $2,6,10,8$.
The first occurs only at the identity and $3$. Among words with
$m_b(v)=2$, only $323$ has $Q_v=D^2$. These data use the
eight choices in the product above, followed by three left
multiplications by $T_i^{-1}$ for $i=1,2,1$, sending $T_z$
to $T_{iz}+DT_z$ at an ascent and $T_{iz}$ at a descent.

We have $C_x=C_uC_4$ and $C_y=C_4C_uC_4$. Indeed
each standard index $v$ of $C_u$ has right ascent $4$.
For $v$ containing $3$, the word $4v4$ is reduced.
Indeed before a first braid of length three involving
$4$ in the reduced word $4v$, only letters $1,2$ can
have moved to the left of $4$. Such a braid is
impossible, so the $4$ cannot become the last letter.
Thus for $v$ containing $3$,
\[
 C_4T_v C_4=T_{4v4}+V^{-1}(T_{4v}+T_{v4})+V^{-2}T_v .
\]
For the other $v$ it is $(V+V^{-1})(T_{v4}+V^{-1}T_v)$.
In this last case $[T_v]C_u$ has degree at most
$3a-3b$ by the product formula for $C_u$. Thus all
lower coefficients have negative degree, proving the
assertions by bar invariance.

The left descents of $x,y$ are $\{3\},\{4\}$ and
their right descents are both $\{4\}$. We claim that
\begin{equation}\label{eq:Fproduct}
 \begin{aligned}
 C_i C_y&=C_{iy}\quad(i=1,2),\\
 C_3 C_y&=C_{3y}+C_x-\psi C_d,\qquad
 \psi=\begin{cases}
 U^3V^{-1}+U^{-3}V&2a<b<3a,\\
 1&b=3a,\\
 0&b>3a .
 \end{cases}
 \end{aligned}
\end{equation}
Here the string $iy$ denotes multiplication by
the generator $i$. Before subtracting the intermediate
terms in~\eqref{eq:Msimple}, consider $z<y$ with left
descent $i$ and $\deg p_{z,y}\ge-L(i)$.
If $v$ contains two letters $3$, the only
possible contributions come from $4v4$. No such word
has left descent $3$. A first braid moving a $3$ to
the left of the first $4$ would require just one
intervening $3$, whereas braids on $1,2,3$ preserve
the number of $3$'s. For the cutoff $-a$ the only
candidate in this group is $4(323)4$, with left descent
$4$ alone. For one or zero letters $3$ only the light
coefficient $D^3+D$ can reach the cutoff $-b$, and
neither term reaches $-a$. With the leading word $u$
the only candidates below $y$ are $x$ and $4u$.
Thus there are none for $i=1,2$, and only $x$ and
possibly $d$ for $i=3$. The calculation gives seven words of the form $4v4$
with $m_b(v)=2$. Among them three have left descent set
$\{4\}$, two have $\{1,4\}$ and two have $\{2,4\}$.
At $z=x,d$ the two coefficients $Vp_{z,y}$ are
$1$ and $V^{-1}(D^3+D)$, respectively. Subtracting
$C_x$ changes only terms of negative degree. The highest term
of the second polynomial is $-U^3 V^{-1}$ and all
other terms have strictly negative degree.
The correction at $d$ has degree less than $a$ when
nonzero, whereas $\deg p_{z,d}\le-b$ for $z<d$.
This proves~\eqref{eq:Fproduct} including the single
constant at equality.

Next we identify the two-sided cells needed for the
path argument. We have
\begin{equation}\label{eq:Fdegrees}
                   \ba(u)=3b-3a,\qquad \ba(d)=3b .
\end{equation}
For the first value use the parabolic character
calculation in \cite[\S7.6]{SeriesXI} and P12. The second
is the parabolic longest-element formula.

The step from $u$ to $x$ on the right is reversible by
multiplying by $C_3$, by~\eqref{eq:covercoef}.
The left step from $x$ to $y$ is reversible by
\eqref{eq:Fproduct}. Thus $u\sim_R x\sim_L y$.
At a generic order, the value forms in~\eqref{eq:Fdegrees}
identify the two-sided cells of $x,d$ as $2_1,8_1$.
By constancy and the size in Section~\ref{sec:pre},
the left cell of $x$ is exactly $\{x,y\}$ throughout.
The two-sided cover and P9 imply that any descending
left path from $x$ to $d$ must have a single step
from $\{x,y\}$ into the left cell of $d$. Indeed after entering the target
two-sided cell one cannot leave it, and all comparisons
within it are equivalences on the left. Every target
in the left cell of $d$ has right descents $3,4$.

For $i=1,2,3$, all terms of $C_iC_x$ have indices $v4$
with $v$ in the first three generators, since
$C_vC_4=C_{v4}$. Each has right ascent $3$, as $43$ is
shortest in its left coset for that parabolic. The
remaining product gives $C_y$. At $y$ the generator $4$
acts by a scalar, and each of $1y,2y,3y$ has right
ascent $3$. Indeed $y\alpha_3=2\alpha_2+2\alpha_3+\alpha_4$
in simple roots rescaled to Cartan entries $-2,-1$
at $(2,3),(3,2)$, with both entries $-1$ on the
single edges. A simple reflection preserves positivity
of this nonsimple root. Thus the only possible entry
is $-\psi C_d$ in~\eqref{eq:Fproduct}. This proves
\eqref{eq:Fcompare} by inversion. Section~\ref{sub:parind}
gives the same comparisons in the ambient group by
projection to the parabolic suffix or prefix.

Finally $y=y^{-1}$. Invert~\eqref{eq:Fproduct} and
compare the two orders over the common Laurent ring.
All terms except the top term and the correction at
$d$ have identical expressions. It follows that
\[
                C_w^--C_w^+=(U^3V^{-1}+U^{-3}V) C_d .
\]
By \cite[Theorem~5.4]{SeriesIV} the common two-sided lower
ideal of $w$ contains the term at $d$. Conversely $w$
has suffix $343=d$, giving $w\le_L d$. Hence P9 gives
$w\sim_L d$, and the left diagonal block of
\cite[Theorem~5.16]{SeriesIV} gives~\eqref{eq:Ftransport}.
\end{proof}

\begin{example}\label{ex:Fwall}
For $(a,b)=(4,11),(4,12),(4,13)$ the coefficient at $d$
in $C_3C_y$ is respectively $-v-v^{-1},-1,0$.
On evaluating the two generic bases at $X=(1,3)$ one gets
\[
 \operatorname{ev}_X C_w^-=C_w^X+C_d^X,\qquad
 \operatorname{ev}_X C_w^+=C_w^X-C_d^X .
\]
In particular the change on the left cell of $d$
is nontrivial even after augmentation.
\end{example}

Geck computed the preorders for all positive integral
weights in type $F_4$ \cite[\S4]{Gcompute},
\cite[proof of Proposition~5.2]{Giso}. We compare those
relations as subsets of $W\times W$, keeping the generators
fixed. This distinguishes changes of the one-sided preorders
from the changes of partitions in \cite[Corollary~4.8]{Gcompute}
and \cite[Theorem~5.4]{BonSemi}. Write $r=b/a$, interpreting
$r\lesseqgtr p/q$ as $qb\lesseqgtr pa$ for $q>0$.

\begin{theorem}[Preorders in type \texorpdfstring{$F_4$}{F4}]\label{th:Fpreorders}
On the positive cone the least arrangement fixing the left
preorder on each facet has walls
\[
          r=1/3,\quad 1/2,\quad 1,\quad 2,\quad 3 .
\]
The right preorder has the same walls. For the two-sided
preorder the least list is $1/2,1,2$. There are nine distinct
left preorders, nine right preorders and seven two-sided
preorders. At each of the respective walls the preorder is
the transitive closure of the union of the two adjacent
preorders.

More precisely, let $x,y,d,w$ be as in Theorem~\ref{th:Fjump}.
At all nonnegative ordered weights one has
\[
 \begin{aligned}
 d\le_L x&\quad\Longleftrightarrow\quad d\le_R x^{-1}
              \quad\Longleftrightarrow\quad a\le b\le3a,\\
 d\le_{LR}x&\quad\Longleftrightarrow\quad w\sim_L d
              \quad\Longleftrightarrow\quad a\le2b .
 \end{aligned}
\]
For $\preceq$ equal to $\le_L$ or $\le_{LR}$ one has
\[
 3\preceq23\iff a\le b,\qquad
 121\preceq321\iff b\le2a,\qquad
 31\preceq1231\iff 2a\le b .
\]
\end{theorem}

\begin{proof}
By diagram reversal it suffices to compute the relations for
$b\ge a>0$ and then treat the axes. For positive integral
weights, \cite[Proposition~2.10 and Lemmas~4.1--4.7]{Gcompute}
reduce the first calculation to the seven rays
\[
                1,\quad 4/3,\quad 3/2,\quad 2,\quad
                       5/2,\quad 3,\quad 4
\]
and the seven open intervals between successive rays and
beyond the last. Since $W$ is finite, one can include these
cuts in Lemma~\ref{lem:sign} for all simple products at once.
Thus a positive integral weight realizes the same signs and
the same products up to specialization of exponents, with
all exponent coincidences preserved.

We give the finite calculation to specify exactly which
relations agree. Writing $1_W$ for the identity, start with $C_{1_W}$ and form $C_sC_g$ at
each ascent in increasing order of $\ell(g)$. In the column
of $C_g$ replace $T_z$ by $T_{sz}+v^{-L(s)}T_z$ if $sz>z$
and by $T_{sz}+v^{L(s)}T_z$ otherwise. At each index $t$
shorter than $sg$ in decreasing length, let $p$ be its
current coefficient and subtract
$(p_{\ge0}+\overline{p_{>0}})C_t$, where the subscripts
select the indicated exponents. The remainder is $C_{sg}$
by bar invariance and triangularity. Draw an arrow from $g$
to $sg$ and to each index of a nonzero subtraction. Descents
add no new pairs.

For a ray collect powers in one variable. For an open interval
use exponents $(i,j)$ of $U^iV^j$ and order them by $(i+jr_0,j)$
lexicographically at an interior rational $r_0$. In the
calculation every lower exponent of a canonical column is
nonpositive at both bounding rays and strictly negative on
at least one, using $(0,1)$ at infinity. Thus each column
specializes to the canonical column throughout the interval.
No new arrow can appear. Nor does any existing arrow disappear.
Indeed a nonzero sum of coefficients precludes cancellation.
Otherwise fix one monomial and collect equal powers at each
interior ratio where its exponent meets another. Vanishing
requires such a coincidence.

Take reflexive transitive closure on the $1152$ elements.
A computer calculation gives identical rows throughout each of
the five ranges
\[
          \{1\},\qquad(1,2),\qquad\{2\},\qquad(2,3],
                     \qquad(3,\infty).
\]
For instance $(2,3]$ and $(3,\infty)$ give $151\,615$ and
$150\,063$ ordered pairs, respectively, counting the diagonal.
The latter relation is contained in the former. Adjoining
the images under inversion and taking transitive closure
makes these two relations equal, with $788\,668$ pairs.
At $1,2,3$ the transitive closure of the union of the adjacent
left preorders agrees row by row with the wall relation.
Inversion and transitive closure give the other two assertions.

Reading the specified pairs from the rows gives the tests
in the statement. For instance the first short comparison
at positive weights already follows from
\cite[Example~4.9]{SeriesX} and Section~\ref{sub:parind}
when $a\le b$. For $a>b$, the factor $2$ of $23$ gives
$\ba(23)\ge a>b=\ba(3)$, excluding even a two-sided
comparison. The six short tests distinguish both sides of
each of $1/2,1,2$ and detect equality there. The two extra
one-sided tests distinguish the outer ranges and place the
ray $3$ with $(2,3)$ and the ray $1/3$ with $(1/3,1/2)$.
This proves minimality and gives nine one-sided classes
and seven two-sided classes.

On a nonzero axis repeat the calculation using $C_s=T_s$
when $L(s)=0$. By~\eqref{eq:zero} this adds $g\to sg$
for every $g$ regardless of length. The resulting rows give
the same formulas for the displayed comparisons. At the
origin all steps are reversible.
\end{proof}

The diagram shows the equality classes on $0<r<\infty$.
Each connected segment or isolated point represents one
class. A dot joined to a segment includes that endpoint.
\begin{center}
\begin{tikzpicture}[x=1.48cm,y=0.78cm, every node/.style={font=\small}]
 \foreach \x/\t in {1/{1/3},2/{1/2},3/1,4/2,5/3}{
  \node at (\x,1.72) {$\t$};
  \draw[gray!55,densely dotted] (\x,-.25)--(\x,1.43);
 }
 \node[left] at (-.1,1.72) {$r$};
 \node[left] at (-.1,1) {Left or right};
 \node[left] at (-.1,0) {Two-sided};
 \begin{scope}[draw=blue!55!black,line width=1.4pt]
 \draw (0,1)--(.88,1) (1,1)--(1.88,1) (4.12,1)--(5,1) (5.12,1)--(6,1);
 \draw (0,0)--(1.88,0) (4.12,0)--(6,0);
 \foreach \y in {0,1}{
  \draw (2.12,\y)--(2.88,\y) (3.12,\y)--(3.88,\y);
  \foreach \x in {2,3,4}{\fill[blue!55!black] (\x,\y) circle[radius=2.05pt];}
 }
 \foreach \x in {1,5}{\fill[blue!55!black] (\x,1) circle[radius=2.05pt];}
 \end{scope}
\end{tikzpicture}
\end{center}

For example, at $b=2a>0$ the coefficient of $C_d$ in
$C_3C_y$ vanishes. The comparison $d\le_L x$ survives
along the path
\[
 x=3231234\longrightarrow31234\longrightarrow231234
 \longrightarrow3234\longrightarrow43234\longrightarrow d .
\]
Here $x=3231234$ by commutation of $1$ and $3$.
The successive generator indices are $1,2,3,4,3$ and the
coefficients are $-1,1,-1,1,-U-U^{-1}$ with $U=v^a$.

Every one-sided
preorder on the positive cone has a representative with
both weights at most four, taking $(1,1),(2,3),(1,2),(1,3)$
and $(1,4)$ and their reversals. This bound for positive
integers is sharp since $b>3a$ forces $b\ge4$.

The positive-wall assertion does not extend to the left
preorder on $b=0<a$ even after adjoining left translations
by the zero subgroup. Indeed \cite[Example~3.3]{SeriesX}
in the parabolic on $2,3,4$ gives
$C_4 C_{234}=C_{2434}+C_{42}$ at positive weights.
On the axis $42$ and $234$ are in different left cells of
one two-sided cell, so P9 excludes $42\le_L234$.
Section~\ref{sub:parind} preserves this failure in $F_4$.
Closing the adjacent left preorder with the zero steps
gives a relation containing the axis preorder, with $305\,424$
pairs in place of $261\,108$ and the same $36$ left cells.
For the two-sided preorder, closing with zero steps on both
sides gives exactly the axis relation, with $893\,736$ pairs.
These assertions follow by the same row comparison. Diagram
reversal treats the other axis. The distinction concerns the
preorders, whereas~\eqref{eq:join} concerns the partitions.

A fixed comparison asks whether $z\preceq g$ for a pair
$(z,g)$ chosen in advance. A list determines a preorder
if any two weights giving the same answers induce the
same relation on $W$.

\begin{corollary}[Five comparisons]\label{cor:Ffive}
For each of the left, right and two-sided preorders in
type $F_4$, the minimum number of fixed comparisons in
that preorder which determine it is five. The same minimum
holds for determining all three at once, allowing comparisons
from any of them. Both conclusions apply on the positive
and the nonnegative cone. For each fixed pair the positive
ratios at which the comparison holds form an interval,
possibly empty, containing every finite positive endpoint.
The interval property can fail upon adjoining a coordinate axis.
\end{corollary}

\begin{proof}
Use the first two comparisons in the appropriate line below,
their images under diagram reversal and the last comparison.
The digit $1$ denotes a simple reflection. For the right
preorder invert both words in the left tests.
\[
\begin{aligned}
 &31\le_L1231,\qquad 2343\le_L x,\qquad
                     3431\le_L2343231,\\
 &3\le_{LR}1,\qquad 323\le_{LR}31,\qquad
                     31\le_{LR}23423123 .
\end{aligned}
\]
By the rows computed in Theorem~\ref{th:Fpreorders}, the
first two tests on the first line mean $2a\le b$ and
$(b=0\text{ or }a\le b\le3a)$. On the second line they
mean $a\le b$ and $(b=0\text{ or }2a\le b)$. The final
test on either line means $a\le2b$ and $b\le2a$.
On the positive cone these conditions distinguish the
ranges of Theorem~\ref{th:Fpreorders} and their reversals.
At $b=0<a$ the second left test and the reversal of the
first both hold, which is impossible at positive weights.
On two sides the second test and its reversal both hold,
and the first test distinguishes the two axes. At the origin
all five tests hold. The second test on each line also
shows why the interval assertion requires positivity.

For the lower bound, list the distinct positive preorders
in increasing order of $r$, indexing them from zero.
Read each of the $1152^2$ entries across this list and
discard constant strings. On the left the sets of indices
at which an entry is one are the $18$ integer intervals
$[i,j]$ with
\[
 i\in\{0,1,2,4,6\},\qquad j\in\{2,4,6,7,8\},\qquad i\le j,
\]
excluding $[0,8],[1,2],[1,7],[6,7]$. On two sides they
are $[0,j],[j,6],\{j\}$ for $j=1,3,5$ and $[1,5]$.
Each nonconstant string has just one block of ones.
The listed starting and ending indices include their
finite positive endpoints by Theorem~\ref{th:Fpreorders}.
Thus a nonempty comparison locus on the positive cone is
defined by at most two weak inequalities from the wall list.

Arrange the nine left preorders on a circle in the listed
order. A single comparison changes along at most two edges.
All nine edges must be distinguished, requiring at least
five comparisons. For the seven two-sided preorders consider
the triples of indices $\{j-1,j,j+1\}$ for $j=1,3,5$.
At least two tests must vary on each triple to distinguish
its three members. After discarding duplicate strings only
$[1,5]$ can vary on two triples, and none varies on all
three. Thus $k$ tests give at most $k+1$ such incidences
and $k+1\ge6$. Both lower bounds persist on the larger cone.

The left preorder gives the right one by inversion, and
together they generate the two-sided preorder. Thus the five
left tests recover all three. Even a two-sided test changes
at most twice around the nine one-sided classes, since
passing to the two-sided classes only merges neighbouring
ranges. The circular bound therefore applies to mixed lists.
\end{proof}

\section{Finite tests for affine Weyl groups}\label{sec:aff}

Guilhot's translation theorem \cite[Theorem~1.2]{GuilTrans}
compares canonical coefficients at two translated indices.
Here we seek a bound independent of the parameters and of
the word, preserving both of its one-sided cells together
with reducedness in arbitrary contexts. The argument uses
a bound on the number of translations whose removal can
strictly lower a value.

Let $W$ be irreducible affine with finite Weyl group $W_0$
of order $m$. Put $\mathcal B_N=\{w:\ell(w)\le N\}$.
For each simple root $\alpha_i$ let $q_i$ be the least
positive integer for which $\lambda_i=q_i\varpi_i^\vee$
belongs to the translation lattice. Put
\begin{equation}\label{eq:orbitsizes}
 d_i=|W_0\lambda_i|,\quad h_i=\ell(t_{\lambda_i}),\quad
 B=\sum_i d_i h_i,\qquad
 R_k=\min\{B,\,m(1+k(m-1))-1\}.
\end{equation}
These constants use only the finite root system.

\begin{theorem}[Short representatives]\label{th:short}
The following bounds are independent of the parameters.
\begin{enumerate}
\item Each $w$ has a representative $w^\circ\in\mathcal B_B$
which is both a prefix and a suffix of $w$ and lies
in both its left and its right cell at \emph{every} ordered
weight simultaneously. For every $x,y$, the products
$x\cdot w\cdot y$ and $x\cdot w^\circ\cdot y$ are either
both length-additive or neither is. In the former case
the same simultaneous equivalences hold for these products.
\item For $k\ge1$ let $D_i$, $1\le i\le k$, be cells of
arbitrary sides at possibly different ordered weights.
If $\bigcap_i D_i$ is nonempty, it meets $\mathcal B_{R_k}$.
\item Given two such cells $D,E$ and $s\in S$, suppose
$w\in D$, $ws\in E$ with $\ell(ws)=\ell(w)+1$ for some $w$.
There is such a pair with both endpoints in
$\mathcal B_{R_2+1}$. The same holds for left steps.
\end{enumerate}
In particular every cell meets $\mathcal B_{m^2-1}$.
\end{theorem}

\subsection{Scalar matrix coefficients}\label{sub:scalar}

First let $L$ be an integral weight. We use the indeterminate
$v$, extending coefficients to $\C[v,v^{-1}]$ even if the
weight image is a proper subgroup of $\Z$. We may change
signs at the outset. There are finitely many left cells.
Indeed the range of $\ba$ is finite by boundedness. As in
\cite[proof of Theorem~18.2]{LusztigBook}, after augmentation
each level is a subquotient of $\Z W$, a noetherian module
over $\Z\mathcal T$. It is a direct sum of the nonzero
modules of the left cells at the level by {\rm(H1)}.
This proves finiteness. Thus at every occupied level $b$
the complex algebra $J_\C[b]=\C\otimes_\Z J[b]$ has identity
$e_b=\sum_D f_D$ over the left cells there.

\begin{lemma}\label{lem:PI}
The surjective complex algebra homomorphisms from $J_\C[b]$
to complex matrix algebras of sizes at most $m$ separate
its elements.
\end{lemma}
\begin{proof}
By \cite[Proposition~3.7(a)]{LusztigGraded}, left
multiplication embeds the Hecke algebra over $\C[v,v^{-1}]$
in $M_m(\C[v,v^{-1}][\mathcal T])$. Hence it satisfies
the standard identity of degree $2m$. This identity passes
to the internal multiplication of the level, a
subquotient algebra. In a product of $2m$ basis vectors of
that level, the coefficient at degree $(2m-1)b$ is exactly
their ordered product in $J[b]$ since each of the $2m-1$
multiplications has degree at most $b$. Thus $J_\C[b]$
satisfies the same identity.

Extend $*$ conjugate-linearly. By {\rm(H3)} the trace has
$\tau_J(u^*u)>0$ for $u\ne0$. If $u$ belongs to the radical,
$u^*u$ is nilpotent by countable dimensionality and Amitsur's
theorem. For a self-adjoint nilpotent, descend through powers
of two, using the trace of the square at each step, to get
zero. Hence $u=0$. By \cite[proof of Theorem~1]{Kaplansky},
each primitive quotient is $M_r(D)$ for a division algebra
$D$. As a corner of the quotient, $D$ has at most countable
complex dimension. It is algebraic over $\C$ by
\cite[Corollary~$2'$]{Amitsur}, hence equals $\C$.
The degree bound in \cite[\S3, Consequences~(2)]{Levitzki}
gives $r\le m$. The kernels intersect in zero.
\end{proof}

\begin{lemma}\label{lem:matrix}
Let $D$ be a cell on any side at $L$, of value $b$, and
fix $w\in D$. There are a representation $\pi$ of $\HH_L$
over $\C(v)$ of dimension at most $m$ and a constant row
$\xi$ and column $\eta$ such that
\[
 F(u)=\xi\,\pi(T_u)\eta\in\C[v,v^{-1}],\qquad
 \deg F(u)\le b\quad(u\in W),
\]
\[
       [v^b]F(w)\ne0,\qquad [v^b]F(u)=0\quad(u\notin D).
\]
\end{lemma}
\begin{proof}
Identify the level in canonical coordinates with the scalar
extension of $J[b]$. The external left action commutes with
all right multiplications in $J[b]$, by {\rm(H4)} applied
to the degree-$b$ right operators. Hence the external action
of $h$ is left multiplication in the leading ring by
\[
                       \phi_b(h)=h\cdot e_b.
\]
In particular $\phi_b$ is an algebra map. In the setting of
\cite[\S3.5, Theorem~18.9 and \S18.10(a)]{LusztigBook},
this is the level-$b$ component of $h\mapsto\phi(h^\dagger)$,
since $C_x=c_x$ in that notation and $T_s^\dagger=-T_s^{-1}$.
The output bound on the
level gives $\deg\phi_b(C_u)\le b$, and its part at degree
$b$ is $t_u e_b=t_u$ for $\ba(u)=b$ and zero otherwise,
by {\rm(H2)}. Strict triangular inversion now gives
\begin{equation}\label{eq:symbol}
 \deg\phi_b(T_u)\le b,\qquad
 [v^b]\phi_b(T_u)=
     \begin{cases}t_u&\ba(u)=b,\\0&\ba(u)\ne b.\end{cases}
\end{equation}

Choose a matrix representation $\rho$ as in
Lemma~\ref{lem:PI} with $\rho(t_w)\ne0$.
Project to the coordinates of $D$ by multiplying
$\phi_b(T_u)$ on the right by $f_D$ for a left cell, or on
the left by $f_{D^{-1}}$ for a right cell. For a two-sided
cell use the sum on the right over its left cells. Take
a matrix entry after $\rho$ whose top coefficient at $w$
is nonzero. Absorb the constant projector into the row
or column of this entry. Equation~\eqref{eq:symbol} gives
the assertion with $\pi=\rho\phi_b$.
\end{proof}

\subsection{Deleting translations}\label{sub:cutgallery}

For one repeated translation compare
\cite[Lemma~4.2(b)]{GuilTrans}. Recall that a reduced
gallery crosses the hyperplanes of any one parallel
family in only one direction. A reversal
would recross the last wall of that family. Conversely
this condition suffices for reducedness. In a length-additive
product $t_{\mu_1}\cdots t_{\mu_r}y$ the translations
can therefore be reordered, omitted or repeated, with
length still additive. Indeed they shift each family by
integers without changing orientations, and in each family
the nonzero displacements have one sign, also compatible
with the gallery for $y$. Deleting any one of them gives
both a prefix and a suffix of the old element. For the
suffix put the deleted translation first. For the prefix
move it to the end by conjugation, using invariance of
translation length.

\begin{lemma}\label{lem:translate}
In a length-additive product $t_{\mu_1}\cdots t_{\mu_r}y$
of nontrivial translations followed by $y$, fix any ordered
weight. At most $m-1$ of the individual deletions can lower
$\ba$. If the same translation $t_\mu$ occurs at least
$|W_0\mu|$ times, deleting one copy preserves $\ba$ at every
ordered weight.
\end{lemma}
\begin{proof}
First take an integral weight. Move a collection of $p$
translations each of whose individual deletions lowers
the value to the front, writing the product as
$w=u_1\cdots u_p z$. Take $F,\pi$ from Lemma~\ref{lem:matrix}
for a cell of $w$ of value $b$. Consider the matrix
\[
 H_{ij}=F(u_1\cdots u_i\,u_{j+1}\cdots u_p z),
                         \qquad 0\le i,j\le p.
\]
All these products are length-additive. The row and column
factorization through $\pi$ gives rank at most $m$.
All entries have degree at most $b$, so the matrix of
coefficients at $b$ also has rank at most $m$, by taking
minors of $v^{-b}H$ at $v^{-1}=0$. On the diagonal these
coefficients are nonzero. For $i<j$ the argument of $F$
has strictly smaller value than $w$, since one of the
specified deletions lowers the value and further deletions
cannot increase it by {\rm(H1)}. Thus the leading matrix
is triangular with nonzero diagonal, proving $p+1\le m$.

For identical translations $u_j=t_\mu$ this rank bound
can be replaced by $|W_0\mu|$. Indeed the matrices in the
representation $\pi$ can be taken to span a full matrix
algebra over $\C(v)$. Use a primitive quotient $\rho$ in
Lemma~\ref{lem:PI}. The matrices $\rho(t_x)$ at the given
level span the full constant matrix algebra, and a basis
among them stays independent on replacing them by
$v^{-b}\pi(T_x)$, by~\eqref{eq:symbol}. Thus the centre
acts by scalars. For dominant $\mu$ the monic polynomial
\[
                   \prod_{\nu\in W_0\mu}(Z-\theta_\nu)
\]
has central coefficients and annihilates $T_{t_\mu}$.
The same degree bound for a scalar annihilating polynomial
of $\pi(T_{t_\mu})$ holds for every $\mu$. To see this,
conjugate by a finite simple reflection $s$. If $s\mu=\mu$
there is no change. Otherwise one of $st_\mu,t_\mu s$
has length $\ell(t_\mu)+1$, by the position of the
translated alcoves for $\mu$ and $-\mu$ relative to the
wall of $s$. Since $\ell(t_{s\mu})=\ell(t_\mu)$, the
corresponding length-additive equality gives conjugacy
of the two standard elements by $T_s$ or $T_s^{-1}$.
The rows of $H$ now factor through the span of the row
vectors $\xi\pi(T_{t_\mu})^i$, of dimension at most
$|W_0\mu|$. If deleting one copy lowers the value,
deleting any one copy does so. This proves the second
assertion.

For an ordered weight the finitely many strict drops
could all be realized simultaneously at an integral
weight by \cite[Theorem~3.1]{SeriesII} and Lemma~\ref{lem:sign}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:short}]
First consider $w=t_\mu^d\cdot z$, $d=|W_0\mu|$, with
$\mu\ne0$. Put $w'=t_\mu^{d-1}z$. The two elements
are left and right equivalent at all weights by
Lemma~\ref{lem:translate}, the prefix and suffix
comparisons and {\rm(H1)}. Suppose $x\cdot w\cdot y$
is length-additive. Move all $d$ translations to the
front by conjugating with $x$. Lengths and orbit size
are unchanged. Deleting one therefore gives $xw'y$
length-additively, with the two equivalences still true.
Conversely if the shorter product is length-additive,
build the context one simple letter at a time. At each
stage for which the longer product is reduced, the two
elements have the same left and right descents by their
equivalences at equal positive weights. The next step
thus preserves reducedness in both. This proves the
context assertion for a single deletion.

For a general $w$, take the finite Weyl chamber containing
$w\mathfrak a$, with simple roots $\beta_i=g\alpha_i$
for $g\in W_0$, and choose $a\in w\mathfrak a$.
Whenever $\beta_i(a)>d_i q_i$, the element has a prefix
$t_{g\lambda_i}^{d_i}$. Indeed for any root
$\beta=\sum_j c_j\beta_j$ positive in this chamber the
initial strip number $\lfloor\beta(\mathfrak a)\rfloor$
is $0$ or $-1$, and the final one $\lfloor\beta(a)\rfloor$
is at least $c_i d_i q_i$. Translating back by
$d_i g\lambda_i$ therefore reduces the length by exactly
$d_i h_i$. Delete one copy, retaining the same chamber.
Iterate until each coordinate satisfies
$0<\beta_i(a)<d_iq_i$ on the resulting alcove. Call
the result $w^\circ$. The coordinates are never integers.
The strip difference for $\beta$ is now at most
$\sum_i c_i d_iq_i$. Summing over the roots of this
positive system gives the bound $B$. Successive deletions
prove part~(1), including its assertion for contexts.
This gives the bounds $B$ in part~(2) and $B+1$ in part~(3).

For the remaining bounds take $w$ shortest as in part~(2)
or take a shortest starting element for the step in
part~(3). Fix a reduced expression of length $n$ and
group its $n+1$ prefixes, including $1$, by their linear
parts in $W_0$. Between consecutive cuts in any one group
of $r+1$ prefixes the intervening factors are nontrivial
translations. They can all be brought to the beginning
by conjugation with the first prefix in this group,
retaining length additivity. Deleting any one gives
a shorter word with the prefix and suffix comparisons
above. In part~(2) at least one of the $k$ values must
drop, since otherwise both one-sided equivalences hold
at every required weight. Thus $r\le k(m-1)$ by the
lemma. In part~(3) we have the same translations at the
beginning of $ws$. Each deletion gives a shorter
ascending step. The value must drop at the first
endpoint for the weight of $D$ or at the second for
that of $E$. Hence $r\le 2(m-1)$. Sum over at most
$m$ linear parts and apply inversion for left steps.
\end{proof}

\begin{example}\leavevmode\label{ex:cut}
In the infinite dihedral group $m=2$, the basic translation
has length two and its orbit has size two. Thus $B=4$,
$R_1=3$ and $R_2=4$. For instance, deleting the first
$st$ from $ststs$ gives $sts$. Both words have the
same two one-sided cells at every weight. This includes
weights zero on exactly one letter.
\end{example}

\subsection{A uniform arrangement of affine hyperplanes}\label{sub:affregions}

For equal parameters Du described left cells by finitely
many polyhedra \cite{DuSign}. See \cite[Theorem~4.3 and
Lemma~4.4]{Gun} for the passage to regions of an affine
arrangement. We give a single explicit width for all
ordered parameters.

\begin{theorem}\leavevmode\label{th:affregions}
Put
\begin{equation}\label{eq:stripbound}
 H=\max_{\alpha=\sum c_i\alpha_i\in\Phi^+}
                           \sum_i c_i(d_i-1)q_i .
\end{equation}
Under $w\mapsto w\mathfrak a$ every right cell is a union
of regions of the arrangement of the $H_{\alpha,j}$
with $\alpha\in\Phi^+$ and $|j|\le H$, in the sense of
taking the alcoves in those regions. Use
$w^{-1}\mathfrak a$ for the corresponding left statement.
\end{theorem}
\begin{proof}
Consider adjacent alcoves
$w\mathfrak a,ws\mathfrak a$ with $\ell(ws)>\ell(w)$,
separated by a hyperplane omitted from the arrangement.
Orient its root $\beta$ so its equation is $\beta=j$
with $j>H$. At $a\in w\mathfrak a$ one has
$j-1<\beta(a)<j$. In the simple system $\beta_i=g\alpha_i$
of its finite chamber, write $\beta=\sum_i c_i\beta_i$.
For some $i$ with $c_i>0$ we have
$\beta_i(a)>(d_i-1)q_i$, by~\eqref{eq:stripbound}.
The strip argument in Theorem~\ref{th:short} gives a
prefix $t^{d_i-1}$ of $w$, where $t=t_{g\lambda_i}$.
Thus $tw$ is length-additive and has the value of $w$
at every weight. Also $ws$ is a prefix of $tw$. Indeed
$w$ is a prefix by conjugating the translation to the
right. The crossed hyperplane separates $w\mathfrak a$
from $tw\mathfrak a$ since $c_i q_i\ge1$, so a shortest
gallery between them can begin with this step.
Consequently $w,ws$ are right equivalent by {\rm(H1)}.
Within any region a segment in general position joins
any two alcoves by such adjacencies, proving the result.
\end{proof}

For the second question in \cite[Remark~4.10]{Gun} the
proposed smaller arrangement has hyperplanes
\[
  H_{\alpha,j},\quad -\nu(\alpha)\le j\le \nu(\alpha)+1,\qquad
  \nu(\alpha)=
    \begin{cases}0&\alpha\text{ short},\\1&\alpha\text{ long}.\end{cases}
\]
Here the distinction between long and short is made in
a root system with two root lengths.

\begin{proposition}\label{prop:gun}
The extension of \cite[Conjecture~4.9]{Gun} to unequal
parameters fails in type $\widetilde C_2$, even with
strictly positive weights.
\end{proposition}
\begin{proof}
Take $0<y<x<1/2$ for the fundamental alcove. Denote the
reflections in $x=1/2$, $x=y$ and $y=0$ by $0,1,2$
respectively, and read strings of digits as products.
The two short positive roots are $x-y,x+y$ and the long
ones are $2x,2y$. The adjacent alcoves of $w=1012$
and $w\,1=10121$ are the images of the fundamental
alcove under
\[
                 (x,y)\longmapsto(x,1+y),\qquad
                 (x,y)\longmapsto(y,1+x),
\]
respectively. Thus only the wall $x-y=-1$ separates
them. This short-root wall is omitted, as shown in Figure~\ref{fig:gun}.
For weights $(b,a,c)$ in the order $0,1,2$, the factor
formula of Section~\ref{sub:affinput} gives
\[
 \ba(w)=\max\{b,a,c,2a-b\},\qquad
 \ba(w\,1)=\max\{\ba(w),2a-c\}.
\]
Neither word admits a braid move. The only new nonsimple
candidate in the factor maximum is $121$. At $(2,2,1)$
the two values are $2,3$.
In fact the strict difference holds on the open set
$c<b$ and $b<2a-c$ with $c<a$. The alcoves are therefore
in different right cells. By inversion these are different
left cells in the convention of \cite{Gun}. This does not
concern the equal-parameter conjecture.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1, every node/.style={font=\small}]
\draw[gray!65,thin] (0,0) grid[xstep=2.65,ystep=2.65] (2.65,2.65);
\fill[black!8] (0,0)--(2.65,0)--(2.65,2.65)--cycle;
\draw (0,0)--(2.65,0)--(2.65,2.65)--(0,0);
\node at (1.84,.81) {$\mathfrak a$};
\node[below] at (1.325,0) {$2$};
\node[above left] at (1.325,1.325) {$1$};
\node[right] at (2.65,1.325) {$0$};
\draw[->] (3.48,1.325)--node[above]{$1012$}node[below]{$+(0,1)$}(5.4,1.325);
\begin{scope}[xshift=6.25cm]
\fill[black!8] (0,0)--(2.65,0)--(2.65,2.65)--cycle;
\fill[black!20] (0,0)--(0,2.65)--(2.65,2.65)--cycle;
\draw[thick] (0,2.65)--(0,0)--(2.65,0)--(2.65,2.65);
\draw[gray] (0,2.65)--(2.65,2.65);
\draw[dashed,thick] (-.19,-.19)--(2.84,2.84);
\node[align=center] at (1.86,.71) {$1012$\\$\ba=2$};
\node[align=center] at (.77,1.96) {$10121$\\$\ba=3$};
\node[below] at (1.325,0) {$y=1$};
\draw[->] (4.32,2.18) node[right] {$x-y=-1$} -- (2.75,2.78);
\end{scope}
\end{tikzpicture}
\caption{The two triangles on the right are in the same
region for the proposed arrangement. The omitted diagonal
separates their right cells at weights $(2,2,1)$.}\label{fig:gun}
\end{figure}

\subsection{The exact strip widths in affine root rank two}
\label{sub:width}

For the two root lengths ask for the least nonnegative
integers $\nu_s,\nu_l$ in the preceding arrangement, allowing
all the short roots a common width $\nu_s$ and the long
ones a common width $\nu_l$. We require all right cells
to be unions of regions for $w\mapsto w\mathfrak a$.
Equivalently $\ba$ is constant on each region. Necessity
is immediate and sufficiency follows by joining the alcoves
by adjacent steps in the region and using {\rm(H1)}.
By inversion the same widths work for left cells with
the inverse convention.

\begin{theorem}\label{th:width}
At nonnegative ordered weights the componentwise least
widths are as follows. Write $[P]$ for $1$ or $0$ according
as $P$ is true or false.
\begin{enumerate}
\item In $\widetilde C_2$ use the notation of
Proposition~\ref{prop:gun}. Then
\[
 \nu_s=[b\ne c\ \text{and}\ 2a>b+c],\qquad
 \nu_l=[b\ne c\ \text{or}\ 0<a<2b].
\]
\item In $\widetilde G_2$ number the nodes so that
$m_{01}=2$, $m_{02}=3$, $m_{12}=6$, with weights
$(b,a,b)$. Then
\[
                       \nu_s=0,\qquad \nu_l=[a>0,\ b>0].
\]
\end{enumerate}
For signed weights use the absolute values.
\end{theorem}

\begin{proof}
The factor formula of Section~\ref{sub:affinput} holds on
the nonnegative faces too. Call the nonidentity spherical
longest elements and both orientations of the extra
alternating words in \cite[\S~2.5]{SeriesII} \emph{markers}.
For $m_{st}=2k\ge4$ finite, assign
$F_L(d)=kL(s)-(k-1)L(t)$ to the marker $d$ of length
$2k-1$ starting with $s$. When $L(s)\le L(t)$ this is
at most the value $L(s)$ of its first letter. Thus both
orientations may be included when refining to positive weights and
projecting the finite maximum by \cite[Theorem~4.5]{SeriesII}.
We turn the factor maximum into a maximum over prefixes.
The prefix regions will let us test the two root lengths
separately.

\smallskip
\noindent\emph{Prefix regions.}
For a root $U$ and an integer $j$ write
\[
             U_j=\begin{cases}
                    \{U>j\}& j>0,\\
                    \{U<j\}& j\le0 .
                  \end{cases}
\]
Juxtaposition means intersection. In $\widetilde C_2$ use
$A=x-y$, $B=x+y$, $C=2x$, $D=2y$ as above. In
$\widetilde G_2$ take simple root coordinates $u,v$, short
and long respectively. The fundamental alcove has $u,v>0$,
$3u+2v<1$. Use
\[
       (A,B,C,D,E,F)=(u,u+v,2u+v,v,3u+v,3u+2v).
\]
Here $0,1,2$ act respectively by
\[
     (u,1-3u-v),\qquad (-u,v+3u),\qquad(u+v,-v).
\]
These letters for roots and coordinates are local to this
proof.

Let $P_p$ denote the region of alcoves $w\mathfrak a$
for which $w=p\cdot z$ for some $z$.
For the empty prefix put $P_{\varnothing}$ equal to the
whole plane. To prepend $s$ to a reduced word $p$, discard
the step if $s$ is a left descent. In the other case use
\begin{equation}\label{eq:prefixregion}
                 P_{sp}=P_s\cap sP_p .
\end{equation}
Indeed the first step is towards the side of the wall of
$s$ opposite to $\mathfrak a$, and after reflecting back
one must have prefix $p$. Thus $P_s$ is the open half-plane
opposite to $\mathfrak a$ across the wall of $s$, and
$s$ is a left descent of $p$ exactly when $p\mathfrak a$
lies in $P_s$. To find $P_p$ directly, for every positive
root $U$ put $n=\lfloor U(p\mathfrak a)\rfloor$,
the strip number on that alcove. Intersect $U_n$ for $n>0$
and $U_{n+1}$ for $n<0$, ignoring $n=0$. This follows
from inclusion of the sets of separating walls, the
prefix criterion by the length formula.

We construct the required finite family $\mathcal P$ of
pairs $(p,d)$ with $p=x'\cdot d$ and $d$ a marker. Denote by
$n(p)$ the vector of strip numbers in the displayed root order
and by $c(d)$ the coefficient vector of $F_L(d)$ in the
independent weights. For strip vectors write
\[
 m\preceq n\quad\Longleftrightarrow\quad
 \text{for each $j$, either $m_j=0$ or
 $m_jn_j>0$ and $|m_j|\le |n_j|$.}
\]
This tests the prefix relation and hence the reversed inclusion
of prefix regions. The sum of the absolute strip numbers is
the length.

In order of increasing length start each marker with $(d,d)$
and prepend any letter increasing length to every retained
pair of the preceding length. For a proposed pair $(p,d)$ discard
it if a shorter retained $(q,e)$ satisfies
\[
                n(q)\preceq n(p),\qquad c(e)\ge c(d)
                          \quad\text{coordinatewise}.
\]
Keep one copy of each $(n(p),c(d))$. All marker seeds survive.
Here are the details for reproducing the finite recursion.
For $n(p)$ act from right to left on $(1/3,1/9)$ in type
$\widetilde C_2$ and $(1/11,1/13)$ in type $\widetilde G_2$
and take the floors of the root coordinates. In the first
type the actions of $0,1,2$ are
$(1-x,y),(y,x),(x,-y)$. For $c(d)$ count letters by weight,
with alternating signs starting positive on a marker of length
$2k-1$ from an edge of exponent $2k\ge4$.

More explicitly, for each $j\ge1$ take all seeds of length $j$
and all $(sp,d)$ with $(p,d)$ retained at $j-1$ and
$\sum_i |n_i(sp)|=j$. Apply the two vector comparisons above
against the union of the earlier levels. The numbers retained
at consecutive lengths starting at one are
\[
\begin{aligned}
 \widetilde C_2&\quad 3,5,8,10,8,6,4,2,2,2,0,\\
 \widetilde G_2&\quad 3,3,3,3,4,6,3,3,2,2,2,1,1,1,1,1,0 .
\end{aligned}
\]
There are no later seeds. For example, in $\widetilde C_2$
the pair $(12101,101)$ has region $A_{-1}B_0$.
Prepending $0$ gives $C_1 B_2 A_1=B_2 A_1$. Prepending
$2$ gives $D_0 B_{-1} A_0\subset A_0 D_0$, where the shorter
prefix $1212$ has value $2a+2c\ge 2a-b$. In $\widetilde G_2$
the last retained word $0212012120\cdot121212$ has region
$A_1D_1$. Prepending $1$ or $2$ gives respectively
$A_0 A_{-1} E_1$ and $D_0 B_1 D_{-1}$, contained in the
regions $A_0 E_1$ and $B_1 D_0$ with the same marker $121212$.

The $50$ and $39$ retained pairs give the desired closure by
construction.
Whenever $sp>p$ and $(p,d)\in\mathcal P$, there is a pair
$(p',d')\in\mathcal P$ with
\[
      P_{sp}\subseteq P_{p'},\qquad F_L(d')\ge F_L(d)
           \quad\text{for every nonnegative }L .
\]

\smallskip
\noindent\emph{The maximum.}
Let $f(w)$ be the maximum of zero and the values $F_L(d)$
for $(p,d)\in\mathcal P$ with $w\mathfrak a\in P_p$.
It is at most $\ba_L(w)$ by the factor formula.
Under a length-additive extension $w\mapsto sw$, any
decomposition $w=p\cdot z$ gives $sw=s\cdot p\cdot z$.
The closure property shows that $f$ cannot decrease.
The same holds for extensions on the right by definition.
Since $f(d)\ge F_L(d)$ for every marker, this proves
$f=\ba_L$.

\smallskip
\noindent\emph{Smaller widths.}
To read the necessary inequalities for a retained $p$,
start with the half-planes given by $n(p)$. Delete an inequality
if the other half-planes have empty intersection with its open
opposite. This test uses open regions, so equality alone cannot
produce an exception. For an explicit arithmetic rule write all
inequalities as $h x+k y>l$. Keep the ones with $k=0$ and
combine each pair of opposite $k$ signs with the positive
multipliers $|k'|,|k|$. The resulting lower and upper bounds
on $x$ must be strictly compatible. This eliminates one
coordinate and applies unchanged in $u,v$. With the vectors
above the remaining wall indices are all in $\{-1,0,1,2\}$.

A pair whose marker is dominated by the value on a proper
prefix may be omitted. Indeed, take a shortest prefix of $w$
attaining $\ba_L(w)$. At positive value its maximum must use
a pair which has not been omitted. In $\widetilde C_2$ it
suffices to work up to $0\leftrightarrow2$. The corresponding
map $(x,y)\mapsto(1/2-y,1/2-x)$ preserves the fundamental
alcove and the two families of widths.

The only short-root inequalities with indices $-1,2$ occur
for $12101$ and $012101$, with marker $101$. Proper prefixes
already contain all three letters and the factor $121$. Hence
the marker can raise the maximum only if
$2a-b>\max\{c,2a-c\}$, giving $b<c$ and $2a>b+c$.
For long roots the same elimination leaves respectively
$2,2,3,4$ pairs with markers $0,02,010,0101$, up to the
exchange of endpoints. Suppose $b=c=h$. In the last group
$x'$ ends in $212$ up to commutation and $0101=1010$, so a
proper prefix contains $1212$ of the same weight. In the first
three groups every prefix $p$ already has the middle letter
in a proper prefix, which suffices when $a\ge2h$. When $a=0$
use respectively the other endpoint, the factor $010$ and
the pair $02$ in a proper prefix, using $02=20$.

In $\widetilde G_2$ all short inequalities have width zero.
The five pairs requiring width one for a long root are obtained
from $212\cdot01$ by prepending nothing, $0$ or $1$, and
from $2121\cdot020$ by prepending nothing or $0$. On either
axis the first three markers of value $a+b$ are dominated by a
singleton in a proper prefix. The last two have value $3b$,
zero when $b=0$. When $a=0$ a proper prefix contains the
factor $21212$ of value $3b$, since $020=202$.

\smallskip
\noindent\emph{Necessity.}
For the short root in $\widetilde C_2$ use
Proposition~\ref{prop:gun} or the interchanged endpoints,
with the same two maxima also on the coordinate faces.
In $\widetilde G_2$ the step $2121\to21210=21201$
crosses $D=-1$ and raises $\max\{a,b\}$ to $a+b$
at positive weights. In $\widetilde C_2$, when $b<c$,
appending $2$ to $010121$ gives the factor $1212$ and
raises the value to $2a+2c$. For $b=c=h$ with
$0<a<2h$, appending $2$ to $010$ raises it to $2h$.
These last two steps cross $C=2$. The adjacent alcoves
in each pair lie in one region if the indicated wall
is omitted, whatever the width on the short roots.
For the unequal endpoints the old word $010121$ contains
only one $2$ in any reduced expression. Its nonsimple marker
values belong to $2a+2b,b+c,2b-a,2a-b,2a-c$, all strictly
below $2a+2c$ for $b<c$. For equal endpoints the old value
at $010$ is $\max\{a,h,2h-a\}<2h$.
This proves minimality. Sign changes preserve the
three partitions.
\end{proof}

\begin{example}\label{ex:stripwidth}
For $\widetilde C_2$ the weights $(b,a,c)=(2,2,1)$,
$(1,1,1)$ and $(1,2,1)$ have least pairs $(1,1)$,
$(0,1)$ and $(0,0)$, respectively. For $\widetilde G_2$
the proposed pair $(0,1)$ works at every weight and
is least at every positive weight.
\end{example}

\subsection{Testing the finite-factor and connectedness assertions}
\label{sub:affconnect}

We give another use of the same length bound. In the notation
of \cite[\S\S2.6--2.7]{Guilhot}, (C1) is $\ba_L=m_L$
as in~\eqref{eq:Gmax}, using P12, and (C2) is connectedness
of left cells by simple left steps. See also
\cite[\S13.12]{LusztigBook} for the related assertion
that each two-sided cell meets a finite standard parabolic
and \cite{ShiCox,GeckHalls,TangConn} for cases of connectedness.
The original question \cite[\S13.12(a)]{LusztigFirst}
asks for equality with the maximum of the values on
finite parabolic factors. By P12 this is {\rm(C1)}
with intrinsic values. See also
\cite[Hypothesis~2.3]{BGCells}. Shi
\cite[Theorem~4.1]{ShiCounter} disproved {\rm(C1)}
in equal-parameter type $\widetilde A_{10}$.
Thus the two tests have independent purposes.

\begin{corollary}\label{cor:affconnect}
In irreducible affine type both assertions are decidable
at all positive weights of a given diagram by finite tests.
For {\rm(C1)} it is enough to check the formula on
$\mathcal B_B$. For {\rm(C2)} one can use the graph below
on the same set of vertices. In particular the assertion
of \cite[Conjecture~3.3]{Guilhot} is decidable.
\end{corollary}
\begin{proof}
Use positive integral weights first. The contractions in
Theorem~\ref{th:short} make $w^\circ$ both a prefix and a
suffix of $w$. Thus at all weights
\begin{equation}\label{eq:shortprefix}
       \ba_L(w)=\max\{\,\ba_L(p):p\in\mathcal B_B,\
                                    p\text{ a prefix of }w\,\}.
\end{equation}
If {\rm(C1)} holds on the ball, an attaining finite
parabolic factor for $w^\circ$ works for $w$. The converse
inequality follows from {\rm(H1)} and P12.

For {\rm(C2)} use right cells by inversion. In the set
of alcoves let $P_p$ again denote the condition of having
prefix $p$, given by the half-spaces beyond the finitely
many walls separating $\mathfrak a$ and $p\mathfrak a$.
For $p\in\mathcal B_B$ put
\[
       U_p=P_p\ \setminus\
          \bigcup_{\substack{q\in\mathcal B_B\\
                             \ba_L(q)>\ba_L(p)}}P_q .
\]
By~\eqref{eq:shortprefix} this is exactly the set of
extensions of $p$ at its own value. It is right-connected
to $p$ by truncating the extension. These sets cover $W$.
Join $p,q$ by an edge whenever $U_p\cap U_q$ contains
an alcove. This is a finite test of strict linear
inequalities. Indeed all defining walls are reflecting
hyperplanes, so any nonempty open sign region contains
an alcove. The graph gives exactly the components
under right simple steps at constant value. To see this,
an ascending step of constant value beginning in $U_p$
stays in $U_p$. Thus every step is covered by one set,
and intersections suffice to pass between sets.
Compare the resulting components on the ball with its
right detector classes. Every group element belongs to
the right cell of a vertex in its covering set, so equality
on the ball is equivalent to {\rm(C2)}.

All input comparisons of values, finite parabolic
products and equivalences on the ball require only
finitely many tests by \cite[Theorem~3.1]{SeriesII}. Thus the
criterion works simultaneously and extends to positive
ordered weights. Finally {\rm(C1)} and {\rm(C2)} imply
the component description by {\rm(H1)}, inversion and
the join of the one-sided relations. Conversely that
description gives {\rm(C2)}, and a factor attaining
$m_L(w)$ is connected to $w$ in its fibre by removing
the surrounding letters. P12 and constancy on a two-sided
cell then give {\rm(C1)}. This is the argument of
\cite[Remark~3.4]{Guilhot} and Section~\ref{sub:affinput}.
\end{proof}

\roomfor{13}

\subsection{Partitions and incidence on a finite ball}\label{sub:test}

Define $\mathcal A_N$ by taking the finitely many linear
tests of Lemma~\ref{lem:sign} for all the products in
\cite[Theorem~3.1]{SeriesII} at inputs $w\in\mathcal B_N$, with
the trace factors there. Add the coordinate hyperplanes
and all sign images. Basis expansions up to length $2N$
suffice.

\roomfor{11}
\begin{theorem}[An affine decision criterion]\label{th:test}
Take $N=R_2+1$. Then the following statements hold.
\begin{enumerate}
\item The three partitions on $W$ are constant on each
facet of $\mathcal A_N$. The number of left cells at any
weight is at most $|\mathcal B_{m^2-1}|$.
\item For each facet and incident chamber use the left
detectors on $\mathcal B_N$ to form their partitions of
this ball. On the ball take the join of the incident
chamber partitions and all edges $u\longleftrightarrow su$
with $s$ of weight zero on the facet and both ends in the
ball. The condition that this join equal the facet partition
for every facet is necessary and sufficient for
Conjecture~A on $W$.
\item The same test works on the positive domain, omitting
the edges. In either test one can use any finite complete
arrangement known to give constancy of the partitions.
\item The smallest complete arrangement for A{\rm(a)} is computable.
Keep the coordinate hyperplanes. Keep a noncoordinate
$H\in\mathcal A_N$ precisely if, for some codimension-one
facet $F\subset H$ of $\mathcal A_N$, the left cell partitions on $F$ and on
its two incident chambers do not all agree on $\mathcal B_{R_2}$.
\end{enumerate}
\end{theorem}
\begin{proof}
For a single weight every left or right cell meets the
smaller ball by Theorem~\ref{th:short}. For two weights
every nonempty intersection of two such cells has a
representative in $\mathcal B_N$. Thus two partitions agreeing
there agree everywhere. Indeed, a class of the first split
between two classes of the second would give representatives
of both intersections on the ball. This proves the first
assertion by \cite[Theorem~3.1]{SeriesII}. For two-sided cells
one can also take the join of the one-sided partitions
directly on the ball. Every meeting between a left and
a right cell is seen there, so this gives precisely the
restriction of the global join.

For the incidence test consider a chain in the global join
between two elements of the ball. Regard a chamber class as a
single vertex, with vertices in different chamber partitions
linked when they meet. Every element belongs to a class in
each incident chamber. A change of chamber at the same element
can be made at a short representative of the intersection.
A zero-weight simple step between chamber classes can be
replaced by one in the ball by the third assertion of
Theorem~\ref{th:short}, reversing the step if necessary.
Inside any one chamber class the ball test uses the entire
restricted equivalence. This replaces the chain by one in
the ball. Conversely every step in the test is global.
If the ball test succeeds, no incident chamber cell splits
between facet cells, since Theorem~\ref{th:short}(2) would
witness such a split on the ball. Move arbitrary endpoints
into the ball within their respective cells of one incident
chamber. The moves preserve their facet classes, and the
ball test joins the representatives of any two endpoints
in the same facet cell. Thus the test gives exactly the left formula~\eqref{eq:join}.
Inversion gives the right formula, and joining the two gives
the two-sided formula by \cite[Theorem~3.1]{SeriesII}.

Finally the join at a given $X$ is unchanged on refining
an arrangement with constant partitions on facets. Every
refined incident chamber is in an old incident chamber.
Conversely, for an old chamber containing $Y$ and incident
at $X$, the lexicographic weight $(X,Y,Z)$ for generic
$Z$ is in a refined incident chamber inside it. The zero
set is unchanged at $X$. Use a common refinement to compare
two arrangements. This proves necessity even when the
arrangement asserting A was unspecified. The positive proof
uses the same chains without the translation steps.

By Theorem~\ref{th:short}(2), equality of two left partitions
on $\mathcal B_{R_2}$ gives equality on $W$, as above.
The integral hypotheses of \cite[Corollary~6.7]{SeriesIII}
hold by Section~\ref{sub:affinput}, including at zero weights.
If every comparison for $H$ gives equality, delete $H$.
Completeness is preserved since $H$ is noncoordinate.
Each chamber after deletion is either unchanged or the
union of two old chambers and their common relatively
open facet. Thus left cells are constant on each new
chamber. Inversion and the join give two-sided constancy,
so the cited corollary gives A{\rm(a)} on the smaller arrangement.
Conversely the smallest arrangement is contained in
$\mathcal A_N$. If it omits $H$, each such triple lies in
one of its chambers. Thus the comparisons select exactly
the hyperplanes of the smallest arrangement.
\end{proof}

\begin{remark}\label{rem:decision}
Theorem~\ref{th:test} uses finite sign feasibility and
Hecke products in a specified ball. It decides the question
for each given affine diagram, without a uniform assertion
that the equalities pass for all affine diagrams. For $\widetilde C_2$
the two primitive dominant translations are by $(1,0)$
and $(1,1)$ in the coordinates of Proposition~\ref{prop:gun}.
Their lengths are $4,6$ and their orbit sizes are both
four. Thus $B=40$, and radius $41$ suffices for the
incidence test. The explicit partitions in
\cite{Guilhot,GPC} give much smaller descriptions.

For the infinite dihedral group on $s,t$, the smallest
complete arrangement consists of the coordinates and
$L(s)=\pm L(t)$. Indeed the formulas in
Section~\ref{sub:parind} give constancy on the open
chambers. At equal positive weights $s\sim_L ts$ by
the simple products, whereas for $L(t)>L(s)>0$
the factor $t$ gives $\ba_L(ts)>\ba_L(s)$. This
detects the equality wall. Sign changes give the other
wall, and completeness requires the coordinates.
\end{remark}

\roomfor{7}

\subsection{Finite parabolic values and the integral filtration}
\label{sub:finitevalues}

\begin{theorem}\label{th:affine}
In irreducible affine type, form a list $\mathcal V$ of
linear forms as follows. In each finite standard parabolic
take the sign tests of Lemma~\ref{lem:sign} for the degree
detectors of Section~\ref{sub:prior}. Collect the value
forms, including the zero form, on all facets in the strictly
positive orthant, in every dimension. Pull them back to
$\Lambda$.
For a product of affine and possibly finite components,
form such a list $\mathcal V_i$ for each component
(including the whole component if it is finite) and use
\[
       \mathcal V=
       \left\{\lambda_1+\cdots+\lambda_r:
                          \lambda_i\in\mathcal V_i\right\},
\]
where the forms on different components are pulled back
to the parameter lattice of the product. Compare all
pairs in $\mathcal V$, discarding differences that vanish
identically after pullback. The resulting arrangement,
with coordinates and sign images, controls all levels,
leading tables and partitions. Refinement holds for all
incident facets. At every
ordered weight $L$ each two-sided cell meets a finite
standard parabolic and
\[
     \ba_L(W)=\bigcup_{K\ \mathrm{spherical}}
                       \ba_{L|_K}(W_K).
\]

More generally, for the same group $W$, suppose a finite
complete arrangement has constant two-sided partitions on
its open chambers.
On each facet $\ba$ is linear at each index and all
three partitions are constant. Every incidence of
facets gives the integral filtration
\cite[(6.4)]{SeriesIV}. In particular A implies B
in affine type.
\end{theorem}
\begin{proof}
First take an irreducible component. The finite standard
parabolics give a finite list of forms by taking all
possible expressions for their values, from the finite
local products of \cite[Theorem~3.1]{SeriesII} and
Lemma~\ref{lem:sign}. At a positive integral affine
weight the use of this \emph{parabolic} list depends
on the affine input of Section~\ref{sub:affinput}:
P12 and the fact that every two-sided cell meets a
finite standard parabolic. In particular, for the
general unequal-parameter affine types we use Tang's
preprint~\cite[Theorem~1.1]{TangAff} and, in
types $\widetilde B,\widetilde C,\widetilde F_4$,
the finite parabolic attainment in
\cite[Theorems~6.1 and 7.1]{TangAff} through
\cite[Propositions~4.3 and 4.5]{TangAff}, as explained
in that section. For simply laced affine type,
the infinite dihedral group and $\widetilde G_2$ the respective inputs are
also specified there. The finite standard parabolic
attainment does not follow merely from the finiteness
of a detector list. For each $w$, take such a
parabolic witness in its two-sided cell. Its
intrinsic value is the ambient value by P12, and
(H1) makes the value constant on that cell. Hence
the list supplies all values at positive integral
weights. For a finite component we can use the
whole component as a finite parabolic.

For a product $W=W_1\times\cdots\times W_r$ the
canonical basis is the tensor product basis, so the
structure coefficient with output
$z=(z_1,\ldots,z_r)$ is the product of the
corresponding structure coefficients in the components.
The degree of a nonzero product is the sum of its
degrees, giving the upper bound
\[
             \ba_L(z)\le\sum_i\ba_{L|_{W_i}}(z_i).
\]
For the reverse bound choose in \emph{each} component
inputs attaining the displayed component value and
combine them to form the two inputs in $W$. Their
coefficient is a product of nonzero polynomials,
whose leading coefficient is nonzero. Thus equality
holds. In particular the possible expressions to be
compared in the product are the forms in the indicated
sum list $\mathcal V$. Differences in distinct components
can cancel or change the sign of their sum. We therefore
compare the full sums to control the order of the levels.

The integral hypothesis on all zero sets in the
finite and affine factors follows from the affine
and finite inputs and the zero-weight reduction of
Section~\ref{sub:affinput}, and passes to products by
tensor products. Apply \cite[Theorem~5.1]{SeriesIII}
on the strictly positive orthant to the finite list
supplying all positive integral values. Passage to all
zero sets and sign images by \cite[Corollary~5.6]{SeriesIII}
gives the levels, leading tables, partitions and refinement
at ordered weights. On a signed facet the coordinate signs
are fixed, so a single sign isomorphism transports the
leading tables throughout the facet.

We can now transfer the parabolic witnesses themselves.
Let $X$ be a nonnegative ordered weight and $w\in W$.
Choose a positive chamber incident at $X$, for example
by following $X$ lexicographically with a generic
positive weight. By Lemma~\ref{lem:sign} that chamber
contains a positive integral weight $Y$. In each component,
Section~\ref{sub:affinput} gives an element $d_i$ of the
two-sided $Y_i$-cell of $w_i$ in some finite standard
parabolic $W_{K_i}$, where $Y_i$ is the restriction of $Y$.
Then $K=\bigcup_i K_i$ is spherical and $d=(d_i)_i\in W_K$.
The product formula for the cells gives $w\sim_{LR}^Y d$.
Refinement gives $w\sim_{LR}^X d$. Thus
\[
      \ba_X(w)=\ba_X(d)=\ba_{X|_K}(d)
\]
by {\rm(H1)} and parabolic restriction
\cite[Theorem~4.7]{SeriesII}. The same restriction gives
the reverse inclusion for the sets of values.
The sign isomorphism of Section~\ref{sub:weight}
preserves cells and degrees, giving the assertion
for arbitrary ordered weights.

Alternatively, to obtain a finite arrangement controlling
levels, leading tables and partitions without using
parabolic intersection, one can take the expressions
given by the detectors on $\mathcal B_{m^2-1}$ by
Theorem~\ref{th:short}.
For a product take these balls
in the affine factors and all indices in the finite
factors, then form the same sums of their lists and
compare the sums. This alternative arrangement
does not require finite parabolic attainment, but
may have more hyperplanes.

For the more general assertion,
\cite[Corollary~6.7]{SeriesIII} gives constancy of all
three partitions on every facet of the given arrangement.
Apply \cite[Theorem~6.1]{SeriesIII} on each facet for
linearity and \cite[Theorem~6.3 and Corollary~6.4]{SeriesIV}
for the integral filtrations and the implication from A
to B. These deductions require no parabolic intersection
result.
\end{proof}

\begin{example}\label{ex:paraff}
Let $W$ have type $\widetilde C_n$, $n\ge3$, and denote
the two end weights by $b,c$ and the interior weight by
$a$. In the positive region the parabolics obtained by
deleting one end force all the hyperplanes
$b=ja$ and $c=ja$, $1\le j<n$. For example in
$\widetilde C_3$ the element $p$ which is longest in the
$B_3$ factor at the $b$ end has value $6a+3b$.
Every element in the same two-sided cell on a fixed
chamber has this value throughout the chamber, independently
of $c$. For additional necessary hyperplanes from the
affine support ideals see \cite[\S5]{ZAffine}.
\end{example}

\subsection{Computing all three affine preorders}\label{sub:affpre}

\cite[Theorem~5.20]{SeriesIV} gives a finite arrangement
for the preorders. We now show how to find one.
The question is how to certify the absence of a path
without knowing a length bound for the intermediate
vertices. The following test uses the short \emph{suffix}
in Theorem~\ref{th:short}.

Fix a weight $L$, put $K_L=\Frac(A_L)$ and write
$H=K_L\otimes_{A_L}\HH_L$, $H[I]=K_L\otimes_{A_L}\HH_L[I]$.
For a union $U$ of left cells define
\[
       D(U)=\sum_{v\in U\cap\mathcal B_B} H C_v,\qquad
       U_e=U\cap\{\ba_L=e\}.
\]
Write $H_{\ge e}=H[\ba_L\ge e]$ and use analogous
notation for the strict cut.

\begin{proposition}[An ideal test on a word ball]\label{prop:affideal}
The set $U$ is left lower if and only if for every value $e$
\begin{equation}\label{eq:affideal}
         D(U)\cap H_{\ge e}\ \subseteq\
                         H_{>e}+D(U_e).
\end{equation}
Both cuts are generated as left ideals by their canonical
indices of length at most $B$. The test on the right
uses the same ball and inversion.
\end{proposition}
\begin{proof}
For $w\in U$ take $w=p\cdot v$ with $v$ the specified
short suffix. In particular $v\in U$. The element
$C_p C_v$ belongs to $D(U)$ and has leading word $w$
with coefficient one and only shorter corrections.
If $U$ is lower, all terms are in $U$ and induction
on length gives $D(U)=H[U]$. This proves the assertion
about cuts. For arbitrary $U$, the same argument modulo
$H_{>e}$ gives
\[
                   H_{>e}+D(U_e)=H_{>e}+H[U_e].
\]
Indeed terms at value $e$ in a product from the left
with $C_v$, $v\in U_e$, belong to the left cell of $v$
by {\rm(H1)}, and all other terms have larger value.
This proves necessity.

Conversely the products $C_p C_v$ above are bar fixed
and have integral coefficients. Eliminate shorter
indices in $U$ to obtain the vectors of
\cite[Lemma~5.3]{SeriesIV}. The weak lower set of any
two-sided cell of value $e$ lies in $\{\ba_L\ge e\}$.
Hence~\eqref{eq:affideal} verifies the vanishing needed
in that lemma. We get $H[U]\subseteq D(U)$. For a
vector of $D(U)$ subtract all its terms in $U$. If a
nonzero vector remains, take the least value $e$ on its
support. Then~\eqref{eq:affideal} excludes all its terms
of value $e$, a contradiction. Thus $H[U]=D(U)$, which
is left stable. Extension to $K_L$ detects nonzero
coefficients faithfully.
\end{proof}

\begin{example}\label{ex:idealA}
In $\widetilde A_2$ at equal positive weight $a$, take
the left cell $U$ of a letter $s$ and a different letter
$t$. Put $w=sts$. Then
$C_{st}C_s=C_w+C_s$, so $C_w\in D(U)$.
Its value is $3a$ by P12, whereas $U$ has value $a$.
The test at $3a$ fails. By contrast, taking all left
cells with right descent $s$ gives $H C_s$ by the
eigenspace argument in \cite[Example~5.21]{SeriesIV}.
In infinite dihedral type with $L(s)=0<L(t)=a$ the
cell $\{1,s\}$ generates $H$ already from $C_s=T_s$.
The nonzero element $C_t$ violates the test at $a$.
\end{example}

\begin{theorem}[Effective affine preorders]\label{th:affpre}
From an irreducible affine Coxeter diagram one can compute a finite
rational arrangement controlling all three preorders,
together with the orders of the cells on each facet.
One can also compute a radius $N\ge B$ such that, at
every ordered weight, each true comparison between
elements of $\mathcal B_B$ is witnessed by a path of
simple multiplication steps in $\mathcal B_N$.
\end{theorem}
\begin{proof}
\smallskip
\noindent\emph{A finite free module.}
We describe the left-module version of the Bernstein
basis of Section~\ref{sub:affinput}, including the
needed change of coordinates at arbitrary ordered
weights. Over $K_L$ the elements $\theta_\nu$,
$\nu\in\mathcal T$, form the Laurent monomials of
a subalgebra $R=K_L[\mathcal T]$. A left $R$-basis of
$H$ is
\[
                        b_g=T_{g^{-1}}^{-1}\qquad(g\in W_0).
\]
Here are direct details to allow all specializations.
The dominant translations multiply length-additively,
so the definition of $\theta$ extends multiplicatively
to the lattice. For strictly dominant $\nu$,
$\ell(t_\nu g)=\ell(t_\nu)-\ell(g)$ by counting
separating hyperplanes. For a positive root $\alpha$,
the final alcove is in the strip just below
$\alpha(\nu)$ if $g^{-1}\alpha$ is negative and just
above otherwise. Consequently
\[
                       \theta_\nu b_g=T_{t_\nu g}.
\]
Translating a finite list of exponents by a sufficiently
dominant $\mu$ gives linear independence of all
$\theta_\nu b_g$ by left multiplication by $\theta_\mu$.
For spanning, expand $T_{t_\mu}T_x$ along a reduced
expression for $x$. Every index has the form $t_\mu y$
for a subword product $y$ of that expression. Choose
$\mu$ so large that $\mu+\lambda$ is strictly dominant
for all the finitely many $y=t_\lambda g$ in question.
The displayed identity applies to every term, and
multiplication by $\theta_{-\mu}$ gives the desired
expansion of $T_x$. All these steps are finite and
independent of nonvanishing assumptions on the weights.

\smallskip
\noindent\emph{Lower sets.}
The left ideal $D(U)$ is now the $R$-submodule of $R^m$
generated by the finitely many vectors $b_g C_v$ for
$g\in W_0$ and $v\in U\cap\mathcal B_B$. Use the same
description for the two cuts and for $D(U_e)$.
The module operations of Section~\ref{sub:affinput}
therefore decide~\eqref{eq:affideal}. At a given weight
we need just the partition and values on $\mathcal B_B$
to specify these lists, by \cite[Theorem~3.1]{SeriesII}
and Theorem~\ref{th:short}. Enumerate unions of left cells and
use Proposition~\ref{prop:affideal}. An index is below
another precisely when it belongs to every lower set
containing the other. Inversion and transitive closure
of the two relations give the other sides. The closure
can be taken on $\mathcal B_B$, since $w^\circ$ meets
both one-sided cells of $w$ simultaneously.

\smallskip
\noindent\emph{Uniformity.}
Perform these operations with monomials represented
by forms in $\Lambda$, using finite sums and fractions
for field arithmetic. To test a field element for zero,
collect the equal exponents in its numerator, deciding
equality by linear signs. An inverse is used only after
a nonzero test. Together with Lemma~\ref{lem:sign} this
gives a finitely branching procedure, discarding infeasible
finite sign systems by rational linear inequalities.
It terminates at each ordered weight, since the field
operations and the module algorithms do. If the tree
were infinite, successive choices of children with
infinitely many descendants would give an infinite
branch. The diagonal argument in \cite[Theorem~5.1]{SeriesIII}
realizes every sign along the branch by one ordered
weight. This contradicts termination there. The union
of the tests thus gives a computable finite arrangement.
The representatives $w^\circ$ work independently of
the weight, so it controls the entire relations.

Finally increase the path radius from $B$, checking by
finite signs at each radius whether all comparisons
on $\mathcal B_B$ just determined hold using only
vertices in that radius. Termination follows by the
compactness argument of \cite[Theorem~5.20]{SeriesIV}
applied to this particular ball. Otherwise, for one
fixed pair and side, there would be weights admitting
the comparison but no path of radius $n$ for arbitrarily
large $n$. Pass to a subsequence with fixed signs for
the computed arrangement and eventually constant signs
on every lattice element. The limiting ordered weight
has the comparison. A single finite path witnessing it
persists along the subsequence by Lemma~\ref{lem:sign},
a contradiction.
\end{proof}

The radius for the path search can differ from the
explicit radius in Theorem~\ref{th:test}, which tests
generation of an equivalence by known partitions.

\section{When a parabolic retains its cells}\label{sec:parthreshold}

We now work without the integral hypothesis, even on the
parabolic. We first sharpen the sufficient condition of
Guilhot recalled in Section~\ref{sub:parind}. The result
will let us transfer failures of generation to systems for
which no description of the ambient cells is available.

For $K\subseteq S$ and $t\notin K$ write
\[
 J_t=\{s\in K:m_{st}=2\},\qquad
 W_K^{J_t}=W_K\cap W^{J_t}.
\]

\subsection{Retention of a single cell}\label{sub:individual}

We use degrees of matrix entries in the parabolic cell
basis. The matrices can be infinite, with each column
finitely supported. Let $D$ be a left cell of $W_K$.
For $x\in W_K$ write
\[
        T_x\bar C_b=\sum_{c\in D}r^D_{x,c,b}\bar C_c
                      \qquad (b\in D)
\]
in $V_D^L$.

\begin{theorem}[Individual parabolic cells]\label{th:onecell}
For a nonnegative ordered weight, $D$ is a left cell
of $W$ if and only if
\begin{equation}\label{eq:onecell}
      \deg r^D_{x,c,b}< L(t)
      \quad(t\notin K,\ x\in W_K^{J_t},\ b,c\in D).
\end{equation}
When these conditions hold, the ambient module is the
extension of $V_D^L$ on which each outside generator
$T_t$ acts by $-v^{-L(t)}$. Inversion gives the
right-handed criterion.
\end{theorem}
\begin{proof}
Suppose $D$ is an ambient left cell. Each $t\notin K$
has positive weight, since otherwise $tb\sim_L b$ for
$b\in D$ by~\eqref{eq:zero}. In the induced module
of~\eqref{eq:induce} the span of the $\bar C_{yb}$ for
$y\ne1$, $b\in D$, is a submodule. Indeed $yb\le_L b$
in $W$, and any arrow back into $D$ would put $yb$
in the ambient left cell $D$.

On the quotient by this submodule the parabolic action
is that on $V_D^L$. Also $C_tC_b=C_{tb}$ by triangularity,
so $T_t$ acts by $-v^{-L(t)}$. For $x\in W_K^{J_t}$
we have $xt\in W^K$. Indeed $x\cdot t$ is reduced and no
braid can be the first to move its final $t$. A commutation
would require a right descent of $x$ in $J_t$ and a
longer braid ending in $t$ would require two occurrences
of $t$. Apply~\eqref{eq:induce} with representative $xt$.
The image of $T_{xt}\otimes\bar C_b$ on the quotient has
all coefficients of strictly negative degree. It equals
$-v^{-L(t)}T_x\bar C_b$, proving~\eqref{eq:onecell}.

Conversely, $x=1$ in~\eqref{eq:onecell} shows that
$L(t)>0$ for $t\notin K$. Define the proposed outside
actions on $V_D^L$. The quadratic and even mixed braid
relations hold, and odd braids between outside generators
use the same scalar. If $s\in K$, $t\notin K$ and
$m_{st}$ is odd, then $s\in W_K^{J_t}$ and $L(s)=L(t)$.
For any nonzero vector $\xi$ in $V_D^L$,
\[
               \deg(T_s\xi)<L(s)+\deg\xi .
\]
Only finitely many entries are used here. Hence there
is no eigenvector of eigenvalue $v^{L(s)}$. Every vector
in the image of $T_s+v^{-L(s)}$ satisfies that
eigenvalue equation, so $T_s=-v^{-L(s)}$ as well.
This proves the remaining braid relations. The extension
respects bar since $\overline{T_t}=T_t^{-1}$.

Consider the bar-compatible action map
\[
       \HH_L\otimes_{\HH_K}V_D^L\longrightarrow V_D^L
\]
with this extension as target. For $y\in W^K$, $y\ne1$,
choose a reduced expression of the form
\begin{equation}\label{eq:blocks}
            y=x_1t_1\cdots x_m t_m,\qquad
      t_i\notin K,\quad x_i\in W_K^{J_{t_i}} .
\end{equation}
Starting with arbitrary $K$-blocks, factor off the
right $J_{t_i}$-part of each and commute it past $t_i$
into the next block, in order from left to right.
This preserves reducedness. The last $K$-block is empty
by minimality of $y$. Each $T_{x_i}T_{t_i}$ now acts
with all entries of strictly negative degree. Hence
$T_y\otimes\bar C_b$ maps to a vector of strictly negative
degree. The inverse of~\eqref{eq:induce} gives the same
strict bound for the image of $\bar C_{yb}$. It is bar
fixed in a bar-fixed basis and must vanish.

The kernel therefore has precisely the basis with
$y\ne1$. No path starting at $b\in D$ can leave the
induced section and return to it, since it is the
difference of two lower sets. No path inside it that
enters this kernel can return to $D$. As parabolic
equivalences already hold in the ambient group, $D$
is a whole left cell, with the asserted action.
\end{proof}

\begin{example}\label{ex:onecell}
Take $K=\{s\}$ in type $A_2$ on $\{s,t\}$ and give both
letters weight $a>0$. The two parabolic cells are
$\{1\},\{s\}$. The eigenvalues of $T_s$ are $-v^{-a}$
and $v^a$, respectively. The bounds for $x=1,s$ are
strict precisely on the first cell. It stays a singleton,
whereas $s$ and $ts$ belong to one ambient left cell.
Indeed $C_t C_s=C_{ts}$ and $C_s C_{ts}=C_{sts}+C_s$.
\end{example}

\subsection{Removing all letters above a given degree}\label{sub:oplow}

Theorem~\ref{th:onecell} concerns a single cell.
We give a criterion for an entire quotient, in
which even the coefficients of products with
arbitrary inputs can be recovered. For now take
any nonnegative ordered weight $L$ with degree
group $\Gamma$. Let $E\subseteq\Gamma$ be an
initial segment containing zero, so that
$\gamma\le\eta\in E$ implies $\gamma\in E$.
A degree in $E$ will also allow the degree
$-\infty$ of zero. Put
\[
            J=\{s\in S:L(s)\in E\}.
\]
For $K\subseteq S$ use the intrinsic preorders
and coefficients in $W_K$ to define
\begin{equation}\label{eq:oplowcut}
 U_K(E)=\{w\in W_K:\deg h^K_{x,y,z}\in E
        \text{ whenever } x,y,z\in W_K,\
                         w\le_{LR}^{W_K}z\}.
\end{equation}
This is an upper set. Its complement spans
a two-sided ideal. Moreover it is the largest
upper set such that all product coefficients
in the associated canonical quotient have
degrees in $E$. Indeed any input in the omitted
lower set can give outputs only in that set.
No maximum defining $\ba$ is needed.

For a related scalar quotient with one added generator
of strictly largest weight $b$, see
\cite[round~18, arbitrary commuting core, \S9]{TangArchive}.
There the weights are positive integers, the core satisfies
P1 and P4, and the cutoff is an integer strictly below $b$.
Here we remove all generators outside an arbitrary initial
segment at once. We first identify the canonical kernel
and all retained coefficients without assuming P1 or P4.

\begin{theorem}[Restriction of the lower values]\label{th:oplow}
For every $K$ with $J\subseteq K\subseteq S$ we have
\[
                       U_K(E)=U_J(E).
\]
For $z$ in this common set and arbitrary $x,y\in W$
one has
\begin{equation}\label{eq:oplowtable}
   h^S_{x,y,z}=
   \begin{cases}
       h^J_{x,y,z}& x,y\in W_J,\\
       0&\text{otherwise}.
   \end{cases}
\end{equation}
All three preorders there agree with those of $W_J$.
The cells are whole ambient cells, with each
outside simple $T_t$ acting by $-v^{-L(t)}$ on
their modules on the relevant sides.

If the values exist and P4 holds in $W_J$, the
common set consists of precisely the $w\in W$
with all output degrees in $E$. At each such $w$
the ambient value exists and equals the intrinsic
value. If {\rm(H1)--(H4)} hold in $W_J$, they hold
on these levels, including the support rules for
coefficients with arbitrary ambient inputs.
\end{theorem}
\begin{proof}
We first note the lower bound
\begin{equation}\label{eq:oplowseam}
     h_{u t,t r,u t r}=v^{L(t)}+v^{-L(t)}
       \qquad (u\cdot t\cdot r\ \text{reduced},\ L(t)>0).
\end{equation}
In the product of the two leading standard terms
use
\[
       T_{ut}T_{tr}=T_u T_r+
                      (v^{L(t)}-v^{-L(t)})T_{utr}.
\]
The first product has strictly shorter support.
Each input correction in the canonical product
has strictly negative scalar degree, and the sum
of the two input lengths after such a change is
at most $\ell(utr)$. To contribute at this length
the standard product must add lengths and then
has coefficient one. No longer terms occur.
Thus the nonnegative part of the coefficient in
\eqref{eq:oplowseam} is $v^{L(t)}$, and bar
invariance proves the formula. In particular
every word outside $W_J$ has an output degree
outside $E$.

Write $U=U_J(E)$ and let $Q$ be the quotient of
$\HH_J$ by the canonical span of $W_J\setminus U$.
Write $\bar C_w$ for the canonical images.
The standard and canonical bases restrict to
parabolics. There is a surjective algebra map
\[
 \HH_L\longrightarrow Q,\qquad
     T_s\longmapsto\bar T_s\ (s\in J),\qquad
     T_t\longmapsto -v^{-L(t)}\ (t\notin J).
\]
Indeed a finite mixed exponent is even since
the two weights differ. The scalar images agree
on odd edges outside $J$, and the map commutes
with bar. On the $\bar C$-basis of $Q$ all the
entries of left multiplication by $\bar T_x$,
$x\in W_J$, have degrees in $E$. This follows
from~\eqref{eq:oplowcut} and the nonpositive
degrees of the change of basis. The image of
$T_y$ itself has coefficient degrees at most
zero for $y\in W_J$.

For a reduced word outside $W_J$ write
$w=x_0 t_1 x_1\cdots t_m x_m$ with $x_i\in W_J$
and $t_i\notin J$. Start at the image of $T_{x_m}$.
Each factor $T_{x_{i-1}}T_{t_i}$ on the left
strictly lowers the largest degree of any vector
with nonzero image. In fact the increase from
the first letter block is bounded by a member
of $E$ on the finite support in use, whereas
the scalar from $t_i$ subtracts $L(t_i)\notin E$.
The image of $T_w$ therefore has strictly negative
coefficient degrees. The same is true of $C_w$
by triangularity. Its image is bar invariant in
a bar invariant basis and must vanish.

The kernel is now exactly the canonical span of
$W\setminus U$. This proves~\eqref{eq:oplowtable}
and the preorder and module assertions. It also
gives $U\subseteq U_S(E)$. For the reverse inclusion
use~\eqref{eq:oplowseam} and restriction of products
and comparisons from $W_J$. The same proof applies
with $K$ in place of $S$.

Under P4 in $W_J$, $U$ is exactly the set on which
the intrinsic values belong to $E$. A word omitted
in $W_J$ already has a degree outside $E$ there.
This proves the precise ambient description.
Finally the trace of every retained canonical vector
is unchanged on inclusion of parabolics. On each
retained level the leading products and all the
actions are read in~\eqref{eq:oplowtable}, proving
the last assertion.
\end{proof}

For an individual $z$ with $\Delta(z)<\infty$,
take $E=\{\gamma:\gamma\le\Delta(z)\}$.
The inequalities~\cite[(4.4)]{SeriesII} ending
at $z$ then hold precisely when $z\in W_J$ and
the intrinsic inequalities at $z$ hold in $W_J$.
Here $\Delta(z)$ is unchanged in every standard
parabolic containing $z$. This test uses only
Theorem~\ref{th:oplow}.

The lower bound for a spherical factor is due, at
positive integral weights, to \cite[round~18, finite
sources, \S9, (9.1)]{TangArchive}. See also
\cite[Theorem~3.4]{SeriesV} for a coefficient bound
at nonnegative ordered weights. For the particular
factor $d_P$ defined in Section~\ref{sub:prior} one
can exhibit a single coefficient of degree exactly
$L(w_P)$ at every output $z$ having this factor,
without assuming the existence of $\ba_L(z)$.
Indeed $\pi_I^+(z)=p\cdot d\cdot q$ in the
positive system with $d$ the longest element
of a conjugate of $J_P$ by $W_I$, where
$I=\{s:L(s)=0\}$. This uses the count of positive
letters in a reduced expression. In that system
$p,q^{-1}$ are minimal for the indicated parabolic.
As in the proof of \cite[Theorem~5.7]{SeriesII} write
$C_{pd}=E_p C_d$ and $C_{dq}=C_d F_q$. Then
$E_p C_d F_q$ has coefficient one at $C_{pdq}$
by length, since every choice except that of
the three leading terms is shorter. Thus the
coefficient at $C_{pdq}$ in $C_{pd}C_{dq}$ is the
scalar in $C_d^2$, of degree $L(w_P)$. Apply
\eqref{eq:zero} with the group component of $z$
in the second input. No maximality of $P$ is
required.

\begin{proposition}[A trace estimate below a simple weight]\leavevmode\label{prop:oplowtrace}
Let $b>0$, $E=\{\gamma:\gamma<b\}$ and
$J=\{s:L(s)<b\}$. Suppose the intrinsic
values in $W_J$ exist and satisfy P1 and P4.
Then
\begin{equation}\label{eq:oplowtrace}
        z\notin U_J(E)\quad\Longrightarrow\quad
                              \Delta(z)\ge b .
\end{equation}
Thus all the inequalities~\cite[(4.4)]{SeriesII}
with $\Delta(z)<b$ hold in $W$.
\end{proposition}
\begin{proof}
Write $\rho$ for the quotient map of
Theorem~\ref{th:oplow}. Define a linear
functional $\chi$ on $Q$ by
$\chi(\bar C_z)=\tau(C_z)$ for $z\in U_J(E)$.
For $u,r\in W_J$ we have
\[
           \deg\chi(\bar T_u\bar T_r)\le0 .
\]
In canonical coordinates each retained output
degree is bounded by its intrinsic value and
hence by its $\Delta$, and the changes at both
inputs have nonpositive degrees.

We claim that $\tau-\chi\rho$ has degree at
most $-b$ on each standard vector. Inside $W_J$
only discarded canonical indices contribute,
and these have $\Delta\ge b$ by P1 and P4.
Outside $W_J$ the trace is zero. Use the same
block expression as in Theorem~\ref{th:oplow},
with $m\ge1$. Before the scalar factors from
$t_1,\ldots,t_m$, multiply the first $m$ standard
blocks in $Q$. Their coefficients have degrees
at most $(m-1)b$, by the bound in that proof.
The last block adds no degree after applying
$\chi$, by the displayed inequality with the
first input changed to canonical coordinates.
The $m$ scalars have total degree at most $-mb$,
proving the claim.

Triangularity gives the same bound on every
$C_z$. For $z\notin U_J(E)$ we have
$\rho(C_z)=0$, proving~\eqref{eq:oplowtrace}.
At a retained endpoint $z$, every $w\ge_{LR}z$
is retained, so~\eqref{eq:oplowtable} and
the intrinsic P1 and P4 give the asserted
inequalities.
\end{proof}

\begin{corollary}\label{cor:oplowequal}
Let $a<b$ be the two smallest distinct positive
simple weights in an arbitrary finite-rank system.
All ambient values below $b$ and the assertions
{\rm(H1)--(H4)} on them are determined unconditionally.
More precisely take $J=\{s:L(s)<b\}$ and use the
positive system of $W_J$ obtained by removing
its zero set $I$. For $w=xg\in W_J$ with
$x\in\widetilde W_J$ and $g\in W_I$, retain exactly
the elements with
\[
                 a\,\ba_{\rm eq}(x)<b ,
\]
where $\ba_{\rm eq}$ uses weight one in that
positive system. The ambient value is then
$a\,\ba_{\rm eq}(x)$ and the cells are given
by~\eqref{eq:zero}. Every other element has
some output degree at least $b$.
\end{corollary}
\begin{proof}
Every positive simple reflection in the new system
has weight $a$, even if its simple reflections
belong to several classes. Apply the equal parameter
result of Section~\ref{sub:properties} on finite-rank
standard parabolics and \cite[Proposition~3.4]{SeriesII}
for the possibly infinite rank positive system.
Use~\eqref{eq:zero} and Theorem~\ref{th:oplow}
for the initial segment of degrees strictly below $b$.
\end{proof}

\begin{corollary}[Intervals to be tested]\label{cor:oplowtest}
For a nonnegative integral weight let
$b_1<\cdots<b_r$ be the distinct positive
simple weights, $K_j=\{s:L(s)\le b_j\}$ and
$M_j=M(L|_{K_j})$. Then P1 and P4 hold in $W$
if and only if, for every $2\le j\le r$, the
intrinsic inequalities~\cite[(4.4)]{SeriesII}
in $W_{K_j}$ hold for the endpoints $z$ with
\[
                      b_j\le\Delta(z)<M_j .
\]
Once these pass, to obtain {\rm(H1)--(H4)}
it is necessary and sufficient to check P2 and
P15 in $W_{K_j}$ for $2\le j\le r$ only on
the levels in $[b_j,M_j)$. The values for these
tests are obtained by taking the degree of the product
coefficient in any nonzero detecting term as in Section~\ref{sub:prior}
and \cite[(6.5)]{SeriesII}.
\end{corollary}
\begin{proof}
An intrinsic inequality is also an ambient
inequality, since the products and comparisons
in a parabolic remain valid in the larger group.
For sufficiency start in $W_{K_1}$ by the
equal parameter argument above. If there are
no positive letters use group multiplication.
At stage $j$, Proposition~\ref{prop:oplowtrace}
handles all endpoints below $b_j$ in the trace
test. \cite[Proposition~5.1]{SeriesII} handles all
those at or above $M_j$. This proves P1 and P4
by~\cite[(4.4)]{SeriesII}, and gives {\rm(T)}
by \cite[Lemma~4.1]{SeriesII}.

For the last assertion necessity follows from
\cite[Proposition~3.4]{SeriesII}. In the same
induction the levels below $b_j$ have the full
properties by Theorem~\ref{th:oplow}, and the
top level has them by \cite[Theorem~5.14]{SeriesII}.
Apply \cite[Corollary~4.10]{SeriesII}.
\end{proof}

In particular a stage with $b_j=M_j$ requires
no new tests. At such a stage the transfer of
{\rm(H1)--(H4)} from the preceding parabolic
holds even at ordered weights, by the two
theorems used in the last paragraph.

All the letters of weight zero must be retained
when $0\in E$. Omitting even one would separate
the identity from a member of its own cell.
At the upper endpoint an entire weight class
can be removed when its weight is strictly
above the retained degrees. The theorem allows
one to keep some of the letters at such a
higher weight in an intermediate $K$, even
when their ambient class splits on restriction.
It does not assert removal of a letter whose
weight belongs to the retained degrees.

\begin{example}\label{ex:oplow}
Take $m_{rs}=3$, $m_{si}=4$, $m_{ri}=2$. Adjoin
$t$ with $m_{tu}=4$ for $u=i,r,s$. Put
$L(i)=0$, $L(r)=L(s)=a>0$, $L(t)=3a$.
Below $3a$ use $J=\{i,r,s\}$. In its positive
system the simple reflections are $s,r,isi$,
in this order in type $A_3$, by the matrix
rule of Section~\ref{sub:zero}. The fibre of the
identity contains $1,i$, both of value zero. We have
$\pi_I^+(s)=\pi_I^+(si)=s$ and $\pi_I^+(is)=isi$, so the three
words have value $a$. The commuting end reflections
give $\pi_I^+(sis)=s(isi)$ of value $2a$.
The words $s,si$ are in one
right cell, whereas $is$ lies in another.
In fact $s$ and $isi$ have distinct left
descent sets in the positive system.
The longest word on $r,s$ has already reached
the excluded threshold intrinsically.
\end{example}

\subsection{The simultaneous bound}\label{sub:simultaneous}

At a nonnegative ordered weight define
\begin{equation}\label{eq:parbound}
 \delta_t^K(L)=
   \max_{\substack{x\in W_K^{J_t}\\y,z\in W_K}}
                  \deg [T_z](T_xT_y).
\end{equation}
Here $[T_z]$ extracts a standard coefficient. As in
\cite[Proposition~5.1]{SeriesII}, this maximum exists and is
the maximum of a finite list of integral linear forms for
each fixed zero set. One restricts the first input of
the fold calculation to $W_K^{J_t}$. In particular
$0\le\delta_t^K(L)\le M(L|_K)$.

\begin{theorem}[Parabolic criterion]\label{th:parbound}
For $L\ge0$ the following are equivalent.
\begin{enumerate}
\item $W_K$ is a union of left cells in $W$.
\item $W_K$ is a union of right cells in $W$.
\item $W_K$ is a union of two-sided cells in $W$.
\item The span of $C_w$ for $w\notin W_K$ is a two-sided
ideal of $\HH_L$.
\item $L(t)>\delta_t^K(L)$ for every $t\notin K$.
\end{enumerate}
When these conditions hold, all three preorders on $W_K$
are the restrictions of the ambient preorders. Its cell
modules extend to the corresponding ambient modules by
letting every outside $T_t$ act by $-v^{-L(t)}$ on the
relevant sides. If $W_K$ is finite, then
\begin{equation}\label{eq:finitebound}
                \delta_t^K(L)=L(w_K)-L(w_{J_t}).
\end{equation}
\end{theorem}

\begin{proof}
Inversion interchanges the first two conditions. The
fourth implies the third, which implies the first.
We prove that the first implies the fifth and the fifth
implies the fourth.

\smallskip
\noindent\emph{The highest entries of one operator.}
Fix $x\in W_K$. In the regular representation of $\HH_K$
the matrices of left multiplication by $T_x$ and
$T_{x^{-1}}$ in the standard basis are transposes, by
$\tau(T_u^*T_v)=\delta_{uv}$. Their entries have a common
largest degree $d$, by the fold bound with first input
fixed. The coefficient matrices at degree $d$ are unchanged
by passage to the canonical basis, since both triangular
changes have strictly negative off-diagonal degrees.
Thus a nonzero entry in row $z$, column $y$ at this
degree gives $z\le_L y$ in $W_K$ and the transposed entry
gives $y\le_L z$. In particular the maximum in
\eqref{eq:parbound} is attained on a single left cell
module of $W_K$ by the action of some $T_x$,
$x\in W_K^{J_t}$.

Under (1) every parabolic left cell is a whole ambient
left cell by restriction as in Section~\ref{sub:parind}.
Applying Theorem~\ref{th:onecell} to the entry just
found proves (5).

\smallskip
\noindent\emph{Sufficiency.}
Suppose the inequalities in (5) hold. There is no odd
finite edge between $K$ and its complement. Indeed if
$m_{st}$ is odd with $s\in K$, $t\notin K$, then
$s\in W_K^{J_t}$ and $\delta_t^K(L)\ge L(s)=L(t)$
by the quadratic relation, also when $L(s)=0$.
Consequently there is an algebra retraction
\[
  \pi:\HH_L\longrightarrow\HH_K,\qquad
  \pi(T_s)=T_s\ (s\in K),\qquad
  \pi(T_t)=-v^{-L(t)}\ (t\notin K).
\]
The mixed braid relations have even length and odd
braids outside use equal scalars. The retraction
commutes with bar.

Write a reduced word outside $W_K$ in the
form~\eqref{eq:blocks} followed by a final parabolic
factor, by first taking its shortest representative.
In its standard expansion after applying $\pi$, left multiplication
by $T_{x_i}$ increases the degree of a vector in standard
coordinates by at most $\delta_{t_i}^K(L)$. Thus every
coefficient of the image has degree at most
\[
              \sum_{i=1}^m\big(\delta_{t_i}^K(L)-L(t_i)\big)<0 .
\]
The standard basis elements in the parabolic map to
themselves. It follows that for $w\notin W_K$ the image
of $C_w$ is bar-fixed and every standard coefficient has
strictly negative degree. Hence the image is zero. This identifies
the asserted ideal with $\ker\pi$. The quotient has
exactly the canonical basis of $\HH_K$. No arrow from
the complement can return to $W_K$, and all coefficients
between parabolic indices are read in this quotient.
This proves the assertions on preorders and modules.

\smallskip
\noindent\emph{The finite formula.}
For finite $W_K$, $\deg[T_z](T_xT_y)\le L(x)$ by
successive simple multiplications on the left. This
is attained for $y=w_K$. Retain every positive-weight
descent and perform every zero-weight multiplication.
The current element stays of the form $g w_K$ with
$g$ in the zero-weight parabolic of $W_K$. Each
positive-weight letter $s$ is a left descent there,
since $\ell(sg)>\ell(g)$. The top path has positive
coefficient and cannot cancel. Finally
$x\cdot w_{J_t}$ has weight at most $L(w_K)$ for
$x\in W_K^{J_t}$, with equality at $x=w_Kw_{J_t}$.
This proves~\eqref{eq:finitebound}.
\end{proof}

\begin{corollary}[Necessary hyperplanes]\label{cor:parwalls}
Let $t\notin K$ have conjugacy class disjoint from $K$.
Suppose $\delta_t^K(L)$ agrees with a form $\beta$
in the classes of $K$ and is positive on a nonempty
open cone of strictly positive real weights of $W$.
Then every arrangement with constant left partitions
on its positive chambers contains the hyperplane
\[
                              L(t)=L(\beta).
\]
For a full arrangement the same holds for the sign images.
The assertions also hold for right partitions.
\end{corollary}
\begin{proof}
The condition on the value depends only on the weights
in $K$, so the equality can be imposed independently
on the class of $t$. Apply Theorem~\ref{th:parbound}
inside $W_{K\cup\{t\}}$. On the two open sides of a
relatively open piece of the indicated hyperplane,
$W_K$ changes from a union of left cells to a set
meeting some left cell in a proper nonempty subset.
By parabolic restriction from $W$ the ambient partition
therefore changes. Finitely many other hyperplanes
cannot cover the open piece. Now use sign change and
inversion.
\end{proof}

\begin{example}\label{ex:parwalls}
In $B_n$ take $t$ to be the end generator of weight
$b$ and $K$ the next $j$ letters of weight $a$,
$1\le j<n$. Formula~\eqref{eq:finitebound} gives
$\binom{j+1}2a-\binom j2a=ja$. Thus all the positive
walls in the type $B_n$ list of Section~\ref{sub:affinput} are
necessary already for left partitions. The largest
of the bounds recovers the asymptotic threshold of
\cite{BI,BonnafeAsym} for separating the symmetric
subgroup. For $B_5$ the bound is $4a$ even though the
largest degree of the symmetric subgroup is $10a$.

In $\widetilde C_n$, $n\ge2$, give the two endpoints
weights $b,c$ and the $n-1$ intervening letters weight
$a$. The preceding segments force $b=ja$ and $c=ja$
for $1\le j<n$. Removing the $b$-endpoint leaves
$B_n$ of longest weight $nc+n(n-1)a$. Removing its
one neighbour as well gives longest weight
$(n-1)c+(n-1)(n-2)a$. Thus $b=c+2(n-1)a$ is necessary,
as is its counterpart with $b,c$ exchanged. At $n=2$
these are among the walls in
\cite[Theorem~5.6]{BonSemi}. This argument gives
necessary walls without any affine cell theorem.
\end{example}

\subsection{A necessary test for finite arrangements}\label{sub:profile}

There is a consequence of Theorem~\ref{th:onecell}
for the possible degrees on infinitely many different
cell modules. It uses no structural hypothesis on
either group.

\begin{corollary}\label{cor:profile}
Let $S=K\sqcup\{t\}$, with all $m_{st}$ for $s\in K$
even or infinite. Assume that a finite complete
arrangement makes the left partition of $W$ constant
on each facet. Then there is a finite complete
arrangement for $W_K$ such that on each nonnegative
facet $F$ its left cells $D$ are fixed and
\begin{equation}\label{eq:profile}
      d_t(D,L)=\max_{x\in W_K^{J_t},\ b,c\in D}
                                      \deg r^D_{x,c,b}
\end{equation}
exists for every $L\in F$. For each $D$ it is given
throughout $F$ by one of a fixed finite list of
integral linear forms, independent of the size and
number of cells. Every nonzero form so realized on
an open positive chamber forces the corresponding
wall $L(t)=d_t(D,L)$ in the given arrangement.
The result on positive facets uses only constancy on
positive facets of $W$.

If $J_t=\varnothing$ and the integral hypothesis holds
on $W_K$, then $d_t(D,L)=\ba_L(b)$ for $b\in D$.
\end{corollary}
\begin{proof}
Write the hyperplanes involving the independent variable
$h=L(t)$ as $h=\beta(L)$ with $\beta$ rational in the
$K$-coordinates, including $\beta=0$. Keep all the other
hyperplanes on $K$. Add the pairwise comparisons of the
$\beta$ and their comparisons with the finitely many
fold bounds of \cite[Proposition~5.1]{SeriesII} on $K$.
These are integral tests after clearing denominators.
The left partition of $W_K$ is constant by restriction
from the stratum above all these bounds, using
Theorem~\ref{th:parbound}. Such a height exists for
any weight by adjoining an ordered coordinate.

On a fixed facet $F$, a specified $D$ is a whole ambient
cell or fails to be one on each of the graphs and open
intervals cut out by the ordered nonnegative heights.
These alternatives are independent of the point of $F$.
For an integral point of $F$ the entries in~\eqref{eq:profile}
have a nonnegative maximum, by the integer degree bound
and the identity. Theorem~\ref{th:onecell} shows that
the retained heights are exactly those strictly above
this maximum. Here one can vary $h$ over the rationals.
The threshold must therefore equal one of the $\beta$,
possibly zero, and equality means loss of the cell.
Every facet has an integral point by Lemma~\ref{lem:sign}.

For any ordered $L$ in the same facet take $h=\beta(L)$
in the divisible hull of its value group. At this height
some entry has degree at least $h$ by loss of the cell
(or use the identity when $h=0$). If any entry had degree
strictly larger, taking that degree as the new height
would contradict retention. Extending the value group
does not alter the entries. This proves existence and
the formula even for nondiscrete weights. The rational
form is integral on the lattice in the span of $F$.
Indeed choose an integral point $p$ of $F$ in its
relative interior. Each lattice vector $u$ in the span
is a difference of the points $Np+u,Np$ of $F$ for
large $N$, and the maximum is integral at both.
This lattice is saturated, so the form on it extends
to an integral linear form on the full lattice.
Only finitely many choices are needed. On an open
chamber a positive threshold identifies an actual
hyperplane in the original list.

For the last assertion use \cite[Theorem~3.1]{SeriesII} on
$W_K$. With all $x$ allowed, the maximum computed with
$C_x$ is bounded above by $\ba_L(b)$ by definition
and (H1). For a given $b\in D$, let $D'$ be the left
cell containing $b^{-1}$. Take $x$ distinguished in $D'$
and $c=b$. Since $b\in(D')^{-1}$, the left selector
in (H3) gives $n_x t_x t_b=t_b$, so the bound is attained.
The negative triangular changes in the input preserve
this maximum.
\end{proof}

\begin{example}\label{ex:profile}
Suppose $W=W_K*W(A_1)$, and write $t$ for the last
generator. In this case $J_t=\varnothing$.
A finite arrangement for the left cells forces a
uniform bound on the number of different maxima of the
standard actions on left cell modules of $W_K$, even
in the absence of a formula for $\ba$. Under the
integral hypothesis the last part of the corollary
recovers all the comparisons with the $A_1$ weight
in~\cite[(5.3)]{SeriesXI} from individual left cells alone.
\end{example}

\subsection{The degree at an individual basis vector}\label{sub:rowtest}

Even within a single cell one can work at one chosen
basis vector. Write $M_K(u)$ for the right cell module
of $u\in W_K$ in the parabolic, and $m$ for the class
of $C_u$ there. Use the analogous notation in $W$.
For an ordered weight, inequalities about all degrees
will avoid assuming that a maximum exists.

\begin{proposition}\label{prop:onerow}
For every nonnegative ordered weight, $u\in W_K$ and
$h$ in the value group, the following are equivalent.
\begin{enumerate}
\item $\deg(mT_x)<h$ for all $x\in W_K$ in $M_K(u)$.
\item The same holds for all $x\in W$ in $M_S(u)$.
\end{enumerate}
The same equivalence holds with weak inequalities.
If $z\notin K$ has $m_{zs}=\infty$ for every $s\in K$
and $L(z)=h>0$, these strict inequalities are equivalent to
\[
                         u\not\sim_R uz .
\]
When the inequalities hold, the words $uzd$
with $z\notin\mathcal L(d)$ form a union of ambient
right cells.
\end{proposition}
\begin{proof}
Take the induced section $N=M_K(u)\otimes_{\HH_K}\HH_L$
as in \cite[\S~3.3]{SeriesIX}. Write $\widehat C_y$
for its canonical vectors. The degree of $mT_x$
in its relative standard basis is that of $m T_k$ in
$M_K(u)$, where $k$ is the $K$-prefix of $x$. Passing
to its canonical basis preserves this degree by
\eqref{eq:induce}. The right cell module of $u$ in $W$
is a further subquotient. On a product $mT_x$ it just
discards the strict predecessors of the ambient cell.
For $x\in W_K$ no term is discarded since the parabolic
cell lies in the ambient one. This proves the tests.

For the last part, an element with left descent $z$
has no left descent in $K$. Thus in $N$
\[
  \widehat C_{uz}=m C_z=mT_z+v^{-h}m,\qquad
  \widehat C_{uz} T_d=mT_{zd}+v^{-h}mT_d
                          \quad(z\notin\mathcal L(d)).
\]
Under (1) the second summand has negative degree.
As in \cite[Theorem~3.5]{SeriesIX}, the bar-compatible map
$C_z\HH_L\to N$ sending $C_z$ to $\widehat C_{uz}$
takes $C_{zd}$ to $\widehat C_{uzd}$. Its image
gives the asserted union of cells, which excludes $u$.
Otherwise choose $d\in W_K$ with $\deg(mT_d)\ge h$.
The second summand now has a term of nonnegative degree
on the original parabolic cell. These basis vectors
are canonical. Changing the first summand to canonical
coordinates can only add strictly negative degrees
there. Thus some member of the parabolic cell is
$\le_R uz$. Since $uz\le_R u$, this gives equivalence.
\end{proof}

In particular, at integral weights the maximum on the
row of $u$ exists by \cite[Proposition~5.1]{SeriesII} and
can be taken in the parabolic on the letters occurring
in a reduced expression for $u$. Under (H1)--(H4) the
maximum is $\ba_L(u)$ by the right selector in (H3).
The proposition applies also without those hypotheses.

\begin{corollary}\label{cor:rowlist}
If $W=W_K*\langle z\rangle$ has a finite arrangement
for the right partitions on positive facets, all the
maxima
\[
        \rho_L(u)=\max_{x\in W_K}\deg(mT_x)
                         \quad (u\in W_K)
\]
exist for positive ordered weights on $K$.
On a common finite subdivision they are each given by
one of a finite list of integral linear forms.
\end{corollary}
\begin{proof}
Use the proof of Corollary~\ref{cor:profile} with
$u\not\sim_R uz$ in place of retention of $D$. The
identity gives the lower bound zero, and the same fold
bound applies to every row. Proposition~\ref{prop:onerow}
gives the strict threshold at integral points and its
attainment at ordered points.
\end{proof}

\subsection{Comparison with a finite parabolic}\label{sub:alternating}

The preceding test used a new independent weight.
We next compare the same degrees with $H=L(w_P)$
for a finite standard parabolic $W_P$, allowing $P$
to overlap $K$. We will need a generator $s\in K\cap P$
which is a right descent of $u$. Assume all weights
positive. Suppose $z\notin K\cup P$ has infinite
exponent with every member of $K\cup P$. Set
\[
       a=L(s),\quad c=L(z),\quad
       p_j=(zs)^{j-1}z\ (j\ge1),\quad
       e_j=L(p_j)=jc+(j-1)a .
\]

\begin{theorem}\label{th:rowcompare}
Let $a<c<H$ and choose $k\ge1$ such that
$\deg(mT_x)<e_k$ for every $x\in W_K$ in $M_K(u)$.
Then the following conditions are equivalent.
\begin{enumerate}
\item $\deg(mT_x)<H$ for all $x\in W_K$.
\item $\{up_kw_P d:d\in W,\ \mathcal L(d)\cap P=\varnothing\}$
is a union of right cells.
\item $u\not\sim_R up_k w_P$.
\end{enumerate}
The products in (2) are length-additive.
\end{theorem}
\begin{proof}
An element beginning with a letter of $K\cup P$ cannot
have left descent $z$ and conversely. This proves the
length assertion. In the induced module $N$ just used,
put $A=v^a$, so $mT_s=A m$. The following vector
is bar fixed.
\begin{align}
 h&=\frac{m C_{s p_k} C_{w_P}}{A+A^{-1}}\notag\\
 &=m\left(T_{p_k}+
       (1+A^2)\sum_{j=1}^{k-1}v^{e_j-e_k} T_{p_j}
                     +v^{-e_k}\right)C_{w_P}.
 \label{eq:altcomp}
\end{align}
Indeed, pair the terms indexed by $y,sy$ with $sy>y$
in~\eqref{eq:evenD}. The shorter words in the pairs
are $1,p_k$ and $p_j,p_j s$ for $j<k$.
On the left use $mT_s=A m$, and on the right use
$T_s C_{w_P}=A C_{w_P}$. This gives the second line
over the coefficient ring. Bar invariance follows by
cancelling the nonzero fixed scalar in a free module.
The coefficients of $T_{p_j}$ for $j<k$ have degree
at most $a-c<0$.

Take $d$ as in (2). Expand
\[
      C_{w_P} T_d=\sum_{w\in W_P}v^{L(w)-H} T_{wd}.
\]
The term from $v^{-e_k}$ in~\eqref{eq:altcomp} has
strictly negative degree after multiplication by $T_d$
by the hypothesis on $e_k$ and parabolic factorization
of $wd$. For $w\ne1$, $p_jwd$ is reduced and shortest
on the left modulo $W_K$ by the infinite exponents.
These terms give exactly one leading vector, indexed
by $up_k w_Pd$, and strictly negative degrees otherwise.
At $d=1$ the remaining terms $w=1$ also have negative
degree. Thus $h=\widehat C_{up_k w_P}$.

For general $d$ the terms $w=1$ have a factor $v^{-H}$.
Expand $T_{p_j}T_d$ starting with the last letter of
$p_j$. As long as the next letter decreases length,
one choice deletes it from the front of the current
group element. At the first ascent or fold, the resulting
element begins with the letter just applied. All remaining
letters then increase length by alternation and the
infinite exponent. This term begins with $z$ and has
cost at most $c$, since at most one fold has occurred.
If the entire $p_j$ is deleted, what remains is $mT_y$
for the remaining suffix $y$ of $d$, of degree given
by its $K$-prefix.

Under (1) every such term has degree strictly below $H$.
Since $h T_i=v^{L(i)}h$ for $i\in P$, the induced
module description in Section~\ref{sub:parind} gives
a bar-compatible map $C_{w_P}\HH_L\to N$ sending
$C_{w_P}$ to $h$. The vector $hT_d$ has one leading
entry, at $up_kw_Pd$, and strictly negative corrections.
Replacing $C_{w_P}T_d$ by $C_{w_Pd}$ adds only
strictly negative terms. Thus the image of $C_{w_Pd}$
is $\widehat C_{up_kw_Pd}$ by bar invariance, as in
\cite[\S~3.3]{SeriesIX}. This proves (2), which
implies (3) since all these indices are longer than $u$.
If (1) fails choose $x\in W_K$ of row degree at least
$H$ and put $d=p_k^{-1}x$. It is reduced and begins
with $z$, so qualifies for (2). Full deletion for
$j=k$ gives $v^{-H}mT_x$. For $j<k$ full deletion
leaves a word beginning with $sz$, of $K$-prefix $s$,
so its degree before the factor $v^{-H}$ is at most $a$.
All other corrections have strictly negative degree.
Hence in canonical coordinates $hT_d$ still has a
nonzero coefficient on the original parabolic cell.
This gives $u\sim_R up_k w_P$ by the same return
argument as in Proposition~\ref{prop:onerow}.
\end{proof}

\begin{example}\label{ex:rowb}
Assume $W$ contains a standard $B_n$ with $n\ge5$ in
the notation of Section~\ref{sub:dom}. Let $z$ be a generator outside this parabolic with
infinite exponent with the generators $0,1,2,4$.
Take
\[
  K=\{0,1,2\},\qquad u=121012,\qquad
  s=1,\quad P=\{1,2,4\},\quad w_P=1214 .
\]
With $a=L(1)$, $b=L(0)$ and $c=L(z)$, take $a<c<4a$
and $0<b<2a$. Then $H=4a$ and $e_3=3c+2a>4a$.
\cite[Lemma~3.15]{SeriesV} and Theorem~\ref{th:rowcompare}
give
\[
                  u\sim_R u\,z1z1z\,1214
                       \quad\Longleftrightarrow\quad b=a .
\]
When $b\ne a$ the entire set in (2) is a union of
right cells. Provided $0,1$ are in distinct ambient
conjugacy classes, this gives a failure of one-sided
generation at each positive weight with $b=a$ and
$a<c<4a$, by the perturbation argument of
\cite[Theorem~3.5]{SeriesIX}. This proof uses only the small
parabolic calculation. In $W(B_n)*W(A_1)$
\cite[Theorem~6.9]{SeriesXI} gives a shorter pair and also
covers $0<c\le a$.
\end{example}

\begin{proposition}[Joins on the lower values]\label{prop:oplowjoin}
For $X\ge0$ take an initial segment $E$ of its
value group containing zero, and put
$J=\{s:X(s)\in E\}$. Suppose that in $W_J$
condition {\rm(T)} holds at every positive
injective refinement of $X|_J$ and also with the
kernel order reversed as in \cite[Theorem~4.5]{SeriesII}.
Put $U=U_J(E)$ at $X|_J$. For all three sides,
$U$ is a union of whole classes both of
$\sim_\bullet^X$ and of $\equiv_\bullet^X$,
and on $U$ one has
\[
 \left.\sim_\bullet^X\right|_U
       =\left.\sim_\bullet^{X|_J}\right|_U,\qquad
 \left.\equiv_\bullet^X\right|_U
       =\left.\equiv_\bullet^{X|_J}\right|_U .
\]
Thus generation and refinement there reduce to
the corresponding questions in $W_J$, including
the two-sided version.
\end{proposition}
\begin{proof}
No simple conjugacy class splits on restriction to
$J$, since an odd path has constant weight. Every
$Y\in\mathscr Y_X$ therefore restricts to a positive
injective refinement on $J$. All such refinements
occur up to equivalence by the extension in
\cite[Proposition~4.6]{SeriesVI}.

Write $\psi$ for the specialization from $Y$ to $X$.
\cite[Theorem~4.5]{SeriesII} in $W_J$ gives {\rm(T)} at
$X|_J$ and
\[
         \psi(\ba_{Y|_J}(w))=\ba_{X|_J}(w)
                                \qquad(w\in W_J).
\]
With $E_Y=\psi^{-1}(E)$, the simple letters
retained at $Y$ are precisely $J$. Moreover the
set $U_J(E_Y)$ at $Y|_J$ equals $U$ by P4.
Apply Theorem~\ref{th:oplow} at both weights.
Every individual cell relation on $U$ is the
parabolic one, and no step leaves $U$. The zero
translations also preserve $U$ by~\eqref{eq:zero},
since all zero letters belong to $J$. This proves
the assertion for paths in either join.
\end{proof}

Here the hypothesis concerns only the retained
parabolic. Theorem~\ref{th:delete} below gives a
complementary generation result without this
hypothesis when letters of weight $M(X)>0$ are
removed.

\begin{theorem}[Parabolic descent of semicontinuity]\label{th:pardescent}
Suppose $K$ is a union of conjugacy classes in $S$.
If Conjecture~A holds for $W$, then it holds for $W_K$.
The assertion holds separately on each side, also for
part~{\rm(a)} alone and also on the strictly positive
domain. An arrangement on $W$ with the indicated property
induces one on $W_K$ by retaining only its forms supported
on the classes in $K$. For either one-sided version it
suffices that no simple conjugacy class split on
restriction, retaining the forms supported on the
represented classes.
\end{theorem}
\begin{proof}
Assume first only that the classes do not split.
Choose positive integers $b_\omega$
for the unrepresented classes avoiding the zeros of all the
nonzero outside parts of the finitely many tested forms.
Extend a weight $X$ of $W_K$ to an ordered weight of $W$
in the lexicographic group $\Z\times\Gamma_X$ by
\[
   \bar s\longmapsto(0,X(s))\quad(s\in K),\qquad
   \omega\longmapsto(b_\omega,0)\quad(\omega\text{ unrepresented}).
\]
For one-sided assertions simply restrict the partitions
to get (a), and apply \cite[Proposition~4.6]{SeriesVI}
for (b). Indeed the outside parts have fixed signs
as explained below. For two-sided assertions suppose
now $K$ is a union of classes, so in particular the
classes do not split by the odd-edge description.
After sign change every outside weight is larger than
every value in~\eqref{eq:parbound}. Thus the three sorts
of cells through elements of $W_K$ stay inside $W_K$ and
are exactly its cells. There are no outside translations
at weight zero.

Every tested form with a nonzero outside part has a
fixed nonzero sign. Consequently each facet of the
smaller arrangement lifts to a single facet and the
incident chambers correspond bijectively. Indeed the
remaining signs specify just the smaller chamber, and
extending a point of that chamber realizes all the signs.
This proves (a) by restriction. Each step in the join
of incident chamber relations and zero-weight translations
starting in $W_K$ stays there. Restricting the equality
of relations therefore gives (b).
\end{proof}

\begin{corollary}\label{cor:irreducible}
For every rank at least four there are irreducible
systems with all pairwise exponents finite in which
one-sided generation fails at the constant weight one.
There are also irreducible examples of every rank at
least four admitting no nontrivial free splitting as
Coxeter systems in which it fails at a coordinate face.
\end{corollary}
\begin{proof}
Start with \cite[Example~3.6]{SeriesIX} and give every
pair involving any new generator exponent four. The
old conjugacy classes are unchanged, so
\cite[Theorem~3.5]{SeriesIX} applies at weight one in every rank.

For the second assertion take the system of
\cite[Theorem~3.1]{SeriesIX} with $r=3$ and adjoin at least
one generator. Make each new generator commute with $s,t$
and have exponent four with $z$ and with every other new
generator. The graph of noncommuting pairs is connected,
as is the graph of finite pairs. These exclude a direct
and a free splitting, respectively. The old classes do not split, so the failure holds for
every extension by \cite[Proposition~4.6]{SeriesVI}.
Indeed the separation from \cite[Theorem~3.1]{SeriesIX}
at integral perturbations also holds for the injective
orders here, by the finite arrangement in
\cite[Theorem~6.1]{SeriesVI} for part~(a) and
Lemma~\ref{lem:sign}.
\end{proof}

\roomfor{11}
\begin{example}\label{ex:rankseven}
For a different example start with $W(B_5)*W(A_1)$
and attach one new generator with all mixed exponents
four. One can use integral weights
$3$ on the five $B_5$ generators, $2$ on the $A_1$
generator $z$ and $76$ on the last generator. The
largest degree on the rank-six parabolic is
$\max(25\cdot3,2)=75$ by \cite[Theorem~5.2]{SeriesXI} and
\cite[Proposition~5.1]{SeriesII}. The strict gap persists
near this point, since the largest degree at positive
weights is a finite maximum of linear forms. For any
finite arrangement satisfying (a) choose in each
incident chamber a point this close avoiding the old
parabolic walls. Theorem~\ref{th:parbound} keeps each
of its cells through $W_K$ inside $W_K$. Its restriction
is an incident parabolic chamber partition. Hence the
elements $u$ and $uzv_0$ of \cite[Example~6.11]{SeriesXI}
remain separated by the join although they are right
equivalent at the specified point.
\end{example}

\section{Cells after adjoining generators of large weight}\label{sec:heavy}

The bound for retaining a parabolic has a second use.
When the new generators have only exponents two and
infinity, it is the exact bound for a description
of \emph{all} the cells. The parabolic and the subgroups
of letters commuting with a new generator may be infinite.
The basis can change strictly inside this range.

\subsection{The formula at a specified occurrence}\label{sub:heavy}

Write $S=J\sqcup U$ and assume
\begin{equation}\label{eq:manyt}
 \begin{gathered}
 m_{tr}=\infty\quad(t,r\in U,\ t\ne r),\qquad
 m_{ts}\in\{2,\infty\}\quad(t\in U,\ s\in J),\\
 K_t=\{s\in J:m_{ts}=2\},\qquad I_t=K_t\cup\{t\},\\
          L\ge0,\qquad b_t=L(t)>D_t=\delta_t^J(L)
                                      \quad(t\in U).
 \end{gathered}
\end{equation}
Here $D_t$ is the standard degree bound
in~\eqref{eq:parbound}. In particular
$D_t=L(w_J)-L(w_{K_t})$ for finite $W_J$.
We give the cell formula first, then prove the
degree estimates which make the strict inequalities
in~\eqref{eq:manyt} sufficient.

The sequence of letters in $U$ is the same in all
reduced expressions for $w$. At a specified occurrence
of $t$ write
\begin{equation}\label{eq:atletter}
       w=p\cdot t\cdot k\cdot q,\qquad
       p,q^{-1}\in W^{I_t},\qquad k\in W_{K_t}.
\end{equation}
Factor out the final $W_{K_t}$ part before the
occurrence and the initial $W_{K_t}$ part after it.
Their product is $k$. The two outer factors satisfy
the indicated conditions since a second $t$ could
otherwise cancel the specified one. The factorization
is unique at this occurrence by the word property.
A move across this $t$ merely transfers one commuting
letter between the two parabolic factors. Conversely
every such product adds lengths. One may use the
normalization in~\eqref{eq:tseq}, factoring before
each successive $r\in U$ by its own $W_{K_r}$.
A trivial intervening block is now allowed between
distinct letters of $U$. Equivalently, at the
specified $t$ only letters of $K_t$ can cross, and
neither outside factor has a letter which could
first enter the middle from that side.

Write $\ba_B$ for the value in $W_B$ with the induced
weight. Give the occurrence~\eqref{eq:atletter} the
number $b_t+\ba_{K_t}(k)$. For $w\notin W_J$ set
\begin{equation}\label{eq:heavymax}
       f(w)=\max_{w=p\cdot t\cdot k\cdot q}
                      \big(b_t+\ba_{K_t}(k)\big)
\end{equation}
using just the specified factorizations. At the
first attaining occurrence record
\begin{equation}\label{eq:heavyrow}
                (p,t,[k]_{R,K_t}),
\end{equation}
where $[k]_{R,K_t}$ denotes its right cell in
$W_{K_t}$. Inverting the word gives the analogous
data at the last attaining occurrence.

\begin{theorem}[Adjoining several generators]\label{th:heavy}
Assume~\eqref{eq:manyt} at an integral weight and
{\rm(H1)--(H4)} in each $W_{K_t}$ at the restricted
weight.
\begin{enumerate}
\item On $W_J$ all three preorders are the parabolic
ones, and $\ba=\ba_J$ whenever the latter is defined.
On the complement, $\ba=f$. Two elements there are
right equivalent if and only if~\eqref{eq:heavyrow}
agrees. Use inversion for the left cells and the
join for the two-sided cells. In a row with data
$(p,t,R)$ the unique distinguished element and its
sign are
\begin{equation}\label{eq:heavyselector}
                 p t d p^{-1},\qquad n_d ,
\end{equation}
where $d$ is distinguished in $R$.
\item If $W_J$ satisfies {\rm(H1)--(H4)}, then so
does $W$. In this case the assumptions on the
$W_{K_t}$ are automatic. At positive integral weights
P1--P15 pass from $W_J$ to $W$.
\end{enumerate}
In particular the right and left cell data outside
$W_J$ use only the diagrams and the indicated data
in the commuting parabolics. No hypotheses on the
other cells of $W_J$ are needed for this part.
\end{theorem}

We will prove the ordered version in
Corollary~\ref{cor:heavyordered}. The strict range
is necessary for the assertion that $W_J$ is a union
of cells, on any of the three sides, by
Theorem~\ref{th:parbound}. In the case of finite $W_J$
and $K_t=\varnothing$ for all $t$, compare the
cell descriptions of Shi and Yang
\cite{ShiYangMixed}, which also treat
equality there. The free product theorem
\cite[Theorem~5.2]{SeriesXI} allows arbitrary weights.
For one new generator heavier than each individual
generator of a finite core, with even or infinite
incident exponents, Tang studies the principal
quotient at its weight. The results on signed units,
P15 and cells in \cite[round~18, the three principal
sector notes]{TangArchive} concern the surviving
indices. Here our condition on the weight is relative
to the whole commuting parabolic. Part~{\rm(1)}
determines all outside cells, including the higher
levels, without assuming {\rm(H1)--(H4)} on $W_J$.

Under the extra hypothesis on $W_J$, part~{\rm(2)}
is already a consequence of visual amalgamation
\cite[Theorem~4.1]{SeriesV}, even without the strict
inequalities. Indeed {\rm(H1)--(H4)} pass to each
$W_{K_t}$ by \cite[Proposition~3.4]{SeriesII} and
hence to $W_{I_t}=W_{K_t}\times\langle t\rangle$
by tensor products. Adjoin the generators one at
a time. For a set $U'$ already adjoined, the
parabolics on $J\cup U'$ and $I_t$ intersect in
$W_{K_t}$ and all exponents across their differences
are infinite. If the first set is $K_t$, the step is
just the direct product above. This proves the claim,
including the positive P1--P15 assertion.

We now prove part~{\rm(1)}. We use the preservation
of right comparisons under parabolic prefix projection
and under adjoining a shortest coset representative on
the left, as in \cite[\S4.1]{SeriesV}. Both rules apply
to each $W_{K_t}$ and its standard parabolics.

Under a length-additive extension of a word,
the entry $k$ of any old occurrence changes to
$l\cdot k\cdot h$ with $l,h\in W_{K_t}$. Thus
its number cannot decrease by {\rm(H1)}. The
occurrences before the one in~\eqref{eq:atletter}
are determined in $p t k$, and those after it in
$t k q$. Indeed no first letter of $q$ can move
back through this $t$, and the inverse statement
holds for $p$. It follows that $f$ is nondecreasing
on taking extensions.

\subsection{Projection at two successive occurrences}\label{sub:htransfer}

Return to the comparison in \cite[\S~4.2]{SeriesV}.
We give the consequence for two successive occurrences.
Let $r,t\in U$, possibly equal, and put $B=K_r$,
$K=K_t$. Write $E_B$ for projection onto $\HH_B$
in standard coordinates, and similarly for other
parabolics. Suppose
$x,y^{-1}\in W_J\cap W^K$ and $k\in W_K$ has value
$\alpha$ there. Write
\begin{equation}\label{eq:hangled}
          E_B(T_x C_k T_y)=\sum_{l\in W_B} c_l C_l .
\end{equation}
Then with $\beta=\ba_B(l)$,
\begin{equation}\label{eq:htransport}
      \deg c_l\le\min\{D_t,\beta-\alpha\}.
\end{equation}
At degree $\beta-\alpha$ one necessarily has
\begin{equation}\label{eq:hpropagate}
   l\sim_R^{W_B}\pi_B(x k),\qquad
   l^{-1}\sim_R^{W_B}\pi_B(y^{-1} k^{-1}).
\end{equation}
Indeed $T_x C_k$ has degree zero and right multiplication
by $T_y$ costs at most $D_t$, by inversion in
\eqref{eq:parbound}. For the other bound factor
$x=u d$ and $y^{-1}=v d'$ using shortest
$W_B,W_K$ double coset representatives in $W_J$.
The projection vanishes unless $d=d'$. For
$d=d'$ put
\[
 R=K\cap d^{-1}B d,\quad P=d R d^{-1},
                \qquad \theta(h)=d h d^{-1}\quad(h\in W_R).
\]
Then $u,v\in W_B\cap W^P$ and
\begin{equation}\label{eq:hidentity}
 E_B(T_x C_k T_y)=T_u\,\theta(E_R(C_k))\,T_{v^{-1}} .
\end{equation}
We also use $\theta$ for the induced Hecke algebra
isomorphism, since the corresponding generators are
conjugate. To check the formula, pair
$T_d T_h T_{(d')^{-1}}$, $h\in W_K$, with $T_{j^{-1}}$
for $j\in W_B$ by the trace. The answer is one if
$d h=j d'$ and zero otherwise, by length additivity.
Apply \cite[Lemma~4.4, (4.4)--(4.5)]{SeriesV}, first
to $E_R(C_k)$ and then to each lifted term in $\HH_B$.
The intermediate values cancel. At equality the
right class is that of $u\,\theta(\pi_R(k))=\pi_B(x k)$
by the double coset rule. This proves~\eqref{eq:hpropagate}
and its inverse version.

In particular if the part of~\eqref{eq:atletter}
preceding $t$ contains $r\in U$ as its last new
letter, write $p=p_0 r x$ with $p_0 r$ shortest on
the right for $J$ and $x\in W_J\cap W^{K_t}$.
Then $p_0\in W^{I_r}$, and the entry at that $r$
in $p t k$ is $\pi_{K_r}(x k)$. Its right cell
depends only on $x$ and the right cell of $k$, by
the formula just obtained for the parabolic prefix
and the two parabolic comparison rules. Repetition
shows that changing $k$ within its right cell preserves
the entire list of earlier numbers and right cells.
At equality in~\eqref{eq:htransport} for the second
bound, replacing the end $r x t k$ by $r l$ preserves
that list up to and including $r$. There is a dual
statement on the right. These observations include
$x=1$ between distinct letters in $U$.

\subsection{The relative bound as a difference of values}\label{sub:hdifference}

The estimates above also evaluate the module criterion
of Theorem~\ref{th:onecell}. This application does
not require~\eqref{eq:manyt}. Use any $J\subset S$
and $t\notin J$, with $K=K_t$ the letters of $J$
commuting with $t$. Set
\[
                   g_t(x)=\ba_J(x)-\ba_K(\pi_K(x))
                         \qquad(x\in W_J).
\]
For a left cell $D$ of $W_J$ use the entries
$r^D_{p,z,x}$ of Section~\ref{sub:individual} with
$J$ in place of the parabolic there.

\begin{proposition}\label{prop:hgap}
Assume {\rm(H1)--(H4)} in $W_J$ at a nonnegative
integral weight. Then for each $x\in D$, viewed as
the input index,
\begin{equation}\label{eq:hrowupper}
       \deg r^D_{p,z,x}\le g_t(x)
            \qquad(p\in W_J\cap W^K,\ z\in D).
\end{equation}
For each $x\in D$ there is also an entry with
\emph{output} $x$ attaining $g_t(x)$, possibly with
a different input in $D$. In particular
\begin{equation}\label{eq:hgap}
 \begin{aligned}
  \max_{p,x,z}\deg r^D_{p,z,x}
     &=\ba_J(D)-\min_{x\in D}\ba_K(\pi_K(x)),\\
  \delta_t^J(L)&=\max_{x\in W_J}g_t(x),
 \end{aligned}
\end{equation}
where the first maximum ranges over $p\in W_J\cap W^K$
and $x,z\in D$.
For nonnegative ordered parameters under the integral
hypothesis in $W_J$ on the given zero set, the
bound, the output attainment and the second formula
hold. In the first formula the set of degrees of
the cell-module entries and the set of $g_t(x)$,
$x\in D$, have the same upper bounds and the same
strict upper bounds, without requiring extrema
within one cell. Consequently the retention test for
$D$ is exactly
\[
          L(t)>g_t(x)\qquad (x\in D,\ t\notin J).
\]
\end{proposition}
\begin{proof}
Write $x=k\cdot q$, with $k=\pi_K(x)$ and
$q^{-1}\in W_J\cap W^K$, and put
$\alpha=\ba_K(k)$ and $\beta=\ba_J(x)=\ba_J(D)$.
By the right-hand version of the parabolic induction
argument in Section~\ref{sub:parind}, the expansion
of $C_x$ in the basis $C_hT_u$, with $h\in W_K$
and $u^{-1}\in W_J\cap W^K$, has leading term
$C_kT_q$. All other coefficients have strictly
negative degree, and only $h\le_R^{W_K}k$ occur.
By {\rm(H1)} in the parabolic, $\ba_K(h)\ge\alpha$.
Formula~\cite[(4.5)]{SeriesV} gives
\[
     \deg[C_z](T_p C_hT_u)
                 \le \beta-\ba_K(h)\le\beta-\alpha
                         \qquad(z\in D).
\]
The corrections in the expansion of $C_x$ therefore
contribute at degrees strictly less than $\beta-\alpha$.
This proves~\eqref{eq:hrowupper}. Moreover, at degree
$\beta-\alpha$ the coefficient of any $C_z$ with
$z\in D$ is unchanged upon replacing $C_x$ by
$C_kT_q$. These coefficients in the full algebra are
the cell-module coefficients, since passage to
$V_D^L$ removes only indices outside $D$.

We next prescribe the output $x\in D$. Let $d$ be the
distinguished element of the left cell containing
$x^{-1}$ in $W_J$, equivalently of the right cell
containing $x$. By {\rm(H3)} the signed selector
$n_dt_d$ of that left cell acts on the \emph{left}
of $t_x$ as the identity. Hence, writing coefficients
of the leading ring in the usual convention,
$\gamma^{W_J}_{d,x,x^{-1}}=n_d$. The degree of any
coefficient at the fixed output $C_x$ of a product of
two canonical basis elements is at most $\beta$,
by the definition of $\ba_J(x)$. Both negative
triangular changes in the inputs preserve the coefficient
at degree $\beta$. Consequently
\[
          [v^\beta][C_x](T_dT_x)=n_d\ne0.
\]
Factor $d=p\cdot h$, with $p\in W_J\cap W^K$ and
$h\in W_K$, so that
\[
    T_dT_x=T_p(T_hT_k)T_q
          =\sum_{j\in W_K}a_jT_p C_jT_q,
          \qquad a_j=[C_j](T_hT_k).
\]
This is a finite sum. At each $j$ we have
$\deg a_j\le\ba_K(j)$, and the coefficient at
$\ba_K(j)$ is $\gamma^{W_K}_{h,k,j^{-1}}$, again
by the negative triangular changes in the inputs
and the bound at a fixed output. By
\cite[(4.5)]{SeriesV},
\[
      \deg[C_x](T_p C_jT_q)\le\beta-\ba_K(j).
\]
Every summand thus has degree at most $\beta$.
Since the total coefficient at $\beta$ is nonzero,
at least one $j$ satisfies both
\[
  \gamma^{W_K}_{h,k,j^{-1}}\ne0,\qquad
  \deg[C_x](T_pC_jT_q)=\beta-\ba_K(j).
\]
By {\rm(H2)} this $j$ is in the left cell of $k$
in $W_K$, and $\ba_K(j)=\alpha$. The suffix $q$ is
a fixed shortest representative on the left for $K$,
so $jq$ is reduced with $K$-prefix $j$. Left-cell
equivalence in $W_K$ is preserved by appending this
suffix: apply the right-equivalence lifting of
Section~\ref{sub:parind} to $j^{-1},k^{-1}$ and the
prefix $q^{-1}$, then invert. It follows that
$jq\sim_L^{W_J} kq=x$, so $jq\in D$. We may also
read this from the equality case of
\cite[(4.5)]{SeriesV}. Apply the first paragraph to
the input $jq$. Its leading relative-basis term is
$C_jT_q$, and its corrections cannot affect degree
$\beta-\alpha$. Thus the cell-module entry with
input $jq$ and output $x$ has
\[
                \deg r^D_{p,x,jq}
                       =\beta-\alpha=g_t(x).
\]
In particular this argument does not require that
an extremal entry have both input and output $x$.

Every cell-module entry is bounded above by the
gap $g_t$ of its input, and every gap occurs as the
degree of a cell-module entry. This proves the
first formula in~\eqref{eq:hgap}: at integral weights
the values of $\ba_K$ are nonnegative integers
bounded by the fold bound, so the minimum there
is attained. For the global formula, distinguish
the fixed-input estimates on a cell from the global
standard-coordinate bound $\delta_t^J(L)$ of
\eqref{eq:parbound}. Every entry for $T_p$, with
$p\in W_J\cap W^K$, in any cell module is at most
$\delta_t^J(L)$, since the negative triangular
coordinate changes preserve this global bound.
Output attainment therefore gives $g_t(x)\le
\delta_t^J(L)$ for every $x$. Conversely, the
maximum in~\eqref{eq:parbound} is attained in a
single cell module by the highest-coefficient
transposition argument of Theorem~\ref{th:parbound}.
For the input $x$ of such an entry,
\eqref{eq:hrowupper} gives
$\delta_t^J(L)\le g_t(x)$. This proves the second
formula with an attained global maximum.

For ordered parameters under the indicated integral
hypothesis, the detector and specialization results of
\cite[Theorem~3.1]{SeriesII} give existence of the
$\ba$-values and {\rm(H1)--(H4)}, including the
selector used above. The bounds and equality
conditions of \cite[Lemma~4.4]{SeriesV} at specified
indices carry over by the finite sign tests, including
the degree and detector tests. There is no need to choose a
finite list of selectors for the whole group. The
argument for output attainment uses only the finite
support of $T_hT_k$ and is unchanged. The global fold
maximum in~\eqref{eq:parbound} is still attained.
Within an individual cell, each degree is bounded
by an indicated gap and each gap is a degree.
Thus the degree set and the gap set have identical
upper bounds and identical pointwise strict upper
bounds even when no maximum exists in that cell.
Theorem~\ref{th:onecell} now gives the last test.
\end{proof}

\begin{corollary}\label{cor:hspec}
Suppose $W_J$ satisfies the integral hypothesis on
all zero sets. For a weak specialization of nonnegative
ordered weights $Y\to X$ on $J$ with group map $\psi$,
\[
                 \psi\big(\delta_t^J(Y)\big)=\delta_t^J(X).
\]
\end{corollary}
\begin{proof}
By \cite[Theorem~4.7]{SeriesII}, both values in
$g_t(x)$ can be computed in $W_J$ and commute with
$\psi$. The map preserves the attained maximum
in~\eqref{eq:hgap}, even when several values merge.
\end{proof}

\begin{example}\label{ex:hgap}
For the singleton left cell on $w_J$ at positive
parameters in finite type, the difference is
$L(w_J)-L(w_K)$, since $\pi_K(w_J)=w_K$. Thus this
one cell needs the full simultaneous bound. The
singleton on $1$ requires only strict positivity of
the outside parameters. More generally an element
whose $K$-prefix has the same value as the element
itself contributes just the inequality $L(t)>0$.
\end{example}

\subsection{An operator on the commuting parabolic}\label{sub:hcost}

\begin{lemma}\label{lem:hcorrect}
Suppose $W_K$ satisfies P1, P2 and P4 at a
nonnegative integral weight. Let $k\in W_K$ and
$A\ge\ba_K(k)$ be an integer.
There exists $X\in\HH_K$ such that
\begin{equation}\label{eq:hcorrect}
 X=T_k+\sum_{\ba_K(z)>A}a_z C_z,\qquad
 \deg a_z<0,\qquad
 \deg(H X),\ \deg(X H)\le A+\deg H
\end{equation}
for every $H$ in any ambient Hecke algebra containing
$\HH_K$ parabolically.
\end{lemma}
\begin{proof}
Apply \cite[Theorem~4.11, (4.18)]{SeriesII} to
$x=T_k$ and $e=A$. The integral assertion applies by
P2. This bounds both actions in $\HH_K$ by transposition
and inversion. For the ambient right action expand $H$
on the shortest representatives times $\HH_K$, applying
the bound to each coefficient. For the left action
use the opposite decomposition.
\end{proof}

We record a consequence across the boundary of $W_J$
when $W_J$ satisfies {\rm(H1)--(H4)}. If
$x=u\cdot k\in W_J$, $u\in W^K$, $K=K_t$ and
$k\in W_K$, then
\begin{equation}\label{eq:hjcompare}
                \ba_J(x)\le D_t+\ba_K(k)<b_t+\ba_K(k).
\end{equation}
Apply~\eqref{eq:hgap} to $x^{-1}$, since
$\pi_K(x^{-1})=k^{-1}$ and inversion preserves
the values. We will also use the standard bound
$\deg(T_y T_u)\le D_t$ for all $y\in W_J$.
Indeed left multiplication by $T_{u^{-1}}$ is
the transpose of left multiplication by $T_u$
in standard coordinates, so inversion gives this
version of~\eqref{eq:parbound}.

\subsection{A product across one occurrence}\label{sub:hsandwich}

Fix a value $N$ of~\eqref{eq:heavymax}. We argue
downward through the finitely many such values.
Suppose the canonical span on $w\notin W_J$ with
$f(w)>N$ is a two-sided ideal. This holds at the
highest value. Denote the quotient by $\mathcal Q_N$
and use the original symbols for images in it.
The surviving standard and canonical indices give
bases with the same degree and leading vectors. In
fact solving for the removed standard elements in
the full canonical basis shows that their images
have strictly negative degree. The quotient also
inherits bar and $*$.

For $t\in U$ write $K=K_t$, $q_t=v^{-b_t}$ and
$\alpha=\ba_K(k)$ for $k\in W_K$. For
$p,q^{-1}\in W^{I_t}$ use the two products
\[
  R(p,k,q)=T_p C_k T_q,\qquad
  S(p,t,k,q)=T_p C_t C_k T_q .
\]
The dependence of $R$ on the chosen $t$ is through
the domains of its indices. We have $C_t C_k=C_{tk}$.

\begin{lemma}\label{lem:hthrough}
In $\mathcal Q_N$ one has
\begin{align}
 \deg R(p,k,q)&\le\max\{D_t,N-\alpha\},
                                                 \label{eq:hR}\\
 \deg S(p,t,k,q)&\le N-b_t-\alpha
                &&(b_t+\alpha\le N).            \label{eq:hS}
\end{align}
If $b_t+\alpha>N$ the second product is zero.
For $b_t+\alpha\le N$, suppose every earlier
occurrence in $p t k$ has number strictly below
$N$, or every later one in $t k q$ has number
strictly below $N$. Then $\deg R(p,k,q)<N-\alpha$.
At degree $N-b_t-\alpha$ in~\eqref{eq:hS} one then
gets zero unless $b_t+\alpha=N$ and $p t k q$
survives. In that case one gets just the vector
indexed by $p t k q$.
\end{lemma}
\begin{proof}
Induct on the total number of letters of $U$ in
$p,q$, proving the first bound first. The second
follows since
\begin{equation}\label{eq:htwo}
        S(p,t,k,q)=T_p T_t C_k T_q+q_t R(p,k,q).
\end{equation}
All products in the first term add lengths on
expanding $C_k$ in standard coordinates. For
$b_t+\alpha>N$ use the removed index $tk$.

Write $p=p' x$, $q=y q'$ with $p',(q')^{-1}\in W^J$
and $x,y^{-1}\in W_J\cap W^K$. The middle
$T_x C_k T_y$ has degree at most $D_t$. The products
with $p'$ and $q'$ add lengths for every standard
index in the middle if either outside factor is
the identity, or if the final letter of $p'$ and
initial letter of $q'$ from $U$ are different.
Indeed distinct letters of $U$ cannot pass one
another, even if the intervening block is trivial.

In the remaining case put $p'=p_0 r$ and
$q'=r q_0$ with $r\in U$. Again lengths add for
all middle indices outside $W_{K_r}$. For the
others use~\eqref{eq:hangled} and the identity
\[
             T_r^2=(v^{b_r}-q_r)C_r+q_r^2.
\]
The resulting terms for $l\in W_{K_r}$ are
\begin{equation}\label{eq:hstep}
       c_l\big((v^{b_r}-q_r)S(p_0,r,l,q_0)
                      +q_r^2 R(p_0,l,q_0)\big).
\end{equation}
For $\beta=\ba_{K_r}(l)$ the term with $q_r^2$
has degree at most
\[
           \max\{D_t+D_r-2b_r,N-\alpha-2b_r\}
                    <\max\{D_t,N-\alpha\},
\]
by both bounds in~\eqref{eq:htransport} and
induction. The other term is zero for $b_r+\beta>N$
and has degree at most $N-\alpha$ otherwise.
This proves~\eqref{eq:hR}.

If $b_t+\alpha\le N$, then $D_t<N-\alpha$. To attain
$N-\alpha$ the first summand of~\eqref{eq:hstep}
must use equality at $\beta-\alpha$ in
\eqref{eq:htransport}. By~\eqref{eq:hpropagate}
the earlier and later lists are preserved on the
corresponding sides, now including the occurrences
of $r$ which are brought together. If one of the
original lists is strictly below $N$, then
$b_r+\beta<N$ and the remaining list on that side
is still strictly below $N$. Induction in~\eqref{eq:hS}
excludes the required degree. This proves strictness
and the last assertion by~\eqref{eq:htwo}.
\end{proof}

\subsection{Coefficients outside the parabolic}\label{sub:houtputs}

\begin{lemma}\label{lem:houtputs}
In $\mathcal Q_N$, the coefficient at a canonical
index outside $W_J$ in a product of two canonical
basis elements has degree at most $N$. Equality
requires both inputs outside $W_J$ with $f=N$.
\end{lemma}
\begin{proof}
We prove the bound first for standard inputs, keeping
canonical output coordinates outside $W_J$. Induct
first on the total number of occurrences from $U$,
then on total length. A removed standard input is
a combination of shorter surviving standard inputs
of strictly negative degree, with no increase of
the counts, by Bruhat triangularity. Hence such
a product has strict bound. Two parabolic inputs
give no outside output.

Write a surviving nonparabolic second input at
its first occurrence as
\[
       y=d\cdot l\cdot r\cdot q,\quad
       r\in U,\quad B=K_r,\quad l\in W_B,\quad
       d\in W_J\cap W^B,\quad q^{-1}\in W^{I_r}.
\]
Set $A=N-b_r$, so $A\ge\ba_B(l)$. If the first
input is $u\in W_J$, replace $T_y$ by
$T_d T_l C_r T_q$. The difference is
$q_r T_d T_l T_q$, whose standard expansion has
strictly negative degree and strictly fewer
letters from $U$. Indeed $T_l T_q$ adds lengths, and $T_d$
acts on the whole algebra with degree at most $D_r$,
by factoring out the initial $W_J$-part of each input.
Thus this replacement does not affect the desired
bound or equality test.

Expand $T_u T_d$ in the standard basis at cost
at most $D_r$, using transposition and inversion
as in~\eqref{eq:hjcompare}. Factor each output
in $W_J$ as $v\cdot h$ with $v\in W^B$, $h\in W_B$.
Write $T_h T_l$ in the canonical basis of $W_B$.
An index $j$ of value $\beta$ costs at most $\beta$.
What remains is $S(v,r,j,q)$, zero for $\beta>A$
and of degree at most $A-\beta$ otherwise. This gives
the strict bound $D_r+A<N$. Invert for the other
mixed case.

Now let the first input be
\[
        x=p\cdot t\cdot k\cdot c,\qquad
        c^{-1}\in W_J\cap W^{K_t},\qquad
        p\in W^{I_t},\quad k\in W_{K_t},
\]
at its last occurrence. Since
$\deg T_{k c} T_d\le D_r$, use
Lemma~\ref{lem:hcorrect} in $W_B$ for $l$, with
the ambient test $v^{-D_r}T_{k c}T_d$. We obtain
an element $X$ with
\begin{equation}\label{eq:htest}
    F=T_{k c}T_d X\in\HH_J,\qquad
              \deg F\le D_r+A<N .
\end{equation}
Replace $T_y$ in $\mathcal Q_N$ by $T_d X T_r T_q$.
Indeed $(X-T_l)C_r$ vanishes there, as each term
uses an index $jr$ with $b_r+\ba_B(j)>N$.
The resulting difference is $-q_r T_d(X-T_l)T_q$,
again of strictly negative degree in standard
coordinates with fewer occurrences. The induction
therefore leaves only
\[
                         T_p T_t F T_r T_q .
\]
For $t\ne r$ all standard terms add lengths. For
$t=r$ the same holds outside $W_B$. These terms
give a strict bound by~\eqref{eq:htest}.

It remains to consider $t=r$ and the part
\[
 E_B(F)=\delta_{c,d^{-1}}T_k X=\sum_{j\in W_B} h_j C_j .
\]
The projection identity follows from
$E_B(T_c T_d)=\delta_{c,d^{-1}}T_1$ by the
parabolic trace calculation. For $\beta=\ba_B(j)$,
\[
        \deg h_j\le\min\{D_r+A,\beta\},\qquad
        [v^\beta]h_j=
         \delta_{c,d^{-1}}\gamma^{W_B}_{k,l,j^{-1}}
\]
by~\eqref{eq:hcorrect}. Use~\eqref{eq:hstep} with
$p,q$ in place of $p_0,q_0$. The term with $q_r^2$
has degree bounded by
\[
           \max\{2D_r+A-2b_r,N-2b_r\}<N .
\]
The other term vanishes for $\beta>A$ and costs
at most $\beta+b_r+A-\beta=N$ otherwise.
Equality requires $c=d^{-1}$ and the indicated
nonzero leading coefficient. In particular
$j\sim_R^{W_B}k$, $j\sim_L^{W_B}l$ and all three
have value $\beta$. If $f(x)<N$, then $b_r+\beta<N$
and all earlier numbers in $p r j$ are strictly
below $N$ by the preservation after
\eqref{eq:hpropagate}. Lemma~\ref{lem:hthrough}
now excludes equality. The same applies to $f(y)<N$
by inversion.

This proves the assertion for all standard inputs.
Strict negativity of the lower terms in canonical
inputs now gives the same bound with the same
restriction at equality.
\end{proof}

\subsection{Rows, trace and the two actions}\label{sub:hrows}

For each $t$ with $A=N-b_t$ a value in $W_{K_t}$,
take in $\HH_{I_t}$ the section $V_{t,A}$ on
$C_{tk}$ with $\ba_{K_t}(k)=A$. This is the tensor
product of the line on $C_t$ and the level $A$ of
$\HH_{K_t}$. Multiplication gives a bimodule map
\begin{equation}\label{eq:hbilateral}
   \HH_L\otimes_{\HH_{I_t}} V_{t,A}
             \otimes_{\HH_{I_t}}\HH_L
            \longrightarrow\mathcal Q_N .
\end{equation}
Indeed $C_{tj}$ with $\ba_{K_t}(j)>A$ maps to
zero. The initial vectors $T_p\otimes C_{tk}\otimes T_q$
for~\eqref{eq:atletter} map to $S(p,t,k,q)$ of
degree at most zero.

Apply the two triangular bar corrections in the
proof of \cite[Lemma~3.1]{SeriesV} to this tensor.
The only inputs there for constructing the basis
and the commuting actions are parabolic freeness,
triangularity and {\rm(H4)} on the middle section,
which hold here. In particular the resulting vectors
are bar fixed and differ from the initial ones by
strictly negative coefficients. The left coefficient
operators preserve $q$ and the left cell of $k$.
The right ones preserve $p$ and the right cell of
$k$. The two sets of coefficient operators commute.

Every corrected image is bar fixed with coefficients
of degree at most zero in the quotient canonical basis.
Hence its coordinates are integers, given by the
degree-zero standard vector of the initial image.
In particular when all earlier numbers in $p t k$
are strictly below $N$, the image is
\begin{equation}\label{eq:hexactimage}
   \begin{cases}
        C_{p t k q} &\text{if } f(p t k q)=N,\\
        0 &\text{otherwise}
   \end{cases}
\end{equation}
by Lemma~\ref{lem:hthrough}. Since this condition
on the earlier numbers is constant on the right
cell of $k$, the canonical span of each proposed
row~\eqref{eq:heavyrow} is right lower in the quotient.
The analogous assertion by inversion uses the last
attaining occurrence. Thus the full outside level
is two-sided lower in the quotient. This proves the
ideal assertion for the next step of the downward
induction.

All the images of~\eqref{eq:hbilateral} are in this
outside level, since it is an ideal containing the
indices $tk$ used in the middle. Together the maps
are surjective there even on the integral spans of
the displayed bases, by taking the first attaining
occurrence. Because their matrices are constant,
they intertwine each coefficient operator separately.
In particular opposite coefficient operators commute
on the outside level.

We compute the trace in the full algebra. We claim
for $f(w)=N$ that
\begin{equation}\label{eq:htrace}
 \deg\tau(C_w)\le-N,\qquad
 [v^{-N}]\tau(C_w)=\delta_{q,p^{-1}}\,
                    [v^{-A}]\tau_{K_t}(C_k)
\end{equation}
when~\eqref{eq:atletter} uses the first attaining
occurrence. Here $\tau_{K_t}$ is the standard trace.
For any initial vector used in~\eqref{eq:hbilateral}
one has
\[
        \tau(T_p C_t C_k T_q)
            =v^{-b_t}\delta_{q,p^{-1}}\tau_{K_t}(C_k).
\]
The part with $T_t$ adds lengths. For $h\in W_{K_t}$
one has $\tau(T_p T_h T_q)=\delta_{p h,q^{-1}}$,
which forces $h=1$ by minimality on the right for
$K_t$. This proves the displayed identity.

Take the corrected tensor for $w$ in~\eqref{eq:hexactimage}.
Lift its expansion term by term using the indicated
products in the full algebra. Its trace has the
claimed bound and coefficient, since all correcting
terms have strictly negative degree in the tensor
coordinates and all middle indices have value $A$
in $W_{K_t}$. We must subtract possible terms on
outside levels $N'>N$ to obtain $C_w$.
In $\mathcal Q_{N'}$ the degree bound on every
initial tensor image in this expansion is $N'-N$
by~\eqref{eq:hS}. The bound is strict for the initial
term at $w$ by the assertion on earlier occurrences
in Lemma~\ref{lem:hthrough}. It is strict after
including the scalar coefficients for all correction
terms as well. Thus the coefficient at each removed
canonical index of level $N'$ has degree strictly
less than $N'-N$. Its trace has degree at most
$-N'$ by downward induction. This proves
\eqref{eq:htrace}.

\begin{proof}[Completion of the proof of Theorem~\ref{th:heavy}]
The complement of $W_J$ spans a canonical two-sided
ideal by Theorem~\ref{th:parbound}. This gives the
preorder and degree assertions on $W_J$. At each
outside value $N$ we have proved that the proposed
rows are right lower modulo the higher outside
values, and dually for columns. In particular $f$
is nondecreasing down paths in this ideal.
Lemma~\ref{lem:houtputs} and~\eqref{eq:htrace} give
the two bounds~\cite[(4.2)]{SeriesII} there.

For completeness take degree $N$ of multiplication
in the quotient on the outside ideal. By
Lemma~\ref{lem:houtputs} only two inputs of value
$N$ can contribute, and for these the outputs
also have value $N$. This defines an associative
table, by taking degree $2N$. Its trace with weights
$[v^{-N}]\tau(C_w)$ is orthonormal after inversion
as in~\cite[(4.3)]{SeriesII}. Indeed a higher output
in $C_{x^{-1}}C_y$ for $f(x)=f(y)=N$ cannot
contribute to the constant term of its trace, by
the strict input bound at that output's own level.
Consequently we have cyclic symmetry and attainment
as in \cite[Lemma~4.1]{SeriesII}. In particular $\ba=f$
off $W_J$, independently of any hypothesis on
products internal to $W_J$.

By~\eqref{eq:htrace} there is at most one distinguished
element per proposed row. It must be~\eqref{eq:heavyselector}.
For $w$ in the row, the degree-zero trace pairing
for $C_w C_{w^{-1}}$ shows that this element occurs
in the row and has a nonzero leading coefficient in
that product. Cyclic symmetry gives the reverse
right comparison. Thus each row is a right cell.
The same reasoning for distinct inputs gives the
selector identity as in the proof of
\cite[Theorem~4.1]{SeriesV}. Inversion gives the left
assertion. The join gives the two-sided cells.
The equal-value implication on the outside now
holds also for two-sided comparisons since each
step at that value is an equivalence. Applying the
one-sided comparisons to the cyclic permutations
gives the leading support of {\rm(H2)}.

For comparison, when $W_J$ satisfies {\rm(H1)--(H4)},
a first step to the outside is $C_x C_t=C_{xt}$
or $C_t C_x=C_{tx}$ for $x\in W_J$ and $t\in U$,
by triangularity. The value strictly increases
by~\eqref{eq:hjcompare} and its inverse version.
Thus on every level the inside and outside parts
are separate bimodule summands. This is the extra
separation provided by~\eqref{eq:manyt}.
\end{proof}

\subsection{Ordered parameters and incidence}\label{sub:hordered}

\begin{corollary}\label{cor:heavyordered}
In~\eqref{eq:manyt} allow nonnegative ordered weights.
The conclusions on the outside, including the formula
for the three partitions, hold if each $W_{K_t}$
satisfies the integral hypothesis for its zero set.
For part~{\rm(2)} it suffices to have the integral
hypothesis for $W_J$ on its zero set. In both
statements it suffices to impose the corresponding
integral assumptions on a collection of weights
realizing every finite list of signs at the given
weight.
\end{corollary}
\begin{proof}
The inequalities $b_t>D_t$ require only finitely
many signs with fixed zero set, by~\eqref{eq:parbound}.
The integral assumptions on the full zero sets
therefore give the stated finite realizations by
Lemma~\ref{lem:sign}. For any fixed list of words
one can test the values and the one-sided cells of
all their entries $k$ by finitely many products in
$W_{K_t}$, as in \cite[Theorem~3.1]{SeriesII}. Include
the comparisons of all resulting numbers and the
products for the same tests at the outside words.
The proof of \cite[Theorem~3.1]{SeriesII} applies to
those words without any tests internal to $W_J$.
Indeed the outside canonical span is an ideal, so
all terms in the detector products and all paths
from these indices remain there. Its upper bound
against any input pair, including a mixed pair, was
proved in Lemma~\ref{lem:houtputs}. The unique
detector, the degree, the leading identities and
the two coefficient commutations thus transfer
by finite tests. In particular the first and last
attaining occurrences for any two words give the
same equivalence tests as their detectors. For
part~{\rm(2)} use the same argument on the full
group. This also proves the last assertion.
\end{proof}

Here and below a finite arrangement on a region
means that the statements for its facets are
restricted to that region. Comparisons at a
boundary point require the point to belong to the
region as well.

\begin{corollary}[A finite arrangement on the strict range]\label{cor:harrange}
Suppose $W_J$ satisfies the integral hypothesis on
all zero sets.
On~\eqref{eq:manyt} a finite rational arrangement
gives constancy of all three cell partitions,
the ordered levels and their linear forms, together
with the module and incidence conclusions of
\cite[Theorems~5.1 and~6.3]{SeriesIV}.
\end{corollary}
\begin{proof}
The visual amalgamation argument after
Theorem~\ref{th:heavy} gives the integral hypothesis
on \emph{all} zero sets of $W$, independently of
the strict inequalities. Use the arrangements of
\cite[Corollary~5.7]{SeriesIII} for $W$ and $W_J$.
The values and one-sided detectors on $W_{K_t}$
are computed by the same products in $W_J$,
by Section~\ref{sub:prior} and
\cite[Proposition~3.4]{SeriesII}. Thus their
constancy uses only restrictions of ambient weights,
even if conjugacy classes split. Include the
coordinate hyperplanes, the tests for~\eqref{eq:manyt},
the sums of a $b_t$ with a value form of $W_J$,
and all pairwise
differences among old and new forms. Take all sign
images. By Corollary~\ref{cor:heavyordered} this also
fixes the attaining occurrences in every word.
The hypotheses of \cite[Theorems~5.1 and~6.3]{SeriesIV}
now hold on the resulting facets and at their
incidences. In particular the outside filtration
can be ordered by~\eqref{eq:heavymax}.
\end{proof}

\begin{corollary}\label{cor:hspherical}
If $W_J$ is finite, then the conclusions of
Corollary~\ref{cor:harrange} hold. At fixed
nonnegative ordered parameters on $J$, with a
single added generator $t$, the exact range of
agreement of the left cell partition with the
dominant order is
\begin{equation}\label{eq:heavyexact}
                  b_t>L(w_J)-L(w_{K_t}).
\end{equation}
The same is true separately for the right and
two-sided partitions.
\end{corollary}
\begin{proof}
Use the finite-type inputs in Section~\ref{sec:pre}
and the trivial bound $|W_J|$ on the number of
values. With one letter the same $b_t$ is added
in every comparison of occurrences. The three
partitions on the complement are therefore fixed
in~\eqref{eq:heavyexact}, and $W_J$ retains its
partitions as well. Outside this range, $W_J$ is
no longer a union of cells on any of the three sides
by Theorem~\ref{th:parbound}.
\end{proof}

\begin{example}\label{ex:hthreshold}
For the end of $A_n$ in Example~\ref{ex:lightA},
$n\ge3$, every one of the three cell partitions
agrees with the dominant one throughout
\[
         na<b\le\left(\binom n2+1\right)a ,
\]
although some canonical column fails to specialize
at each of these weights. At $n=5$ and $b=11a$,
the shortest possible count for a failure is ten.
The cells can be read at this very parameter by
taking the maximum of the values of permutations
in $W(A_4)$ at the occurrences of $t$.
\end{example}

\begin{example}\label{ex:hfree}
Take $W_J=W(A_3)*W(A_3)$ with one weight $a>0$.
Adjoin $t$ commuting with an $A_2$ at one end
in each factor, with exponent infinity at the
two remaining vertices. Thus $W_{K_t}=W(A_2)*W(A_2)$
is infinite. Here $D_t=6a$. Indeed the upper bound
is the maximum for $W_J$. For the lower bound take
$x=w_{J_1}s$ with $J_1$ the first factor and $s$
the omitted vertex of the second. Then $x$ is
shortest on the right for $K_t$. In $T_x T_{x^{-1}}$
take the scalar $1$ in $T_s^2$ and then the full
degree in $T_{w_{J_1}}^2$. Terms retaining $s$
have support outside the first factor, so this
degree occurs. For $b_t>6a$ the formula thus
applies to both infinite parabolics by
\cite[Theorem~5.2]{SeriesXI}. The possible outside values
are $b_t,b_t+a,b_t+3a$, using the values in $A_2$.
\end{example}

\section{Removing generators of maximal weight}\label{sec:delete}

Let $X\ge0$, $D=M(X)>0$ and $I=\{i:X(i)=0\}$.
Take a nonempty subset $H$ of the simple reflections
of weight $D$, and put $K=S\setminus H$. As in
\cite[Theorem~5.19]{SeriesII}, each $s\in H$ has exponent
two or infinity with every other letter, and
$A_s=s^\perp\subseteq I\subseteq K$. Its simple
conjugacy class is a singleton. The parabolic $W_K$
may be infinite.

For weights with the same zero set, compare
\cite[Theorem~5.21 and Corollary~5.22]{SeriesII}.
When zero weights become positive, the refinement
results of \cite[Theorem~5.25 and Corollary~5.26]{SeriesII}
use a bound of one on the multiplicity of each
newly positive class in every maximizing spherical
longest element. The generation theorem
\cite[Theorem~5.28]{SeriesII} uses the corresponding
bound on all zero classes. We exploit the simple
reflections attaining $D$ and allow higher multiplicities
elsewhere. We first prove an equivalence for generation,
then transfer refinement and cell modules from $W_K$.
Together these give a pointwise result even for systems
with no known arrangement.

\subsection{Two comparisons after separating one letter}
\label{sub:separateletter}

Fix $s\in H$. For now put $B=S\setminus\{s\}$
and $A=A_s$. The only moves across $s$ are
commutations with $A$. Let $Z\ge0$
have $Z(s)>M(Z|_B)$ and vanish on $A$. For
instance take $Z=(X,\epsilon_s)$ where $\epsilon_s$
is one on the class of $s$ and zero elsewhere.
Then $M(Z)=Z(s)$, and the elements of $V_Z$ are
exactly those containing $s$ by
\cite[Theorem~5.16]{SeriesII}. Indeed the maximizing
spherical subsets are $\{s\}$ together with a spherical
subset of $A$, and all their shortest representatives
are $s$. For any $p\in W_B\cap W^A$ the prefix $p s$
is minimal, since no expression for $p$ ends in a letter
movable past $s$. Thus $p s$ has the continuations of
$s$ by~\cite[(5.12)]{SeriesII}.

If $x$ contains $s$, parabolic factorization gives
$x=x^B h$, $h\in W_B$, $x^B\in W^B$, with $x^B$
ending in $s$. Put $h=g_0\cdot b$ with $g_0\in W_A$
and $b^{-1}\in W^A$. We get a unique factorization
\[
                x=u\cdot s\cdot b,\qquad
                u s=x^B g_0 .
\]
Indeed in any expression for $x$ the block after
the last $s$ belongs to the same left $W_A$-coset
of $W_B$, by the word property. Minimality of that
block determines $b$ and $u$. In particular $x^B h$
ends in $s$ exactly when $h\in W_A$. Conversely if
$u s$ is reduced and $b\in W_B$ is left minimal for $A$,
then $u s b$ is reduced by the cone equality for
$b^{-1}s$ and inversion.

For the next comparison only $Y(s)>M(Y|_B)$ will
matter. It includes all nonnegative refinements of
$Z$, including those positive on $A$. The comparison
also applies to real perturbations without any
specialization map.

\begin{lemma}[Deleting a final block]\label{lem:tail}
Let $Y\ge0$ with $Y(s)>M(Y|_B)$.
With $x=u\cdot s\cdot b$ as above,
\begin{align}
 u s b&\sim_R^Y u s ,\label{eq:dropB}\\
 u s b s&\sim_R^Y u s
   &&\text{if } b\ne1,\ b\in W^A .
   \label{eq:dropS}
\end{align}
In the second line $u s b s$ is reduced.
\end{lemma}
\begin{proof}
For $b$ as in the first line, right multiplication
by $T_{b^{-1}}T_s$ at degree $Y(s)$ sends
\[
  T_x\longmapsto v^{Y(s)}T_{u s}
         \quad\text{if } x=u\cdot s\cdot b
              \text{ in the indicated factorization},
\]
and is zero on the other indices. To check this,
write $x=u'\cdot s\cdot c$ with $c$ left minimal as
above. In $T_c T_{b^{-1}}$ the part supported on
$W_A$ is $\delta_{c,b}T_1$. Indeed its coordinate at
$T_g$, $g\in W_A$, is
$\tau(T_{g^{-1}}T_c T_{b^{-1}})=\delta_{c,gb}$,
by minimality. Other terms do not permit a fold
of the final $s$. To see the degree bound even
when $u'$ has terminal letters in $A$, first factor
$x=x^B h$ by its full parabolic suffix $h\in W_B$.
In $T_h T_{b^{-1}}$ every degree is at most $M(Y|_B)$.
Here $h=g_0 c$ for $g_0\in W_A$ and $x^B g_0=u's$,
since the only suffix letters movable past the last
$s$ are in $A$. Multiplication by $T_{g_0}$ preserves
the two standard spans on $W_A$ and its complement.
Thus the whole part on $W_A$ is
$\delta_{c,b}T_{g_0}$. The final $s$ is a descent precisely on
the part with parabolic suffix in $W_A$. For $x\in W_B$
there is no such descent.

For the second assertion $b$ is shortest on both
sides. Now multiply by $T_s T_{b^{-1}}T_s$.
The first crossing gives the preceding rule applied
to $xs$. A first fold is possible exactly when $x$
ends in $s$, and $x b^{-1}s$ is then reduced with
length $\ell(x)+\ell(b)+1$. Indeed $b^{-1}$ has
no initial letter movable through the preceding $s$,
and the two copies of $s$ cannot meet. The first
crossing contributes at degree $Y(s)$ only if $x s$
has suffix $s\cdot b$. Appending $s$ after this suffix
increases length, so this also requires $x$ to end in $s$.
Thus the coefficient at degree $Y(s)$ vanishes unless
$x$ ends in $s$. In that case it is $T_{x b^{-1}s}$,
with the additional summand $T_{u' s}$ precisely when
$x=u'\cdot s\cdot b\cdot s$.

The calculations bound every coordinate of both
operators by $Y(s)$, even if $M(Y)>Y(s)$.
Here we used \cite[Proposition~5.1]{SeriesII} only in $W_B$. Changing the input
and output to the canonical basis cannot change
their coefficients there, by strict negativity
of every off-diagonal coefficient. The coefficients
at $C_{u s}$ for the two inputs $C_{u s b}$ and
$C_{u s b s}$ give $u s\le_R^Y u s b$ and
$u s\le_R^Y u s b s$, respectively. The opposite
comparisons are the prefix comparisons.
\end{proof}

\begin{corollary}\label{cor:tail}
Under these hypotheses, every element with prefix
$p s$, $p\in W_B\cap W^A$, can be joined to $p s$
by right $Y$-cell equivalences and right translations
by $W_A$. It suffices to use this one weight $Y$.
\end{corollary}
\begin{proof}
Remove the trailing left-minimal $B$-block by
\eqref{eq:dropB}. If two or more copies of $s$ remain,
write the ending as $u'\cdot s\cdot q\cdot s$ with
$q\in W_B$ left minimal for $A$ by the same factorization
of the word preceding the final $s$. Then $q\notin W_A$.
Write $q=q_0\cdot g$ with $g\in W_A$ and $q_0$ right
minimal. The nonempty prefix $q_0$ is still left minimal.
Move $g$ through the final $s$ and use a right
translation to remove it. Now~\eqref{eq:dropS} removes
$q_0 s$. Iterating reaches the first $s$. The block
before it is in $p W_A$ throughout, by commutation.
Remove its terminal $W_A$-factor by one last translation.
\end{proof}

For the opposite perturbation let $Z\ge0$ vanish on
$A$, with
\[
         0<Z(s)<e=M(Z|_B).
\]
In this comparison we need $m_{s t}=2$ for $t\in A$
and $m_{s t}=\infty$ for $t\in B\setminus A$,
as before. We no longer require $Z\to X$.

\begin{lemma}[Returning to the parabolic]\label{lem:return}
If $p$ is in the lowest two-sided cell for $Z|_B$,
then $p s\sim_R^Y p$ for every nonnegative refinement
$Y\to Z$.
\end{lemma}
\begin{proof}
Let $d$ be the distinguished element of the left
$Z|_B$-cell of $p$. In $\HH_{Z,B}$, extraction
of degree $e$ in right multiplication by $n_d T_d$
in standard coordinates is diagonal and selects
this left cell, by \cite[Proposition~5.1]{SeriesII} and
\cite[Theorem~5.14]{SeriesII}. This operator vanishes off
the largest level, also at zero weights by
\eqref{eq:zero}. In the specialized basis
$\spc(C_x^Y)$ on this parabolic the diagonal entry
at $p$ stays one, by unitriangularity. Thus the
coefficient at $C_p^Y$ in $C_p^Y n_d T_d$ has a
nonzero term of primary degree $e$. Indeed, after
summing the coefficients of that degree under
specialization we obtain one.

We have $C_{ps}^Y=C_p^Y C_s^Y$ by triangularity and
the fact that $s$ is outside $B$. Consequently
\[
       C_{ps}^Y n_d T_d
       = C_p^Y T_s n_d T_d+v^{-Y(s)} C_p^Y n_d T_d .
\]
The first term has primary degrees at most zero.
For $r\in W_B$ factor $r=r_0 g$ with $g\in W_A$,
$r_0\in W^A$. Then
\[
              T_r T_s T_d=T_{r_0s} T_g T_d .
\]
Products by $T_g$ have primary degree at most zero.
The element $r_0s$ is in $W^B$, since no terminal
letter of $r_0$ moves through $s$. Conversion to
canonical coordinates also cannot increase primary
degree. The second term therefore has a surviving
coefficient at $C_p^Y$ in primary degree $e-Z(s)>0$.
This proves $p\le_R^Y ps$. The converse is by length.
\end{proof}

\begin{example}\label{ex:twodirections}
At $b=2$ in \cite[Example~5.20]{SeriesII} raise $s$
lexicographically, then give $i$ a positive weight.
For $t$ between successive copies of $s$ formula
\eqref{eq:dropS} gives $sts\sim_R^Y s$.
For input $sts$ the two terms in the proof of
Lemma~\ref{lem:tail} have indices $ststs$ and $s$.
Lowering $s$ lexicographically instead gives
$tit s\sim_R^Y tit$ by Lemma~\ref{lem:return}, since
$tit$ belongs to the parabolic lowest cell at $X$.
\end{example}

\subsection{Generation reduces to the remaining parabolic}
\label{sub:generationH}

Use $K=S\setminus H$ again. Put $F=V_X\cap W_K$.
This is the lowest cell of $W_K$ when $M(X|_K)=D$,
and is empty otherwise. Outside $W_K$ every word
belongs to $V_X$. A shortest prefix of a right
$X$-cell there either is already a shortest prefix
in $F$, or has the form
\begin{equation}\label{eq:newrows}
                 p s,\qquad s\in H,\quad
 p\in W_K\cap W^{A_s},\quad p\notin F .
\end{equation}
Indeed the argument for~\cite[(5.15)]{SeriesII} requires
no finiteness for this part.

\begin{theorem}[Pointwise generation]\label{th:delete}
At $X$ right generation holds in $W$ if and only if
it holds in $W_K$. The same is true on the left.
The entire lowest two-sided cell $V_X$ lies in a
single class of $\equiv_{LR}^X$.

For the new right cells in~\eqref{eq:newrows},
one positive injective refinement for each $s\in H$
suffices, together with zero translations. To connect
the remaining words outside $W_K$ to $F$ when
$F\ne\varnothing$, one more such refinement suffices.
These assertions use no integral hypothesis.
\end{theorem}
\begin{proof}
Necessity is \cite[Proposition~4.6]{SeriesVI}, since
the removed classes are singletons. For each $s\in H$
choose a positive injective refinement of
$(X,\epsilon_s)$. In a reduced expression outside
$W_K$ take the first letter $s$ of $H$, and move
the terminal $W_{A_s}$-component of the preceding
block through $s$. The result starts with $p s$,
$p\in W_K\cap W^{A_s}$.
Corollary~\ref{cor:tail} joins the word to $p s$.
For $p\notin F$ this is its shortest prefix in
$V_X$. For $p\in F$ let $Z$ follow $X$ by the
functional $-1$ on $H$ and zero elsewhere.
Every $s\in H$ now has strictly smaller weight than
the largest value in $S\setminus\{s\}$, attained
already in $K$. The element $p$ is still in that
parabolic lowest cell because it contains a maximizing
factor from $K$ in the sense of
\cite[Theorem~5.16]{SeriesII}. A single positive injective
refinement of $Z$ works in Lemma~\ref{lem:return}
for all such $p,s$. Hence $p s\equiv_R^X p$.
The residual comparisons in $W_K$ are exactly those
of its own partition, by Section~\ref{sub:parind}.
This proves sufficiency.

For the two-sided assertion, each $p s$ just obtained
is joined on the left to $s$, by the inverse form of
Corollary~\ref{cor:tail}. Any two distinct $s,t\in H$
are joined through $s t$ by the same argument on the
two sides. Every $p\in F$ is joined to $p s$ for
any $s\in H$ by Lemma~\ref{lem:return}, without the
minimality condition on $p$. This connects all of
$V_X$. Inversion gives the left version.
\end{proof}

\subsection{Refinement and modules when zero weights change}
\label{sub:refineH}

Keep $F=V_X\cap W_K$. Let $Y\to X$ be a weak
specialization of nonnegative weights. For a right
$X|_K$-cell $E\subseteq F$ denote by $E^\uparrow$
the inverse image under the parabolic prefix map.
For $p s$ in~\eqref{eq:newrows} use the notation
\[
 R_{p s}=\{p s b:b\in\mathcal C(s)\},\qquad
 U_{-1}=\bigcup_{E\subseteq F}E^\uparrow,\qquad
 U_j=U_{-1}\cup\!\!\!\bigcup_{\substack{p s\text{ in }\eqref{eq:newrows}\\
                                  \ell(p)\le j}} R_{p s}
             \quad(j\ge0).
\]
The union over $E$ is over right cells. These
$E^\uparrow$ and $R_{p s}$ are the right $X$-cells
in $V_X$ by \cite[Theorem~5.16]{SeriesII} and the criterion
for a parabolic prefix. Indeed, a prefix in $W_K$ of
a word is a prefix of its parabolic component.

\begin{theorem}[Transfer from the remaining parabolic]\label{th:liftletter}
If $F\ne\varnothing$, assume the integral hypothesis
on $W_K$ for the zero sets of the two restricted
weights. If $F=\varnothing$ no such assumption is
needed.
\begin{enumerate}
\item $V_X$ is two-sided lower at $Y$. Its canonical
span at $Y$ specializes to its canonical span at $X$.
Each $U_j$ is right lower at $Y$. There are right
module isomorphisms
\begin{equation}\label{eq:Hsection}
 \bigoplus_{\substack{p s\text{ in }\eqref{eq:newrows}\\\ell(p)=j}}
          C_s^Y\HH_Y
   \ \longrightarrow\
          \HH_Y[U_j]/\HH_Y[U_{j-1}],
  \qquad C_{s b}^Y\longmapsto C_{p s b}^Y
                      \bmod \HH_Y[U_{j-1}].
\end{equation}
Each summand specializes to the right $X$-cell module
of its row, and the right $Y$-preorder within the
row is that on the extensions of $s$.
\item All three $Y$-partitions on $V_X$ refine those
at $X$. On the complement, refinement is exactly the
corresponding question inside $W_K\setminus F$.
In particular the three partitions refine on the
whole group if the integral hypothesis holds on
$W_K$ for both restricted zero sets.
\item For $E\subseteq F$ the right cell module on
$E^\uparrow$ is induced from the parabolic module of
$E$. A filtration of the latter by specializations of
parabolic right $Y$-cell modules induces a filtration
of the former. Each induced section for an individual
parabolic $Y$-cell has the canonical filtration by its
ambient right $Y$-cells, in the sense of submodules
for all lower sets of these cells.
\end{enumerate}
In~{\rm(2)}, when $F=\varnothing$, refinement on
$W_K$ must be supplied separately to conclude refinement
on the whole group. There is a left version of
{\rm(1)} and {\rm(3)}.
\end{theorem}
\begin{proof}
Let $\psi:\Gamma_Y\to\Gamma_X$ be the specialization
map. A term of $Y$-degree $g$ has primary degree
$\psi(g)$. Write $P_0$ for the projection onto primary
degree zero in standard coordinates, with coefficients
in $\Z[\ker\psi]$, as in \cite[(4.10)]{SeriesII}.
In $W_K$ we need the following facts, automatic if
$M(X|_K)<D$.
\begin{itemize}
\item $F$ is two-sided lower at $Y|_K$. The columns
$P_0(C_z^Y)$ for $z\in F$ are supported on $F$.
\item Standard products in $W_K$ have primary degrees
at most $D$. At degree $D$ their outputs belong to $F$.
\end{itemize}
In the equality case the first assertion follows from
\cite[Theorem~4.5]{SeriesII}, \cite[(4.10)]{SeriesII} and P4 in
$W_K$. For the second use the same theorem. The degree
bound on each canonical output $z$ projects to
$\ba_X(z)$ in $W_K$, which is $D$ only on $F$.
Both changes of basis have nonpositive primary degrees,
and at degree zero the output columns on $F$ stay in
$F$. In the strict case apply \cite[Proposition~5.1]{SeriesII}
at $Y|_K$ and project the maximum of the finite list.

By parabolic induction $U_{-1}$ is right lower at
$Y$ and $P_0(C_z^Y)$ for $z\in U_{-1}$ is supported
there. For the latter assertion use the induced basis
$C_h^Y T_r$, $h\in F$, $r^{-1}\in W^K$, and the
triangular corrections of Section~\ref{sub:parind}.
Its span specializes onto the corresponding span at
$X$ by \cite[Theorem~4.5]{SeriesII}. The preimage
$E^\uparrow$ is a union of $Y$-cells by parabolic
projection and \cite[Theorem~4.3]{SeriesIII} on $W_K$.
Parabolic induction is free on the representatives
and commutes with specialization. This proves (3)
by Section~\ref{sub:parind}, including the submodules
obtained from lower sets in the induced section.

Fix a new row $p s$. For $b\in\mathcal C(s)$ consider
the bar-invariant vector
\[
                 Z_{p,s,b}=C_p^Y C_{s b}^Y .
\]
Expand the first factor on $T_r$, $r\le p$, and the
second on $C_s^Y T_c$, $c\in\mathcal C(s)$, by
Section~\ref{sub:parind}. Each expansion is unitriangular
in length with strictly negative off-diagonal degrees.
In a typical summand write $r=r_0 g$ with
$r_0\in W_K\cap W^{A_s}$ and $g\in W_{A_s}$. Then
\begin{equation}\label{eq:Hterm}
 T_r C_s^Y T_c=T_{r_0 s}T_g T_c+v^{-Y(s)}T_r T_c .
\end{equation}
The first part has primary degrees at most zero.
All its indices have prefix $r_0s$, since multiplying
$c$ on the left by letters in $A_s$ preserves the
absence of the left descent $s$, and $r_0s$ has the
continuations of $s$. For $r=p$ it is exactly
$T_{p s c}$. For $r\ne p$ it is supported on
$U_{\ell(p)-1}$, including the case $r_0\in F$.

For the second part take the parabolic prefix of
$c$ in $W_K$ before multiplying by $T_r$. Our second
parabolic fact gives primary degrees at most zero
after the shift, with all terms at zero in $U_{-1}$.
Consequently all canonical coefficients of $Z_{p,s,b}$
lie in $\Z[\ker\psi]$ by the degree bound and bar
invariance. The standard vector at primary degree
zero off $U_{\ell(p)-1}$ is $T_{p s b}$ plus terms
of strictly negative $Y$-degree in that row.

Induct on total length. Subtract $C_{p s b}^Y$
and eliminate all remaining canonical coefficients
in decreasing length. Subtraction of a term from
an earlier row does not affect the primary degree
zero vector outside those rows, by induction applied
to its smaller index. At each other index the current
coefficient lies in $\Z[\ker\psi]$, is bar invariant
and has only strictly negative $Y$-degrees. Hence it
vanishes. This proves
\[
             Z_{p,s,b}\equiv C_{p s b}^Y
                              \pmod{\HH_Y[U_{\ell(p)-1}]}
\]
and the required support assertion on the new
columns at primary degree zero. Left multiplication by
$C_p^Y$ on $C_s^Y\HH_Y$ proves~\eqref{eq:Hsection}
by induction. No right path can leave a summand
and return. At $X$ the identical calculation applies
with $Y=X$, and $C_s^Y$ specializes to $C_s^X$.
The ideal on $s$ specializes with its basis
$C_s^Y T_c$, proving the assertion on modules.

The union is stable under inversion, hence two-sided
lower. The support statement for all its primary
columns and triangularity give equality of the
specialized spans. The right partition refines there
by the sections and the assertion on $U_{-1}$.
Invert for left cells. The two-sided assertion on
$V_X$ is immediate. Its complement lies in $W_K$.
No path with both endpoints there can enter $V_X$
and return. All remaining simple steps within $W_K$
are parabolic, since multiplication on either side by
a letter outside $K$ gives just the canonical element
of the extended word. This proves the comparison on
the complement for $Y$ and $X$.
\end{proof}

\subsection{Real perturbations and a finite one-sided partition}
\label{sub:realH}

We give a version which compares actual nearby weights,
even when there is no weak specialization from the
nearby value group. The following calculation will
keep the length of the varying tail out of the estimates.

\begin{proposition}[A uniform right ideal]\label{prop:heavy}
Suppose a simple reflection $s$ has only exponents
two and infinity with the remaining generators.
Write $B=S\setminus\{s\}$, $A=s^\perp$. Let
$Q\subseteq W_B\cap W^A$ be lower for Bruhat order
on these representatives. For an ordered weight
$L\ge0$ suppose that
\begin{equation}\label{eq:light}
         \deg (T_p T_h)< L(s)
                   \qquad(p\in Q,\ h\in W_B).
\end{equation}
The union of the sets $R_{p s}$ of all reduced
extensions of $p s$ for $p\in Q$ is right lower.
There is an internal direct sum of right modules
\begin{equation}\label{eq:heavy}
  \HH_L\left[\bigcup_{p\in Q}R_{p s}\right]
             =\bigoplus_{p\in Q} T_p C_s^L\HH_L .
\end{equation}
Filtering by Bruhat lower subsets of $Q$ gives at $p$
the based section $C_s^L\HH_L$ via
$C_{s b}^L\mapsto C_{p s b}^L$. In particular
each right cell meeting the union stays in one row.
Condition~\eqref{eq:light} holds for all representatives
if $L(s)>M(L|_B)$, and holds on any such $Q$ with
$L(p)<L(s)$ for all $p\in Q$.
\end{proposition}
\begin{proof}
We may assume $Q\ne\varnothing$, so $L(s)>0$.
The cone and word assertions in
Section~\ref{sub:separateletter} depend only on the
diagram, as is seen by first giving $s$ weight one
and all other letters zero. For $c\in\mathcal C(s)$,
\[
       T_p C_s^L T_c=T_{p s c}+v^{-L(s)} T_p T_c .
\]
The last term has strictly negative degrees by taking
the parabolic prefix of $c$ in $W_B$ and using
\eqref{eq:light}. Thus $T_p C_{s b}^L$ is $T_{p s b}$
modulo negative degrees, by the expansion on $C_s^L T_c$
in Section~\ref{sub:parind}. Every other term has
smaller length. These vectors are independent.

Their span is bar stable. In $\overline{T_p}-T_p$
the indices $r$ satisfy $r<p$. Write $r=r_0 g$ with
$r_0\in W_B\cap W^A$, $g\in W_A$. Then $r_0<p$,
and $T_g C_{s b}^L$ lies in $C_s^L\HH_L$ because
$T_g$ commutes with $C_s^L$. Thus bar on our basis
has corrections only at strictly smaller representatives.
Triangular bar recursion gives a bar-fixed vector
for each $p,b$ with strictly negative corrections
on such representatives. The recursion involves
only finite sums, since along each branch the
representative length decreases. These vectors are
the $C_{p s b}^L$ by uniqueness in standard coordinates.
This proves~\eqref{eq:heavy} for each lower subset,
and then the statement on sections. The two sufficient
conditions follow from \cite[Proposition~5.1]{SeriesII}
and the bound by the sum of the weights of the
letters in the left multiplier.
\end{proof}

For a real nonnegative $X$ take a neighbourhood in
the nonnegative parameter space. A positive real weight
is called generic here if it is injective on $\Lambda$.
One can also use an integral point after rescaling
whenever just finitely many strict rational comparisons
are specified.

\begin{theorem}[Semicontinuity at finite one-sided partitions]\label{th:finiteweight}
Let $W$ have finite rank and suppose there are finitely
many left cells at $X\ge0$.
\begin{enumerate}
\item Every nonnegative weak refinement of $X$ refines
all three partitions. If $X$ is real, all weights in
a neighbourhood refine the three partitions on the
whole group.
\item On each irreducible nonaffine factor the three
generation equalities hold at $X$ in the sense of
\cite[\S~4.3]{SeriesVI}. If $X$ is real, one
can use a finite list of generic positive real weights
in \emph{any} sufficiently small neighbourhood, together
with the zero translations. The list can be chosen off
any prescribed finite collection of additional proper
hyperplanes.
\item For an irreducible infinite nonaffine factor with
$X\ne0$, every one-sided $X$-cell in $V_X$ admits
the following module comparison for any weak refinement
$Y\to X$. There is a right or left module over the finer
algebra, specializing to that cell module, whose
canonical sections are the corresponding $Y$-cells
inside it. The same holds for the two-sided cell $V_X$
with its two actions and multiplication. In particular
if the finer cell order in any one of these modules
has bounded chain length, there is a finite filtration
with sections the sums of the respective specialized
$Y$-cell modules. The same finite filtration conclusion
holds for all cells outside $V_X$ without the chain
condition.
\end{enumerate}
There is no additional integral hypothesis on $W$.
In (2) an affine factor can be included at a weight
where its generation equalities hold.
\end{theorem}
\begin{proof}
First take the refining weights to be nonnegative. For
a signed weak refinement $Y\to X$, a negative simple
weight can occur only on the zero set of $X$. Replacing
every $Y(s)$ by its absolute value gives another weak
refinement $|Y|\to X$. The sign
isomorphism of Section~\ref{sub:weight} preserves the
partitions and orders. At $X$ the same sign change on
zero generators acts diagonally on the canonical basis.
The isomorphisms commute with specialization, so twisting
the modules in (3) for $|Y|$ gives the desired modules
for $Y$ and respects the two-sided multiplication.
The same reduction applies to the real neighbourhood
in (1), after fixing the signs of the nonzero coordinates.

The zero weight gives one cell by group multiplication
and translations. Finite and affine factors have
refinement by Sections~\ref{sub:affinput} and
\ref{sec:aff}, with a neighbourhood given by the
strict signs at $X$ in their finite arrangements.
A finite factor has generation, with a finite list
of incident chambers. The same choice works for an
affine factor when it has generation at the weight
in question. Direct products use the separate classes
of the factors. To combine generic real choices, one
can rescale each factor by a positive scalar arbitrarily
close to one. Outside countably many hyperplanes in
these scalars the combined weight is injective.
The equivalences in a single factor can be used with
the other factors fixed. For ordered weights extend
a refinement in one factor by following $X$ first with
that refinement on its factor and then by separating
all remaining classes.

Consider an irreducible infinite nonaffine factor with
$X\ne0$. By \cite[Theorem~5.19]{SeriesII} we may use
$H=\{s:X(s)=D\}\ne\varnothing$ with $W_K$ finite.
Theorem~\ref{th:liftletter} and finite type give
refinement for weak specializations. One-sided generation
follows from Theorem~\ref{th:delete}. The same theorem
connects the whole of $V_X$ on the two-sided level.
On the complement use finite type in $W_K$. In fact
on that complement all cell paths at $X$ stay in
$W_K\setminus F$, and the parabolic chamber paths
lift to $W$ by using the same multiplications.
Every required parabolic refinement extends since
the classes of $H$ are singletons.

For the neighbourhood assertion, for $s\in H$ put
\[
  Q_s=(W_K\cap W^{A_s})\setminus F
       \ \subseteq\ W_{S\setminus\{s\}}\cap W^{A_s}.
\]
This is Bruhat lower on the latter representatives
by the subword property and
$F=\{p\in W_K:X(p)=D\}$. The finitely many strict
inequalities
\[
                    L(p)<L(s)\qquad(p\in Q_s,\ s\in H)
\]
hold throughout a neighbourhood. Proposition~\ref{prop:heavy}
separates the right cells through all these rows.
If $F\ne\varnothing$ it is $d_K W_I$, one parabolic
right cell. It remains right lower in $W_K$ for all
nearby parameters. Indeed the assertion holds for
the lexicographic refinements $(X,L)$ by
\cite[Theorem~4.5]{SeriesII}, and a finite list of signs
from Lemma~\ref{lem:sign} on $W_K$ agrees for $L$
and $(X,L)$ near $X$. The induced right lower set
$U_{-1}$ is a single $X$-row. Their union $V_X$ is
inversion stable, hence two-sided lower at $L$.
The same argument on the complement as in
Theorem~\ref{th:liftletter} finishes (1).

We now realize generation by actual perturbations.
For each $s\in H$, arrange
\[
                    L(s)>M(L|_{S\setminus\{s\}})
\]
by raising $s$ slightly before a smaller generic
perturbation. This gives the same reductions as in
Corollary~\ref{cor:tail} for all words simultaneously.
When $F\ne\varnothing$ we still need the comparisons
$p s\sim_R p$ for $p\in F$, $s\in H$. Use the lowering
order in the proof of Theorem~\ref{th:delete}.
For each pair this comparison has a finite witness,
in fact in $W_{K\cup\{s\}}$ by applying
Lemma~\ref{lem:return} with $B=K$. There are only
finitely many pairs. Preserve the finitely many signs
in Lemma~\ref{lem:sign} for these witnesses at one
generic real perturbation. Such a point exists
arbitrarily close to $X$ by following $X$ towards
a real realization of the strict signs of the
injective refinement. The remaining finite parabolic
comparisons use one choice per required incident
chamber on $K$. Every choice allows an open set of
perturbations, as required.

Finally for (3) use $C_s^Y\HH_Y$ in
\eqref{eq:Hsection}, or its inverse-side version.
For the single old row, if present, use the ideal on
$U_{-1}$. For the whole lowest cell use the ideal on
$V_X$, with specialization as proved in
Theorem~\ref{th:liftletter}. In each module the spans
of lower subsets of the cell order are submodules
with free quotients. A layer of incomparable cells
gives the direct sum of their cell sections. In the
two-sided case products between distinct cells in
such a layer vanish modulo earlier cells, since
their outputs are below both. If chain length is
bounded, group the cells by the greatest length of
a chain ending at them, beginning with minimal cells.
Specialize these free sections. Outside $V_X$ use
the finite parabolic filtration from
\cite[Theorem~3.3]{SeriesIV}. The modules there are the
parabolic ones with each outside $T_s$ acting by
$-v^{-L(s)}$, since the outside canonical step enters
$V_X$. This action is compatible with specialization.
\end{proof}

\begin{example}\label{ex:finiteweight}
Let $K$ have type $B_n$ with end generator $i$,
$n\ge3$. Give $i$ weight zero and all other members
of $K$ weight one. Adjoin a reflection $s$ commuting
with $i$ and having infinite exponents with the other
letters. Give $s$ weight $n(n-1)$. Then
$X(w_K)=n(n-1)$ by the signed permutation
length formula \cite[\S8.1]{BjBr}. Equivalently
the matrix rule of Section~\ref{sub:zero} gives
the positive system of type $D_n$ and its $n(n-1)$
positive roots \cite[Ch.~2]{Humphreys}. The top right cells number
\[
             1+\frac{2^n n!-2}{2}=2^{n-1}n!.
\]
The generating diagram has a connected graph of
finite exponents. The comparison applies also to
perturbations making $i$ positive. For the rows
$p s$ it suffices for~\eqref{eq:heavy} that
$L(s)>L(p)$ for $p\in Q_s$. To connect the old
row one additionally uses a perturbation lowering $s$.
\end{example}

\subsection{Consequences for the whole parameter space}
\label{sub:globalfinite}

\begin{corollary}[One strictly positive weight]\label{cor:singlefinite}
There exists a strictly positive weight with finitely
many left cells if and only if every irreducible
infinite nonaffine component is a free product of
a finite Coxeter group, possibly trivial, and a
nonempty finite number of groups of order two.
In this case A{\rm(a)}, refinement and the integral
filtrations hold throughout parameter space, with
no additional integral hypothesis. On each such
nonaffine component one-sided generation holds everywhere
exactly when the finite factor has no component of
type $B_n$ for $n\ge4$ or $F_4$. On the positive domain
one need only exclude $B_n$ for $n\ge5$. Affine factors
have the finite test of Theorem~\ref{th:test}.

There are finitely many left cells at \emph{every}
positive integral weight if and only if all irreducible
components are finite or affine. In this case the same
holds at every ordered weight, and there is a single
finite arrangement for all three preorders.
All assertions apply to right cells as well.
\end{corollary}
\begin{proof}
At a strictly positive weight the letters of $H$ in
\cite[Theorem~5.19]{SeriesII} have infinite exponents with
every other letter. This gives the required splitting.
Conversely give all generators in the finite factor
weight one, and all extra involutions the same weight
strictly larger than the length of the finite longest
element. Apply \cite[Theorem~5.19]{SeriesII}. The global
assertions follow from \cite[Theorem~7.1]{SeriesXI}
and Theorems~\ref{th:affine} and~\ref{th:affpre}, using direct
products and the finite type results. In the case
of a trivial finite factor use the extra involutions
as the finite factors in \cite[Theorem~7.1]{SeriesXI}.

If finiteness holds at all positive integral weights,
take equal parameters first. By \cite[Theorem~5.12]{SeriesII}
the only possible infinite nonaffine irreducible
component is universal of rank at least three.
Give one generator weight two and all others weight
one. The remaining generators generate an infinite
group, contrary to \cite[Theorem~5.19]{SeriesII}.
The converse uses finite type and
Theorem~\ref{th:short}. The preorders are controlled
by the finite sign tests in finite type and by
Theorem~\ref{th:affpre} in affine type.
\end{proof}

In particular any failure of a one-sided generation
equality in an irreducible infinite nonaffine group
forces infinitely many one-sided cells at that very
weight, by Theorem~\ref{th:finiteweight}. Finiteness
at a different strictly positive weight does not
suffice. For example $W(B_5)*W(A_1)$ has a finite
one-sided partition when the weight of its extra
involution exceeds the finite longest weight, and
also has the strictly positive failures of
\cite[Proposition~7.2]{SeriesXI}.


\begin{thebibliography}{99}
\raggedright
\bibitem{KL}
D.~Kazhdan and G.~Lusztig, Representations of Coxeter groups and Hecke algebras, \href{https://doi.org/10.1007/BF01390031}{Invent. Math.} 53 (1979), 165--184.

\bibitem{LusztigBook}
G.~Lusztig, Hecke Algebras with Unequal Parameters, CRM Monograph Series 18, American Mathematical Society, 2003. Revised edition (2014), \arxiv{math/0208154v2}.

\bibitem{Gcompute}
M.~Geck, Computing Kazhdan--Lusztig cells for unequal parameters, \href{https://doi.org/10.1016/j.jalgebra.2004.07.029}{J. Algebra} 281 (2004), 342--365, \arxiv{math/0312392v1}.

\bibitem{BonSemi}
C.~Bonnaf\'e, Semicontinuity properties of Kazhdan--Lusztig cells, New Zealand J.~Math. 39 (2009), 171--192, \arxiv{0808.3522v2}.

\bibitem{BonBook}
C.~Bonnaf\'e, \href{https://doi.org/10.1007/978-3-319-70736-5}{Kazhdan--Lusztig Cells with Unequal Parameters}, Algebra and Applications~24, Springer, Cham, 2017.

\bibitem{BI}
C.~Bonnaf\'e and L.~Iancu, Left cells in type $B_n$ with unequal parameters, \href{https://doi.org/10.1090/s1088-4165-03-00188-2}{Represent. Theory} 7 (2003), 587--609, \arxiv{math/0302037v1}.

\bibitem{BonnafeAsym}
C.~Bonnaf\'e, Two-sided cells in type $B$ (asymptotic case), \href{https://doi.org/10.1016/j.jalgebra.2006.05.035}{J. Algebra} 304 (2006), 216--236, \arxiv{math/0502086v3}.

\bibitem{BGIL}
C.~Bonnaf\'e, M.~Geck, L.~Iancu and T.~Lam, On domino insertion and Kazhdan--Lusztig cells in type $B_n$, in Representation Theory of Algebraic Groups and Quantum Groups, \href{https://doi.org/10.1007/978-0-8176-4697-4_3}{Progr. Math. 284}, Birkh\"auser, 2010, 33--54.

\bibitem{TangDomino}
Q.~Tang, Domino insertion and cells in type $B$, \hexa{2611.00405v1} (2026).

\bibitem{ZS}
Y.~Zhang, Integral and Hecke-algebra semicontinuity of Kazhdan--Lusztig cells in type $B$, preprint, \hexa{2612.03882v2} (2026).

\bibitem{ZFinite}
Y.~Zhang, Integral cellular bases and wall filtrations for finite Coxeter groups, \hexa{2612.08370v1} (2026).

\bibitem{ZOrder}
Y.~Zhang, The Kazhdan--Lusztig order, recursive induction and alternating paths,
\hexa{2612.03881v2} (2026).

\bibitem{GeckInd}
M.~Geck, On the induction of Kazhdan--Lusztig cells, \href{https://doi.org/10.1112/S0024609303002236}{Bull. London Math. Soc.} 35 (2003), 608--614.

\bibitem{GeckRelative}
M.~Geck, Relative Kazhdan--Lusztig cells, \href{https://doi.org/10.1090/S1088-4165-06-00287-1}{Represent. Theory} 10 (2006), 481--524, \arxiv{math/0504216v2}.

\bibitem{GuilInd}
J.~Guilhot, Generalized induction of Kazhdan--Lusztig cells, \href{https://doi.org/10.5802/aif.2468}{Ann. Inst. Fourier (Grenoble) 59 (2009), 1385--1412}, \arxiv{0802.1408v3}.

\bibitem{DuSign}
J.~Du, Sign types and Kazhdan--Lusztig cells, \href{https://camath.fudan.edu.cn/camb/ch/reader/view_abstract.aspx?file_no=12B104&flag=1}{Chinese Ann. Math. Ser.~B} 12 (1991), no.~1, 33--39.

\bibitem{GuilTrans}
J.~Guilhot, On the determination of Kazhdan--Lusztig cells for affine Weyl groups with unequal parameters, \href{https://doi.org/10.1016/j.jalgebra.2007.08.027}{J.~Algebra 318 (2007), 893--917}, \arxiv{math/0702272v5}.

\bibitem{Gun}
P.~E.~Gunnells, Automata and cells in affine Weyl groups, \href{https://doi.org/10.1090/S1088-4165-2010-00391-X}{Represent. Theory} 14 (2010), 627--644, \arxiv{0807.2463v2}.

\bibitem{Guilhot}
J.~Guilhot, Kazhdan--Lusztig cells in affine Weyl groups of rank~2, \href{https://doi.org/10.1093/imrn/rnp243}{Int. Math. Res. Not. IMRN} (2010), 3422--3462, \arxiv{0901.1711v3}.

\bibitem{GPC}
J.~Guilhot and J.~Parkinson, Balanced representations, the asymptotic Plancherel formula, and Lusztig's conjectures for $\widetilde C_2$, \href{https://doi.org/10.5802/alco.75}{Algebr. Comb.} 2 (2019), 969--1031, \arxiv{1803.11067v2}.

\bibitem{GPG}
J.~Guilhot and J.~Parkinson, A proof of Lusztig's conjectures for affine type $G_2$ with arbitrary parameters, \href{https://doi.org/10.1112/plms.12211}{Proc. Lond. Math. Soc.} (3) 118 (2019), 1188--1244, \arxiv{1711.06551v5}.

\bibitem{ZAffine}
Y.~Zhang, Affine cellular filtrations and sharp parameter walls, \hexa{2612.08371v1} (2026).

\bibitem{TangAff}
Q.~Tang, A proof of Lusztig's conjectures for extended affine Weyl groups, \hexa{2611.00411v4} (2026).

\bibitem{SeriesII}
Y.~Zhang, Degree detection and the lowest cells of~Coxeter~groups, Paper~II in this series, revised manuscript (2026).

\bibitem{SeriesIII}
Y.~Zhang, Semicontinuity of Kazhdan--Lusztig cells for finite-rank Coxeter systems under four of Lusztig's properties, Paper~III in this series, revised manuscript (2026).

\bibitem{SeriesIV}
Y.~Zhang, Integral cell modules over parameter cones, Paper~IV in this series, revised manuscript (2026).

\bibitem{SeriesIX}
Y.~Zhang, Counterexamples to Bonnaf\'e's semicontinuity conjecture, Paper~IX in this series, revised manuscript (2026).

\bibitem{SeriesXI}
Y.~Zhang, Cells and chamber generation in Coxeter amalgams and graph products, Paper~XI in this series, revised manuscript (2026).

\bibitem{Cass}
B.~Casselman, Coxeter groups. Part I. Geometry and combinatorics, \href{https://personal.math.ubc.ca/~cass/coxeter/r.html}{University of British Columbia, online notes}.

\bibitem{BjBr}
A.~Bj\"orner and F.~Brenti, \href{https://doi.org/10.1007/3-540-27596-7}{Combinatorics of Coxeter Groups}, Graduate Texts in Mathematics 231, Springer, 2005.

\bibitem{BonDyer}
C.~Bonnaf\'e and M.~Dyer, Semidirect product decomposition of Coxeter groups, \href{https://doi.org/10.1080/00927870902980354}{Comm. Algebra} 38 (2010), 1549--1574, \arxiv{0805.4100v3}.

\bibitem{XiComplete}
N.~Xi, Lusztig's $a$-function for Coxeter groups with complete graphs, \href{https://www.math.sinica.edu.tw/bulletins/20121/2012103.pdf}{Bull. Inst. Math. Acad. Sin. (N.S.)} 7 (2012), 71--90.

\bibitem{Humphreys}
J.~E.~Humphreys, \href{https://doi.org/10.1017/CBO9780511623646}{Reflection Groups and Coxeter Groups}, Cambridge Studies in Advanced Mathematics 29, Cambridge University Press, 1990.

\bibitem{HL}
C.~Hohlweg and J.-P.~Labb\'e, On inversion sets and the weak order in Coxeter groups, \href{https://doi.org/10.1016/j.ejc.2016.01.002}{European J. Combin.} 55 (2016), 1--19, \arxiv{1502.06926v3}.

\bibitem{HLR}
C.~Hohlweg, J.-P.~Labb\'e and V.~Ripoll, Asymptotical behaviour of roots of infinite Coxeter groups, \href{https://doi.org/10.4153/CJM-2013-024-6}{Canad. J. Math.} 66 (2014), 323--353, \arxiv{1112.5415v3}.

\bibitem{BKPST}
S.~C.~Billey, M.~Konvalinka, T.~K.~Petersen, W.~Slofstra and B.~E.~Tenner, Parabolic double cosets in Coxeter groups, \href{https://doi.org/10.37236/6741}{Electron. J. Combin.} 25 (2018), no.~1, Paper 1.23.

\bibitem{Speyer}
D.~E.~Speyer, Powers of Coxeter elements in infinite groups are reduced, \href{https://doi.org/10.1090/S0002-9939-08-09638-X}{Proc. Amer. Math. Soc.} 137 (2009), no.~4, 1295--1302, \arxiv{0710.3188v1}.

\bibitem{SeriesVI}
Y.~Zhang, Lusztig's conjectures and cells in two-dimensional Coxeter groups, Paper~VI in this series, revised manuscript (2026).

\bibitem{FIPoly}
F.~Fillastre and I.~Izmestiev, Shapes of polyhedra, mixed volumes and hyperbolic geometry, \href{https://doi.org/10.1112/S002557931600019X}{Mathematika} 63 (2017), no.~1, 124--183, \arxiv{1310.1560v1}.

\bibitem{CHbound}
X.~Chen and H.~Hu, Boundedness of Lusztig's $\mathbf a$-function
for Coxeter groups of finite rank,
\href{https://doi.org/10.1007/s00222-026-01453-1}{Invent. Math.} (2026),
\arxiv{2503.06432v10}.

\bibitem{Giso}
M.~Geck, On Iwahori--Hecke algebras with unequal parameters and Lusztig's isomorphism theorem, \href{https://doi.org/10.4310/PAMQ.2011.v7.n3.a5}{Pure Appl. Math. Q.} 7 (2011), 587--620, \arxiv{0711.2522v4}.

\bibitem{XieComplete}
X.~Xie, Conjectures P1--P15 for Coxeter groups with complete graph, \href{https://doi.org/10.1016/j.aim.2021.107565}{Adv. Math.} 379 (2021), 107565, \arxiv{1903.00078v2}.

\bibitem{EW}
B.~Elias and G.~Williamson, The Hodge theory of Soergel bimodules, \href{https://doi.org/10.4007/annals.2014.180.3.6}{Ann. of Math.} (2) 180 (2014), 1089--1136.

\bibitem{GeckMurphy}
M.~Geck, Kazhdan--Lusztig cells and the Murphy basis, \href{https://doi.org/10.1017/S0024611506015930}{Proc. London Math. Soc.} 93 (2006), 635--665, \arxiv{math/0504217v2}.

\bibitem{Schensted}
C.~Schensted, \href{https://doi.org/10.4153/CJM-1961-015-3}{Longest increasing and decreasing subsequences}, Canad. J. Math. 13 (1961), 179--191.

\bibitem{Nystedt}
P.~Nystedt, A survey of $s$-unital and locally unital rings, \href{https://doi.org/10.18273/revint.v37n2-2019003}{Rev. Integr. Temas Mat.} 37 (2019), no.~2, 251--260, \arxiv{1809.02117v2}.

\bibitem{Higman}
G.~Higman, Ordering by divisibility in abstract algebras, \href{https://doi.org/10.1112/plms/s3-2.1.326}{Proc. London Math. Soc. (3) 2 (1952), 326--336}.

\bibitem{BGasym}
C.~Bonnaf\'e and J.~Guilhot, Asymptotic lowest two-sided cell, \arxiv{1103.4025v2} (2011).

\bibitem{TangP}
Q.~Tang, Lusztig's conjectures for $B_n$, $\widetilde B_n$, and $\widetilde C_n$, \hexa{2611.00205v3} (2026).

\bibitem{GaoXie}
J.~Gao and X.~Xie, Conjectures P1--P15 for hyperbolic Coxeter groups of rank 3,
\href{https://doi.org/10.1016/j.jalgebra.2020.09.020}{J. Algebra} 567 (2021), 139--195, \arxiv{1906.09451v2}.

\bibitem{CJ}
M.~Chlouveraki and N.~Jacon, Schur elements for the Ariki--Koike algebra and applications, \href{https://doi.org/10.1007/s10801-011-0314-4}{J. Algebraic Combin.} 35 (2012), no.~2, 291--311, \arxiv{1105.5910v1}.

\bibitem{Sol}
M.~Solleveld, Affine Hecke algebras and their representations, \href{https://doi.org/10.1016/j.indag.2021.01.005}{Indag. Math.} (N.S.) 32 (2021), 1005--1082, \arxiv{2009.03007v2}.

\bibitem{LusztigMult}
G.~Lusztig, Singularities, character formulas, and a $q$-analog of weight multiplicities, \href{https://www.numdam.org/item/AST_1983__101-102__208_0/}{Ast\'erisque 101--102 (1983), 208--229}.

\bibitem{KatoSF}
S.-i.~Kato, Spherical functions and a $q$-analogue of Kostant's weight multiplicity formula, \href{https://doi.org/10.1007/BF01389223}{Invent. Math. 66 (1982), 461--468}.

\bibitem{NelsenRam}
K.~Nelsen and A.~Ram, Kostka--Foulkes polynomials and Macdonald spherical functions, in \emph{Surveys in Combinatorics 2003}, London Math. Soc. Lecture Note Ser. 307, Cambridge University Press, \href{https://doi.org/10.1017/CBO9781107359970.011}{2003, 325--370}, \arxiv{math/0401298v1}.

\bibitem{LPP}
N.~Libedinsky, L.~Patimo and D.~Plaza, Pre-canonical bases on affine Hecke algebras, \href{https://doi.org/10.1016/j.aim.2022.108255}{Adv. Math. 399 (2022), Paper No.~108255}, \arxiv{2103.06903v3}.

\bibitem{LusztigGraded}
G.~Lusztig, Affine Hecke algebras and their graded version, \href{https://doi.org/10.1090/S0894-0347-1989-0991016-9}{J.~Amer. Math. Soc.} 2 (1989), 599--635.

\bibitem{KR}
M.~Kreuzer and L.~Robbiano, \href{https://doi.org/10.1007/978-3-540-70628-1}{Computational Commutative Algebra 1}, Springer, Berlin, 2000.

\bibitem{LusCellsIV}
G.~Lusztig, \href{https://math.mit.edu/~dav/atlassem/lusztig89B.pdf}{Cells in affine Weyl groups, IV},
J.~Fac. Sci. Univ. Tokyo Sect.~IA Math. 36 (1989), 297--328.

\bibitem{Dawydiak}
S.~Dawydiak, \href{https://doi.org/10.1017/S1474748025101321}{Denominators in Lusztig's asymptotic Hecke algebra via the Plancherel formula}, J.~Inst. Math. Jussieu 25 (2026), 285--337.

\bibitem{SeriesVII}
Y.~Zhang, Lusztig's conjectures for Coxeter groups of spherical rank three, Paper~VII in this series, revised manuscript (2026).

\bibitem{Amitsur}
A.~S.~Amitsur, Algebras over infinite fields, \href{https://doi.org/10.1090/S0002-9939-1956-0075933-2}{Proc. Amer. Math. Soc.} 7 (1956), 35--48.

\bibitem{Kaplansky}
I.~Kaplansky, Rings with a polynomial identity, \href{https://doi.org/10.1090/S0002-9904-1948-09049-8}{Bull. Amer. Math. Soc.} 54 (1948), 575--580.

\bibitem{AmLev}
A.~S.~Amitsur and J.~Levitzki, Minimal identities for algebras, \href{https://doi.org/10.1090/S0002-9939-1950-0036751-9}{Proc. Amer. Math. Soc.} 1 (1950), 449--463.

\bibitem{Levitzki}
J.~Levitzki, A theorem on polynomial identities,
\href{https://doi.org/10.1090/S0002-9939-1950-0035758-5}{Proc. Amer. Math. Soc.} 1 (1950), 334--341.

\bibitem{vanLeeuwen}
M.~A.~A.~van Leeuwen, The Robinson--Schensted and Sch\"utzenberger algorithms, an elementary approach, \href{https://doi.org/10.37236/1273}{Electron. J. Combin.} 3 (1996), no.~2, Research Paper~R15.

\bibitem{Taskin}
M.~Ta\c{s}k\i n, Plactic relations for $r$-domino tableaux, \href{https://doi.org/10.37236/2042}{Electron. J. Combin.} 19 (2012), no.~1, Paper~P38, \arxiv{0803.1148v3}.

\bibitem{GIa}
M.~Geck and L.~Iancu, Lusztig's $a$-function in type $B_n$ in the asymptotic case, \href{https://doi.org/10.1017/s0027763000026878}{Nagoya Math. J.} 182 (2006), 199--240, \arxiv{math/0504213v2}.

\bibitem{Apostol}
T.~M.~Apostol, \href{https://doi.org/10.1007/978-1-4757-5579-4}{Introduction to Analytic Number Theory}, Undergraduate Texts in Mathematics, Springer, New York, 1976.

\bibitem{PietrahoConstruct}
T.~Pietraho, Cells and constructible representations in type $B$, New York J. Math. 14 (2008), 411--430, \arxiv{0710.3846v2}.

\bibitem{PietrahoEquiv}
T.~Pietraho, Equivalence classes in the Weyl groups of type $B_n$, \href{https://doi.org/10.1007/s10801-007-0085-0}{J. Algebraic Combin.} 27 (2008), 247--262, \arxiv{math/0607231v2}.

\bibitem{Gerr}
M.~Geck, Erratum to Left cells and constructible representations, \href{https://doi.org/10.1090/S1088-4165-07-00321-4}{Represent. Theory} 11 (2007), 172--173.

\bibitem{GP}
M.~Geck and G.~Pfeiffer, \href{https://doi.org/10.1093/oso/9780198502500.001.0001}{Characters of Finite Coxeter Groups and Iwahori--Hecke Algebras}, London Mathematical Society Monographs, New Series 21, Oxford University Press, 2000.

\bibitem{Gconstruct}
M.~Geck, Left cells and constructible representations, \href{https://doi.org/10.1090/S1088-4165-05-00245-1}{Represent. Theory} 9 (2005), 385--416, \arxiv{math/0404510v2}.

\bibitem{BonnafeCells}
C.~Bonnaf\'e, On Kazhdan--Lusztig cells in type $B$, \href{https://doi.org/10.1007/s10801-009-0183-2}{J. Algebraic Combin.} 31 (2010), 53--82, \arxiv{0806.0214v2}.

\bibitem{BonnafeErratum}
C.~Bonnaf\'e, Erratum to: On Kazhdan--Lusztig cells in type $B$, \href{https://doi.org/10.1007/s10801-012-0351-7}{J. Algebraic Combin.} 35 (2012), 515--517.

\bibitem{SeriesI}
Y.~Zhang, Cocenters and twisted centralizers of Hecke algebras, Paper~I in this series, revised manuscript (2026).

\bibitem{RaumSkalski}
S.~Raum and A.~Skalski, Classifying right-angled Hecke $C^*$-algebras via $K$-theoretic invariants, \href{https://doi.org/10.1016/j.aim.2022.108559}{Adv. Math.} 407 (2022), 108559, \arxiv{2103.02962v4}.

\bibitem{OkunScott}
B.~Okun and R.~Scott, The Atiyah conjecture for the Hecke algebra of the infinite dihedral group, \href{https://doi.org/10.4171/GGD/259}{Groups Geom. Dyn.} 8 (2014), 1161--1194, \arxiv{1202.6285v2}.

\bibitem{GLP}
J.~Guilhot, E.~Little and J.~Parkinson, Bounded weight functions on regular languages and groups, \href{https://doi.org/10.4171/GGD/983}{Groups Geom. Dyn.}, published online 27 August 2026, \arxiv{2510.17061v1}.

\bibitem{SeriesV}
Y.~Zhang, Parabolic reduction and diagonal degree tests for Lusztig's conjectures, Paper~V in this series, revised manuscript (2026).

\bibitem{ShiYangMixed}
J.-y.~Shi and G.~Yang, Kazhdan--Lusztig cells in some weighted Coxeter groups, \href{https://doi.org/10.1007/s11425-017-9133-2}{Sci. China Math.} 61 (2018), 325--352.

\bibitem{KashGB}
M.~Kashiwara, Global crystal bases of quantum groups, \href{https://doi.org/10.1215/S0012-7094-93-06920-7}{Duke Math. J.} 69 (1993), 455--485.

\bibitem{ShiYang}
J.-y.~Shi and G.~Yang, The weighted universal Coxeter group and some related conjectures of Lusztig, \href{https://doi.org/10.1016/j.jalgebra.2015.05.021}{J. Algebra} 441 (2015), 678--694.

\bibitem{PilaudStump}
V.~Pilaud and C.~Stump, EL-labelings and canonical spanning trees for subword complexes, in Discrete Geometry and Optimization, \href{https://doi.org/10.1007/978-3-319-00200-2_13}{Fields Inst. Commun. 69}, Springer, 2013, 213--248, \arxiv{1210.1435v2}.

\bibitem{SeriesX}
Y.~Zhang, Chamber generation and corrected semicontinuity in spherical rank three, Paper~X in this series, revised manuscript (2026).

\bibitem{ShiCox}
J.-y. Shi, Coxeter elements and Kazhdan--Lusztig cells, \href{https://doi.org/10.1006/jabr.2001.9090}{J.~Algebra 250 (2002), 229--251}.

\bibitem{GeckHalls}
M.~Geck and A.~Halls, On the Kazhdan--Lusztig cells in type $E_8$, \href{https://doi.org/10.1090/mcom/2963}{Math. Comp.} 84 (2015), 3029--3049, \arxiv{1401.6804v3}.

\bibitem{TangConn}
Q.~Tang, A proof of Lusztig's connectedness conjecture in finite type, \hexa{2611.00406v4} (2026).

\bibitem{LusztigFirst}
G.~Lusztig, Hecke algebras with unequal parameters, first version, \arxiv{math/0208154v1} (2002).

\bibitem{BGCells}
M.~Belolipetsky and P.~E.~Gunnells, \href{https://doi.org/10.1016/j.jalgebra.2013.03.016}{Cells in Coxeter groups, I}, J.~Algebra 385 (2013), 134--144, \arxiv{1012.0489v4}.

\bibitem{ShiCounter}
J.-Y.~Shi, \href{https://doi.org/10.1016/j.jalgebra.2010.01.018}{A counter-example to a conjecture of Lusztig}, J.~Algebra 323 (2010), 2591--2598.

\bibitem{TangArchive}
Q.~Tang,
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/tag/rounds-1-18}{Research archives, rounds 1--18},
Lusztig-P1-P15, public research notes, 15 November 2026.
Round~18, \nolinkurl{finite_source_pointwise_a_lower_support.md},
\nolinkurl{bounded_source_pointwise_a_lower_support.md},
\nolinkurl{heavy_vertex_arbitrary_commuting_core_conditional.md},
\nolinkurl{heavy_vertex_principal_cells_from_p15.md},
\nolinkurl{heavy_vertex_principal_independent_p15.md}
and \nolinkurl{heavy_vertex_principal_orthogonality_and_units.md}.
\end{thebibliography}
\end{document}